\documentclass[a4paper,UKenglish]{lipics-v2021}
\usepackage{booktabs}
\usepackage{placeins}
\usepackage{float}
\usepackage{figures/paper-figures}

\title{Push and PushPush Puzzles Are PSPACE-Complete}
\titlerunning{Push and PushPush Puzzles Are PSPACE-Complete}
\author{Xuyang Peng}{Shanghai Jiao Tong University, Shanghai, China}{}{}{}
\authorrunning{X. Peng}
\Copyright{Xuyang Peng}
\hideLIPIcs
\nolinenumbers
\makeatletter
\def\ps@plain{\let\@mkboth\@gobbletwo
  \let\@oddhead\@empty
  \let\@evenhead\@empty
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}%
  \def\@evenfoot{\hfil\normalfont\thepage\hfil}}
\makeatother
\hypersetup{hidelinks}
\AtBeginDocument{\definecolor{lipicsYellow}{gray}{1}}
\begin{document}
% Title page: title, author, abstract; affiliation and email in a footnote.
\thispagestyle{empty}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\begin{center}
  \vspace*{1cm}
  % 16.5pt instead of the class size 17.28pt, so that the title fits on one line.
  {\fontsize{16.5}{20}\selectfont\sffamily\bfseries Push and PushPush Puzzles Are PSPACE-Complete\par}
  \vspace{1.5em}
  {\large Xuyang Peng\footnote{Shanghai Jiao Tong University. Email: \texttt{controlvector@sjtu.edu.cn}}\par}
  \vspace{3em}
  {\bfseries Abstract\par}
\end{center}
\endgroup
\setcounter{footnote}{0}
\begin{list}{}{\leftmargin=2em\rightmargin=2em\itemindent=1.5em\listparindent=1.5em\parsep=0pt}\item[]
In the pushing-block puzzles Push-$k$ and PushPush-$k$, a player walks on a grid and pushes a line of at most $k$ boxes, by one cell in Push and until stopped in PushPush; $k=*$ means unbounded strength.
Hoffmann proved Push-$*$ NP-hard in 2000 and asked whether it is PSPACE-complete; the question has remained open since.
We prove that Push-$*$ and PushPush-$*$ are PSPACE-complete, as are the storage versions, where the boxes must end exactly on prescribed targets, for every fixed $k\geq1$ and $k=*$, for both Push and PushPush, with and without fixed walls.
Together with known results, this completes their complexity classification.
All main theorems are formally verified in Lean~4.

At unbounded strength, no block of boxes is immovable, so standard box-wall constructions fail.
For Push-$*$S, we instead use the exact target to freeze the boxes around a constraint-logic board.
For PushPush, we simulate self-closing doors with sliding boxes; for storage goals, a cleanup chain resets every accepting run to one fixed configuration, covering all strengths at once.
For Push-$*$ and PushPush-$*$, we replace the target with a wall-free gadget that requires a single configuration to pass a fixed sequence of row and column counts to reach the goal.
For Push storage, one walled construction forces every solution to use single-box pushes at any strength, and $(k+1)$-wide box-wall gadgets give the wall-free case for fixed~$k$.
\end{list}
\clearpage

% Table of contents (tighter spacing so it fits on a single page).
\begingroup
\small
\linespread{0.92}\selectfont
\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.15em \@plus\p@}%
    \setlength\@tempdima{1.5em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil
      \nobreak\hb@xt@\@pnumwidth{\hss #2\kern-\p@\kern\p@}\par
    \endgroup
  \fi}
\makeatother
\tableofcontents
\endgroup
\clearpage
% First ten pages: introduction with results and related work, technical overview.
\section{Introduction}
\label{sec:introduction}

Pushing-block puzzles are a classical family of motion-planning problems with movable obstacles.
A player walks on a rectangular grid whose cells are empty or occupied by unit boxes.
In one move, the player steps into an adjacent empty cell or pushes boxes in the direction of motion.
The variants differ in four respects.
\begin{itemize}
\item \emph{Movement.} In Push, a push moves the boxes by one cell; in PushPush, they slide until they are stopped by another box, a wall, or the boundary of the rectangle.
\item \emph{Strength.} In Push-$k$ and PushPush-$k$, a push moves a contiguous line of at most $k$ boxes; we write $*$ for unbounded strength.
\item \emph{Walls.} Without a suffix, the boundary of the rectangle is the only fixed obstacle; the suffix F permits fixed internal walls.
\item \emph{Goal.} Without a suffix, the player must reach a given cell. The suffix S replaces this by an exact storage goal: the final set of boxes must equal a prescribed target set of the same size, and the player may end anywhere.
\end{itemize}
For example, Sokoban is Push-1FS, which Culberson proved PSPACE-complete~\cite{culberson1998sokoban}.
We call a cell that is neither a wall nor occupied by a box a \emph{hole}; the cell of the player is a hole.

\subsection{Our results}
\label{sec:results}

Two groups of cases have remained open.
Hoffmann proved Push-$*$ NP-hard in 2000 with a reduction that also applies to PushPush-$*$, and asked whether the problem is in NP or PSPACE-complete~\cite{hoffmann2000pushstar}; the question has been listed as open repeatedly since~\cite{demaine2004pushpush,ani2024checkable,group2026push1}.
Among the storage versions, only Push-1FS~\cite{culberson1998sokoban} and Push-1S~\cite{hearn2005ncl} were known to be PSPACE-complete.
We settle both.

\begin{theorem}
\label{thm:star}
Push-$*$, PushPush-$*$, and PushPush-$*$F are PSPACE-complete.
\end{theorem}

\begin{theorem}
\label{thm:storage}
For every fixed $k\geq1$ and for $k=*$, Push-$k$S, Push-$k$FS, PushPush-$k$S, and PushPush-$k$FS are PSPACE-complete.
\end{theorem}

Membership in PSPACE is standard (Section~\ref{sec:preliminaries}), so both theorems are hardness results; for $k=1$, Push-1S and Push-1FS were known, and we include them for uniformity.
Together with the known results, the theorems complete the classification in Table~\ref{tab:classification}: for every fixed $k\geq1$ and for unbounded strength, Push and PushPush are PSPACE-complete under both goals, with and without fixed walls.

\begin{table}[!ht]
  \caption{PSPACE-completeness of pushing-block puzzles. Citations give prior results; \textbf{New} marks results of this paper.
    Rows give the movement rule and suffixes, columns the pushing strength.}
  \label{tab:classification}
  \centering
  \begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\noindent\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Problem family & $1$ & Fixed $k\geq2$ & $*$ \\
\midrule
Push & \cite{destefano2025push1,group2026push1} & \cite{ani2024checkable} & \textbf{New} \\
Push (F) & \cite{ani2022push1f} & \cite{demaine2002push2f} & \cite{bremner1994blocks,ani2024checkable} \\
Push (S) & \cite{hearn2005ncl} & \textbf{New} & \textbf{New} \\
Push (FS) & \cite{culberson1998sokoban} & \textbf{New} & \textbf{New} \\
PushPush, PushPush (F) & \cite{demaine2004pushpush} & \cite{demaine2004pushpush} & \textbf{New} \\
PushPush (S), PushPush (FS) & \textbf{New} & \textbf{New} & \textbf{New} \\
\bottomrule
\end{tabular*}\par
\endgroup

\end{table}

This paper is mathematically self-contained.
In addition, we have completely formalized the proofs of Theorems~\ref{thm:star} and~\ref{thm:storage} in Lean~4; the formalization is available at \url{https://github.com/Galuisss/push-puzzles-lean}.

\subsection{Related work}
\label{sec:related}

\subparagraph*{Walls and rigid backgrounds.}
Every F variant contains its wall-free counterpart and inherits its lower bounds.
Bremner, O'Rourke, and Shermer showed in an unpublished manuscript that Push-$*$F is PSPACE-complete~\cite{bremner1994blocks}; Ani et al.\ later gave a complete proof~\cite{ani2024checkable}.
Demaine, Hearn, and Hoffmann proved Push-$k$F PSPACE-complete for every fixed $k\geq2$~\cite{demaine2002push2f}, and Push-1F followed in 2022~\cite{ani2022push1f}.
Without walls, a reduction needs boxes that act as walls.
At fixed strength $k$, a $(k+1)\times(k+1)$ square of boxes can never move and serves as a fixed wall~\cite{demaine2004pushpush}; such walls are thick, so gadgets built from thin fixed walls do not carry over directly.
With such backgrounds, the player-goal versions are resolved at every fixed strength: PushPush-$k$ is PSPACE-complete for every $k\geq1$~\cite{demaine2004pushpush}, Push-$k$ for every $k\geq2$~\cite{ani2024checkable}, and Push-1 was recently resolved by two independent proofs~\cite{destefano2025push1,group2026push1}.

\subparagraph*{Unbounded strength.}
Hoffmann's NP-hardness proof for Push-$*$~\cite{hoffmann2000pushstar} is also included in~\cite{demaine2003pushing}.
The question whether Push-$*$ is PSPACE-complete was listed as open in 2004~\cite{demaine2004pushpush} and 2024~\cite{ani2024checkable}, and was raised again after the resolution of Push-1~\cite{group2026push1}.
At unbounded strength a single push may move an arbitrarily long line of boxes, so no block of boxes, however thick, is rigid, and the player can shift or break any part of a gadget.
Since Push-$*$F is PSPACE-complete, Hoffmann's question is about boards without fixed walls.

\subparagraph*{Storage goals.}
Culberson's proof for Sokoban~\cite{culberson1998sokoban} simulates a linear bounded automaton with fixed walls.
Hearn and Demaine introduced nondeterministic constraint logic (NCL) and reduced it to Push-1S, using $2\times2$ blocks of boxes as walls~\cite{hearn2005ncl}.
No exact storage version of PushPush was known.
The storage versions do not follow from the player-goal results, even with fixed walls: an exact storage goal fixes the final position of every box, while in the known reductions the boxes that carry the computation end in positions that depend on the run.
For example, in the reduction for PushPush-$k$~\cite{demaine2004pushpush}, the boxes that encode automaton states and input symbols end in channels that depend on the chosen word.\footnote{Barish and Shibuya~\cite{barish2025storage} note PSPACE-completeness of single-box PushPush with a covering goal, in which every target must be occupied and additional boxes may remain elsewhere. Their instances have more boxes than targets. On instances with equally many boxes and targets the two goals coincide, so Theorem~\ref{thm:storage} also gives hardness for covering goals; hardness for covering goals does not imply hardness for exact storage goals.}
Nor does a reduction for one strength carry over to another, since a stronger player has more moves.

\subparagraph*{Checkable gadgets.}
Allowing gadgets to be misused and catching misuse in a subsequent forced check is an established method: Ani et al.~\cite{ani2022push1f,ani2024checkable} introduced \emph{checkable gadgets} for Push-1F, and the MIT Hardness Group et al.~\cite{group2026push1} extended this framework to reconfiguration via \emph{checkable gizmos} for Push-1.
Our contribution is therefore not end-state checking itself, but the problem-specific constructions needed where existing gadgets and rigid box walls fail.

\subparagraph*{Source problems.}
NCL is PSPACE-complete for planar graphs~\cite{hearn2005ncl}, and van der Zanden showed that it stays PSPACE-complete for planar graphs of bounded bandwidth~\cite{vanDerZanden2015}, which our Push-$*$ constructions use to keep the nesting of gadgets bounded.
For PushPush we reduce from reachability in networks of directed symmetric self-closing doors, which Ani et al.\ proved PSPACE-complete~\cite{ani2021doors}.

\section{Technical overview}
\label{sec:overview}

Following the checkable-gadget and checkable-gizmo approach~\cite{ani2022push1f,ani2024checkable,group2026push1}, we catch unintended moves at the end rather than forbidding them locally.
Our contributions are the constructions for each regime: multi-scale separator freezing for Push-$*$S (Section~\ref{sec:ov-push-storage}), a wall-free count \emph{reader} and certificate for Push-$*$ (Section~\ref{sec:ov-push-star}), role-swapping doors and a cleanup route for PushPush (Section~\ref{sec:ov-pushpush}), and a single-push move-graph condition with thick-wall gadgets for Push storage (Section~\ref{sec:ov-push-k}).

\subsection{\texorpdfstring{Push-$*$S: trains of boxes and a protected background}{Push-*S: trains of boxes and a protected background}}
\label{sec:ov-push-storage}

\subparagraph*{The source problem.}
A \emph{constraint graph}~\cite{hearn2005ncl} has oriented edges and two types of vertices, each with three edges.
At an \emph{OR} vertex at least one edge must point in, and at an \emph{AND} vertex its \emph{heavy} edge or both of its \emph{light} edges must point in.
An edge pointing into a vertex is a resource held by that vertex, and a \emph{move} reverses one edge, handing the resource to the other endpoint, so that all constraints stay satisfied.
NCL asks whether moves lead from a satisfying orientation $\sigma$ to another one,~$\tau$; it is PSPACE-complete~\cite{hearn2005ncl}.

\subparagraph*{AND and OR gadgets.}
We first build the board with fixed walls.
Each edge $e$ becomes a long vertical line of boxes, its \emph{train}, with an end at each endpoint of~$e$.
The train has two canonical positions one cell apart, and it \emph{points into} the end at which it stops one cell short, which leaves room there.
Figure~\ref{fig:push-cores} shows our gadget for an AND or OR vertex in representative states.
The train of its middle edge ends above a gap of holes, the \emph{core}, and the trains of its left and right edges pass on whether they point in through horizontal lines of boxes, the \emph{bars}, and a single box, the \emph{short bar}.
The boundary rows and columns of the board form the empty \emph{frame}, where the player starts, and empty paths from the frame, the \emph{corridors}, reach the gadget from below.
The core is joined to the corridors exactly when the edges that point in satisfy the constraint of the vertex.
Otherwise the core is \emph{cut off}, as in~(d) and~(g), and the gadget is built so that \emph{a cut-off core can only be reopened by a push from inside it}.
Our AND gadget lets its middle edge point in only after its left edge does, so we restrict NCL to such \emph{ordered} orientations; this keeps it PSPACE-hard (Appendix~\ref{app:push-source}).

\begin{figure}[!ht]
  \centering
  \input{figures/core-states}
  \caption{An OR (top) and an AND with its heavy edge on the right (bottom), labelled by the edges that point in.
    Trains are blue, bars orange, short bars green, walls gray, holes joined to the frame through the bottom corridors yellow, other holes white; in~(d) and~(g) the core (red) is cut off, and in~(h), which is not ordered, it has closed.}
  \label{fig:push-cores}
\end{figure}

\begin{figure}[t]
  \centering
  \input{figures/push-board}
  \caption{(a)~A graph drawn as in Section~\ref{sec:push-walls}, not to scale: three nested wires in the top half, an OR and an AND in the bottom half; the central row is dashed, and the arrows give an orientation.
    (b)~The board of~(a) in the canonical configuration of this orientation, compressed: long uniform stretches are drawn as two cells, so local structure is exact and long distances are not to scale; the scales are those of Section~\ref{sec:push-no-walls}.
    Trains are blue, bars orange, short bars green, crossing cells dark, and holes yellow; gray cells are walls for Push-$*$FS and boxes for Push-$*$S, and light blue cells continue the column of a train to the frame.}
  \label{fig:push-layout}
\end{figure}

\subparagraph*{Wires and layout.}
To route the edges, we subdivide them by \emph{wires}, vertices with two edges that need at least one of them to point in.
A bar joins the two trains of a wire, and where a train meets the bar there is a \emph{pocket} of three holes, which is joined to a corridor while its train or the bar points into it.
The bar points into one end only, so if neither train points in, a pocket is cut off, and again only a push from inside can reopen it.
Figure~\ref{fig:push-layout} shows a whole board.
The \emph{central row} splits it into two halves, with wires above and wires, ANDs, and ORs below; each half's vertices nest like parentheses, with bars on their own \emph{working row}.

This gives soundness with walls.
The exact target $B_\tau$ is the canonical configuration of $\tau$, so trains and bars keep their lengths along a successful trajectory and every push reverses at most one edge.
Consider the first push after which some vertex $u$ is violated.
The constraints are monotone, so this push reversed an edge away from~$u$ by moving its train one cell towards $u$ from the far end, where the player now stands; a pocket or the core at $u$ is now cut off with the player outside, and it stays cut off, while $B_\tau$ has none.
Hence every orientation along the trajectory is satisfying, which proves Push-$*$FS PSPACE-complete (Theorem~\ref{thm:push-walls}); completeness pushes each train from the open pocket or core at its new endpoint.

\subparagraph*{Walls become boxes.}
For Push-$*$S we fill every wall cell with a box.
The \emph{tracks} are the columns of the trains (continued to the frame, except that a middle train stops at its working row) and the bar rows between their trains; the boxes off the tracks form the \emph{background}.
At unbounded strength the player could push a long segment of background along its row and later push it back, which the target cannot detect.
The main lemma (Lemma~\ref{lem:push-background}) says that \emph{along every trajectory that ends with $B_\tau$, no push moves a box off the tracks or fills a hole off the tracks}; then the proof with walls applies word for word.

The tool is that the player cannot go far from the empty frame, since few holes lie elsewhere.
If the cells of a set $A$ stay empty and $h$ holes lie outside~$A$, then after leaving $A$ at a cell $s$ the player stays within distance $h$ of $s$ until it returns to~$A$ (Lemma~\ref{lem:hole-radius}), because a push moves a hole to the player's new cell, which lies between the player and the old place of the hole.
So a hole farther than $h$ from $A$ that is a hole at the start and the end is never filled, and it keeps a segment of boxes through it from being pushed along its length; we add such single holes, the \emph{separators}.
Running the trajectory backwards, pulls keep the holes of $B_\tau$ on a set of pairwise non-adjacent rows and columns, the \emph{streets}, so no box off the streets ever moves.
On the streets, the corridors are the problem, since they bring holes deep into the board.
A vertex of level $j$ has its working row at depth $Y_j$ and its train corridors at distance $L_j$ from its trains, where the scales $Y_1<L_1<\dots<Y_m<L_m<D$ grow by a factor $\Theta(n)$ for $n$ trains.
We proceed from the central row outwards: the separators of one level are blocking, so its corridors stay empty and join~$A$, and $h$ drops enough for the separators at the next, shorter scale (Figures~\ref{fig:board-streets}--\ref{fig:board-cores} in Section~\ref{sec:push-no-walls}).
Planar NCL of bounded bandwidth~\cite{vanDerZanden2015} gives a constant nesting depth $m$, so the board has polynomial size.

\subsection{\texorpdfstring{Push-$*$: a certificate read from one configuration}{Push-*: a certificate read from one configuration}}
\label{sec:ov-push-star}

A player goal says nothing about the boxes.
The proof of Section~\ref{sec:ov-push-storage} used the exact target in three places: it started the backward street argument and kept the separators empty; it kept trains and bars at their lengths, so that tracks never exchange boxes; and it excluded cut-off pockets and cores at the end.
Without it, the player could, for instance, cut off a core and then walk to the goal.
We replace the target by a check that a player goal can enforce: \emph{the hole set of a single configuration passes a fixed list of row and column counts}.
This has two halves.
A \emph{reader} turns the player goal into such a check on any wall-free board, and a \emph{certificate theorem} shows that the check suffices on our board.
Neither forces a canonical final configuration, so we must extract from counts what the walled proof needs.

\subparagraph*{Reading programs.}
Let $E$ be a set of holes of a board $R$.
A \emph{read} chooses a side of $R$ and a quota $q_L\geq0$ for every line $L$ (row or column) perpendicular to it; on each such line it deletes the first $q_L$ holes of $E$ counted from that side, and it fails if $L$ has fewer.
A \emph{clear} deletes all remaining holes on chosen lines.
A \emph{program} is a fixed sequence of reads and clears, and it \emph{accepts} $E$ if no read fails.
It is \emph{full} for $E$ if its quotas add up to~$|E|$.
Pushes never change the number of holes, so fullness depends only on the initial configuration, and when a full program accepts, every clear deletes nothing: a clear then checks that earlier reads have emptied a line.
So the order of a full program gives lower bounds (reads succeed) and upper bounds (clears delete nothing) at every stage.
Acceptance is monotone: if a program accepts $F\subseteq E$, it accepts $E$.
Hence deleting extra holes only makes later reads harder---if the player still passes, the prescribed deletions also pass---so the reader may allow it.

\begin{figure}[t]
  \centering
  \input{figures/reading-scan}
  \caption{One read from the bottom with quotas $2,1,1$ on a $3\times3$ board $R$ (dashed), on the actual reader; holes the player can reach are yellow.
    (a)~The player is at the lower right corner $c$ of $R$.
    (b)~The exit cell east of $c$ is filled, and the holes of $R$ are out of reach.
    (c)~One push north from its pinhole has filled the lowest hole of the right column.
    (d)~All columns are read, and the player is at the goal (circle).}
  \label{fig:reader}
\end{figure}

\subparagraph*{A reader for one read.}
Consider a read from the bottom with quotas $q_x$ (Figure~\ref{fig:reader}).
We surround $R$ by boxes, except for a single \emph{exit cell} next to the lower right corner $c$ of $R$, a corridor down the east side, and in every column $x$ a \emph{pinhole} below~$R$.
The pinholes form a staircase: the pinhole of the next column to the west lies $q_x$ cells north of that of column~$x$, and the goal lies north of the westmost pinhole by the quota of its column.
The canonical route leaves $R$ through the exit, walks down the corridor, and fills the exit cell by two pushes north from below.
It then visits the pinholes east to west: from column $x$'s pinhole, $q_x$ northward pushes shift the column, fill its lowest $q_x$ holes in $R$, and reach the next pinhole.

Three counting arguments show that an arbitrary trajectory to the goal pays all quotas from one hole set.
First, below $R$ every cell holds a box except the pinholes, and a new hole there can only be made by a push that uses up a pinhole.
So the strip west of a column can first be entered from the south only through one of its pinholes; these first entries happen from east to west, and since there are as many pinholes as columns, every pinhole is first entered by a walk from the east, unused.
Second, until then the player leaves $R$ only through the exit cell, and a counting argument along the exit column shows that the first pinhole cannot be reached before the exit cell is filled, after which nothing can empty it.
Earlier excursions return through the same corner and can be cut out, which leaves a trajectory in $R$ that ends at $c$ with some hole set~$E$.
Third, once the exit is filled, approaching $R$ requires pushing columns north, costing one hole of $R$ per row; with more rows below $R$ than holes in $R$, the player never returns and every quota is paid from~$E$.

\subparagraph*{Many reads.}
For a read from another side, we rotate the board so that this side becomes the bottom and build the next reader around it.
The previous reader leaves auxiliary rows that cross the lines of the next read; we place reserve holes on them far from $R$, and the next read takes a fixed number of holes from each, so that all leftover holes avoid the rows and columns of $R$.
A clear is compiled into a read after preparing one reserve hole per row of $R$ below every column of~$R$: taking that many holes from the top of each chosen column always succeeds and deletes whatever holes of $R$ remain on it, just as the clear does.
Each step cubes the area, which gives the reader lemma (Lemma~\ref{lem:reader-push}): \emph{for a wall-free board $R$ and a program $\mathcal{P}$ of fixed length, there is a polynomial-size Push-$*$ instance that contains $R$ and is solvable if and only if $R$ has a reachable configuration with the player at~$c$ whose hole set $\mathcal{P}$ accepts.}
Our programs have $O(m)$ steps, which is a constant; this is the second place where bounded nesting depth is needed.

\subparagraph*{The certificate theorem.}
The board $R$ is that of Section~\ref{sec:ov-push-storage} with three changes, which we introduce where they are needed.
From the canonical configuration $B_\tau$ we compute a full program $\mathcal{P}_\tau$ with $O(m)$ steps that accepts the holes of $B_\tau$, and we prove (Theorem~\ref{thm:push-certificate}): \emph{if a trajectory from $B_\sigma$ ends with a hole set $E$ that $\mathcal{P}_\tau$ accepts, then $\tau$ is reachable from~$\sigma$.}
The final player position is arbitrary, and $E$ need not be canonical; for example, a short bar may end one cell beyond its canonical position.
So the proof derives from the counts exactly what the argument with walls needs: the background stays fixed, the tracks keep their boxes, the orientation can be decoded, and nothing is cut off.

\subparagraph*{Fixing the background from counts.}
The first reads take every cell of the boundary lines, so the frame is empty at the end and hence throughout, and the number of other holes is fixed.
Every quota takes holes on read lines and every clear deletes nothing, so every hole of $E$ lies on a read line; the order of the reads places $E$ in two unions of pairwise non-adjacent rows and columns, whose intersection is essentially the streets.
The backward argument of Section~\ref{sec:ov-push-storage} needs only this: if $E$ lies in such a union, then so do the holes of every configuration of the trajectory, wherever the player ends.
A read counts holes from an end of a line, so by itself it cannot certify that a particular cell, such as a separator on the central row, is still a hole.
We therefore add \emph{marker holes} a few cells from these separators, in both $B_\sigma$ and~$B_\tau$.
Markers lie beyond the reach of the player, so they can only be filled; saturated reads of the marker rows show that none ever was, so no push used a marker as its first hole, and turning the markers back into boxes leaves every push legal.
With markers as cut points, the reads certify the separators level by level: when the separator row of a level is read, only the columns of that level can still pay, at most one hole each, and the quota equals their number.
The stages of Section~\ref{sec:ov-push-storage} then go through.
Their budgets must come from the global number of holes minus holes already shown to stay empty, never from the boxes of individual tracks, which are not known yet.

\subparagraph*{Tracks that exchange boxes.}
This is the new difficulty.
With an exact target, every train ends with its initial boxes; here, two kinds of exchange remain possible.
A train whose lower end meets a long bar of an AND or OR vertex may absorb $J_i\geq0$ boxes from it, and a middle train may give boxes to the working row of its core.
All other exchanges would need the player to stand on or push the fixed background behind a pocket, and reads of the working rows show that every wire bar keeps its boxes.
For a train $i$, let $\theta_i\in\{0,1\}$ say whether $\tau$ points it into its upper end, and let $z_i\in\{0,1\}$ be its number of holes left on the \emph{probe row} of its level, two rows beyond the working row, when that row is read.
The reads of the column of train $i$ give $J_i=\theta_i-z_i$ for an ordinary train, and $z_i-\theta_i\geq0$ for a middle train, with equality only if it gave no box away.
Reading and clearing the probe row of a level gives $\sum_i z_i=\sum_i \theta_i$ over its trains, that is,
\[
  \textstyle\sum_{\text{middle trains }i}(z_i-\theta_i)\;=\;\sum_{\text{ordinary trains }i}J_i .
\]
Both sides are sums of non-negative terms, but a box absorbed by one train can be paid for by a box given away by another, so the equation alone does not make the terms vanish.

\begin{figure}[t]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0,0) rectangle (134,45.00);
\draw (10.0,6.0) rectangle (54.0,40.0);
\path[train box] (15.69,12.64) rectangle (16.89,34.04);
\path[train box] (26.16,12.64) rectangle (27.36,34.04);
\path[train box] (36.64,12.64) rectangle (37.84,34.04);
\path[train box] (47.11,18.08) rectangle (48.31,34.04);
\path[bar box] (17.49,34.64) rectangle (25.56,35.84);
\path[bar box] (38.44,34.64) rectangle (46.51,35.84);
\path[bar box] (17.49,10.84) rectangle (25.56,12.04);
\path[short box] (27.96,10.84) rectangle (28.86,12.04);
\path[bar box] (30.16,10.84) rectangle (36.04,12.04);
\node[figure label] at (26.76,8.40) {OR};
\path[bar box] (48.91,16.28) rectangle (54.00,17.48);
\draw[guide] (13.79,33.04) -- (50.21,33.04);
\node[port] at (16.29,35.24) {};
\node[port] at (16.29,11.44) {};
\node[figure label] at (16.29,42.40) {$\mathsf{a}$};
\node[port] at (26.76,35.24) {};
\node[port] at (26.76,11.44) {};
\node[figure label] at (26.76,42.40) {$\mathsf{b}$};
\node[port] at (37.24,35.24) {};
\node[port] at (37.24,11.44) {};
\node[figure label] at (37.24,42.40) {$\mathsf{c}$};
\node[port] at (47.71,35.24) {};
\node[port] at (47.71,16.88) {};
\node[figure label] at (47.71,42.40) {$\mathsf{d}$};
\draw[guide] (10.0,23.00) -- (54.0,23.00);
\draw (66.0,6.0) rectangle (126.0,40.0);
\path[train box] (71.21,18.08) rectangle (72.41,28.60);
\path[train box] (80.88,18.08) rectangle (82.08,34.04);
\path[train box] (90.56,12.64) rectangle (91.76,34.04);
\path[train box] (100.24,12.64) rectangle (101.44,28.60);
\path[train box] (109.92,12.64) rectangle (111.12,34.04);
\path[train box] (119.59,18.08) rectangle (120.79,34.04);
\path[bar box] (82.68,34.64) rectangle (89.96,35.84);
\path[bar box] (73.01,29.20) rectangle (99.64,30.40);
\path[bar box] (111.72,34.64) rectangle (118.99,35.84);
\path[bar box] (73.01,16.28) rectangle (80.28,17.48);
\path[bar box] (92.36,10.84) rectangle (99.64,12.04);
\path[short box] (102.04,10.84) rectangle (102.94,12.04);
\path[bar box] (104.24,10.84) rectangle (109.32,12.04);
\node[figure label] at (100.84,8.40) {OR};
\path[bar box] (121.39,16.28) rectangle (126.00,17.48);
\draw[guide] (78.98,33.04) -- (122.69,33.04);
\draw[guide] (69.31,27.60) -- (103.34,27.60);
\node[port] at (71.81,29.80) {};
\node[port] at (71.81,16.88) {};
\node[figure label] at (71.81,42.40) {$\mathsf{p}$};
\node[port] at (81.48,35.24) {};
\node[port] at (81.48,16.88) {};
\node[figure label] at (81.48,42.40) {$\mathsf{q}$};
\node[port] at (91.16,35.24) {};
\node[port] at (91.16,11.44) {};
\node[figure label] at (91.16,42.40) {$\mathsf{a}$};
\node[port] at (100.84,29.80) {};
\node[port] at (100.84,11.44) {};
\node[figure label] at (100.84,42.40) {$\mathsf{b}$};
\node[port] at (110.52,35.24) {};
\node[port] at (110.52,11.44) {};
\node[figure label] at (110.52,42.40) {$\mathsf{c}$};
\node[port] at (120.19,35.24) {};
\node[port] at (120.19,16.88) {};
\node[figure label] at (120.19,42.40) {$\mathsf{d}$};
\draw[guide] (66.0,23.00) -- (126.0,23.00);
\node[figure label] at (32.00,1.5) {(a)};
\node[figure label] at (96.00,1.5) {(b)};
\end{tikzpicture}%
  \caption{An ear of the partner repair, drawn as in Figure~\ref{fig:push-layout}(a); dashed lines below the bars of the top half are probe rows.
    (a)~The partner of the middle train $\mathsf{b}$ is $\mathsf{a}$, whose lower end can absorb boxes from the bar of the OR, and both meet the probe row of level~$1$.
    (b)~After inserting $\mathsf{p}$ and $\mathsf{q}$ with a wire between them in the bottom half, $\mathsf{b}$ has partner $\mathsf{p}$ on level~$2$, whose lower end is at a wire, and the probe row of level~$1$ meets no middle train.}
  \label{fig:partner-repair}
\end{figure}

We remove this by changing the graph (Figure~\ref{fig:partner-repair}).
Call the other train of the wire at the upper end of a middle train its \emph{partner}.
We subdivide edges by extra wires so that every partner is a middle train or has its lower end at a wire, and therefore cannot absorb boxes; and in the top half we give the wires that hold a middle train even levels and all others odd levels.
Then on an even probe row every ordinary train has $J_i=0$, so every middle term is zero; on an odd probe row there is no middle train, so every $J_i$ is zero.
Two local operations suffice: an \emph{ear} where a wire joins two adjacent ends of one AND or OR vertex, and a \emph{cut} at an AND or OR vertex whose middle train has an outer end of another such vertex as partner.
They do not change the answer, and the nesting depth stays at most $2m+2$, still a constant.
Hence every track keeps its boxes throughout.

\subparagraph*{Decoding and the first violation.}
Near each core, the reads certify cell by cell the working holes of $B_\tau$; a marker below the central row keeps the other half from paying for them.
These cells exclude every position of the short bar on the wrong side, so the bits of each vertex (whether its bars, short bar, and middle train point into the core) are those of $\tau$, and both gaps of its working row are nonempty, so its runs of boxes never merged.
Now the first-violation argument of Section~\ref{sec:ov-push-storage} applies: a first violation produces one of five cut-off shapes (a pocket, the gap beyond the short bar, or one of three shapes of a core), none of them can be reopened from outside, and the decoded final configuration has none.
Along an original edge subdivided into a chain, the wires forbid two consecutive edges pointing away from each other, so the chain carries a single cursor that reverses the original edge when it reaches the other end; this gives the moves of NCL.

\subparagraph*{The instance.}
The column reads near a core use pairwise non-adjacent (even) columns, so a one-box short bar could hide on an odd column undetected; moreover, the column that leads to the few holes beside each middle train must stay closed to the frame, so that the program can check those holes directly.
We therefore widen the short bar to two boxes, which five pushes move across the core and which always covers an even column.
The Push-$*$ instance is $R$ with initial configuration $B_\sigma$ and the reader of $\mathcal{P}_\tau$ attached at its corner.
If $\tau$ is reachable, each train reversal takes at most eight pushes, after which the player walks to the corner and passes the reader; conversely, passing the reader invokes the certificate theorem.

\subsection{\texorpdfstring{PushPush-$k$S and PushPush-$*$: doors that store one box}{PushPush-kS and PushPush-*: doors that store one box}}
\label{sec:ov-pushpush}

A train in PushPush slides the length of the gap in front of it. Our construction stores each door state in a single box resting against a stopper.

\subparagraph*{Doors.}
A directed symmetric self-closing door has a state $0$ or $1$ and two directed passages; in state $i$ only passage $i$ can be traversed, and traversing it changes the state to $1-i$.
Reachability of a location in a network of such doors is PSPACE-complete~\cite{ani2021doors}.
Our board has a column $P$ of fixed \emph{stopper} boxes on its right, and every door and location is a room on the column $c$ west of $P$, separated from the next room by a \emph{partition}, a single box on $c$ between two holes.
A door stores its state in one box at slot $\alpha$ or $\beta$ of its room (Figure~\ref{fig:door-room}), and one further box, the \emph{signal}, carries the player's position through the network: it slides east into an input slot of a room and stops at the stopper in~$P$.
The signal and the stored box then lie on $c$, and the player slides one onto the other; whichever box stays, the other leaves westward along the row where it stops.
Boxes are unlabelled, so the stored box may become the signal and vice versa.
The six slots of a door are placed so that the correct choices traverse the passage and flip the stored state, while a wrong choice sends a box into a dead row from which no successful trajectory continues.
Wires between rooms use ordinary boxes as stoppers at their turns; the player may push these the wrong way, but such pushes lead to dead ends as well (Section~\ref{sec:pushpush}).

\begin{figure}[t]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0,-1.75) rectangle (134,54.50);
\path[ordinary box] (31.00,48.35) rectangle (32.45,49.80);
\path[ordinary box] (29.15,46.50) rectangle (30.60,47.95);
\path[ordinary box] (31.00,44.65) rectangle (32.45,46.10);
\path[ordinary box] (31.00,40.95) rectangle (32.45,42.40);
\path[bar box] (29.15,33.55) rectangle (30.60,35.00);
\path[ordinary box] (31.00,33.55) rectangle (32.45,35.00);
\path[train box] (29.15,28.00) rectangle (30.60,29.45);
\path[ordinary box] (31.00,28.00) rectangle (32.45,29.45);
\path[ordinary box] (31.00,24.30) rectangle (32.45,25.75);
\path[ordinary box] (31.00,18.75) rectangle (32.45,20.20);
\path[ordinary box] (31.00,11.35) rectangle (32.45,12.80);
\path[ordinary box] (31.00,7.65) rectangle (32.45,9.10);
\path[ordinary box] (29.15,5.80) rectangle (30.60,7.25);
\path[ordinary box] (31.00,3.95) rectangle (32.45,5.40);
\draw (16.00,3.75) rectangle (32.65,50.00);
\draw[motion] (16.32,28.72) -- (28.65,28.72);
\node[figure label,anchor=north] at (24.33,2.55) {(a) state $0$};
\node[figure label,anchor=east] at (15.00,34.27) {$\alpha$};
\node[figure label,anchor=east] at (15.00,19.47) {$\beta$};
\node[figure label,anchor=east] at (15.00,47.23) {partition};
\node[figure label,anchor=east] at (15.00,6.52) {partition};
\node[figure label,anchor=south east] at (30.70,50.60) {$c$};
\node[figure label,anchor=south west] at (31.10,50.60) {$P$};
\path[ordinary box] (62.78,48.35) rectangle (64.23,49.80);
\path[ordinary box] (60.93,46.50) rectangle (62.38,47.95);
\path[ordinary box] (62.78,44.65) rectangle (64.23,46.10);
\path[ordinary box] (62.78,40.95) rectangle (64.23,42.40);
\path[ordinary box] (62.78,33.55) rectangle (64.23,35.00);
\path[train box] (60.93,29.85) rectangle (62.38,31.30);
\path[bar box] (60.93,28.00) rectangle (62.38,29.45);
\path[ordinary box] (62.78,28.00) rectangle (64.23,29.45);
\path[ordinary box] (62.78,24.30) rectangle (64.23,25.75);
\path[ordinary box] (62.78,18.75) rectangle (64.23,20.20);
\path[ordinary box] (62.78,11.35) rectangle (64.23,12.80);
\path[ordinary box] (62.78,7.65) rectangle (64.23,9.10);
\path[ordinary box] (60.93,5.80) rectangle (62.38,7.25);
\path[ordinary box] (62.78,3.95) rectangle (64.23,5.40);
\draw (47.78,3.75) rectangle (64.43,50.00);
\draw[guide] (60.93,33.55) rectangle (62.38,35.00);
\draw[motion] (61.66,33.72) -- (61.66,31.41);
\draw[motion] (60.43,30.57) -- (48.11,30.57);
\node[figure label,anchor=north] at (56.11,2.55) {(b) first slide};
\node[figure label,anchor=south east] at (62.48,50.60) {$c$};
\node[figure label,anchor=south west] at (62.88,50.60) {$P$};
\path[ordinary box] (94.57,48.35) rectangle (96.02,49.80);
\path[ordinary box] (92.72,46.50) rectangle (94.17,47.95);
\path[ordinary box] (94.57,44.65) rectangle (96.02,46.10);
\path[ordinary box] (94.57,40.95) rectangle (96.02,42.40);
\path[ordinary box] (94.57,33.55) rectangle (96.02,35.00);
\path[ordinary box] (94.57,28.00) rectangle (96.02,29.45);
\path[ordinary box] (94.57,24.30) rectangle (96.02,25.75);
\path[ordinary box] (94.57,18.75) rectangle (96.02,20.20);
\path[train box] (92.72,13.20) rectangle (94.17,14.65);
\path[bar box] (92.72,11.35) rectangle (94.17,12.80);
\path[ordinary box] (94.57,11.35) rectangle (96.02,12.80);
\path[ordinary box] (94.57,7.65) rectangle (96.02,9.10);
\path[ordinary box] (92.72,5.80) rectangle (94.17,7.25);
\path[ordinary box] (94.57,3.95) rectangle (96.02,5.40);
\draw (79.57,3.75) rectangle (96.22,50.00);
\draw[guide] (92.72,28.00) rectangle (94.17,29.45);
\draw[motion] (93.44,28.17) -- (93.44,14.76);
\draw[motion] (92.22,13.92) -- (79.89,13.92);
\node[figure label,anchor=north] at (87.89,2.55) {(c) second slide};
\node[figure label,anchor=south east] at (94.27,50.60) {$c$};
\node[figure label,anchor=south west] at (94.67,50.60) {$P$};
\path[ordinary box] (126.35,48.35) rectangle (127.80,49.80);
\path[ordinary box] (124.50,46.50) rectangle (125.95,47.95);
\path[ordinary box] (126.35,44.65) rectangle (127.80,46.10);
\path[ordinary box] (126.35,40.95) rectangle (127.80,42.40);
\path[ordinary box] (126.35,33.55) rectangle (127.80,35.00);
\path[ordinary box] (126.35,28.00) rectangle (127.80,29.45);
\path[ordinary box] (126.35,24.30) rectangle (127.80,25.75);
\path[bar box] (124.50,18.75) rectangle (125.95,20.20);
\path[ordinary box] (126.35,18.75) rectangle (127.80,20.20);
\path[train box] (124.50,16.90) rectangle (125.95,18.35);
\path[ordinary box] (126.35,11.35) rectangle (127.80,12.80);
\path[ordinary box] (126.35,7.65) rectangle (127.80,9.10);
\path[ordinary box] (124.50,5.80) rectangle (125.95,7.25);
\path[ordinary box] (126.35,3.95) rectangle (127.80,5.40);
\draw (111.35,3.75) rectangle (128.00,50.00);
\draw[guide] (124.50,11.35) rectangle (125.95,12.80);
\draw[motion] (125.22,12.63) -- (125.22,16.79);
\draw[motion] (124.00,17.62) -- (111.67,17.62);
\node[figure label,anchor=north] at (119.67,2.55) {(d) state $1$};
\node[figure label,anchor=south east] at (126.05,50.60) {$c$};
\node[figure label,anchor=south west] at (126.45,50.60) {$P$};
\end{tikzpicture}%
  \caption{A door room traversing passage $0$ from state $0$, on the board of Section~\ref{sec:pushpush}: the working column $c$, the stopper column $P$, and a few columns west; each long stretch of empty rows is drawn as one row.
    The stored box is orange and the signal blue; a dashed square marks the old cell of the box that slid.
    (a)~The signal arrives at an input slot.
    (b)--(d)~Each time a box arrives, the player slides the stored box onto it; the slid box stops next to it and leaves west as the new signal, and the arrived box is stored. After~(d) the stored box is at $\beta$.}
  \label{fig:door-room}
\end{figure}

\subparagraph*{Protecting the stoppers.}
The doors work only while $P$ and the partitions stay in place.
Suppose no box ever touches the board's boundary.
Then every slide stops at a box, so no box ever moves east of $P$; column $P$ can only lose boxes, and vertical slides along $P$ merge runs of boxes that never split again.
Hence if $P$ ends with its initial boxes, it never changes; a similar argument keeps every partition, and a storage target gives these conditions.

\subparagraph*{One target for every run.}
When the signal reaches the goal location, each door is in a state that depends on the run, so no exact target can be fixed in advance.
We add a \emph{cleanup chain} that starts at the goal location and visits the doors one by one.
At door $i$, the signal enters a new slot $E_i$ south of $\alpha$ and $\beta$, and the player pushes the old stored box south onto it.
The stored box stops one cell north of $E_i$ and becomes the signal for door $i+1$, and the incoming box stays at $E_i$; neither step depends on the state of door~$i$.
The target consists of the boxes that never move (the stoppers, the partitions, the caps that end the rooms, and the boxes at wire turns), the cells $E_i$, and the final signal cell; the board has quadratic area and a linear number of boxes.
A successful trajectory must enter the cleanup chain, and its prefix up to that moment decodes into a path to the goal.
Completeness uses single pushes and soundness allows unbounded strength, so one instance covers every $k\geq1$ and $k=*$.

\subparagraph*{A player goal.}
Without the cleanup chain, a reader for maximal slides checks the conditions: a northward slide from a pinhole fills a complete run of holes, so the reads become \emph{run reads}, and a full program of seven rounds certifies the frame, the stoppers, the partitions, the caps, and arrival at the goal location.
This proves PushPush-$*$ PSPACE-complete.

\subsection{\texorpdfstring{Push-$k$FS and Push-$k$S: single pushes at every strength}{Push-kFS and Push-kS: single pushes at every strength}}
\label{sec:ov-push-k}

A Push-1FS reduction may fail at higher strength because a stronger player has more moves; we give a static condition forcing every solution to use only single pushes.

\subparagraph*{Strongly connected components of box moves.}
Let $D_W$ be the directed graph on non-wall cells with an arc $u\to u+d$ whenever $u-d$ and $u+d$ are non-wall cells of the board (Figure~\ref{fig:ov-scc-transfer}).
Every pushed box moves along an arc of $D_W$, including inner boxes of a pushed line.
Suppose that (C1)~each strongly connected component $Q$ of $D_W$ contains as many initial boxes as targets, (C2)~every box-bearing component lies in one row or column, and (C3)~no two targets in one component are adjacent.
Then every Push-$*$FS solution uses only single pushes: in a topological order of the components, the rank sum $\Phi$ rises strictly whenever a box leaves its component, so by~(C1) none does; adjacent boxes in a straight component then never separate, against~(C3), ruling out multi-box pushes.

\begin{figure}[!ht]
  \vspace{-6pt}
  \centering
  \scalebox{0.82}{\begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,4.50) rectangle (134.00,34.20);
\path[cut hole] (16.80,19.40) rectangle (20.20,22.80);
\path[reach hole] (20.20,19.40) rectangle (23.60,22.80);
\path[reach hole] (23.60,19.40) rectangle (27.00,22.80);
\path[reach hole] (27.00,19.40) rectangle (30.40,22.80);
\path[reach hole] (30.40,19.40) rectangle (33.80,22.80);
\path[reach hole] (33.80,19.40) rectangle (37.20,22.80);
\path[reach hole] (37.20,19.40) rectangle (40.60,22.80);
\path[reach hole] (16.80,29.60) rectangle (20.20,33.00);
\path[reach hole] (30.40,29.60) rectangle (33.80,33.00);
\path[reach hole] (16.80,26.20) rectangle (20.20,29.60);
\path[reach hole] (30.40,26.20) rectangle (33.80,29.60);
\path[reach hole] (16.80,22.80) rectangle (20.20,26.20);
\path[reach hole] (30.40,22.80) rectangle (33.80,26.20);
\draw[black!10,line width=0.2pt] (13.40,12.60) -- (13.40,33.00);
\draw[black!10,line width=0.2pt] (16.80,12.60) -- (16.80,33.00);
\draw[black!10,line width=0.2pt] (20.20,12.60) -- (20.20,33.00);
\draw[black!10,line width=0.2pt] (23.60,12.60) -- (23.60,33.00);
\draw[black!10,line width=0.2pt] (27.00,12.60) -- (27.00,33.00);
\draw[black!10,line width=0.2pt] (30.40,12.60) -- (30.40,33.00);
\draw[black!10,line width=0.2pt] (33.80,12.60) -- (33.80,33.00);
\draw[black!10,line width=0.2pt] (37.20,12.60) -- (37.20,33.00);
\draw[black!10,line width=0.2pt] (10.00,29.60) -- (40.60,29.60);
\draw[black!10,line width=0.2pt] (10.00,26.20) -- (40.60,26.20);
\draw[black!10,line width=0.2pt] (10.00,22.80) -- (40.60,22.80);
\draw[black!10,line width=0.2pt] (10.00,19.40) -- (40.60,19.40);
\draw[black!10,line width=0.2pt] (10.00,16.00) -- (40.60,16.00);
\path[ordinary box] (10.20,29.80) rectangle (13.20,32.80);
\path[ordinary box] (10.20,26.40) rectangle (13.20,29.40);
\path[ordinary box] (10.20,23.00) rectangle (13.20,26.00);
\path[ordinary box] (10.20,19.60) rectangle (13.20,22.60);
\path[ordinary box] (10.20,16.20) rectangle (13.20,19.20);
\path[ordinary box] (10.20,12.80) rectangle (13.20,15.80);
\path[ordinary box] (13.60,29.80) rectangle (16.60,32.80);
\path[ordinary box] (13.60,26.40) rectangle (16.60,29.40);
\path[ordinary box] (13.60,23.00) rectangle (16.60,26.00);
\path[ordinary box] (13.60,19.60) rectangle (16.60,22.60);
\path[ordinary box] (13.60,16.20) rectangle (16.60,19.20);
\path[ordinary box] (13.60,12.80) rectangle (16.60,15.80);
\path[ordinary box] (17.00,16.20) rectangle (20.00,19.20);
\path[ordinary box] (17.00,12.80) rectangle (20.00,15.80);
\path[ordinary box] (20.40,16.20) rectangle (23.40,19.20);
\path[ordinary box] (20.40,12.80) rectangle (23.40,15.80);
\path[ordinary box] (23.80,16.20) rectangle (26.80,19.20);
\path[ordinary box] (23.80,12.80) rectangle (26.80,15.80);
\path[ordinary box] (27.20,16.20) rectangle (30.20,19.20);
\path[ordinary box] (27.20,12.80) rectangle (30.20,15.80);
\path[ordinary box] (30.60,16.20) rectangle (33.60,19.20);
\path[ordinary box] (30.60,12.80) rectangle (33.60,15.80);
\path[ordinary box] (34.00,29.80) rectangle (37.00,32.80);
\path[ordinary box] (34.00,26.40) rectangle (37.00,29.40);
\path[ordinary box] (34.00,23.00) rectangle (37.00,26.00);
\path[ordinary box] (34.00,16.20) rectangle (37.00,19.20);
\path[ordinary box] (34.00,12.80) rectangle (37.00,15.80);
\path[ordinary box] (37.40,29.80) rectangle (40.40,32.80);
\path[ordinary box] (37.40,26.40) rectangle (40.40,29.40);
\path[ordinary box] (37.40,23.00) rectangle (40.40,26.00);
\path[ordinary box] (37.40,16.20) rectangle (40.40,19.20);
\path[ordinary box] (37.40,12.80) rectangle (40.40,15.80);
\draw[line width=0.45pt] (10.00,12.60) rectangle (40.60,33.00);
\draw[<->,line width=0.55pt,blue!65!black] (18.50,30.45) -- (18.50,25.35);
\draw[<->,line width=0.55pt,blue!65!black] (32.10,30.45) -- (32.10,25.35);
\draw[<->,line width=0.55pt,orange!75!black] (23.09,21.10) -- (38.22,21.10);
\draw[->,sepred,line width=0.7pt] (21.45,21.10) -- (19.55,21.10);
\draw[->,sepred,line width=0.7pt] (18.50,24.05) -- (18.50,22.20);
\draw[->,sepred,line width=0.7pt] (32.10,24.05) -- (32.10,21.65);
\node[figure label,font=\fontsize{7.2}{8}\selectfont,text=sepred!90!black] at (18.25,20.90) {$K$};
\node[draw,fill=trainfill!25,inner sep=1.8pt,font=\fontsize{8}{9}\selectfont] (v1) at (49.10,29.70) {$Q_V$};
\node[draw,fill=barfill!35,inner sep=1.8pt,font=\fontsize{8}{9}\selectfont] (h) at (49.10,22.60) {$Q_H$};
\node[draw,fill=cutfill,inner sep=1.8pt,font=\fontsize{8}{9}\selectfont] (k) at (49.10,15.50) {$\{K\}$};
\draw[->,sepred,line width=0.65pt] (v1) -- (h);
\draw[->,sepred,line width=0.65pt] (h) -- (k);
\draw[->,sepred,line width=0.65pt] (v1) to[bend right=34] (k);
\node[figure label,anchor=west,font=\fontsize{7.5}{9}\selectfont] at (53.40,29.70) {rank $1$};
\node[figure label,anchor=west,font=\fontsize{7.5}{9}\selectfont] at (53.40,22.60) {rank $2$};
\node[figure label,anchor=west,font=\fontsize{7.5}{9}\selectfont] at (53.40,15.50) {rank $3$};
\path[reach hole] (82.00,26.20) rectangle (85.40,29.60);
\path[reach hole] (85.40,26.20) rectangle (88.80,29.60);
\path[reach hole] (88.80,26.20) rectangle (92.20,29.60);
\path[reach hole] (92.20,26.20) rectangle (95.60,29.60);
\path[reach hole] (95.60,26.20) rectangle (99.00,29.60);
\path[reach hole] (99.00,26.20) rectangle (102.40,29.60);
\path[reach hole] (102.40,26.20) rectangle (105.80,29.60);
\path[reach hole] (105.80,26.20) rectangle (109.20,29.60);
\draw[black!10,line width=0.2pt] (85.40,19.40) -- (85.40,33.00);
\draw[black!10,line width=0.2pt] (88.80,19.40) -- (88.80,33.00);
\draw[black!10,line width=0.2pt] (92.20,19.40) -- (92.20,33.00);
\draw[black!10,line width=0.2pt] (95.60,19.40) -- (95.60,33.00);
\draw[black!10,line width=0.2pt] (99.00,19.40) -- (99.00,33.00);
\draw[black!10,line width=0.2pt] (102.40,19.40) -- (102.40,33.00);
\draw[black!10,line width=0.2pt] (105.80,19.40) -- (105.80,33.00);
\draw[black!10,line width=0.2pt] (82.00,29.60) -- (109.20,29.60);
\draw[black!10,line width=0.2pt] (82.00,26.20) -- (109.20,26.20);
\draw[black!10,line width=0.2pt] (82.00,22.80) -- (109.20,22.80);
\path[ordinary box] (82.20,19.60) rectangle (85.20,22.60);
\path[ordinary box] (85.60,19.60) rectangle (88.60,22.60);
\path[ordinary box] (89.00,19.60) rectangle (92.00,22.60);
\path[ordinary box] (92.40,19.60) rectangle (95.40,22.60);
\path[ordinary box] (95.80,19.60) rectangle (98.80,22.60);
\path[ordinary box] (99.20,19.60) rectangle (102.20,22.60);
\path[ordinary box] (102.60,19.60) rectangle (105.60,22.60);
\path[ordinary box] (106.00,19.60) rectangle (109.00,22.60);
\path[train box] (89.00,26.40) rectangle (92.00,29.40);
\node[figure label,font=\fontsize{7.2}{7.7}\selectfont] at (90.50,27.90) {$u$};
\path[bar box] (92.40,26.40) rectangle (95.40,29.40);
\node[figure label,font=\fontsize{7.2}{7.7}\selectfont] at (93.90,27.90) {$v$};
\draw[line width=0.45pt] (82.00,19.40) rectangle (109.20,33.00);
\node[player] at (86.59,27.90) {};
\draw[motion] (87.34,27.90) -- (88.85,27.90);
\draw[motion,blue!70!black] (95.65,27.90) -- (98.15,27.90);
\draw[->,sepred,line width=0.55pt,densely dashed] (90.50,29.45) -- (90.50,31.65);
\draw[sepred,line width=0.6pt] (89.75,30.45) -- (91.25,31.95);
\draw[sepred,line width=0.6pt] (89.75,31.95) -- (91.25,30.45);
\node[figure label,anchor=west,font=\fontsize{6.8}{7.5}\selectfont,text=sepred!90!black] at (92.20,31.40) {leaves $Q$ ($\Phi\uparrow$)};
\node[figure label,anchor=north,align=center,font=\fontsize{7.4}{8.6}\selectfont] at (95.60,18.40) {Outside push slides $u,v$ together;\\cannot separate $\Rightarrow$ adjacent in $T$ ($\perp$ C3)};
\node[figure label,anchor=north,font=\fontsize{8.4}{9.5}\selectfont] at (35.80,9.00) {(a)~Move graph $D_W$ and topological ranks};
\node[figure label,anchor=north,font=\fontsize{8.4}{9.5}\selectfont] at (95.60,9.00) {(b)~Glued pair in a straight SCC};
\end{tikzpicture}%
}
  \vspace{-5pt}
  \caption{The SCC transfer argument (Lemma~\ref{lem:scc-transfer}): (a)~straight tracks form collinear SCCs in $D_W$, and cross-track arcs raise $\Phi$; (b)~adjacent boxes $u,v$ in a straight SCC $Q$ never separate, against~(C3).}
  \label{fig:ov-scc-transfer}
  \vspace{-6pt}
\end{figure}

\subparagraph*{Push-$k$FS.}
We realize Hearn and Demaine's Sokoban reduction~\cite{hearn2005ncl} with walls replacing immovable blocks, targets for all boxes, and all logic gates in one orientation so that (C1)--(C3) hold.
Completeness uses single pushes; conversely, any solution at any strength uses only single pushes, and the local soundness argument below, taken at width~$2$, decodes it into an NCL path, covering all $k\geq1$ and $k=*$ (Section~\ref{sec:push-k}).

\subparagraph*{Push-$k$S for fixed $k$.}
Let $w=k+1$.
We replace walls $W$ of thickness~$w$ by boxes $B_W$ with targets: if every box of $B_W$ lies in a $w\times w$ square of boxes of $B_W$, none ever moves, since the first push touching $B_W$ would push at least $w>k$ boxes~\cite{demaine2004pushpush}.
Because the width-$2$ gadgets of~\cite{hearn2005ncl} do not directly generalize, we redesign every gadget for width~$w$ (lines, corners, phase shifters, flips, AND, OR) and prove soundness directly: if two consecutive boxes on a track enclose a walled empty interval with the player outside, reopening it needs a push from inside, so any bad state first entered from outside is permanent and excluded by the target.
With $B_W$ frozen, (C1)--(C3) hold for the remaining boxes, proving Push-$k$S PSPACE-complete for every fixed~$k$; this needs $w>k$ and fails at $k=*$, which is why Push-$*$S requires Section~\ref{sec:ov-push-storage}.

\label{end-of-front}
\clearpage
% Full proofs.
\section{Preliminaries}
\label{sec:preliminaries}

We make the rules of the introduction precise.
A board is a rectangle $R$ of cells with a set $W$ of walls, where $W=\emptyset$ unless the problem has the suffix F; whenever we use coordinates, $x$ increases rightward (east) and $y$ increases downward (south).
A state $(p,B)$ consists of the player cell $p$ and the \emph{configuration} $B\subseteq R\setminus W$, the set of cells holding boxes.
The other cells of $R\setminus W$, including $p$, are \emph{holes}.
If the player moves in direction $d$ and $p+d$ holds a box, it pushes the maximal line of $\ell$ consecutive boxes starting at $p+d$, never a part of it.
The push requires $\ell\leq k$ at strength $k$, with no bound at strength $*$, and a hole just beyond the line.
In Push the line moves by one cell, and in PushPush it slides until the cell in front of it is not a hole; under both rules the player moves to $p+d$.
A \emph{trajectory} is a sequence of moves from the initial state.
An instance gives the board, the initial state $(p_0,B_0)$, and the goal cell by cell.
A storage goal is a target set $T$ with $|T|=|B_0|$, and it is met when the configuration equals $T$.

Each problem asks for reachability in a graph on at most $|R|\cdot2^{|R|}$ states, in which an edge can be checked in polynomial space.
Hence all problems in this paper lie in NPSPACE${}={}$PSPACE.

\section{\texorpdfstring{Push-$*$S}{Push-*S}}
\label{sec:push-storage}

We reduce from nondeterministic constraint logic (NCL).
Section~\ref{sec:push-walls} first builds the board with walls, which proves Push-$*$FS PSPACE-complete.
Each edge is a long vertical line of boxes, a \emph{train}, and at each vertex a few holes are joined to the empty frame of the board only while the constraint of the vertex holds; once cut off, they stay cut off.
Section~\ref{sec:push-no-walls} then replaces every wall by a box.
These boxes could now be pushed, and most of the work is to show that the exact target keeps those off the tracks in place.

\subsection{The source problem}
\label{sec:ncl}

A \emph{constraint graph}~\cite{hearn2005ncl} has oriented edges and two types of vertices, each with three edges.
At an \emph{OR} vertex, at least one of its edges must point in.
At an \emph{AND} vertex, its \emph{heavy} edge or both of its two \emph{light} edges must point in.
A move reverses one edge so that all constraints stay satisfied.
\emph{NCL} asks whether moves lead from a satisfying orientation $\sigma$ to another one,~$\tau$, and it is PSPACE-complete~\cite{hearn2005ncl}.

\subsection{The board with walls}
\label{sec:push-walls}

\subparagraph*{Trains.}
The boundary rows and columns of the board form the empty \emph{frame}, and the player starts at a corner $p_0$ of it.
A box pushed onto the frame could never leave it, and the target leaves the frame empty, so the frame stays empty.
Each edge $e$ is a vertical line of boxes, its \emph{train}, with an end at each endpoint of~$e$.
The train has two canonical positions, one cell apart, and it \emph{points into} the end at which it stops one cell short; so $e$ points into $v$ when its train is shifted away from~$v$, which leaves room at~$v$.
\emph{Corridors} are empty paths from the frame, and all other cells are walls, except for the boxes and holes described below.
\subparagraph*{AND and OR vertices.}
Figure~\ref{fig:full-cores} shows, in representative states, our gadget for an AND or OR vertex $v$ on three edges, from left to right $e_i$, $e_{i+1}$, and~$e_{i+2}$.
The train of $e_{i+1}$ ends above a gap of holes, the \emph{core}, and the trains of $e_i$ and $e_{i+2}$ pass on whether they point in through a horizontal line of boxes, a \emph{bar}, and a single box, the \emph{short bar}.
The core is joined to the corridors exactly when the edges that point in satisfy the constraint of~$v$; otherwise it is cut off, and only a push from inside the core can reopen it.
Our AND gadget lets $e_{i+1}$ point in only after $e_i$ does, so we call an orientation \emph{ordered} if every AND vertex on $e_i,e_{i+1},e_{i+2}$ has $e_{i+1}$ pointing in only if $e_i$ points in.

\begin{figure}[htbp]
  \centering
  \input{figures/core-states}
  \caption{An OR (top) and an AND with its heavy edge on the right (bottom), labelled by the edges that point in (a copy of Figure~\ref{fig:push-cores}).
    Trains are blue, bars orange, short bars green, walls gray, holes joined to the frame through the bottom corridors yellow, and other holes white; in~(d) and~(g) the core (red) is cut off, and in~(h), which is not ordered, the left bar meets the short bar and the core has closed.}
  \label{fig:full-cores}
\end{figure}

\subparagraph*{Wires.}
To route the edges, we subdivide them by \emph{wires}, vertices with two edges that need at least one of them to point in.
A wire has a bar between its two trains, with a \emph{pocket} of three holes where a train meets the bar; the extra hole at the end that a train or bar points into leads to a corridor, so a pocket is joined to the frame if its train or its bar points into it (Figure~\ref{fig:push-pockets}).
The bar points into one end only, so if neither train points in, one pocket is cut off, and only a push from inside it can reopen it.
The bars of an AND or OR vertex have the same pockets at the trains of $e_i$ and~$e_{i+2}$, so a bar that points into the core while its edge points out cuts off its pocket.

\begin{figure}[htbp]
  \centering
  \input{figures/pocket-states}
  \caption{One end of a wire in the top half, exact crops, with the train below, the bar on the right, and the pocket outlined.
    The pocket is joined to the frame through the train corridor on the left when its train points in, and through the bar corridor at the top when its bar points in; in~(d) it is cut off (red).}
  \label{fig:push-pockets}
\end{figure}
\subparagraph*{Layout.}
The \emph{central row} splits the board into two halves, and every train crosses it (Figure~\ref{fig:full-board}).
The upper end of a train belongs to a wire in the top half, and its lower end to a wire in the bottom half or to an AND or OR vertex on three consecutive edges, with the heavy edge of an AND last.
Vertices in the same half are nested like parentheses, and each has a \emph{working row} in its half for its bar, closer to the central row than the working rows of the vertices nested inside it, so a bar crosses only trains of vertices nested inside it; both can be pushed through a crossing cell.

\begin{figure}[htbp]
  \centering
  \input{figures/push-board}
  \caption{(a)~A graph drawn as in Section~\ref{sec:push-walls}, not to scale: three nested wires in the top half, an OR and an AND in the bottom half; the central row is dashed, and the arrows give an orientation.
    (b)~The board of~(a) in the canonical configuration of this orientation, compressed: long uniform stretches are drawn as two cells, so local structure is exact and long distances are not to scale; the scales are those of Section~\ref{sec:push-no-walls}.
    Trains are blue, bars orange, short bars green, crossing cells dark, and holes yellow; gray cells are walls in Section~\ref{sec:push-walls} and boxes in Section~\ref{sec:push-no-walls}, and light blue cells continue the column of a train to the frame (a copy of Figure~\ref{fig:push-layout}).}
  \label{fig:full-board}
\end{figure}

Let $n$ be the number of trains; all distances are large compared with~$n$, and Section~\ref{sec:push-no-walls} fixes them.
Starting from planar NCL of bounded bandwidth~\cite[Theorem~6]{vanDerZanden2015}, Appendix~\ref{app:push-source} shows that NCL stays PSPACE-hard on such graphs with ordered $\sigma$ and $\tau$, and that restricting moves to ordered orientations does not change the answer.

\subparagraph*{Reduction.}
For an ordered satisfying orientation $\rho$, the canonical configuration $B_\rho$ places every train as $\rho$ says, every bar of an AND or OR vertex so that it points into the core exactly when its edge points in, the short bar in the cell right of the middle train's column when $e_{i+2}$ points out and four cells further right when it points in, and the bar of a wire so that it points into its left end exactly when the left train does not.
No pocket or core of $B_\rho$ is cut off, and all $B_\rho$ have equal size.
We map an instance $(G,\sigma,\tau)$ to the board with initial configuration $B_\sigma$ and target set $B_\tau$.

\begin{lemma}[completeness]
\label{lem:push-complete}
If $\tau$ is reachable from $\sigma$ through ordered orientations, then there is a trajectory from $(p_0,B_\sigma)$ to $(p_0,B_\tau)$.
\end{lemma}

The player reverses an edge~$e$ by one push on its train from the open pocket (or open core, for a middle train) at its new endpoint.
Before this push, it moves the bars at the old endpoint so that the pocket of $e$ there stays open, and after it, it moves the bars at the new endpoint into their canonical positions; at an AND or OR vertex, these are the bar at the train of~$e$ and, if $e$ is the right edge, the short bar.
Appendix~\ref{app:ps-complete} gives the moves.

\subparagraph*{Tracks.}
Before reading an orientation off an arbitrary trajectory, we verify that every train and bar stays one run of boxes of its original length and never merges with another run.
The \emph{track} of a train is its column up to the walls beyond its ends (for a middle train, down to the cell above its working row), and the track of a bar is its row between its trains.
At an AND or OR vertex, the two bars and the short bar share the working row between the trains of $e_i$ and $e_{i+2}$.

With walls, every push takes place on the tracks.
A push through a crossing cell moves boxes along one of its two tracks and keeps the box counts of both.
A box can leave its track in only two ways: a box of a bar can enter the corner of a pocket, or the lowest box of a middle train can drop onto its working row, which belongs to the track of the bars.
Reversing either transfer would require the player to stand on a wall.
Moreover, every such transfer moves a box strictly forward in the order: wire bars, middle trains, working rows of AND and OR vertices, and other trains.
Weighting each track's box count by its position in this order gives a non-decreasing potential that agrees on $B_\sigma$ and $B_\tau$; hence no box ever leaves its track on a trajectory ending with $B_\tau$.

Along any track, a push translates a whole maximal run of consecutive boxes and empties the cell at its trailing end.
Runs therefore never split, and once two runs meet they can never separate again.
Because $B_\tau$ has as many runs on each track as $B_\sigma$, no two runs ever meet.
For arbitrary (possibly non-canonical) positions, a train \emph{points into} an endpoint when its gap at that end reaches the train corridor (or, for a middle train at its bottom end, leaves at least two holes above the working row).
Consequently, trains and bars keep their lengths, the left bar of an AND or OR vertex never meets its short bar, so every core keeps a hole (unlike Figure~\ref{fig:full-cores}(h)), every train points into a unique endpoint at every moment, and each push reverses at most one edge.

\begin{lemma}[soundness]
\label{lem:push-sound}
If a trajectory from $(p_0,B_\sigma)$ ends with $B_\tau$, then $\tau$ is reachable from $\sigma$.
\end{lemma}

\begin{proof}
Let $\pi$ be such a trajectory.
By the paragraph above, the orientations during $\pi$ run from $\sigma$ to $\tau$, and consecutive ones differ in at most one edge, so it suffices to show that all of them are satisfying.
Suppose not, and consider the first push after which a vertex $u$ is violated.
The constraints are monotone, so this push reversed an edge $e$ away from $u$: it moved the train of $e$ one cell towards~$u$, from the end of $e$ at its other endpoint, where the player now stands.
If $u$ is a wire, neither of its trains points in now, and its bar points into one end only, so one of its pockets is cut off (Figure~\ref{fig:push-pockets}(d)).
If $u$ is an AND or OR vertex, either one of its bars points into the core while the train at its pocket does not point in, which cuts off that pocket, or the core is cut off (Figure~\ref{fig:full-cores}(d),(g)); Appendix~\ref{app:ps-sound} lists the cases.
A cut-off pocket or core can be reopened only by a push from inside it: every run of boxes on a track that borders it, a train, a bar, or any other run, moves away from it only when pushed from its side, so pushes from outside only move such runs further in.
The player stands at the far end of~$e$, outside this region, so the region stays cut off to the end of~$\pi$, but $B_\tau$ has no cut-off pocket or core, a contradiction.
\end{proof}

Since $\tau$ is reachable from $\sigma$ exactly when it is reachable through ordered orientations, Lemmas~\ref{lem:push-complete} and~\ref{lem:push-sound} and Section~\ref{sec:preliminaries} give the following.

\begin{theorem}
\label{thm:push-walls}
Push-$*$FS is PSPACE-complete.
\end{theorem}

\subsection{The board without walls}
\label{sec:push-no-walls}

Without walls, we fill every wall cell of Section~\ref{sec:push-walls} with a box.
The track of a train now continues through these boxes to the frame (for a middle train, down to the cell above its working row), since the player can push the boxes on the column of a train from the frame and later push them back.
The new boxes off the tracks form the \emph{background}.
A push of unbounded strength could now shift a long segment of the background along its row and later shift it back, which the exact target cannot detect, and meanwhile the trains would no longer be held in their columns.
We use the instance of Section~\ref{sec:push-walls} on the new board, and we choose its distances and add single holes so that this cannot happen.

\begin{lemma}[background]
\label{lem:push-background}
Along every trajectory from $(p_0,B_\sigma)$ that ends with $B_\tau$, no push moves a box off the tracks or fills a hole off the tracks.
\end{lemma}

\begin{theorem}
\label{thm:push-storage}
Push-$*$S is PSPACE-complete.
\end{theorem}

The trajectory of Lemma~\ref{lem:push-complete} pushes only trains and bars, so it still works.
Conversely, by Lemma~\ref{lem:push-background}, background boxes never move and every push takes place on the tracks, as with walls, so the paragraph on tracks and the proof of Lemma~\ref{lem:push-sound} apply word for word, with background boxes in place of walls; the only addition is that the boxes continuing a train's column to the frame stay within two cells of their initial position, by the same cut-off argument (Appendix~\ref{app:ps-sound}), so whether a train points into an end still means whether its pocket is joined to a corridor.

The rest of this section proves Lemma~\ref{lem:push-background}.
Fix a trajectory $\pi$ from $(p_0,B_\sigma)$ that ends with $B_\tau$.

\subparagraph*{Holes far from the player.}
The background is made of long segments of boxes, and the player can push a whole column of it from the frame into a corridor and later push it back.
Without walls, the only obstacles we can add are holes that the player never reaches.
The frame stays empty, so the number $b$ of other holes never changes, and with so few holes the player cannot get far from the empty cells it comes from.

\begin{lemma}[hole radius]
\label{lem:hole-radius}
Let a set $A$ stay empty during $\pi$, with $p_0\in A$ if $A\neq\emptyset$, and let $h$ holes lie outside~$A$.
After the player leaves $A$ from a cell~$s$, it stays within Manhattan distance $h$ of $s$ until it returns to~$A$; if $A=\emptyset$, the player stays within Manhattan distance $h-1$ of its initial cell $p_0$ throughout~$\pi$.
Hence the player never enters a cell farther than $h$ from~$A$ (or farther than $h-1$ from $p_0$ when $A=\emptyset$), and such a cell can only be filled: an occupied cell stays occupied, and a hole there at the start and at the end stays a hole, into which no box is ever pushed; we call such a hole \emph{blocking}.
\end{lemma}

\begin{proof}
Mark $s$ (or $p_0$ when $A=\emptyset$), and mark a hole outside $A$ when the player first stands on it or a push first moves it (Figure~\ref{fig:hole-radius}).
We show that once $i$ holes are marked, the player and all marked holes lie within distance $i-1$ of~$s$ (resp.~$p_0$).
A newly marked hole lies at the player's new cell, next to its previous cell.
A push moves the hole beyond the pushed boxes to the cell that the player enters, which lies on the straight segment between the player and the old place of the hole, and a Manhattan ball contains the straight segment between two of its cells.
At most $h+1$ holes get marked when $A\neq\emptyset$ (and at most $h$ when $A=\emptyset$, since $p_0$ is already one of the $h$ holes), which gives the bound.
\end{proof}

\begin{figure}[htbp]
  \centering
  \input{figures/hole-radius}
  \caption{One push in the proof of Lemma~\ref{lem:hole-radius}. (a)~The player at~$p$, with all marked holes in the shaded ball around~$s$, pushes the boxes from $q$ up to the first hole~$z$, which is not marked yet.
    (b)~The hole of $z$ has moved to~$q$, the new cell of the player next to~$p$; it is marked now, and the ball with radius one larger still contains the player and every marked hole.
    Had $z$ been marked, $q$ would lie on the segment from $p$ to~$z$, inside the old ball.}
  \label{fig:hole-radius}
\end{figure}

A blocking hole cuts a segment of boxes like a wall.
If a straight segment of boxes contains a blocking hole and its side neighbours never move, then its boxes never move: the player could only push them from beyond the ends of the segment, along it, and such a push would fill the hole.
The single holes that we add for this purpose are the \emph{separators}; Appendix~\ref{app:ps-coords} lists them all.
We start with $A$ the frame, so that $h=b$, and make blocking the separators that are far from the frame or, along their street, from the ends of their segment.
Then, one level at a time, we show that the corridors stay empty and add them to~$A$; each time $h$ drops, and the separators at the next, shorter distance become blocking.
In the end, every background box on a street lies in a segment that never moves.

\subparagraph*{Separators on the central row.}
We place a separator on the central row in every corridor column, and also in each AND or OR vertex's private column (the column two cells past its middle train on the short-bar side, holding the \emph{private branch}, the three holes beside the lower end of the middle train in Figure~\ref{fig:full-cores}).
Each of these separators lies at distance more than $D/2$ from the frame, where $D$ is the depth of each half.
Choosing $D>4b$ makes all of them blocking by Lemma~\ref{lem:hole-radius}, so no push along these columns ever crosses the central row.

\subparagraph*{Holes stay on streets.}
The exact target already keeps most of the background motionless.
The \emph{streets} of a half consist of its boundary row, the left and right boundary columns, all train columns, its working rows, the rows and columns along which its corridors run, and the private AND/OR columns that received a central-row separator above.
Each non-train street column counts only within its own half; continuing it into the opposite half would open a path from the far frame into a corridor, so those opposite-half cells stay off the streets.
We place all street rows and columns on even coordinates so that no two street rows are adjacent and no two street columns---even from opposite halves---are adjacent.
Every hole of $B_\tau$ lies on a street of its half or at a central-row separator.

Now run $\pi$ backwards from $B_\tau$.
A push in reverse is a \emph{pull}: the player steps from a cell $x$ back to an adjacent hole and pulls boxes from beyond $x$ towards itself.
When both holes lie on streets, non-adjacency forces them onto a common street, so the pull takes its boxes from that street.
Because every non-train street column ends at its blocking separator on the central row, no pull crosses into the opposite half, and every hole stays on a street.
By backward induction from $B_\tau$, no box off the streets ever moves (Figure~\ref{fig:board-streets}).

\begin{figure}[htbp]
  \centering
  \input{figures/board-streets}
  \caption{The board of Figure~\ref{fig:full-board}(b) after the street argument, with all streets and separators; the legend below applies to all whole-board freezing figures in this section.}
  \label{fig:board-streets}
\end{figure}

\subparagraph*{Long segments.}
Between the central row and the deepest street row of its half, a street column crosses no street rows, so its side neighbours on that segment are off the streets and never move.
Each separator on the central row therefore fixes the boxes of its column from the central row to the first hole or street row towards the frame: for a column of a level $j<m$ that is the deepest level of its half, this is its inter-level separator introduced below, and otherwise the deepest street row of the half (Figure~\ref{fig:board-long}(a)).
Street rows need one more step.
Between consecutive street columns of the same half that are more than $L_m$ apart (between the streets of consecutive trains, or between a boundary column and the nearest train), each street row crosses a gap of length more than $D/2$ with no crossing street columns, which gets a separator at its middle unless a bar spans it.
A street row near the frame is close to the frame, so Lemma~\ref{lem:hole-radius} does not make these separators blocking directly.
But the side neighbours of the gap are off the streets and never move, so the player can enter the gap only from the two cells beyond its ends, and inside it moves only along it.
The proof of Lemma~\ref{lem:hole-radius} then works with distance along the gap: after entering from one of these cells, the player stays within distance $h$ of it.
Since $D/4>b$, the separators are blocking, and the boxes in the gaps never move (Figure~\ref{fig:board-long}(b)).

\begin{figure}[htbp]
  \centering
  \input{figures/board-long-pair}
  \caption{Freezing the long segments (same palette as Figure~\ref{fig:board-streets}).
    (a)~The separators on the central row fix the street-column segments up to the first hole or street row towards the frame.
    (b)~The separators at the midpoints of the wide horizontal gaps become blocking and fix the long street rows.}
  \label{fig:board-long}
\end{figure}

\subparagraph*{Corridors and scales.}
What remains are the streets near the trains, between a train and its corridors.
There the corridors are the problem: they lead the player deep into the board, and their holes make $b$ large, too large to show that the separators near a train are blocking.
We therefore show that the corridors stay empty and add them to $A$, one level at a time, from the central row towards the frame.
Each time, $h$ drops enough for the separators at the next, shorter distance to become blocking, so the distances have to shrink by a large factor from level to level.

A vertex $u$ lies \emph{inside} a vertex $v$ in the same half if all edges of $u$ lie between the outermost edges of~$v$.
The \emph{level} of $v$ is one more than the largest level of a vertex inside it, or $1$ if there is none, and the \emph{nesting depth} $m$ is the largest level; Appendix~\ref{app:push-source} bounds it by a constant~$m_0$.
Let $Y_1<L_1<Y_2<\dots<Y_m<L_m<D$ be scales in which consecutive ones differ by a factor $S=c(n+1)$ for a large enough constant~$c$.
The \emph{depth} of a cell is its distance from the boundary row of its half.
A vertex of level $j$ has its working row at depth~$Y_j$.
The corridor of each of its trains runs along the column at distance $L_j$ from the train, on the side away from the bar, to just beyond the working row, and then across to the train; the corridor of its bar runs along the column two cells from the train, on the side of the bar, to just before the working row (Figure~\ref{fig:full-board}(b)).
Consecutive trains are $D$ apart, so the board has height $2D$ and width $\Theta(nD)$, which is polynomial.
Then $b=O(nL_m)$, so $D>4b$, and we choose $c$ so that in each stage below, $h$ is less than half the next scale.
Coordinates are in Appendix~\ref{app:ps-coords}.

\emph{Stage of level $j$}, for $j=m,\dots,1$.
It starts with $h=O(nL_j)$; for $j=m$, $A$ is the frame and $h=b$.
It has three steps; Figures~\ref{fig:board-close}--\ref{fig:board-cores} show them on the board of Figure~\ref{fig:full-board}, whose nesting depth is $m=3$.

\emph{Closing the corridors.}
Between depths $Y_j+2$ and $Y_{j+1}$ (or between $Y_m+2$ and the central row for $j=m$), each level-$j$ corridor column crosses no street rows and gets a separator halfway between $Y_j$ and $Y_{j+1}$ (for $j=m$, the central-row separator); at level~$1$, so do the private column and the \emph{public columns} of each AND or OR vertex, which carry the corridors from the bottom of the frame to its working row.
These separators are blocking by the along-gap argument above, so the column segment that closes each level-$j$ corridor on the side of the central row never moves.
On each level-$j$ bar-corridor column, the crossing box at depth $Y_j+2$ is now backed both vertically by this fixed segment and horizontally by the wide gap fixed earlier, so it cannot move either, and neither can the box between it and the train or the box between it and the working row.
For $j=m=3$ this already holds from the long-segments step; Figure~\ref{fig:board-close} shows levels~$2$ and~$1$.

\begin{figure}[htbp]
  \centering
  \input{figures/board-close-pair}
  \caption{Closing the corridors of levels~$2$ and~$1$ on the side of the central row (level~$3$ is already closed by the central-row separators in Figure~\ref{fig:board-long}(a)).}
  \label{fig:board-close}
\end{figure}

\emph{Train corridors.}
The train corridors of level $j$ now stay empty (Figure~\ref{fig:push-corridor}(a)).
Consider first the horizontal leg of such a corridor.
Its top and bottom neighbours are off the streets, so a box could enter it only from one of its two ends.
From the corner end, pushing a box in would require standing on or pushing the background on the far side of the vertical leg, which was already fixed in the long-segments step.
From the train end, the player would have to stand on or push the cell just beyond the train; that cell has off-street vertical neighbours and is backed on its far side by the box on the bar-corridor column just fixed in the closing step, so it never moves either.
Now consider the vertical leg: a box can enter it from a crossing street row, but it can never leave.
Pushing towards the frame only moves boxes along the leg, which can never exit onto the empty frame; pushing towards the central row hits the closed background; and pushing sideways requires standing on or pushing the fixed background on the far side.
Since $B_\tau$ leaves these corridors empty, no box ever enters them.
Adding all level-$j$ train corridors to $A$ reduces the remaining hole count to $h=O(nY_j)$.

\emph{Next to the trains.}
On each street row up to the working row, the background segment between a level-$j$ train and its train corridor has length $L_j-1$ and carries a midpoint separator.
With $h=O(nY_j)$, this separator is now blocking and fixes the entire segment (Figure~\ref{fig:push-corridor}(b)).
On each strictly shallower street row, we also leave the single cell between the train and its bar corridor as a hole (Appendix~\ref{app:ps-coords}).
No box can then enter a level-$j$ bar corridor:
\begin{itemize}
  \item along a shallower street row, that intervening cell is empty, so pushing a box in from the train side requires standing on or pushing the background just fixed, and pushing from the far side requires standing on or pushing the wide-gap background fixed earlier;
  \item from the working row, pushing a box of the bar into its corridor would require standing on the cell of the corridor column just beyond the working row, whose box was fixed in the closing step.
\end{itemize}
Hence every level-$j$ bar corridor stays empty as well.
For $j>1$, adding them to $A$ drops the hole count to $h=O(nL_{j-1})$.
Figure~\ref{fig:board-cores}(a)--(c) shows this step for levels~$3$, $2$, and~$1$; the corridors of each level turn yellow as they join~$A$.

\begin{figure}[htbp]
  \centering
  \input{figures/corridor-empty}
  \caption{Local freezing at the top end of a level-$j$ train, not to scale (same palette as Figure~\ref{fig:board-streets}).
    (a)~Train corridor: a box may enter the vertical part from a crossing street row~(1), but upward pushes only move boxes along the leg and can never exit onto the empty frame~(2), while pushing down~(3) or sideways~(4) is blocked; no box enters the horizontal part from above~(5) or from the train~(6).
    (b)~Next to the train: once the train corridor joins~$A$, the midpoint separators on the shallow street rows become blocking and fix the background beside the train (pink), blocking pushes into the bar corridor from the train side~(7) or from below the bar~(8).}
  \label{fig:push-corridor}
\end{figure}

\subparagraph*{Cores.}
At level~$1$, the public columns of the AND and OR vertices remain outside~$A$, with $O(nY_1)$ holes, far more than $O(n)$.
No budget is needed for them: around each core, the boxes just beyond the working row on the public columns and on the street row two cells beyond it form segments that each end next to a box already fixed, so none of them can be the first to move (Appendix~\ref{app:ps-bg}).
Hence no box enters a public column, and the public columns join~$A$ at the end of level~$1$, which leaves $O(n)$ holes outside~$A$.
Below each AND or OR vertex, the middle train's column and the private column each hold a \emph{half-depth separator}, at depth $Y_1/2$; by the along-gap argument these are now blocking and fix both columns between the frame and the working row.
The same first-move arguments keep the private branch empty, and every deep crossing on an inner train or bar and every cell strictly between a shallower column's inter-level separator and the central row lies farther than $h$ from~$A$ and stays occupied throughout~$\pi$ (so bars and trains may shift across deep crossings without emptying them, and the remaining deep background segments are pinned between their blocking separators so their boxes never move; Figure~\ref{fig:board-cores}(d) and Appendix~\ref{app:ps-bg}).
Hence no background box ever moves and no hole off the tracks is ever filled, which proves Lemma~\ref{lem:push-background}.

\begin{figure}[!p]
  \centering
  \input{figures/board-finale-quad}
  \caption{Completing the freeze from level~$3$ inwards to the cores.
    (a)--(c)~Next to the trains across levels~$3$, $2$, and~$1$: each level's separators fix the adjacent street rows (pink) and shield its bar corridors, which join~$A$ in turn; at the end of level~$1$, the AND/OR public columns join~$A$ as well.
    (d)~The cores: the half-depth separators below each AND and OR vertex become blocking and fix their columns, and the remaining deep background segments are pinned; every background box is now fixed.}
  \label{fig:board-cores}
\end{figure}

\FloatBarrier

\section{\texorpdfstring{Push-$*$}{Push-*}}
\label{sec:push-star}

In Push-$*$, the goal asks only for the player to reach a given cell; it says nothing about the final positions of the boxes.
The reduction for Push-$*$S in Section~\ref{sec:push-storage} relied on the exact storage target $B_\tau$ in three places:
\begin{enumerate}
  \item \emph{Background:} the backward street induction started from $B_\tau$, and $B_\tau$ guaranteed that every separator was still a hole at the end.
  \item \emph{Tracks:} matching the initial and final configurations kept every train and bar at its original length and prevented runs of boxes from merging.
  \item \emph{Final state:} $B_\tau$ ruled out cut-off pockets and cores at the end of the trajectory.
\end{enumerate}
Without an exact target, a player could push background boxes out of place, move boxes from one track to another, or cut off a core and walk straight to the goal.

We replace the exact target by a condition that a player goal can enforce: \emph{the hole set of a single configuration passes a fixed list of row and column counts}.
The proof splits into two independent layers:
\begin{itemize}
  \item \emph{A black-box reader compiler (Section~\ref{sec:readers}, independent of NCL):} we isolate the exact input--output contract of wrapping one read and rotating the board in a single composition interface (Lemma~\ref{lem:reader-interface}), and deduce both the Push-$*$ reader (Lemma~\ref{lem:reader-push}) and the PushPush-$*$ reader (Lemma~\ref{lem:reader-pushpush}).
    Once Section~\ref{sec:readers} is complete, pinholes, corridors, and rotations disappear from the rest of the proof.
  \item \emph{A counting certificate on the NCL board (Sections~\ref{sec:push-star-board}--\ref{sec:cert-proof}):} we modify the board of Section~\ref{sec:push-storage}, define a program $\mathcal{P}_\tau$ from the canonical configuration $B_\tau$, and prove the \emph{certificate theorem} (Theorem~\ref{thm:push-certificate})---any trajectory ending with a hole set accepted by $\mathcal{P}_\tau$ yields an NCL path from $\sigma$ to~$\tau$---in three phases: freezing the background (Steps~1--3), sealing the tracks (Step~4), and decoding the gadgets (Steps~5--6).
\end{itemize}
Routine inductions, closed-form scale arithmetic, and case analyses are collected in Appendix~\ref{app:push-star}.

\subsection{Reading programs and readers}
\label{sec:readers}

\subparagraph*{Reading programs.}
Let $R$ be a wall-free board and let $E\subseteq R$ be a set of holes.
A \emph{line} of $R$ is a row or a column.
\begin{itemize}
  \item A \emph{read} chooses one side of $R$ (bottom, left, top, or right) and a quota $q_L\geq0$ for each line $L$ perpendicular to that side.
    On each such line $L$, it deletes the first $q_L$ holes of $E$ counted from the chosen side; if $L$ contains fewer than $q_L$ holes, the read \emph{fails}.
  \item A \emph{clear} chooses a set of lines and deletes all remaining holes of $E$ on them. A clear never fails.
  \item A \emph{program} is a fixed sequence of reads and clears applied in order to the remaining holes; it \emph{accepts} $E$ if no read fails.
  \item The program is \emph{full} for $E$ if the sum of all its quotas equals~$|E|$.
\end{itemize}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,-2.30) rectangle (134.00,25.50);
\draw[black!15,line width=0.2pt] (23.80,19.80) rectangle (28.00,24.00);
\path[ordinary box] (28.25,20.05) rectangle (31.95,23.75);
\draw[black!15,line width=0.2pt] (32.20,19.80) rectangle (36.40,24.00);
\path[ordinary box] (36.65,20.05) rectangle (40.35,23.75);
\path[ordinary box] (24.05,15.85) rectangle (27.75,19.55);
\draw[black!15,line width=0.2pt] (28.00,15.60) rectangle (32.20,19.80);
\path[ordinary box] (32.45,15.85) rectangle (36.15,19.55);
\draw[black!15,line width=0.2pt] (36.40,15.60) rectangle (40.60,19.80);
\draw[black!15,line width=0.2pt] (23.80,11.40) rectangle (28.00,15.60);
\draw[black!15,line width=0.2pt] (28.00,11.40) rectangle (32.20,15.60);
\path[ordinary box] (32.45,11.65) rectangle (36.15,15.35);
\path[ordinary box] (36.65,11.65) rectangle (40.35,15.35);
\path[ordinary box] (24.05,7.45) rectangle (27.75,11.15);
\draw[black!15,line width=0.2pt] (28.00,7.20) rectangle (32.20,11.40);
\path[ordinary box] (32.45,7.45) rectangle (36.15,11.15);
\draw[black!15,line width=0.2pt] (36.40,7.20) rectangle (40.60,11.40);
\draw (23.80,7.20) rectangle (40.60,24.00);
\node[figure label,anchor=north] at (32.20,2.00) {(a) hole set $E$ ($|E|=8$)};
\draw[black!15,line width=0.2pt] (60.60,19.80) rectangle (64.80,24.00);
\path[ordinary box] (65.05,20.05) rectangle (68.75,23.75);
\draw[black!15,line width=0.2pt] (69.00,19.80) rectangle (73.20,24.00);
\path[ordinary box] (73.45,20.05) rectangle (77.15,23.75);
\path[ordinary box] (60.85,15.85) rectangle (64.55,19.55);
\draw[black!15,line width=0.2pt] (64.80,15.60) rectangle (69.00,19.80);
\path[ordinary box] (69.25,15.85) rectangle (72.95,19.55);
\draw[black!15,line width=0.2pt] (73.20,15.60) rectangle (77.40,19.80);
\path[reach hole] (60.60,11.40) rectangle (64.80,15.60);
\draw[black!15,line width=0.2pt] (60.60,11.40) rectangle (64.80,15.60);
\node[figure label] at (62.70,13.50) {\scriptsize 1};
\path[reach hole] (64.80,11.40) rectangle (69.00,15.60);
\draw[black!15,line width=0.2pt] (64.80,11.40) rectangle (69.00,15.60);
\node[figure label] at (66.90,13.50) {\scriptsize 2};
\path[ordinary box] (69.25,11.65) rectangle (72.95,15.35);
\path[ordinary box] (73.45,11.65) rectangle (77.15,15.35);
\path[ordinary box] (60.85,7.45) rectangle (64.55,11.15);
\path[reach hole] (64.80,7.20) rectangle (69.00,11.40);
\draw[black!15,line width=0.2pt] (64.80,7.20) rectangle (69.00,11.40);
\node[figure label] at (66.90,9.30) {\scriptsize 1};
\path[ordinary box] (69.25,7.45) rectangle (72.95,11.15);
\path[reach hole] (73.20,7.20) rectangle (77.40,11.40);
\draw[black!15,line width=0.2pt] (73.20,7.20) rectangle (77.40,11.40);
\node[figure label] at (75.30,9.30) {\scriptsize 1};
\draw (60.60,7.20) rectangle (77.40,24.00);
\node[figure label,anchor=north] at (62.70,6.40) {\scriptsize $1$};
\node[figure label,anchor=north] at (66.90,6.40) {\scriptsize $2$};
\node[figure label,anchor=north] at (71.10,6.40) {\scriptsize $0$};
\node[figure label,anchor=north] at (75.30,6.40) {\scriptsize $1$};
\node[figure label,anchor=north] at (69.00,2.00) {(b) read from bottom};
\path[reach hole] (97.40,19.80) rectangle (101.60,24.00);
\draw[black!15,line width=0.2pt] (97.40,19.80) rectangle (101.60,24.00);
\node[figure label] at (99.50,21.90) {\scriptsize 1};
\path[ordinary box] (101.85,20.05) rectangle (105.55,23.75);
\path[reach hole] (105.80,19.80) rectangle (110.00,24.00);
\draw[black!15,line width=0.2pt] (105.80,19.80) rectangle (110.00,24.00);
\node[figure label] at (107.90,21.90) {\scriptsize 2};
\path[ordinary box] (110.25,20.05) rectangle (113.95,23.75);
\path[ordinary box] (97.65,15.85) rectangle (101.35,19.55);
\path[reach hole] (101.60,15.60) rectangle (105.80,19.80);
\draw[black!15,line width=0.2pt] (101.60,15.60) rectangle (105.80,19.80);
\node[figure label] at (103.70,17.70) {\scriptsize 1};
\path[ordinary box] (106.05,15.85) rectangle (109.75,19.55);
\path[reach hole] (110.00,15.60) rectangle (114.20,19.80);
\draw[black!15,line width=0.2pt] (110.00,15.60) rectangle (114.20,19.80);
\node[figure label] at (112.10,17.70) {\scriptsize 2};
\draw[black!15,line width=0.2pt] (97.40,11.40) rectangle (101.60,15.60);
\draw[black!45,line width=0.45pt] (98.35,12.35) -- (100.65,14.65) (98.35,14.65) -- (100.65,12.35);
\draw[black!15,line width=0.2pt] (101.60,11.40) rectangle (105.80,15.60);
\draw[black!45,line width=0.45pt] (102.55,12.35) -- (104.85,14.65) (102.55,14.65) -- (104.85,12.35);
\path[ordinary box] (106.05,11.65) rectangle (109.75,15.35);
\path[ordinary box] (110.25,11.65) rectangle (113.95,15.35);
\path[ordinary box] (97.65,7.45) rectangle (101.35,11.15);
\draw[black!15,line width=0.2pt] (101.60,7.20) rectangle (105.80,11.40);
\draw[black!45,line width=0.45pt] (102.55,8.15) -- (104.85,10.45) (102.55,10.45) -- (104.85,8.15);
\path[ordinary box] (106.05,7.45) rectangle (109.75,11.15);
\draw[black!15,line width=0.2pt] (110.00,7.20) rectangle (114.20,11.40);
\draw[black!45,line width=0.45pt] (110.95,8.15) -- (113.25,10.45) (110.95,10.45) -- (113.25,8.15);
\draw (97.40,7.20) rectangle (114.20,24.00);
\node[figure label,anchor=east] at (96.40,21.90) {\scriptsize $2$};
\node[figure label,anchor=east] at (96.40,17.70) {\scriptsize $2$};
\node[figure label,anchor=east] at (96.40,13.50) {\scriptsize $0$};
\node[figure label,anchor=east] at (96.40,9.30) {\scriptsize $0$};
\node[figure label,anchor=north] at (105.80,2.00) {(c) read from left};
\draw[motion] (44.10,15.60) -- (57.10,15.60);
\draw[motion] (80.90,15.60) -- (91.40,15.60);
\end{tikzpicture}%
  \caption{A full reading program on a $4\times4$ hole set $E$.
    (a)~Initial hole set $E$ ($|E|=8$).
    (b)~Read from the bottom with column quotas $1,2,0,1$; numbered yellow holes are deleted in order from the bottom.
    (c)~Read from the left with row quotas $2,2,0,0$; crossed cells were deleted in~(b).
    All $8$ holes are deleted by positive quotas, so any subsequent clear deletes nothing.}
  \label{fig:pstar-program}
\end{figure}

Every push replaces one hole (the first hole beyond the pushed boxes) by one new hole (the player's new cell), so the total number of holes never changes during play, and fullness depends only on the initial state.
When a full program accepts $E$, its positive quotas already delete $|E|$ distinct holes, so \emph{every clear must delete zero holes} and no hole remains at the end (Figure~\ref{fig:pstar-program}).
Thus a clear in a full program certifies that earlier reads have already emptied the cleared lines.
The order of operations therefore imposes both lower bounds (reads succeed) and upper bounds (clears delete nothing) at every intermediate stage, not only at the end.

A physical reader will allow a player to push further than required, deleting extra holes from~$R$.
This never helps a player pass a program that $E$ itself would fail:

\begin{lemma}[inclusion monotonicity]
\label{lem:prog-monotone}
If $F\subseteq E$ and a program $\mathcal{P}$ accepts $F$, then $\mathcal{P}$ accepts~$E$.
\end{lemma}

Indeed, for one read of quota $q$ on a line $L$, if $F$ has at least $q$ holes on $L$ then so does $E$, and every hole of $F$ surviving the read has at least $q$ holes of $F$ (hence of $E$) ahead of it, so it survives on $E$ as well; clears preserve inclusion directly, and induction over the steps of $\mathcal{P}$ gives the lemma.

\subparagraph*{A reader for one read.}
Suppose first that $\mathcal{P}$ consists of a single read from the bottom with column quotas $q_x\geq0$ on a $w_0\times h_0$ wall-free board $R$ with $n_0$ initial holes (if $Q=\sum_x q_x>n_0$, output a trivial unsolvable instance; assume $Q\leq n_0$).
We want a Push-$*$ instance that is solvable if and only if $R$ has a reachable \emph{corner state} $(c,B)$---with the player at the lower right corner $c$ of $R$---whose hole set $E=R\setminus B$ has at least $q_x$ holes in every column~$x$.

The main obstacle is enforcing a \emph{single snapshot}.
If the player could read some columns of $R$, return to $R$ to rearrange boxes, and then read the remaining columns, the quotas would be met by different configurations at different times.
We prevent this in two ways: the player can leave $R$ only through a single \emph{exit cell} $C$ and must fill $C$ before reaching any reading entry, and a solid band of boxes taller than $n_0$ separates $R$ from the reading area so that pushing north after $C$ is filled can never climb back into~$R$.

We extend $R$ (columns $-w_0,\dots,-1$, bottom row $y=0$, corner $c=(-1,0)$) by two columns on the east (columns $0$ and~$1$) and by a number $L$ of rows on the south (we write $L$ for this added height throughout the reader construction, distinct from a generic line above), keeping $R$ unchanged and filling every added cell with a box except for the following holes (Figure~\ref{fig:pstar-reader-anatomy}; exact coordinates in Appendix~\ref{app:pstar-reader}):
\begin{itemize}
  \item In column $0$, we leave only three holes: the \emph{exit cell} $C$ directly east of $c$, the cell just below $C$, and the bottom cell of column~$0$.
    Thus $C$ is the only hole outside $R$ adjacent to~$R$.
  \item In column $1$, an open vertical corridor connects the row below $C$ down to the bottom row.
  \item Below a solid band of boxes in rows $1,\dots,y^*-1$, where $y^*=L-2-Q$ and the band height $y^*-1$ exceeds $\max(n_0,w_0)$, each column $x$ of $R$ receives a single \emph{pinhole} at row $s_x$.
    The pinholes form a staircase rising from east to west: the eastmost pinhole lies two rows above the bottom, each step west rises by $q_x$ rows, and the player goal sits $q_{-w_0}$ rows north of the westmost pinhole (at row $y^*$).
\end{itemize}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=-1mm]
\path[use as bounding box] (0.00,-3.50) rectangle (134.00,48.00);
\begin{scope}[shift={(54.00,2.00)}]
\draw[black!15,line width=0.2pt] (0.00,0.00) rectangle (2.75,2.75);
\path[ordinary box] (2.97,0.22) rectangle (5.28,2.53);
\draw[black!15,line width=0.2pt] (5.50,0.00) rectangle (8.25,2.75);
\path[ordinary box] (8.47,0.22) rectangle (10.78,2.53);
\path[ordinary box] (11.22,0.22) rectangle (13.53,2.53);
\draw[black!15,line width=0.2pt] (0.00,2.75) rectangle (2.75,5.50);
\draw[black!15,line width=0.2pt] (2.75,2.75) rectangle (5.50,5.50);
\path[ordinary box] (5.72,2.97) rectangle (8.03,5.28);
\path[ordinary box] (8.47,2.97) rectangle (10.78,5.28);
\path[ordinary box] (11.22,2.97) rectangle (13.53,5.28);
\path[ordinary box] (0.22,5.72) rectangle (2.53,8.03);
\path[ordinary box] (2.97,5.72) rectangle (5.28,8.03);
\path[reach hole] (5.50,5.50) rectangle (8.25,8.25);
\path[reach hole] (8.25,5.50) rectangle (11.00,8.25);
\path[ordinary box] (11.22,5.72) rectangle (13.53,8.03);
\path[ordinary box] (0.22,8.47) rectangle (2.53,10.78);
\path[ordinary box] (2.97,8.47) rectangle (5.28,10.78);
\path[ordinary box] (5.72,8.47) rectangle (8.03,10.78);
\path[reach hole] (8.25,8.25) rectangle (11.00,11.00);
\path[reach hole] (11.00,8.25) rectangle (13.75,11.00);
\path[ordinary box] (0.22,11.22) rectangle (2.53,13.53);
\path[ordinary box] (2.97,11.22) rectangle (5.28,13.53);
\path[ordinary box] (5.72,11.22) rectangle (8.03,13.53);
\path[ordinary box] (8.47,11.22) rectangle (10.78,13.53);
\path[reach hole] (11.00,11.00) rectangle (13.75,13.75);
\path[ordinary box] (0.22,13.97) rectangle (2.53,16.28);
\path[ordinary box] (2.97,13.97) rectangle (5.28,16.28);
\path[ordinary box] (5.72,13.97) rectangle (8.03,16.28);
\path[ordinary box] (8.47,13.97) rectangle (10.78,16.28);
\path[reach hole] (11.00,13.75) rectangle (13.75,16.50);
\path[ordinary box] (0.22,16.72) rectangle (2.53,19.03);
\path[ordinary box] (2.97,16.72) rectangle (5.28,19.03);
\path[ordinary box] (5.72,16.72) rectangle (8.03,19.03);
\path[ordinary box] (8.47,16.72) rectangle (10.78,19.03);
\path[reach hole] (11.00,16.50) rectangle (13.75,19.25);
\path[ordinary box] (0.22,19.47) rectangle (2.53,21.78);
\path[ordinary box] (2.97,19.47) rectangle (5.28,21.78);
\path[ordinary box] (5.72,19.47) rectangle (8.03,21.78);
\path[ordinary box] (8.47,19.47) rectangle (10.78,21.78);
\path[reach hole] (11.00,19.25) rectangle (13.75,22.00);
\path[ordinary box] (0.22,22.22) rectangle (2.53,24.53);
\path[ordinary box] (2.97,22.22) rectangle (5.28,24.53);
\path[ordinary box] (5.72,22.22) rectangle (8.03,24.53);
\path[ordinary box] (8.47,22.22) rectangle (10.78,24.53);
\path[reach hole] (11.00,22.00) rectangle (13.75,24.75);
\path[ordinary box] (0.22,24.97) rectangle (2.53,27.28);
\path[ordinary box] (2.97,24.97) rectangle (5.28,27.28);
\path[ordinary box] (5.72,24.97) rectangle (8.03,27.28);
\path[ordinary box] (8.47,24.97) rectangle (10.78,27.28);
\path[reach hole] (11.00,24.75) rectangle (13.75,27.50);
\path[ordinary box] (0.22,27.72) rectangle (2.53,30.03);
\path[ordinary box] (2.97,27.72) rectangle (5.28,30.03);
\path[ordinary box] (5.72,27.72) rectangle (8.03,30.03);
\path[ordinary box] (8.47,27.72) rectangle (10.78,30.03);
\path[reach hole] (11.00,27.50) rectangle (13.75,30.25);
\draw[black!15,line width=0.2pt] (0.00,30.25) rectangle (2.75,33.00);
\path[ordinary box] (2.97,30.47) rectangle (5.28,32.78);
\path[ordinary box] (5.72,30.47) rectangle (8.03,32.78);
\path[ordinary box] (8.47,30.47) rectangle (10.78,32.78);
\path[reach hole] (11.00,30.25) rectangle (13.75,33.00);
\path[ordinary box] (0.22,33.22) rectangle (2.53,35.53);
\draw[black!15,line width=0.2pt] (2.75,33.00) rectangle (5.50,35.75);
\path[ordinary box] (5.72,33.22) rectangle (8.03,35.53);
\path[ordinary box] (8.47,33.22) rectangle (10.78,35.53);
\path[reach hole] (11.00,33.00) rectangle (13.75,35.75);
\path[ordinary box] (0.22,35.97) rectangle (2.53,38.28);
\path[ordinary box] (2.97,35.97) rectangle (5.28,38.28);
\draw[black!15,line width=0.2pt] (5.50,35.75) rectangle (8.25,38.50);
\path[ordinary box] (8.47,35.97) rectangle (10.78,38.28);
\path[reach hole] (11.00,35.75) rectangle (13.75,38.50);
\path[ordinary box] (0.22,38.72) rectangle (2.53,41.03);
\path[ordinary box] (2.97,38.72) rectangle (5.28,41.03);
\path[ordinary box] (5.72,38.72) rectangle (8.03,41.03);
\path[ordinary box] (8.47,38.72) rectangle (10.78,41.03);
\path[reach hole] (11.00,38.50) rectangle (13.75,41.25);
\path[ordinary box] (0.22,41.47) rectangle (2.53,43.78);
\path[ordinary box] (2.97,41.47) rectangle (5.28,43.78);
\path[ordinary box] (5.72,41.47) rectangle (8.03,43.78);
\path[reach hole] (8.25,41.25) rectangle (11.00,44.00);
\path[reach hole] (11.00,41.25) rectangle (13.75,44.00);
\draw (0,0) rectangle (13.75,44.00);
\draw[guide,line width=0.6pt] (0,0) rectangle (8.25,8.25);
\node[goal] at (1.38,26.12) {};
\node[player] at (6.88,6.88) {};
\draw[line width=0.35pt] (-0.8,0.2) -- (-2.0,0.2) -- (-2.0,8.05) -- (-0.8,8.05);
\node[figure label,anchor=east] at (-2.8,4.12) {source board $R$ ($w_0\times h_0$)};
\draw[line width=0.35pt] (-0.8,8.45) -- (-2.0,8.45) -- (-2.0,24.55) -- (-0.8,24.55);
\node[figure label,anchor=east,align=right] at (-2.8,16.50) {solid band\\[-0.5pt](height $>n_0$)};
\draw[line width=0.35pt] (1.38,26.12) -- (-5.50,25.25) node[figure label,anchor=east,inner sep=1.2pt] {goal $(-w_0,\,s_{-w_0}-q_{-w_0})$};
\draw[line width=0.35pt] (1.38,31.62) -- (-5.50,31.08) node[figure label,anchor=east,inner sep=1.2pt] {pinhole col.\ $-3$ ($q=2$)};
\draw[line width=0.35pt] (4.12,34.38) -- (-5.50,36.44) node[figure label,anchor=east,inner sep=1.2pt] {pinhole col.\ $-2$ ($q=1$)};
\draw[line width=0.35pt] (6.88,37.12) -- (-5.50,41.80) node[figure label,anchor=east,inner sep=1.2pt] {pinhole col.\ $-1$ ($q=1$)};
\draw[line width=0.35pt] (9.62,6.88) -- (19.75,4.12) node[figure label,anchor=west,inner sep=1.2pt] {exit cell $C=(0,0)$};
\draw[line width=0.35pt] (9.62,9.62) -- (19.75,11.55) node[figure label,anchor=west,inner sep=1.2pt] {col.\ $0$: only $C$, $(0,1)$, $(0,L)$};
\draw[line width=0.35pt] (12.38,20.62) -- (19.75,20.35) node[figure label,anchor=west,inner sep=1.2pt] {col.\ $1$: corridor to bottom};
\draw[line width=0.35pt] (9.62,37.12) -- (19.75,32.45) node[figure label,anchor=west,inner sep=1.2pt] {sealing cell $g=(0,L-2)$};
\draw[line width=0.35pt] (9.62,42.62) -- (19.75,41.80) node[figure label,anchor=west,inner sep=1.2pt] {two pushes north seal $C$};
\node[figure label,anchor=south,inner sep=0.4pt,font=\fontsize{5.4}{6}\selectfont] at (1.15,-0.9) {$-3$};
\node[figure label,anchor=south,inner sep=0.4pt,font=\fontsize{5.4}{6}\selectfont] at (4.12,-0.9) {$-2$};
\node[figure label,anchor=south,inner sep=0.4pt,font=\fontsize{5.4}{6}\selectfont] at (7.05,-0.9) {$-1$};
\node[figure label,anchor=south,inner sep=0.4pt,font=\fontsize{5.4}{6}\selectfont] at (9.62,-0.9) {$0$};
\node[figure label,anchor=south,inner sep=0.4pt,font=\fontsize{5.4}{6}\selectfont] at (12.38,-0.9) {$1$};
\end{scope}
\end{tikzpicture}%
  \caption{The one-read reader on a $3\times3$ source board $R$ (dashed, $w_0=h_0=3$, $n_0=5$) with bottom quotas $2,1,1$ from west to east; holes reachable from the player (dot) at $c$ are yellow, and the circle is the goal.}
  \label{fig:pstar-reader-anatomy}
\end{figure}

\subparagraph*{Canonical route.}
Starting from $c$ with a hole set $E$ that passes the quotas, the player steps through $C$ and the cell below it into the east corridor, walks down to the bottom row, and steps west into column~$0$.
Two pushes north along column $0$ fill the two upper holes (ending with $C$) and place the player at the \emph{sealing cell} $g=(0,L-2)$, directly east of the eastmost pinhole.
Next, visiting the columns of $R$ from east to west, the player steps west into each pinhole and pushes north $q_x$ times.
Each push shifts the solid column of boxes north by one cell, fills the lowest remaining hole of column $x$ in $R$, and leaves a hole under the player.
After $q_x$ pushes, the player stands directly east of the next pinhole; after the westmost column, the player stands at the goal (Figure~\ref{fig:pstar-reader-steps}).

\begin{figure}[htbp]
  \centering
  \input{figures/reading-scan}
  \caption{Canonical route of the one-read reader of Figure~\ref{fig:pstar-reader-anatomy} (a copy of Figure~\ref{fig:reader}).
    (a)~At $c$.
    (b)~After filling $C$ and reaching $g$, the holes of $R$ are out of reach (white).
    (c)~After reading the rightmost column (quota $1$).
    (d)~At the goal, with $1,1,2$ lowest holes deleted from columns $-1,-2,-3$.}
  \label{fig:pstar-reader-steps}
\end{figure}

\begin{lemma}[one read]
\label{lem:one-read}
The one-read reader has size $(w_0+2)\times(h_0+L)$ and is solvable if and only if $R$ has a corner state $(c,B)$ whose hole set $E=R\setminus B$ has at least $q_x$ holes in every column~$x$.
Moreover, along every trajectory to the goal, there is a corner state $(c,B)$ of $R$ such that at the goal the remaining holes in $R$ are obtained from $E=R\setminus B$ by deleting the lowest $t_x\geq q_x$ holes in each column~$x$.
\end{lemma}

\begin{proof}
The canonical route gives the ``if'' direction.
Conversely, fix any trajectory to the goal, and recall that every pinhole and the goal lie in $y\geq y^*$, where $y^*=L-2-Q>\max(w_0,n_0)$.
Three counting arguments show that all quotas are paid from a single snapshot of~$R$:

\emph{(a) Strip injection.}
For each $j\in\{-1,\dots,-w_0\}$, consider the strip $\{x\leq j\}$ and its \emph{south region} $\{x\leq j,\ y\geq y^*\}$ (Figure~\ref{fig:pstar-reader-strips}(a)).
Before the player enters this south region, let $d$ be the deepest non-pinhole row in $\{x\leq j\}$ (initially $d=0$).
Any new hole below $R$ in $\{x\leq j\}$ must be created by pushing a column south into an original pinhole of $\{x\leq j\}$; each push increases $d$ by at most $1$ and consumes one of the at most $w_0$ pinholes in $\{x\leq j\}$, so all non-pinhole holes stay in $y\leq d\leq w_0<y^*$.
Thus the player cannot reach the south region from the north; first entry must come from the east, using an original pinhole in some column $i(j)\leq j$.
Because the player crosses one column per move, strips are first entered from east to west; a push destroys pinhole $i(j)$ while a walk enters $i(j)=j$ (outside all smaller strips), so $i$ is an injection on $\{-w_0,\dots,-1\}$ with $i(j)\leq j$.
Hence $i(j)=j$ for every $j$: every strip is first entered by walking from the east into its own pinhole $(j,s_j)$, untouched until that visit.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,0.50) rectangle (134.00,52.00);
\path[fill=cutfill!55] (6.00,7.00) rectangle (28.00,23.00);
\path[fill=boxfill!45] (28.00,7.00) rectangle (46.00,23.00);
\path[fill=boxfill!70] (6.00,23.00) rectangle (46.00,37.00);
\path[fill=reachfill] (46.00,7.00) rectangle (58.00,47.00);
\draw (6.00,7.00) rectangle (58.00,47.00);
\draw[guide,line width=0.55pt] (6.00,37.00) rectangle (46.00,47.00);
\node[figure label] at (18.00,42.00) {$R$};
\draw[guide] (6.00,32.80) -- (28.00,32.80);
\node[figure label,anchor=east] at (5.20,32.80) {\scriptsize $y=d$};
\draw[line width=0.45pt] (6.00,23.00) -- (46.00,23.00);
\node[figure label,anchor=east] at (5.20,23.00) {\scriptsize $y=y^*$};
\draw[sepred,line width=0.8pt] (28.00,6.00) -- (28.00,48.00);
\node[figure label,anchor=south] at (28.00,48.20) {\scriptsize col.\ $j\mid j{+}1$};
\path[fill=white,draw=black,line width=0.35pt] (8.35,18.05) rectangle (10.65,20.35);
\path[fill=white,draw=black,line width=0.35pt] (14.75,16.35) rectangle (17.05,18.65);
\path[fill=white,draw=black,line width=0.35pt] (21.15,14.65) rectangle (23.45,16.95);
\path[fill=white,draw=black,line width=0.35pt] (27.55,12.95) rectangle (29.85,15.25);
\path[fill=white,draw=black,line width=0.35pt] (33.95,11.25) rectangle (36.25,13.55);
\path[fill=white,draw=black,line width=0.35pt] (40.35,9.55) rectangle (42.65,11.85);
\node[player] at (30.20,15.80) {};
\draw[motion] (29.20,15.80) -- (23.80,15.80);
\draw[motion,black!65] (16.00,37.00) -- (16.00,33.30);
\node[figure label] at (16.00,26.20) {\scriptsize $d\le w_0<y^*$};
\node[figure label] at (16.50,9.60) {\scriptsize south ($y\ge y^*$)};
\node[figure label,rotate=90] at (52.00,27.00) {\scriptsize cols.\ $0,1$};
\node[figure label,anchor=north] at (32.00,4.80) {(a) strip injection};
\path[fill=reachfill] (76.00,7.00) rectangle (116.00,20.00);
\path[fill=boxfill] (76.00,20.00) rectangle (116.00,37.00);
\path[fill=boxfill!45] (116.00,7.00) rectangle (128.00,47.00);
\draw (76.00,7.00) rectangle (128.00,47.00);
\draw[guide,line width=0.55pt] (76.00,37.00) rectangle (116.00,47.00);
\path[ordinary box] (117.50,37.00) rectangle (120.50,40.00);
\node[figure label,anchor=west] at (121.00,38.50) {\scriptsize $C$};
\node[figure label] at (92.00,42.00) {$R$ ($n_0$ holes)};
\node[figure label,align=center] at (89.00,29.00) {\scriptsize solid band\\[-1pt]\scriptsize height $y^*{-}1>n_0$};
\node[figure label] at (93.00,13.00) {\scriptsize reading area};
\node[player] at (108.00,17.50) {};
\draw[motion] (108.00,18.40) -- (108.00,23.00);
\path[fill=white,draw=black,line width=0.35pt] (106.80,23.00) rectangle (109.20,25.40);
\path[fill=white,draw=black,line width=0.35pt] (106.80,39.20) rectangle (109.20,41.60);
\draw[->,line width=0.5pt,dash pattern=on 1.5pt off 1pt] (109.50,40.00) .. controls (114.00,32.00) .. (109.50,24.50);
\node[figure label,anchor=north] at (102.00,4.80) {(b) barrier after sealing $C$};
\end{tikzpicture}%
  \caption{Two counting arguments in Lemma~\ref{lem:one-read}.
    (a)~Strip injection: southward pushes cannot pass $y=d\leq w_0<y^*$, so first entry into the south of strip $x\leq j$ comes from the east and uses an unused pinhole.
    (b)~Barrier after sealing $C$: each new row entered north of $y=y^*$ consumes one source hole from $R$, and the solid band has height $y^*-1>n_0$.}
  \label{fig:pstar-reader-strips}
\end{figure}

\emph{(b) Exit $C$ is filled before reaching~$g$.}
Until the first visit to $g=(0,L-2)$, all $w_0$ pinholes are untouched by~(a), the northeast quadrants above and right of $C$ remain full, and the player leaves $R$ only from $c$ through $C$, which can never reopen once filled.
Moreover, no horizontal push can create a hole in column~$0$, so column~$0$ undergoes only vertical pushes along itself and horizontal deletions.
Measuring height $z=L-y$ upward from the bottom of column~$0$, colour the bottom hole ($z=0$) red and the top two holes ($z=L-1,L$) blue (Figure~\ref{fig:pstar-reader-seal}), giving each newly created hole along column~$0$ the colour of the pushing player's hole.
A simple rank induction (Appendix~\ref{app:pstar-reader}) keeps all red holes in $z\leq 2$ and all blue holes in $z\geq L-2$, separated by boxes since $L\geq 7$, with every cell gained by red costing one blue hole.
Reaching $g$ ($z=2$) therefore forces all blue holes---including $C$---to be gone.
Deleting all earlier excursions outside $R$ (each returning through the still-empty corner~$c$) leaves a trajectory inside $R$ ending at $c$ with the hole set $E$ present at the last departure from~$R$ (Appendix~\ref{app:pstar-reader}).

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,-3.50) rectangle (134.00,38.70);
\node[figure label,anchor=east] at (35.50,28.70) {initial};
\path[fill=cutfill,draw=black!35,line width=0.3pt] (38.00,26.00) rectangle (43.40,31.40);
\path[ordinary box] (43.70,26.30) rectangle (48.50,31.10);
\path[ordinary box] (49.10,26.30) rectangle (53.90,31.10);
\path[ordinary box] (54.50,26.30) rectangle (59.30,31.10);
\path[ordinary box] (59.90,26.30) rectangle (64.70,31.10);
\path[ordinary box] (65.30,26.30) rectangle (70.10,31.10);
\path[ordinary box] (70.70,26.30) rectangle (75.50,31.10);
\path[ordinary box] (76.10,26.30) rectangle (80.90,31.10);
\path[ordinary box] (81.50,26.30) rectangle (86.30,31.10);
\path[ordinary box] (86.90,26.30) rectangle (91.70,31.10);
\path[ordinary box] (92.30,26.30) rectangle (97.10,31.10);
\path[ordinary box] (97.70,26.30) rectangle (102.50,31.10);
\path[fill=trainfill!55,draw=black!35,line width=0.3pt] (102.80,26.00) rectangle (108.20,31.40);
\path[fill=trainfill!55,draw=black!35,line width=0.3pt] (108.20,26.00) rectangle (113.60,31.40);
\draw (38.00,26.00) rectangle (113.60,31.40);
\node[figure label,anchor=east] at (35.50,18.20) {after 1st push};
\path[fill=cutfill,draw=black!35,line width=0.3pt] (38.00,15.50) rectangle (43.40,20.90);
\path[fill=cutfill,draw=black!35,line width=0.3pt] (43.40,15.50) rectangle (48.80,20.90);
\path[ordinary box] (49.10,15.80) rectangle (53.90,20.60);
\path[ordinary box] (54.50,15.80) rectangle (59.30,20.60);
\path[ordinary box] (59.90,15.80) rectangle (64.70,20.60);
\path[ordinary box] (65.30,15.80) rectangle (70.10,20.60);
\path[ordinary box] (70.70,15.80) rectangle (75.50,20.60);
\path[ordinary box] (76.10,15.80) rectangle (80.90,20.60);
\path[ordinary box] (81.50,15.80) rectangle (86.30,20.60);
\path[ordinary box] (86.90,15.80) rectangle (91.70,20.60);
\path[ordinary box] (92.30,15.80) rectangle (97.10,20.60);
\path[ordinary box] (97.70,15.80) rectangle (102.50,20.60);
\path[ordinary box] (103.10,15.80) rectangle (107.90,20.60);
\path[fill=trainfill!55,draw=black!35,line width=0.3pt] (108.20,15.50) rectangle (113.60,20.90);
\draw (38.00,15.50) rectangle (113.60,20.90);
\node[player] at (46.10,18.20) {};
\node[figure label,anchor=east] at (35.50,7.70) {at $g$ ($z=2$)};
\path[fill=cutfill,draw=black!35,line width=0.3pt] (38.00,5.00) rectangle (43.40,10.40);
\path[fill=cutfill,draw=black!35,line width=0.3pt] (43.40,5.00) rectangle (48.80,10.40);
\path[fill=cutfill,draw=black!35,line width=0.3pt] (48.80,5.00) rectangle (54.20,10.40);
\path[ordinary box] (54.50,5.30) rectangle (59.30,10.10);
\path[ordinary box] (59.90,5.30) rectangle (64.70,10.10);
\path[ordinary box] (65.30,5.30) rectangle (70.10,10.10);
\path[ordinary box] (70.70,5.30) rectangle (75.50,10.10);
\path[ordinary box] (76.10,5.30) rectangle (80.90,10.10);
\path[ordinary box] (81.50,5.30) rectangle (86.30,10.10);
\path[ordinary box] (86.90,5.30) rectangle (91.70,10.10);
\path[ordinary box] (92.30,5.30) rectangle (97.10,10.10);
\path[ordinary box] (97.70,5.30) rectangle (102.50,10.10);
\path[ordinary box] (103.10,5.30) rectangle (107.90,10.10);
\path[ordinary box] (108.50,5.30) rectangle (113.30,10.10);
\draw (38.00,5.00) rectangle (113.60,10.40);
\node[player] at (51.50,7.70) {};
\draw[line width=0.35pt] (38.00,32.20) -- (38.00,33.60) -- (54.20,33.60) -- (54.20,32.20);
\node[figure label,anchor=south] at (46.10,34.40) {\scriptsize red zone $z\le 2$};
\draw[line width=0.35pt] (97.40,32.20) -- (97.40,33.60) -- (113.60,33.60) -- (113.60,32.20);
\node[figure label,anchor=south] at (105.50,34.40) {\scriptsize blue zone $z\ge L-2$};
\node[figure label,anchor=north] at (40.70,4.30) {\scriptsize $0$};
\node[figure label,anchor=north] at (46.10,4.30) {\scriptsize $1$};
\node[figure label,anchor=north] at (51.50,4.30) {\scriptsize $2$};
\node[figure label,anchor=north] at (105.50,4.30) {\scriptsize $L{-}1$};
\node[figure label,anchor=north] at (110.90,4.30) {\scriptsize $L$};
\node[figure label,anchor=north] at (51.50,1.00) {\scriptsize $g$};
\node[figure label,anchor=north] at (110.90,1.00) {\scriptsize $C$};
\node[figure label,anchor=east] at (35.50,2.80) {\scriptsize $z=L-y$};
\end{tikzpicture}%
  \caption{The colouring invariant on column $0$ ($z=L-y$).
    Red holes stay in $z\leq2$ and blue holes in $z\geq L-2$; reaching $g$ ($z=2$) forces all blue holes, including $C$, to vanish.}
  \label{fig:pstar-reader-seal}
\end{figure}

\emph{(c) No return to $R$ after sealing $C$.}
When the player reaches $g$, the holes in $R$ are $E$ and the band $\{x<0,\ 1\leq y<y^*\}$ is solid (Figure~\ref{fig:pstar-reader-strips}(b)).
Entering any row $y\in\{1,\dots,y^*-1\}$ in $\{x<0\}$ for the first time requires a northward push from row $y+1$, which moves one hole of $R$ down to row $y$; that hole can never pay for a higher unvisited row.
Since $R$ has only $n_0<y^*-1$ holes, the player never climbs back to~$R$, and $R$ changes only via northward pushes deleting the lowest remaining hole of their column.
Finally, between first stepping onto pinhole $(j,s_j)$ and first entering $(j-1,s_{j-1})$ (or the goal), no horizontal push can create a hole in column~$j$ (by~(a), no hole to the west can be used without consuming an unused pinhole), so climbing $q_j$ rows from $s_j$ to $s_j-q_j$ consumes at least $q_j$ holes from column~$j$ of~$E$.
\end{proof}

\subparagraph*{Composing reads and compiling clears.}
Our certificate program $\mathcal{P}_\tau$ alternates reads from all four sides and inserts clears between them.
Composing a second read after the first raises two problems: the one-read gadget expects the player at the lower right corner of a rectangle, and the first reader leaves \emph{auxiliary rows} south of $R$ whose leftover holes sit in the same columns as $R$ and could falsely pay for later column reads.

We solve both by wrapping the one-read board $R_1$ inside a larger rectangle $R^+$ (Figure~\ref{fig:pstar-cyclic-erase}(a); exact dimensions and coordinates in Appendix~\ref{app:pstar-reader}).
Specifically, we can arrange coordinates so that $R^+$ extends $R_1$ in three directions with all added cells holding boxes except for:
\begin{itemize}
  \item two added columns on the west, containing only a single \emph{southwest entry} directly west of the old goal, a vertical \emph{push-down shaft} south of $R_1$ of height one more than the box stack above it, and an open \emph{west corridor} down to the new southwest corner; and
  \item a far-east reserve placed strictly beyond the total hole count of $R^+$ (so the player can never stand on it by Lemma~\ref{lem:hole-radius} with $A=\emptyset$), holding $q_{\mathrm{aux}}=w_0+4$ pairwise non-adjacent \emph{reserve holes} on every auxiliary row below~$R$.
\end{itemize}
Because the southwest entry is the only hole west of $R_1$ down to its bottom row and the strip directly south of $R_1$ is solid, the player can first enter the two west columns or the rows south of $R_1$ only by stepping west from the old goal.
(Earlier, pushes east from column~$1$ may spend reserve holes on the rows of $R_1$, but the player never stands on the reserve.)
In the canonical route, the player steps into the southwest entry, pushes the box stack south into the shaft (one maximal slide and walk in PushPush-$*$), and walks down the west corridor to the new southwest corner.
Rotating $R^+$ by $90^\circ$ counter-clockwise produces a rotated extended board $\widetilde{R}$ whose new lower right corner $c^+$ is this southwest corner; the rotation turns the left side of $R$ into the new bottom and turns every auxiliary row into an auxiliary column.
The next read from the left therefore becomes a bottom read on $\widetilde{R}$, taking $R$'s row quotas on $R$'s lines and quota $q_{\mathrm{aux}}=w_0+4$ (the combined width of $R_1$ and the two west columns) on every auxiliary row.
The canonical route pays $q_{\mathrm{aux}}$ exactly using its at most $q_{\mathrm{aux}}$ leftover holes topped up by isolated reserve holes (with zero overshoot even under maximal slides in PushPush-$*$).
On any passing trajectory, reading $q_{\mathrm{aux}}$ from the left sweeps all leftover holes out of $R$'s columns on every auxiliary row, so \emph{every surviving auxiliary hole lies strictly east of $R$'s columns and south of $R$'s rows} and never interferes with later reads on~$R$.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,-1.50) rectangle (134.00,44.50);
\draw (3.00,9.00) rectangle (47.00,37.00);
\draw[guide,line width=0.55pt] (8.00,28.00) rectangle (20.00,37.00);
\node[figure label] at (14.00,32.50) {$R$};
\path[fill=reachfill] (20.00,11.00) rectangle (24.00,30.00);
\path[fill=reachfill] (8.00,11.00) rectangle (24.00,16.00);
\node[figure label] at (14.00,21.50) {\scriptsize 1st reader};
\path[fill=extfill] (3.00,9.00) rectangle (8.00,19.00);
\node[figure label,rotate=90] at (5.50,14.00) {\scriptsize SW};
\path[fill=barfill!55,draw=black!40,line width=0.3pt] (37.00,9.00) rectangle (47.00,28.00);
\node[figure label,align=center,font=\fontsize{6}{7}\selectfont] at (42.00,18.50) {reserve\\$q_{\mathrm{aux}}$/row};
\draw[black!45,line width=0.3pt] (24.00,14.00) -- (37.00,14.00);
\draw[black!45,line width=0.3pt] (24.00,19.00) -- (37.00,19.00);
\draw[black!45,line width=0.3pt] (24.00,24.00) -- (37.00,24.00);
\node[figure label] at (30.50,26.50) {\scriptsize aux.\ rows};
\draw[line width=0.35pt] (3.00,8.20) -- (3.00,6.90) -- (24.00,6.90) -- (24.00,8.20);
\node[figure label,anchor=north,font=\fontsize{6.2}{7}\selectfont] at (13.50,6.30) {$q_{\mathrm{aux}}=w_0+4$ cols};
\draw[motion] (49.00,23.00) -- (56.00,23.00);
\node[figure label,anchor=south] at (52.50,24.00) {\scriptsize $90^\circ$ CCW};
\draw (58.00,13.00) rectangle (72.00,33.00);
\draw[guide,line width=0.5pt] (58.00,23.00) rectangle (64.00,30.00);
\node[figure label] at (61.00,26.50) {\scriptsize $R$};
\path[fill=extfill] (67.00,13.00) rectangle (72.00,16.50);
\node[player] at (70.80,14.20) {};
\node[figure label,anchor=north] at (37.00,2.40) {(a) rotate and clear auxiliary rows};
\draw (82.00,9.00) rectangle (130.00,37.00);
\draw[guide,line width=0.55pt] (87.00,29.00) rectangle (101.00,37.00);
\node[figure label] at (94.00,33.00) {$R$};
\path[fill=extfill] (82.00,17.00) rectangle (87.00,25.00);
\path[fill=trainfill!35] (82.00,9.00) rectangle (87.00,17.00);
\path[fill=reachfill,draw=black!40,line width=0.3pt] (87.00,9.00) rectangle (101.00,17.00);
\node[figure label,align=center,font=\fontsize{6}{7}\selectfont] at (94.00,13.00) {$h_0$ prepared\\holes/col};
\path[fill=barfill!55,draw=black!40,line width=0.3pt] (118.00,9.00) rectangle (130.00,29.00);
\node[figure label,align=center,font=\fontsize{6}{7}\selectfont] at (124.00,19.00) {reserve\\$q_{\mathrm{aux}}{+}w_0$};
\draw[motion] (117.20,13.00) -- (102.00,13.00);
\node[figure label,anchor=south] at (109.60,13.60) {\scriptsize $w_0$ pushes};
\draw[motion,sepred] (94.00,40.20) -- (94.00,37.20);
\node[figure label,anchor=south] at (94.00,40.40) {\scriptsize read $h_0$ from top};
\draw[line width=0.35pt] (81.40,9.00) -- (80.20,9.00) -- (80.20,17.00) -- (81.40,17.00);
\node[figure label,anchor=east] at (79.30,13.00) {\scriptsize $h_0$};
\node[figure label,anchor=north] at (106.00,3.00) {(b) preparing $h_0$ rows for a clear};
\end{tikzpicture}%
  \caption{Composing reads and compiling a clear.
    (a)~Adding the two-column southwest extension and isolated far-east reserve holes ($q_{\mathrm{aux}}=w_0+4$ per auxiliary row), then rotating $90^\circ$ counter-clockwise; reading $q_{\mathrm{aux}}$ from the left on each auxiliary row sweeps all leftover holes east of $R$'s columns.
    (b)~To compile a clear of chosen columns, extend south by $h_0$ rows with $q_{\mathrm{aux}}+w_0$ reserve holes per row, push east $w_0$ times on each extra row to leave $w_0$ holes under $R$'s columns, and read $h_0$ from the top on each chosen column.}
  \label{fig:pstar-cyclic-erase}
\end{figure}

A \emph{clear} of a set $I$ of columns cannot simply be replaced by a top-to-bottom read of quota $h_0$: on a valid configuration, a column in $I$ may have fewer than $h_0$ holes left (in a full program, it has zero), so a read of quota $h_0$ would reject valid inputs.
Instead, we extend $R^+$ south by $h_0$ extra rows, each with an entry from the west corridor and $q_{\mathrm{aux}}+w_0$ isolated far-east reserve holes (Figure~\ref{fig:pstar-cyclic-erase}(b); coordinates in Appendix~\ref{app:pstar-reader}).
Along the west corridor, the canonical route visits each extra row and pushes east $w_0$ times, leaving one prepared hole directly under every column of $R$ while keeping $q_{\mathrm{aux}}$ reserve holes untouched.
On the rotated board $\widetilde{R}$, five cyclic reads then compile the clear: (1)~the left read on $R$'s rows (quota $0$ on auxiliary rows), (2)~a top read of quota $h_0$ on every column in $I$ (deleting every hole left inside the $h_0$-row board $R$ on those columns, with the $h_0$ prepared holes below $R$ guaranteeing payment even on an empty column), (3)--(4)~two zero-quota turns back to the left side, and (5)~a left read of quota $q_{\mathrm{aux}}$ sweeping all auxiliary rows, which leaves the orientation aligned with the next top read.

\subparagraph*{Run reads and the composition interface.}
Section~\ref{sec:pushpush} uses the same wrapper $\widetilde{R}$ under maximal slides.
In PushPush-$*$, a northward slide from a pinhole fills an entire maximal run of consecutive holes in its column.
Define a \emph{run read} on a line $L$ with quota $q_L$ to delete the shortest prefix of complete maximal runs of holes on $L$, counted from the chosen side, that contains at least $q_L$ holes (failing if $L$ has fewer).
In a full program of run reads, each run read deletes exactly $q_L$ holes, so every cut must fall between two runs.

The next lemma collects every property that a single wrapped-and-rotated layer $\widetilde{R}$ exports to the recursive reader constructions for both Push-$*$ and PushPush-$*$.

\begin{lemma}[reader composition interface]
\label{lem:reader-interface}
Let $R$ be a $w_0\times h_0$ wall-free board of area $A$, corner $c$, and $n_0$ initial holes, with bottom column quotas $q_x\geq 0$ ($\sum_x q_x\leq n_0$).
Let $\widetilde{R}$ be its $90^\circ$ counter-clockwise rotated extended board (in plain mode or clear-preparation mode), with new lower right corner $c^+$ and auxiliary-sweep quota $q_{\mathrm{aux}}=w_0+4$.
Then $\widetilde{R}$ has area $O(A^3)$ and satisfies:
\begin{enumerate}
  \item \emph{Source extraction and prefix deletion:} Along any Push-$*$ trajectory on $\widetilde{R}$ reaching a corner state $(c^+,B^+)$ with hole set $E^+=\widetilde{R}\setminus B^+$, there is a Push-$*$ trajectory inside $R$ reaching a corner state $(c,B)$ with hole set $E=R\setminus B$ such that:
    \textup{(i)}~on every column $x$ of $R$, $E^+\cap R$ is obtained from $E$ by deleting a bottom prefix of $t_x\geq q_x$ holes of~$E$; and
    \textup{(ii)}~on every row of $R$, $E^+$ has no hole outside~$R$.
    Under PushPush-$*$, the same holds with a PushPush-$*$ trajectory inside $R$ and each deleted column prefix consisting of complete maximal runs of total length $t_x\geq q_x$.
  \item \emph{Auxiliary isolation after sweep:} On $E^+$, any read from the old left taking at least $q_{\mathrm{aux}}$ holes on every auxiliary row (merged into the next read in plain mode, or as step~\textup{(5)} in clear-preparation mode) empties $[-w_0-2,1]$ on every auxiliary row.
    Every surviving auxiliary hole then lies strictly south of $R$'s rows and strictly east of $R$'s columns, hence off every reading line of $R$ in all subsequent reads and clears.
    \textup{(}In clear-preparation mode, step~\textup{(1)} touches only $R$'s rows, which by~\textup{(1)} have no holes outside~$R$, and step~\textup{(2)}'s top read of $h_0$ on columns $I$ empties $R$ on $I$ before step~\textup{(5)} sweeps the auxiliary rows.\textup{)}
  \item \emph{Canonical forward pass:} Conversely, from any reachable corner state $(c,B)$ of $R$ whose hole set $E$ has at least $q_x$ holes in every column $x$, the canonical Push-$*$ route on $\widetilde{R}$ reaches a corner state $(c^+,B^+)$ where $E^+\cap R$ deletes the exact bottom $q_x$ holes per column, every auxiliary row holds at most $q_{\mathrm{aux}}$ holes in $[-w_0-2,1]$ plus $q_{\mathrm{aux}}$ isolated far-east reserve holes (paying $q_{\mathrm{aux}}$ exactly), and in clear-preparation mode each of the $h_0$ extra rows additionally holds one prepared hole under every column of~$R$.
    Under PushPush-$*$ (plain mode), if $E$ passes $\{q_x\}$ with exact run cuts, the canonical slide-and-walk route reaches the same corner state with exact cuts on both $R$ and the subsequent auxiliary sweep.
  \item \emph{From extra deletions to exact acceptance:}
    \begin{itemize}
      \item \emph{Ordinary Push-$*$ reads and clears:} writing $\mathrm{read}_{\mathrm{bot},q}(E)$ for the holes of $E$ left by the bottom read with quotas $q_x$, $t_x\geq q_x$ implies $E^+\cap R\subseteq\mathrm{read}_{\mathrm{bot},q}(E)$, so parts~\textup{(1)} and~\textup{(2)} together with inclusion monotonicity (Lemma~\ref{lem:prog-monotone}) ensure that if the reduced program on $\widetilde{R}$ accepts $E^+$, then the original program accepts~$E$.
      \item \emph{Full PushPush-$*$ run-read programs:} unwrapping the recursion across all layers via~\textup{(1)} and~\textup{(2)} (with the slide expansion described after this lemma applied to the one-read base case of Lemma~\ref{lem:one-read}) extracts a PushPush-$*$ corner state $E$ of the original board $R$ on which every step $s$ and line $L$ of $R$ deletes a prefix of complete maximal runs of length $t^{(s)}_L\geq q^{(s)}_L$ from pairwise disjoint subsets of~$E$.
        When the program is full ($\sum_{s,L} q^{(s)}_L=|E|$), we have $|E|=\sum_{s,L} q^{(s)}_L\leq\sum_{s,L} t^{(s)}_L\leq|E|$, forcing $t^{(s)}_L=q^{(s)}_L$ term by term and hence exact run-read acceptance of~$E$.
    \end{itemize}
\end{enumerate}
\end{lemma}

Because the far-east reserve lies beyond the total hole count (unreachable by Lemma~\ref{lem:hole-radius}) and east of every source strip, and the southwest entry is the sole hole west of $R_1$ at height $y\leq L$, the strip, rank, and solid-band counts of Lemma~\ref{lem:one-read} extend to arrival at $c^+$, while the full northwest and northeast quadrants and sealed exit $C$ keep $R$'s rows box-filled outside~$R$.
Under PushPush-$*$, expanding each slide of displacement $d$ into $d$ unit pushes followed by $d-1$ steps back preserves these exact bounds while forcing each post-sealing slide into $R$ to delete a complete maximal run; part~(4) then follows directly from parts~(1) and~(2) via Lemma~\ref{lem:prog-monotone} and fullness.
Appendix~\ref{app:pstar-reader} verifies parts~(1)--(4) and the $O(A^3)$ area bound in full.

\begin{lemma}[Push-$*$ reader]
\label{lem:reader-push}
For every fixed number of steps, given a wall-free board $R$ with an initial state and a program $\mathcal{P}$, one can construct in polynomial time a Push-$*$ instance without walls and with a player goal, which contains $R$ and its initial state, and which is solvable if and only if $R$ has a corner state accepted by~$\mathcal{P}$.
\end{lemma}

We first normalize $\mathcal{P}$ into cyclic four-side order: merge consecutive clears of the same orientation, then pad the start and gaps with at most three zero-quota reads so that reads cycle bottom--left--top--right, every column clear follows a left read, every row clear follows a top read, and no clear appears in the first two steps (multiplying the length by at most~$4$).
We then recurse on $(r,e)$---the remaining reads and clears---down to the base cases $e=0,r\leq 1$ (trivial for $r=0$; Lemma~\ref{lem:one-read} for $r=1$; details in Appendix~\ref{app:pstar-reader}).
Each plain step wraps $R$ into $\widetilde{R}$ and maps $(r,e)\mapsto(r-1,e)$; each clear step wraps $R$ in clear-preparation mode and replaces two reads and one clear by five cyclic reads, mapping $(r,e)\mapsto(r+3,e-1)$.
Thus $r+4e$ decreases strictly at every step, and $O(A^3)$ area per step gives polynomial size for fixed program length; completeness follows by induction from Lemma~\ref{lem:reader-interface}(3) and soundness from Lemma~\ref{lem:reader-interface}(1),(2),(4).

\begin{lemma}[PushPush-$*$ reader]
\label{lem:reader-pushpush}
For every fixed number of steps, given a wall-free board $R$ with an initial state and a program $\mathcal{P}$ of run reads that is full for the initial state of $R$, one can construct in polynomial time a PushPush-$*$ instance without walls and with a player goal, which contains $R$ and its initial state, and which is solvable if and only if $R$ has a corner state accepted by $\mathcal{P}$ under PushPush-$*$.
\end{lemma}

Normalize $\mathcal{P}$ into cyclic four-side order (with $e=0$, no clears) and apply the same plain-step recursion down to the one-read base case $r=1$ (polynomial size by Lemma~\ref{lem:reader-interface}).
For completeness, fullness makes every cut of $\mathcal{P}$ on $R$ exact, and induction via Lemma~\ref{lem:reader-interface}(3) lifts exact-cut acceptance across every wrapped layer and auxiliary sweep down to $r=1$ (Appendix~\ref{app:pstar-reader}).
For soundness, Lemma~\ref{lem:reader-interface}(4) immediately extracts a PushPush-$*$ corner state $E$ of $R$ accepted by $\mathcal{P}$ with exact term-by-term payments.

\subsection{The modified board and the certificate theorem}
\label{sec:push-star-board}

We now adapt the wall-free board of Section~\ref{sec:push-no-walls} so that a reading program $\mathcal{P}_\tau$ of $O(m)$ steps replaces the exact target $B_\tau$.
Three modifications are needed:
\begin{enumerate}
  \item \emph{Two-box short bar} (introduced right below): ensures that every short-bar shift covers an even column so sparse even-column reads decode on which side of the core it lies, and makes column $+4$ beside each AND/OR core private for verifying the private branch.
  \item \emph{Central marker holes} (introduced before Table~\ref{tab:pstar-program} and analysed in Step~1 of Section~\ref{sec:cert-proof}): act as fences near the central row so that column reads from one side can certify interior separators without borrowing holes from the opposite half.
  \item \emph{Partner repair and parity levels} (introduced in Step~4 of Section~\ref{sec:cert-proof}): separate middle trains from ordinary trains that can absorb boxes onto different probe rows, so that box exchanges cannot cancel in a row sum.
\end{enumerate}

\subparagraph*{First modification: the two-box short bar.}
Recall from Sections~\ref{sec:push-walls} and~\ref{sec:push-no-walls} that an AND or OR vertex lies in the bottom half at level~$1$ on three consecutive trains $e_i,e_{i+1},e_{i+2}$ (using local $x$-offsets relative to the middle train $e_{i+1}$ at offset~$0$), with its working row at $y_1=2D-Y_1$ (depth $Y_1$ from the bottom frame $y=2D$).
To keep the backward street support sparse (Step~2), all street and sampling columns must be pairwise non-adjacent, so our column reads inspect only \emph{even} offsets around the core.
In the one-box gadget of Section~\ref{sec:push-storage}, however, a one-box short bar can sit on an odd column (such as offset~$3$) undetected by even-column reads, and column $+4$ is a public column rather than a private branch column (Figure~\ref{fig:pstar-dbl-anatomy}(a)).

\begin{figure}[htbp]
  \centering
  \input{figures/pstar-dbl-anatomy}
  \caption{Why we switch to a two-box short bar, on an OR core (local coordinates relative to the middle train at column~$0$, bottom frame below; blue, orange, and green boxes are trains, bars, and short bars as in Section~\ref{sec:push-storage}).
    (a)~In the one-box gadget of Section~\ref{sec:push-storage}, the single green box can hide on an odd column, and column $4$ (red outline) is public.
    (b)~In the two-box gadget, the short bar always covers an even column, and column $4$ is private, leading only to the private branch and a half-depth separator (black dot).
    (c)~Notation on the two-box OR core in state $(l,p,r,v)=(2,1,2,2)$.}
  \label{fig:pstar-dbl-anatomy}
\end{figure}

We therefore widen the core to a \emph{two-box short bar} on offsets $[p+1,p+2]$, which always covers one even cell and one odd cell (Figure~\ref{fig:pstar-dbl-anatomy}(b),(c); exact bar lengths and coordinates in Appendix~\ref{app:pstar-scales}).
Writing $l,r$ for the outer-end hole counts at the left and right bars and $v$ for the number of holes directly above $y_1$ on column~$0$ (region $V$), the two working-row gaps are
\[
  I_G = [\,l-\kappa+1,\; p\,],\qquad I_J = [\,p+3,\; 13-r\,],
\]
with $\kappa=4$ for OR and $\kappa=2$ for AND, and total working-row hole count $\kappa+11$ independent of the state.
Unlike Section~\ref{sec:push-storage} (where AND omitted column~$-2$), here both OR and AND include all four \emph{public columns} at even offsets $-2,6,8,12$, running empty from the bottom frame up to just below $y_1$ (in AND, the cell $(-2,y_1)$ is always covered by the left bar); a five-cell \emph{private branch} $N$ joins $(4,y_1)$ to $V$ whenever $v\geq 2$; and columns $0$ and $4$ hold \emph{half-depth separators} halfway between $y_1$ and the bottom frame.
Column $4$ is now private: below $y_1$ it holds boxes except for its single half-depth separator.

Given incoming edge bits $\iota_l,\iota_m,\iota_r\in\{0,1\}$, we define four internal bits
\[
  \gamma_H=[p\geq 6],\qquad \gamma_L=[l\leq 1],\qquad \gamma_M=[v\geq 2],\qquad \gamma_R=[r\leq 1],
\]
recording whether the short bar, left bar, and middle train point into $I_G$, and whether the right bar makes room for the short bar (the \emph{relay} bit).
In the canonical configuration (exact formulas in Appendix~\ref{app:pstar-scales}), $\gamma_H=\gamma_R=\iota_r$, $\gamma_L=\iota_l$, and $\gamma_M=\iota_m$; Figure~\ref{fig:pstar-dbl-states} shows representative states of the two-box OR and AND gadgets.
Wire endpoints keep the exact three-hole pocket and corridors of Section~\ref{sec:push-storage}, and all canonical configurations share the same total hole count $K=|R\setminus B_\sigma|=|R\setminus B_\tau|$.

\begin{figure}[htbp]
  \centering
  \input{figures/pstar-dbl-states}
  \caption{Representative states of the two-box OR (top) and AND (bottom), labelled by the edges pointing in; yellow holes connect to the public columns (red paths show a route to the core), and red holes are cut off.
    In~(d), (g), and~(h) the core is cut off.}
  \label{fig:pstar-dbl-states}
\end{figure}

\subparagraph*{Scales and central markers.}
Starting from the planarized AND/OR instance $(H,\sigma_H,\tau_H)$ and its two-page wire-subdivided layout $G_0$ of Appendix~\ref{app:push-source}, we first apply the partner repair of Lemma~\ref{lem:partner-repair} (defined in Step~4 of Section~\ref{sec:cert-proof}, where the problem it solves appears; it further subdivides wires while keeping nesting depth $m=O(1)$ and increasing the train count linearly) to obtain the repaired two-page graph $G$ with $n$ trains and maximum working level~$m$.
By Appendix~\ref{app:source-ordered}, applying the canonical cursor encoding of $(\sigma_H,\tau_H)$ on $G$ yields ordered orientations $\sigma,\tau$ of $G$ such that $\tau_H$ is reachable from $\sigma_H$ in $H$ if and only if $\tau$ is reachable from $\sigma$ in $G$ (and equivalently through ordered moves in~$G$).
Throughout the rest of this section, $B_\sigma$ and $B_\tau$ denote the canonical configurations of these orientations $\sigma,\tau$ on the repaired graph~$G$.
Just as in Section~\ref{sec:push-no-walls}, we can arrange geometric scales $Y_1<L_1<\dots<Y_m<L_m<D$ growing by a factor $\Theta(n)$ so that the board $R$ spans $[0,(n+1)D]\times[0,2D]$, central row $M=D$, and trains $e_i$ at $x_i=iD$, with every street line, inter-level row, and marker row on an even coordinate and with every freezing stage's remaining hole budget strictly below half the next scale (exact formulas and inequalities in Appendix~\ref{app:pstar-scales}).

The reading program groups all inspected lines into three geometric families (with every column in $X\cup X_{\mathrm{gap}}\cup X_{\mathrm{samp}}$ on an even coordinate, hence pairwise non-adjacent):
\begin{itemize}
  \item \emph{Streets:} $X$ and $Y$ are the unions of the street columns and street rows of both halves (including the frame), and $U\subseteq X$ denotes the non-train, non-boundary street columns.
  \item \emph{Off-street separator and sampling columns:} $X_{\mathrm{gap}}$ contains the even-rounded wide-gap and midpoint separator columns, and $X_{\mathrm{samp}}$ contains the two \emph{sampling columns} at offsets $+2,+10$ of each AND/OR vertex.
  \item \emph{Separator and marker rows:} $Z$ consists of the inter-level separator rows, the bottom half-depth row $2D-Y_1/2$, and the central row~$M$.
    To prevent column reads from borrowing holes across~$M$, our \emph{second modification} adds \emph{central marker holes} in both $B_\sigma$ and $B_\tau$ on four marker rows near~$M$ (Figure~\ref{fig:pstar-markers}(a)): rows $M\pm 2$ at every $x\in U$ (flanking the central separators $(x,M)$), row $M-4$ at every $x\in X_{\mathrm{gap}}$, and row $M+4$ at every $x\in X_{\mathrm{samp}}$.
\end{itemize}
Let $b$ be the initial number of holes strictly inside the frame (including these markers); by our scales, every interior hole lies more than $b$ cells from the left and right boundaries, and all four marker rows lie more than $b$ cells from the top and bottom boundaries.

\subparagraph*{The reading program $\mathcal{P}_\tau$.}
From $R\setminus B_\tau$, we compute the seven-stage reading program $\mathcal{P}_\tau$ summarized in Table~\ref{tab:pstar-program}, where every pre-read takes the exact hole count of $R\setminus B_\tau$ before its cutoff and the \emph{probe row} of a top level $j$ is row $Y_j+2$, two rows beyond its working row (its role appears in Step~4).
Geometrically, the seven stages scan the board in three acts: Stages~1--2 peel the outer frame, open corridors, and train ends while clearing blank rows; Stages~3--5 lock the four marker fences and read all working rows, probe rows, and sampling columns; and Stages~6--7 sweep the surviving separators from shallowest to deepest.
Because $\mathcal{P}_\tau$ runs statically on the fixed final hole set $E$, the proof in Section~\ref{sec:cert-proof} may extract invariants from later stages (such as Stage~6--7's separator checks in Step~2) before inspecting earlier stages (such as Stage~4's probe rows in Step~4) without circularity.
Appendix~\ref{app:pstar-scales} gives the exact generator pseudocode (maintaining the remaining target hole set $S\subseteq R\setminus B_\tau$ across all seven stages) and verifies column by column that $\mathcal{P}_\tau$ accepts $R\setminus B_\tau$, is full (quotas sum to~$K$), and uses $4m+26=O(m)$ steps.

\begin{table}[htbp]
  \caption{The seven stages of the reading program $\mathcal{P}_\tau$ computed from $B_\tau$ ($O(m)$ steps in total).}
  \label{tab:pstar-program}
  \centering
  \small
  \begin{tabular}{@{}lp{0.58\linewidth}p{0.29\linewidth}@{}}
    \toprule
    Stage & Operations (reads and clears) & Role in Section~\ref{sec:cert-proof} \\
    \midrule
    1 & Read full boundary columns and remaining boundary rows; clear the $b$ inner columns on each side; pre-read corridor and public columns from their frame up to their first inter-level separator (or $M\pm2$), leaving private columns $+4$ untouched. & Empty frame (Step~1); corridors stay empty (Step~3). \\
    2 & Clear rows outside $Y\cup Z$, marker rows, and working rows $\pm1$; pre-read each train from the top to $Y_j+1$, and ordinary trains by $2$ from the bottom; clear extra working-neighbour rows except row $y_1-1$ (which holds the private-branch cell $(4,y_1-1)$). & Locates each train's upper gap on its probe row (Step~4). \\
    3 & Read $4$ holes from the bottom on each private column $+4$; read rows $M\pm2$ to $|U|$; pre-read $X_{\mathrm{gap}}$ from the top above $M-4$, then read row $M-4$ to $|X_{\mathrm{gap}}|$. & Central markers (Step~1); private branch and cell $+4$ (Step~5). \\
    4 & Read to full count and clear every top probe row $Y_j+2$; finish and clear ordinary trains; on middle trains, read remaining target holes north of $y_1$, clear rows outside $Y\cup Z\cup\{M+4\}$, and read $1$ more hole from the top if $(0,y_1)$ is open in $B_\tau$. & Probe-row equations and track conservation (Step~4); core cell $0$ (Step~5). \\
    5 & Finish and clear $X_{\mathrm{gap}}$ from the bottom; pre-read $X_{\mathrm{samp}}$ from the bottom below $M+4$, then read row $M+4$ to $|X_{\mathrm{samp}}|$; read all remaining street rows in $Y$ (working rows and bottom corridor rows) to full count; clear columns outside $U$ and middle trains. & Wire bar inventories (Step~4); sampling cells $+2,+10$ (Step~5). \\
    6 & Bottom verification: read $1$ from the bottom on $U$ columns without a bottom inter-level separator; read the half-depth row and clear middle trains; from shallowest to deepest bottom level, read each inter-level separator row and then read $1$ from the bottom on that group's columns. & Central, bottom inter-level, and half-depth separators (Step~2). \\
    7 & Top verification: clear $U$ columns without a top inter-level separator; from shallowest to deepest top level, read each inter-level separator row and clear that group's columns. & Top inter-level separators (Step~2). \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{theorem}[certificate]
\label{thm:push-certificate}
If a trajectory $\pi$ on $R$ from $(p_0,B_\sigma)$ ends in a state $(p_{\mathrm{end}},B)$ whose hole set $E=R\setminus B$ is accepted by $\mathcal{P}_\tau$, then $\tau$ is reachable from~$\sigma$.
\end{theorem}

Note three features of Theorem~\ref{thm:push-certificate}: the final player cell $p_{\mathrm{end}}\in E$ is arbitrary (it need not lie on the frame or at $c$); $E$ is \emph{not} forced to equal $R\setminus B_\tau$ (for example, a short bar at $p=7$ instead of $6$ can still pass $\mathcal{P}_\tau$); and intermediate states along $\pi$ are unrestricted.

\subparagraph*{Completeness and the main theorem.}
Given the repaired ordered instance $(G,\sigma,\tau)$ constructed above, we build $R$ with initial state $(p_0,B_\sigma)$, compute $\mathcal{P}_\tau$ from $B_\tau$, and attach the Push-$*$ reader of Lemma~\ref{lem:reader-push} for $\mathcal{P}_\tau$ at the lower right corner $c$ of~$R$.
Since $m=O(1)$, $\mathcal{P}_\tau$ has constant length and the construction runs in polynomial time.

\begin{lemma}[completeness]
\label{lem:pstar-complete}
If $\tau$ is reachable from $\sigma$ through ordered orientations in $G$, then there is a trajectory on $R$ from $(p_0,B_\sigma)$ to $(p_0,B_\tau)$, and hence the Push-$*$ instance is solvable.
\end{lemma}

Each ordered move in $G$ reverses a single train while keeping every AND vertex ordered (Appendix~\ref{app:source-ordered}, Figure~\ref{fig:pstar-cursor}).
Simulating one train reversal shifts its bars and train in at most eight pushes from the frame, using the five-push macro of Figure~\ref{fig:pstar-five-pushes} for the two-box short bar; central markers avoid all canonical rays.
Once $(p_0,B_\tau)$ is reached, the player walks along the empty frame to $c$ and passes the reader (Appendix~\ref{app:pstar-scales}).

\begin{figure}[htbp]
  \centering
  \input{figures/pstar-five-pushes}
  \caption{The five-push macro moving the two-box short bar from $p=1$ to $p=6$ on an OR working row ($l=1,r=1,v=1$).
    Standing at $(p,y_1)$, each push right shifts the two green boxes by one cell and fills the next hole in $I_J$; at $p=6$, the core $I_G$ reaches public column $6$ and the player returns to the frame.}
  \label{fig:pstar-five-pushes}
\end{figure}

\begin{theorem}
\label{thm:push-star}
Push-$*$ is PSPACE-complete.
\end{theorem}

\begin{proof}
Membership in PSPACE is given in Section~\ref{sec:preliminaries}.
By Appendix~\ref{app:source-ordered}, $\tau_H$ is reachable from $\sigma_H$ in $H$ if and only if $\tau$ is reachable from $\sigma$ in $G$, and equivalently through ordered orientations in~$G$.
Lemma~\ref{lem:pstar-complete} therefore gives completeness.
Conversely, if the Push-$*$ instance is solvable, Lemma~\ref{lem:reader-push} extracts a trajectory on $R$ from $(p_0,B_\sigma)$ to a corner state $(c,B)$ whose hole set $R\setminus B$ is accepted by $\mathcal{P}_\tau$, and Theorem~\ref{thm:push-certificate} yields an NCL path from $\sigma$ to $\tau$ in~$G$.
\end{proof}

\subsection{Proof of the certificate theorem}
\label{sec:cert-proof}

Fix a trajectory $\pi$ on $R$ from $(p_0,B_\sigma)$ to a state $(p_{\mathrm{end}},B)$ whose hole set $E=R\setminus B$ is accepted by $\mathcal{P}_\tau$.
Since $\mathcal{P}_\tau$ is full for $E$, every clear in $\mathcal{P}_\tau$ deletes zero holes and no hole remains after Stage~7.

Throughout this proof we keep three notions distinct:
\begin{enumerate}
  \item \emph{Physical trajectory invariants (throughout $\pi$):} a cell stays \emph{permanently empty along $\pi$} (such as cells in $A$ or never-filled markers and separators), or a box is \emph{fixed throughout $\pi$}.
  \item \emph{Terminal snapshot properties (in $E$):} a cell belongs to the single final hole set $E=R\setminus B$ at the end of~$\pi$; being a hole of $E$ alone does not say the cell was empty earlier in~$\pi$.
  \item \emph{Static reading state (in $\mathcal{P}_\tau$):} as $\mathcal{P}_\tau$ runs on the fixed snapshot $E$, it maintains a shrinking working set of \emph{remaining} (unconsumed) holes of $E$.
    Reads and clears in $\mathcal{P}_\tau$ never modify the physical board or $\pi$; fullness implies that every clear deletes zero remaining holes, certifying that every hole of $E$ on the cleared lines was already consumed earlier (or absent from~$E$).
\end{enumerate}

We prove Theorem~\ref{thm:push-certificate} in six consecutive steps on the same $\pi$ and~$E$, summarized in Table~\ref{tab:cert-steps}.
To avoid circularity, Steps~1--3 never assume that tracks keep their initial box counts (that is proved in Step~4); every hole-radius budget in Steps~1--3 counts all holes outside the set $A$ already proved permanently empty along~$\pi$.

\begin{table}[htbp]
  \caption{Interface of the six steps proving Theorem~\ref{thm:push-certificate} (separating physical invariants throughout $\pi$ from terminal properties in $E$ and static reading stages of Table~\ref{tab:pstar-program}).}
  \label{tab:cert-steps}
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{0.26\linewidth}>{\raggedright\arraybackslash}p{0.16\linewidth}>{\raggedright\arraybackslash}X@{}}
    \toprule
    Step & Inputs \& prior invariants & $\mathcal{P}_\tau$ stages & New outputs (in $E$ vs.\ throughout $\pi$) \\
    \midrule
    1 & Fullness on $E$; scale bounds ($>b$); Lemma~\ref{lem:hole-radius}. & Stage~1; Stages~3, 5 (marker rows) & \emph{Throughout $\pi$:} frame and all central markers stay permanently empty; projecting markers to boxes gives a legal marker-free trajectory $\pi'$ (same pushes, terminal holes $E'$, interior hole count $<b_m$, where $b_m$ bounds the marker-free non-frame holes of $B_\tau$ in Appendix~\ref{app:pstar-scales}). \\
    2 & Step~1 (empty frame, marker-free $\pi'$ and $E'$); fullness (clears delete~$0$); backward support (Lemma~\ref{lem:sparse-support}, stated in Step~2). & Stages~1--7 (clear/read order); Stages~1, 3, 6, 7 & \emph{Throughout $\pi'$ (hence $\pi$):} holes of $\pi'$ stay on streets $F(X,Y)$, boxes off $F(X,Y)$ never move, central separators $(x,M)$ stay empty, and $M\pm1$ split the halves. \emph{In $E$:} all inter-level, half-depth, and private-column $+4$ cells are holes. \\
    3 & Step~1 (budget $<b_m$); Step~2 (street support, certified separators in $E$); Lemma~\ref{lem:hole-radius} (global budgets outside $A$). & Stage~1 (corridor/public pre-reads); Stages~3, 5 ($X_{\mathrm{gap}}$) & \emph{Throughout $\pi$:} all separators are blocking; every corridor, public column, and private branch $N$ joins $A$ (permanently empty); every background box off tracks is fixed by identity; deep crossings stay occupied. \\
    4 & Step~3 (fixed background, empty corridors and $N$, occupied deep crossings); partner repair (Lemma~\ref{lem:partner-repair}). & Stage~2; Stage~4 (probes, trains); Stage~5 (wire rows) & \emph{Throughout $\pi$:} no track exchanges boxes (trains, wire bars, AND/OR working rows keep initial box counts). \emph{In $E$:} ordinary-train gaps match $\theta_i$; middle trains satisfy $g_i=2+\theta_i$, $h_i=2-\theta_i$ ($\gamma_M=\gamma_M^*$). \\
    5 & Step~2 (private $+4$ and separators in $E$); Step~3 (empty corridors, fixed background); Step~4 (track counts, $\gamma_M$). & Stage~1 (public/bar pre-reads); Stages~3, 4, 5 ($+4,0,+2,+10$) & \emph{In $E$:} working cells $-2,0,2,4,6,8,10,12$ decode all internal bits $(\gamma_H,\gamma_L,\gamma_M,\gamma_R)$ and wire bars to $B_\tau$; both $I_G,I_J$ are nonempty. \emph{Throughout $\pi$:} runs on every track never merged. \\
    6 & Step~3 (fixed background, empty corridors); Steps~4--5 (closed non-merging tracks throughout $\pi$; valid final bits and train orientations in $E$). & none (uses Step~5 output) & \emph{Throughout $\pi$:} every intermediate orientation satisfies all wire, OR, and AND constraints of $G$ (five cut-off shapes), yielding a valid NCL path $\sigma\to\tau$ in~$G$. \\
    \bottomrule
  \end{tabularx}
\end{table}

\subparagraph*{Step 1: The frame and central marker holes.}
Stage~1 reads every cell of the boundary columns and remaining boundary rows, so the frame lies in $E$.
Since a box pushed onto the frame can never leave and the frame starts empty, the frame stays empty throughout~$\pi$.
The number $b$ of interior holes is therefore constant, and by Lemma~\ref{lem:hole-radius} (with $A$ the frame) the player never enters any cell farther than $b$ from the frame.

Distance alone does not make the central marker holes of Section~\ref{sec:push-star-board} harmless: although the player cannot stand on them, a marker could still serve as the first hole of a long push from afar.
We rule this out via $\mathcal{P}_\tau$.
All four marker rows ($M\pm2,M-4,M+4$) lie farther than $b$ from the top and bottom frame, and Stage~1 clears the $b$ inner columns on each side (deleting zero).
Every remaining cell on those rows is unreachable by the player, so no new hole can appear there and existing markers can only be filled.
Stages~3 and~5 read rows $M-2,M+2,M-4,M+4$ to their full initial counts $|U|,|U|,|X_{\mathrm{gap}}|,|X_{\mathrm{samp}}|$ (while earlier pre-reads stop before them), proving that every marker survives in $E$ and was \emph{never filled} during~$\pi$.
Replacing every marker hole by a box therefore produces a legal marker-free trajectory $\pi'$ with the exact same sequence of pushes and player cells (and with every marker box motionless), lowering the interior hole count below the marker-free bound $b_m$ (Appendix~\ref{app:pstar-scales}) for all hole-radius bounds in Steps~2--3 while $\mathcal{P}_\tau$ continues to evaluate on the original terminal hole set $E$ of~$\pi$.
Write $E'=E\setminus\{\text{markers}\}$ for the terminal hole set of~$\pi'$; by the above, $E'$ has zero holes on all four marker rows.

\begin{figure}[htbp]
  \centering
  \input{figures/pstar-markers}
  \caption{Steps 1 and 2.
    (a)~Central band around row $M$: marker holes (yellow) at $M\pm2,M-4,M+4$ fence the original central separators $(x,M)$ (black dots) and separate top and bottom column reads.
    (b)~Intersection of the two sparse supports $F(X,Y\cup Z)$ (blue and green) and $F(X\cup X_{\mathrm{gap}}\cup X_{\mathrm{samp}},Y)$ (orange and green): every cell outside the streets $F(X,Y)$ (green) is an isolated intersection (red cross) that can never become a hole.}
  \label{fig:pstar-markers}
\end{figure}

\subparagraph*{Step 2: Two sparse supports and the separators.}
For columns $X'$ and rows $Y'$, let $F(X',Y')$ be the union of all cells on columns in $X'$ and rows in $Y'$; call it \emph{sparse} if no two columns in $X'$ are adjacent and no two rows in $Y'$ are adjacent.

\begin{lemma}[backward support]
\label{lem:sparse-support}
If $F=F(X',Y')$ is sparse and $E'\subseteq F$, then throughout $\pi'$ every hole lies in $F$ and no box outside $F$ ever moves.
\end{lemma}

Just as in Section~\ref{sec:push-no-walls}, running $\pi'$ backwards from $p_{\mathrm{end}}\in E'\subseteq F$ (for any final player cell~$p_{\mathrm{end}}$, which cannot be a marker by Step~1), each pull steps between two adjacent holes of $F$, which by sparsity share a line of $F$, so the entire pull stays on that line.

Write $U=U_{\mathrm{top}}\cup U_{\mathrm{bot}}$ for the top- and bottom-half columns of $U$, let $X_{\mathrm{top}}$ (respectively~$X_{\mathrm{bot}}$) be the street columns of the top (respectively~bottom) half---the boundary columns, all train columns, and $U_{\mathrm{top}}$ (respectively~$U_{\mathrm{bot}}$)---and write $Y=Y_{\mathrm{top}}\cup Y_{\mathrm{bot}}$ and $Z_{\mathrm{top}}=Z\cap\{y<M\}$, $Z_{\mathrm{bot}}=Z\cap\{y>M\}$.
Note that $U_{\mathrm{top}}$ may intersect $U_{\mathrm{bot}}$ or $X_{\mathrm{samp}}$ (for instance, when a middle train's top-half partner lies to its right, $x_c+2\in U_{\mathrm{top}}\cap X_{\mathrm{samp}}$), so $X_{\mathrm{samp}}$ is off-street in the bottom half rather than globally.

Because $\mathcal{P}_\tau$ is full and $E'$ has zero holes on the four marker rows, every hole of $E'$ is consumed by some positive read outside the marker rows, placing $E'$ in $F(X\cup X_{\mathrm{gap}}\cup X_{\mathrm{samp}},\,Y\cup Z)$.
That single union is too coarse, since it allows holes on $X_{\mathrm{gap}}\cup X_{\mathrm{samp}}$ off $Y$ and on $Z$ off $X$.
The \emph{order} of clears and reads splits it into two sparse supports:
when columns in $X_{\mathrm{gap}}$ or $X_{\mathrm{samp}}$ are read (Stages~3 and~5), all non-marker rows outside $Y\cup Z$ in the active half have already been cleared, so $E'\subseteq F(X,\,Y\cup Z)$;
when rows in $Z$ are read (Stages~6 and~7), all columns outside $X$ have already been cleared (Stage~5), so $E'\subseteq F(X\cup X_{\mathrm{gap}}\cup X_{\mathrm{samp}},\,Y)$.
Applying Lemma~\ref{lem:sparse-support} to each keeps every hole of $\pi'$ in their intersection (Figure~\ref{fig:pstar-markers}(b)):
\[
  F(X,\,Y\cup Z)\;\cap\;F(X\cup X_{\mathrm{gap}}\cup X_{\mathrm{samp}},\,Y)
  \;=\; F(X,Y)\;\cup\;\bigl(((X_{\mathrm{gap}}\cup X_{\mathrm{samp}})\setminus X)\times(Z\setminus Y)\bigr).
\]
Every extra cell in $((X_{\mathrm{gap}}\cup X_{\mathrm{samp}})\setminus X)\times(Z\setminus Y)$ starts as a box and has no orthogonal neighbour inside the intersection, so the player can never step into it to create a hole.
Hence every hole of $\pi'$ stays on the streets $F(X,Y)$, and \emph{no box off the streets ever moves} (in $\pi'$ and therefore in~$\pi$).

This certifies all separators:
\begin{itemize}
  \item \emph{Original central separators:} For $x\in U$, row $M\notin Y$ prevents horizontal pushes, and the never-filled markers at $(x,M\pm2)$ block vertical pushes while row $M\pm1$ is unreachable.
    Thus $(x,M)$ stays empty throughout $\pi$, and its unique consumption in $\mathcal{P}_\tau$ is the single bottom read on column $x$ in Stage~6, certifying that column $x$ had no remaining unconsumed holes of $E$ below~$M$ at Stage~6.
  \item \emph{Inter-level and half-depth separators:} In Stage~6 (bottom half, processed from shallowest to deepest level), shallower $U$ columns have already spent their central separator, while deeper corridor columns have already pre-read past the current inter-level row in Stage~1.
    Only the $U$ columns of the current level can contribute---at most one hole each, matching the quota---so every bottom inter-level separator survives in~$E$.
    Stage~7 symmetrically certifies all top inter-level separators, and Stage~6's half-depth row read together with Stage~3's four bottom reads on each private column $+4$ certify all half-depth separators (Appendix~\ref{app:pstar-bg}).
\end{itemize}
In the central band, the boxes on each $x\in U$ at $(x,M\pm1)$ are fixed by $(x,M)$ and their off-street side neighbours, so rows $M\pm1$ are solid outside the boundary and train columns (which belong to both $X_{\mathrm{top}}$ and $X_{\mathrm{bot}}$) and split the two halves.
We now repeat the two-support argument inside each half separately.
In the bottom half $\{y>M\}$, every $x\in U_{\mathrm{top}}\setminus U_{\mathrm{bot}}$ has no bottom inter-level separator, so Stage~6's initial single bottom read consumes $(x,M)$ and certifies that column $x$ has no remaining holes of $E'$ below $M$ at Stage~6.
Hence $E'\cap\{y>M\}$ lies in both $F(X_{\mathrm{bot}},\,Y_{\mathrm{bot}}\cup Z_{\mathrm{bot}})$ (columns in $X_{\mathrm{gap}}\cup X_{\mathrm{samp}}$ are read in Stage~5 only after Stage~4 clears all non-marker rows outside $Y\cup Z$) and $F(X_{\mathrm{bot}}\cup X_{\mathrm{gap}}\cup X_{\mathrm{samp}},\,Y_{\mathrm{bot}})$ (no column outside $X_{\mathrm{bot}}$ contributes to Stage~6's $Z_{\mathrm{bot}}$ row reads).
Lemma~\ref{lem:sparse-support} assumes $E'\subseteq F$ on the whole board, but its proof only uses that a pull stays on the line shared by its two adjacent holes.
Since no pull crosses row $M+1$ outside $X_{\mathrm{bot}}$, a pull that adds a hole in $\{y>M\}$ either has both adjacent holes there or runs along a column of $X_{\mathrm{bot}}$, so the same backward induction, applied to the holes in $\{y>M\}$ only, confines them throughout $\pi'$ to the intersection $F(X_{\mathrm{bot}},Y_{\mathrm{bot}})\cup\bigl(((X_{\mathrm{gap}}\cup X_{\mathrm{samp}})\setminus X_{\mathrm{bot}})\times(Z_{\mathrm{bot}}\setminus Y_{\mathrm{bot}})\bigr)$ of the two supports.
The extra cells of this intersection, including $(x_c+2,z)$ for $z\in Z_{\mathrm{bot}}$, are isolated and can never become holes.
Thus every hole of $\pi'$ in $\{y>M\}$ stays on $F(X_{\mathrm{bot}},Y_{\mathrm{bot}})$, and symmetrically every hole of $\pi'$ in $\{y<M\}$ stays on $F(X_{\mathrm{top}},Y_{\mathrm{top}})$.

\subparagraph*{Step 3: Freezing the background level by level.}
With the streets and separators certified, the freezing induction of Section~\ref{sec:push-no-walls} goes through using global budgets from $\mathcal{P}_\tau$ (exact budgets and the first-move rule are verified in Appendix~\ref{app:pstar-bg}):
\begin{itemize}
  \item \emph{Wide gaps:} Each wide-gap separator column in $X_{\mathrm{gap}}$ lies farther than $b$ from the nearest street column, so its full column reads in Stages~3 and~5 prove all its separators survive, making them blocking and fixing the wide street-row segments.
  \item \emph{Level $j$, for $j=m,\dots,1$:} Entering level $j$, each corridor column of level $j$ is already closed on the central side (by the central band for $j=m$, or its blocking level-$j$ inter-level separator made blocking at the end of level~$j+1$ for $j<m$).
    Stage~1's pre-read on each level-$j$ train corridor column, combined with its surviving inter-level separator, forces the entire train corridor to be empty in $E$; as in Figure~\ref{fig:push-corridor} of Section~\ref{sec:push-no-walls}, no box can leave it, so every level-$j$ train corridor and its horizontal branch stay empty throughout $\pi$ and join~$A$.
    Subtracting them drops the global remaining hole count to at most $K_j$, strictly below the distance (roughly $L_j/2$) to the midpoint separators between level-$j$ trains and their corridors.
    On each such midpoint column $x_{\mathrm{mid}}\in X_{\mathrm{gap}}$, Step~2 restricts holes of $E'$ in this half to street rows, every street-row cell at depth $d>Y_j+2$ is occupied in $E'$ (either fixed in the wide-gap step, or lying on a deeper level-$j'$ bar with $j'>j$ at Manhattan distance $>K_j$ from $A$, hence occupied throughout $\pi$ by Lemma~\ref{lem:hole-radius}), and depth $Y_j+2$ is already in~$A$.
    Thus the $X_{\mathrm{gap}}$ column read (Stage~3 in the top half, fenced by marker $M-4$, and Stage~5 in the bottom half) forces every level-$j$ midpoint separator ($d\leq Y_j$) to survive in $E'$; being farther than $K_j$ from $A$, those separators are blocking and fix the background next to the trains.
    As in Section~\ref{sec:push-no-walls}, the bar corridors and the single holes between each level-$j$ train and its bar corridor on shallower street rows then stay empty and join~$A$.
    The remaining hole count then drops enough to make the level-$(j-1)$ inter-level separators blocking for the next stage.
  \item \emph{Level~$1$, cores, and deep crossings:} Adding the public columns $-2,6,8,12$ to $A$ drops the remaining holes below our non-corridor bound $q_0$, making the half-depth separators at depth $Y_1/2>q_0$ in columns $0$ and $4$ blocking and fixing the background around each core and private branch~$N$.
    Finally, every deep crossing where a bar crosses another train lies farther than $q_0$ from any reachable hole, so it holds a box throughout $\pi$ (though pushes may pass through it and swap box identities).
\end{itemize}
Thus every background box off the tracks is fixed by identity, and every corridor and separator stays empty throughout~$\pi$.

\subparagraph*{Step 4: Tracks never exchange boxes.}
This step resolves the new difficulty absent in Section~\ref{sec:push-storage}: without an exact target, tracks could trade boxes at their junctions.
The argument works as a conservation ledger: every inter-track transfer is one-way, column reads express each train's net leak in terms of its probe-row bit $z_i$, and probe-row reads balance all leaks---until partner repair separates the two sides of the balance equation onto odd and even levels.

First, every possible exchange is \emph{one-way}.
Pushing a box from a train into a bar at a pocket requires standing on, or pushing, the fixed background behind the pocket corner; pushing a box from an AND/OR working row up into its middle train requires the fixed background below column~$0$; and permanently occupied deep crossings do not change track box counts.
Hence:
\begin{quote}
  \emph{No wire bar or AND/OR bar ever gains a box from a train, and no middle train ever gains a box from its AND/OR working row.}
\end{quote}

\emph{Wire bars keep their boxes.}
On any top-half working row carrying $\ell$ wire bars, each bar starts with $3$ holes between its trains and cannot gain boxes, so its final hole count satisfies $h_e\geq 3$.
Stage~5 reads that working row to full count (together with Stage~1's one-hole bar-corridor pre-read per bar), yielding $\sum_e h_e\leq 3\ell$, so every $h_e=3$; since box counts cannot increase, no wire bar ever loses a box.
The same holds on bottom-half wires (levels $\geq 2$).
Hence every ordinary train whose lower end meets a wire is sealed at both ends and keeps its $5$ holes.

\emph{Ordinary trains.}
An ordinary train $i$ whose top working row lies at depth $u_i=Y_j$ and whose lower end meets an AND/OR outer bar may absorb $J_i\geq 0$ boxes from that bar, leaving $5-J_i$ holes in~$E$.
Let $\theta_i\in\{0,1\}$ indicate whether $\tau$ points train $i$ up, and let $z_i\in\{0,1\}$ be the number of \emph{remaining (unconsumed)} holes of column $x_i$ on its top-half probe row $Y_j+2$ entering Stage~4.
Stage~2 pre-reads $2$ holes from each end of column $x_i$, and Stage~4 consumes $z_i$ on the probe row and then reads $1-\theta_i$ before clearing the column (deleting zero).
Summing all $5-J_i$ holes gives
\begin{equation}
\label{eq:ord-ledger}
  5-J_i = 2 + 2 + z_i + (1-\theta_i),\qquad \text{so}\qquad J_i = \theta_i - z_i.
\end{equation}
Because the midpoint $(x_i,M)$ stays occupied, the upper half of column $x_i$ keeps the occupancy pattern $0^s 1^{u_i-1} 0^g 1^q$ from the top frame to $M$ (Figure~\ref{fig:pstar-probe-axis}(a); Appendix~\ref{app:pstar-tracks}).
Writing $g_i$ and $g_{\mathrm{bot}}$ for its upper and lower gap sizes, Stage~2 clears the row just inside the top frame and row $Y_j+3$, forcing $s=0$ and confining the upper gap to $\{Y_j,Y_j+1,Y_j+2\}$ ($g_i\leq 3$), and symmetrically forces $g_{\mathrm{bot}}\leq 3$.
Once $J_i=0$ is established below, $g_i+g_{\mathrm{bot}}=5$ with $g_i,g_{\mathrm{bot}}\leq 3$ forces $g_i,g_{\mathrm{bot}}\geq 2$, so Stage~2's pre-reads consume $2$ holes at each end without crossing $M$ and $z_i$ coincides with the physical hole at $(x_i,Y_j+2)$.

\begin{figure}[htbp]
  \centering
  \input{figures/pstar-probe-axis}
  \caption{Step~4: locating probe-row holes.
    (a)~Occupancy of the upper half of a train column from the frame to midpoint $M$; clearing row $1$ forces $s=0$, placing the upper gap $0^g$ starting at $u_i=Y_j$.
    (b)~A top-half probe row $Y_j+2$ crossed by ordinary trains and a middle train; yellow cells are horizontal train-corridor branches (already in $A$), and red squares are the probed train cells (contributing $z_i$).}
  \label{fig:pstar-probe-axis}
\end{figure}

\emph{Middle trains.}
A middle train $i$ starts with $4$ holes strictly above its bottom working row $y_1$, has a sealed top bar, and cannot gain boxes from below.
If it loses $\delta_i\geq 0$ boxes into the core, its $4+\delta_i$ holes split between its upper gap ($g_i$ holes) and its lower gap directly above $y_1$ ($h_i=v$ holes; Appendix~\ref{app:pstar-tracks}).
Stage~2's row clears force $g_i\leq 3$ and $h_i\leq 2$, so $g_i\geq 2$, $h_i\geq 1$, and its probe-row hole count is $z_i=g_i-2\in\{0,1\}$.
In Stage~4, after reading the probe row, $\mathcal{P}_\tau$ reads $2-\theta_i$ more holes from the top of column $x_i$ and clears row $y_1-1$; fullness forces $h_i\leq 2-\theta_i$, and since $g_i+h_i=4+\delta_i$,
\begin{equation}
\label{eq:mid-ledger}
  z_i - \theta_i = (g_i - 2) - \theta_i = \delta_i + (2 - \theta_i - h_i) \;\geq\; \delta_i \;\geq\; 0.
\end{equation}

\emph{The cancellation problem on a probe row.}
On a top-half probe row $Y_j+2$, let $I_j^{\mathrm{ord}}$ and $I_j^{\mathrm{mid}}$ be the ordinary trains and middle trains of top level~$j$ (Figure~\ref{fig:pstar-probe-axis}(b)).
After subtracting the horizontal train-corridor branches and the bar-side holes of deeper levels $>j$ (all already proved empty in $A$), reading and clearing row $Y_j+2$ gives $\sum_{i\in I_j^{\mathrm{ord}}\cup I_j^{\mathrm{mid}}} z_i = \sum_{i\in I_j^{\mathrm{ord}}\cup I_j^{\mathrm{mid}}} \theta_i$.
Substituting~\eqref{eq:ord-ledger} yields
\begin{equation}
\label{eq:probe-balance}
  \sum_{i\in I_j^{\mathrm{mid}}} (z_i - \theta_i) \;=\; \sum_{i\in I_j^{\mathrm{ord}}} (\theta_i - z_i) \;=\; \sum_{i\in I_j^{\mathrm{ord}}} J_i.
\end{equation}
Every term on both sides is non-negative, but they sit on \emph{opposite} sides: a middle train dumping a box into its core ($z_i-\theta_i=1$) can cancel an ordinary train absorbing a box from an AND/OR bar ($J_{i'}=1$) on the same probe row.

\emph{Third modification: partner repair and parity levels.}
To prevent cancellation, we ensure that no probe row contains both a middle train and an ordinary train whose lower end meets an AND/OR vertex.
Call the other train in the top-half wire of a middle train its \emph{partner}.
We subdivide edges with extra wires so that:
\begin{enumerate}
  \item[(P1)] Every partner of a middle train is either another middle train or an ordinary train whose lower end meets a wire (hence already known to have $J_i=0$).
  \item[(P2)] In the top half, wires containing a middle train receive even working levels and all other wires receive odd levels; in the bottom half, AND/OR vertices receive level~$1$ and wires receive levels $\geq 2$.
\end{enumerate}

Two local operations achieve (P1) and (P2) (Figure~\ref{fig:pstar-partner-repair}):
an \emph{ear} replaces a top wire pairing adjacent ports $\mathsf{a},\mathsf{b}$ of one AND/OR vertex by $\mathsf{q}$--$\mathsf{a}$ and $\mathsf{p}$--$\mathsf{b}$ with a bottom wire $\mathsf{p}$--$\mathsf{q}$ (and symmetrically for $\mathsf{b},\mathsf{c}$);
a \emph{cut} at the boundary of an AND/OR vertex whose middle train pairs with an outer port of another AND/OR vertex simultaneously slices all $t$ active upper wires crossing that boundary, inserting $\mathsf{p}_t,\dots,\mathsf{p}_1,\mathsf{q}_1,\dots,\mathsf{q}_t$ with nested bottom wires $\mathsf{p}_j$--$\mathsf{q}_j$.

\begin{figure}[htbp]
  \centering
  \input{figures/pstar-partner-repair}
  \caption{Partner repair on the two-page layout (drawn as in Figure~\ref{fig:push-layout}(a); new ports are red).
    Top (ear): (a)~same-OR pair $\mathsf{a}$--$\mathsf{b}$ shares probe row~$1$; (b)~inserting $\mathsf{p},\mathsf{q}$ puts $\mathsf{b}$--$\mathsf{p}$ on even level~$2$, with $\mathsf{p}$ ending at a bottom wire.
    Bottom (cut): (c)~middle train $\mathsf{b}$ pairs with outer port $\mathsf{d}$ of the AND; (d)~cutting all active upper arcs across the dashed line inserts $\mathsf{p}_2,\mathsf{p}_1,\mathsf{q}_1,\mathsf{q}_2$ with nested bottom wires, so $\mathsf{b}$'s new partner $\mathsf{p}_1$ ends at a wire.}
  \label{fig:pstar-partner-repair}
\end{figure}

\begin{lemma}[partner repair]
\label{lem:partner-repair}
Starting from a valid two-page layout with $n_{\mathrm{init}}$ trains, $n_3$ AND/OR vertices, and top and bottom nesting depths $m_T,m_B$, partner repair produces an equivalent wire-subdivided layout satisfying \textup{(P1)} and \textup{(P2)} with
\[
  m \;\leq\; \max(2m_T+2,\; m_T+m_B+2),\qquad n \;\leq\; n_{\mathrm{init}} + 2n_3(m_T+2).
\]
\end{lemma}

Ears raise top depth by at most $1$ without increasing bottom depth; each cut slices at most $m_T+1$ nested upper arcs without increasing top depth and adds one disjoint nested wire chain in the bottom half; placing every AND/OR vertex on level~$1$ and giving each wire the smallest level allowed by (P2) (even for a top wire with a middle train, odd for other top wires, at least $2$ for bottom wires) that exceeds the levels of everything nested inside it preserves strict nesting; by induction, a wire of nesting depth $d$ gets level at most $2d$ in the top half and at most $d+1$ in the bottom half, which gives both bounds (Appendix~\ref{app:pstar-tracks}).

Now return to~\eqref{eq:probe-balance} on the repaired board.
On an \emph{even} top level $j$, every ordinary train $i\in I_j^{\mathrm{ord}}$ is a partner of a middle train, so by~(P1) its lower end meets a wire and $J_i=0$; hence $\sum_{i\in I_j^{\mathrm{mid}}}(z_i-\theta_i)=0$, forcing $z_i=\theta_i$, $\delta_i=0$, and $h_i=2-\theta_i$.
On an \emph{odd} top level $j$, $I_j^{\mathrm{mid}}=\emptyset$, so $\sum_{i\in I_j^{\mathrm{ord}}} J_i=0$, forcing $J_i=0$ for every ordinary train.
Because every transfer was one-way and initial and final counts match, \emph{no track ever exchanges a box with another track throughout~$\pi$}.
Every AND/OR working row keeps its $\kappa+11$ holes, every ordinary train ends with gap sizes $2$ and $3$ matching $\theta_i$, and every middle train ends with $g_i=2+\theta_i$ and $h_i=2-\theta_i$.

\subparagraph*{Step 5: Decoding the final bits and non-merging.}
Fix an AND or OR vertex.
By Step~4, its working row holds its three runs of boxes (left bar, two-box short bar, right bar) in order, though we have not yet ruled out two runs touching.
Allowing touching runs temporarily, write its final state in $E$ by $l,r\geq 0$ and short-bar position $p$ ($l-\kappa\leq p\leq 11-r$), with $I_G=[l-\kappa+1,p]$ and $I_J=[p+3,13-r]$.

The column reads of $\mathcal{P}_\tau$ certify cell by cell every hole of $B_\tau$ on the working row at local offsets $-2,0,2,4,6,8,10,12$: offsets $-2,6,8,12$ come from Stage~1's public-column pre-reads, $2$ and $10$ from Stage~5's bottom reads on sampling columns $X_{\mathrm{samp}}$ (fenced by marker $M+4$), $4$ from Stage~3's four bottom reads on the private column, and $0$ from Stage~4's extra top read on the middle train after its $4$ upper/lower holes are accounted for.
Likewise, bar-corridor pre-reads force $l\geq 2$ or $r\geq 2$ whenever $B_\tau$ has $2$ holes at an outer end (Appendix~\ref{app:pstar-decode}).

These certified holes force the four internal bits $(\gamma_H,\gamma_L,\gamma_M,\gamma_R)$ to match their target values $(\gamma_H^*,\gamma_L^*,\gamma_M^*,\gamma_R^*)$ in $B_\tau$:
$\gamma_M=[h_i\geq 2]$ is already exact from Step~4;
cell $12$ can lie only in $I_J$ and $x_L=2-\kappa$ ($-2$ for OR, $0$ for AND) can lie only in $I_G$, giving $\gamma_R=[r\leq 1]$ and $\gamma_L=[l\leq 1]$;
and since the short bar occupies $[p+1,p+2]$, each certified working-row hole at $x$ rules out $p\in\{x-2,x-1\}$.
Figure~\ref{fig:pstar-p-exclusion} shows that the certified holes rule out every $p\leq 5$ when $\gamma_H^*=1$ and every $p\geq 6$ when $\gamma_H^*=0$, giving $\gamma_H=[p\geq 6]=\gamma_H^*$ even though non-canonical shifts such as $p=7$ can survive (full interval check in Appendix~\ref{app:pstar-decode}).

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,3.00) rectangle (134.00,23.00);
\node[figure label,anchor=south] at (24.80,19.0) {\scriptsize $-4$};
\node[figure label,anchor=south] at (30.40,19.0) {\scriptsize $-3$};
\node[figure label,anchor=south] at (36.00,19.0) {\scriptsize $-2$};
\node[figure label,anchor=south] at (41.60,19.0) {\scriptsize $-1$};
\node[figure label,anchor=south] at (47.20,19.0) {\scriptsize $0$};
\node[figure label,anchor=south] at (52.80,19.0) {\scriptsize $1$};
\node[figure label,anchor=south] at (58.40,19.0) {\scriptsize $2$};
\node[figure label,anchor=south] at (64.00,19.0) {\scriptsize $3$};
\node[figure label,anchor=south] at (69.60,19.0) {\scriptsize $4$};
\node[figure label,anchor=south] at (75.20,19.0) {\scriptsize $5$};
\node[figure label,anchor=south] at (80.80,19.0) {\scriptsize $6$};
\node[figure label,anchor=south] at (86.40,19.0) {\scriptsize $7$};
\node[figure label,anchor=south] at (92.00,19.0) {\scriptsize $8$};
\node[figure label,anchor=south] at (97.60,19.0) {\scriptsize $9$};
\node[figure label,anchor=south] at (103.20,19.0) {\scriptsize $10$};
\node[figure label,anchor=south] at (108.80,19.0) {\scriptsize $11$};
\node[figure label,anchor=east] at (20.00,20.6) {\scriptsize $p=$};
\node[figure label,anchor=east] at (20.00,14.50) {target $\gamma_H^*=1$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (22.00,12.10) rectangle (27.60,16.90);
\node[figure label] at (24.80,14.50) {\scriptsize $-2$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (27.60,12.10) rectangle (33.20,16.90);
\node[figure label] at (30.40,14.50) {\scriptsize $-2$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (33.20,12.10) rectangle (38.80,16.90);
\node[figure label] at (36.00,14.50) {\scriptsize $0$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (38.80,12.10) rectangle (44.40,16.90);
\node[figure label] at (41.60,14.50) {\scriptsize $0$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (44.40,12.10) rectangle (50.00,16.90);
\node[figure label] at (47.20,14.50) {\scriptsize $2$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (50.00,12.10) rectangle (55.60,16.90);
\node[figure label] at (52.80,14.50) {\scriptsize $2$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (55.60,12.10) rectangle (61.20,16.90);
\node[figure label] at (58.40,14.50) {\scriptsize $4$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (61.20,12.10) rectangle (66.80,16.90);
\node[figure label] at (64.00,14.50) {\scriptsize $4$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (66.80,12.10) rectangle (72.40,16.90);
\node[figure label] at (69.60,14.50) {\scriptsize $6$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (72.40,12.10) rectangle (78.00,16.90);
\node[figure label] at (75.20,14.50) {\scriptsize $6$};
\path[fill=reachfill,draw=black,line width=0.95pt] (78.00,12.10) rectangle (83.60,16.90);
\node[figure label] at (80.80,14.50) {\scriptsize $\checkmark$};
\path[fill=reachfill,draw=black,line width=0.35pt] (83.60,12.10) rectangle (89.20,16.90);
\node[figure label] at (86.40,14.50) {\scriptsize $\checkmark$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (89.20,12.10) rectangle (94.80,16.90);
\node[figure label] at (92.00,14.50) {\scriptsize $10$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (94.80,12.10) rectangle (100.40,16.90);
\node[figure label] at (97.60,14.50) {\scriptsize $10$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (100.40,12.10) rectangle (106.00,16.90);
\node[figure label] at (103.20,14.50) {\scriptsize $12$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (106.00,12.10) rectangle (111.60,16.90);
\node[figure label] at (108.80,14.50) {\scriptsize $12$};
\node[figure label,anchor=west] at (113.60,14.50) {\scriptsize $p\ge 6$};
\node[figure label,anchor=east] at (20.00,7.00) {target $\gamma_H^*=0$};
\path[fill=reachfill,draw=black,line width=0.35pt] (22.00,4.60) rectangle (27.60,9.40);
\node[figure label] at (24.80,7.00) {\scriptsize $\checkmark$};
\path[fill=reachfill,draw=black,line width=0.35pt] (27.60,4.60) rectangle (33.20,9.40);
\node[figure label] at (30.40,7.00) {\scriptsize $\checkmark$};
\path[fill=reachfill,draw=black,line width=0.35pt] (33.20,4.60) rectangle (38.80,9.40);
\node[figure label] at (36.00,7.00) {\scriptsize $\checkmark$};
\path[fill=reachfill,draw=black,line width=0.35pt] (38.80,4.60) rectangle (44.40,9.40);
\node[figure label] at (41.60,7.00) {\scriptsize $\checkmark$};
\path[fill=reachfill,draw=black,line width=0.35pt] (44.40,4.60) rectangle (50.00,9.40);
\node[figure label] at (47.20,7.00) {\scriptsize $\checkmark$};
\path[fill=reachfill,draw=black,line width=0.95pt] (50.00,4.60) rectangle (55.60,9.40);
\node[figure label] at (52.80,7.00) {\scriptsize $\checkmark$};
\path[fill=reachfill,draw=black,line width=0.35pt] (55.60,4.60) rectangle (61.20,9.40);
\node[figure label] at (58.40,7.00) {\scriptsize $\checkmark$};
\path[fill=reachfill,draw=black,line width=0.35pt] (61.20,4.60) rectangle (66.80,9.40);
\node[figure label] at (64.00,7.00) {\scriptsize $\checkmark$};
\path[fill=reachfill,draw=black,line width=0.35pt] (66.80,4.60) rectangle (72.40,9.40);
\node[figure label] at (69.60,7.00) {\scriptsize $\checkmark$};
\path[fill=reachfill,draw=black,line width=0.35pt] (72.40,4.60) rectangle (78.00,9.40);
\node[figure label] at (75.20,7.00) {\scriptsize $\checkmark$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (78.00,4.60) rectangle (83.60,9.40);
\node[figure label] at (80.80,7.00) {\scriptsize $8$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (83.60,4.60) rectangle (89.20,9.40);
\node[figure label] at (86.40,7.00) {\scriptsize $8$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (89.20,4.60) rectangle (94.80,9.40);
\node[figure label] at (92.00,7.00) {\scriptsize $10$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (94.80,4.60) rectangle (100.40,9.40);
\node[figure label] at (97.60,7.00) {\scriptsize $10$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (100.40,4.60) rectangle (106.00,9.40);
\node[figure label] at (103.20,7.00) {\scriptsize $r\!\ge\!2$};
\path[fill=boxfill!70,draw=black,line width=0.35pt] (106.00,4.60) rectangle (111.60,9.40);
\node[figure label] at (108.80,7.00) {\scriptsize $r\!\ge\!2$};
\node[figure label,anchor=west] at (113.60,7.00) {\scriptsize $p\le 5$};
\end{tikzpicture}%
  \caption{Decoding the short-bar bit $\gamma_H=[p\geq 6]$ in Step~5.
    Each gray cell shows why that shift $p$ is excluded: a certified working-row hole (for $\gamma_H^*=1$, the shown exclusions $-2,0$ on $[-4,-1]$ apply when $\gamma_L^*=1$; when $\gamma_L^*=0$, the bound $p\geq l-\kappa$ with $l\geq2$ excludes $p\leq-3$, and all of $[-4,-1]$ in an AND, while in an OR the certified hole $0$ still excludes $p\in\{-2,-1\}$), or $r\geq 2$ from the right bar-corridor pre-read when $\gamma_H^*=\gamma_R^*=0$ (forcing $p\leq 11-r\leq 9$ and excluding $p\in\{10,11\}$).
    Yellow cells ($\checkmark$) mark shifts on the surviving side of the threshold, with the canonical shift ($p=6$ or $p=1$) framed in bold (when $\gamma_H^*=0$, some shifts on $p\leq 5$ may also be excluded depending on~$l$).
    Non-canonical shifts such as $p=7$ can survive, yet $\gamma_H=[p\geq 6]$ is still exact.}
  \label{fig:pstar-p-exclusion}
\end{figure}

Furthermore, in every valid target state both $I_G$ and $I_J$ contain at least one certified working-row hole (e.g., $2\in I_G$ and $12\in I_J$ when $\gamma_H^*=1$, and $8\in I_J$ together with $x_L$ or $0$ in $I_G$ when $\gamma_H^*=0$; Appendix~\ref{app:pstar-decode}), so both gaps are nonempty in~$E$.
Because two runs on a closed track can never separate once they meet, the three runs on every AND/OR working row never merged during $\pi$, and neither did the runs on any train or wire bar.
Bar-corridor pre-reads likewise decode every wire bar to its direction in $B_\tau$.

\subparagraph*{Step 6: First violation and decoding back to NCL.}
By Steps~4 and~5, every track is closed and its runs never merge, so at every step of $\pi$ each train points into one endpoint and each push reverses at most one train.
Suppose for contradiction that some vertex violates its constraint along~$\pi$, and consider the first push after which a vertex $u$ is violated.
Since all constraints are monotone, this push reversed some edge $e$ away from~$u$: it moved the train of $e$ one cell towards $u$ from the far end of~$e$, leaving the player \emph{outside}~$u$.

\begin{figure}[htbp]
  \centering
  \input{figures/pstar-traps}
  \caption{The five cut-off shapes in Step~6 (yellow holes connect to the frame, red holes are cut off).
    In the two-box gadget, $I_J$ being nonempty allows $p+r\leq 10$, so the relay trap $\mathcal{T}_{\mathrm{rel}}$ in~(b) (where $I_J\subseteq[9,11]$ is cut off) must be listed alongside the pocket $\mathcal{T}_{\mathrm{pkt}}$ and the three core shapes $\mathcal{T}_{\mathrm{OR}},\mathcal{T}_{\mathrm{mid}},\mathcal{T}_{\mathrm{left}}$.}
  \label{fig:pstar-traps}
\end{figure}

Figure~\ref{fig:pstar-traps} shows the five cut-off shapes in the two-box geometry (each paired with ``the player is outside the red region''): the ordinary pocket $\mathcal{T}_{\mathrm{pkt}}$, the \emph{relay gap} $\mathcal{T}_{\mathrm{rel}}$ ($p\geq 6$ and $r\geq 2$, cutting off $I_J\subseteq[9,11]$---needed here because $I_J\neq\emptyset$ only gives $p+r\leq 10$, whereas in Section~\ref{sec:push-storage}'s one-box gadget it forced $p+r\leq 5$), the OR core $\mathcal{T}_{\mathrm{OR}}$ ($l\geq 2,p\leq 5,v\leq 1$), and the two AND cores $\mathcal{T}_{\mathrm{mid}}$ ($p\leq 5,v\leq 1$) and $\mathcal{T}_{\mathrm{left}}$ ($p\leq 5,l\geq 2$).
In all five shapes, restoring the violated condition requires pushing from inside the cut-off region, while pushes from outside only shrink its gaps; every first violation at a wire, OR, or AND hits one of these five shapes (case analysis in Appendix~\ref{app:pstar-decode}).
Hence the cut-off condition persists to the end of $\pi$, contradicting the valid final bits decoded in Step~5.
Therefore every orientation along $\pi$ satisfies all wire, OR, and AND constraints of~$G$.
Since $\pi$ starts at $\sigma$, reverses at most one train per push, and ends with every ordinary and middle train matching its target orientation $\theta_i$ in $\tau$ (Step~4), the sequence of orientations along $\pi$ yields a valid NCL path from $\sigma$ to $\tau$ in~$G$ (which decodes to a valid path from $\sigma_H$ to $\tau_H$ in $H$ by Appendix~\ref{app:source-ordered}), proving Theorem~\ref{thm:push-certificate}.

\FloatBarrier

\section{\texorpdfstring{PushPush-$k$S and PushPush-$*$}{PushPush-kS and PushPush-*}}
\label{sec:pushpush}

Maximal slides change the geometry of pushing completely.
In Push (Sections~\ref{sec:push-storage} and~\ref{sec:push-star}), a long train of boxes could be nudged by a single cell, encoding one bit in a one-cell offset while distant holes froze the background.
In PushPush, a train advances exactly one cell when the gap ahead is one cell long. A longer gap forces a longer slide, so the player cannot choose the one-cell displacement used in the Push construction.

We therefore reverse the encoding.
Instead of moving trains, \emph{every unit of state is a single box resting against a fixed stopper}, and \emph{one extra moving box---the signal---carries the player's location through a network of doors}.
Whenever the signal enters a door room on the same column as the door's stored box, sliding one box onto the other lets them swap roles: one stays parked as the new stored state, and the other shoots out westward as the new signal.

\subparagraph*{The source problem.}
We reduce from reachability in a network of \emph{directed symmetric self-closing doors}, which Ani et al.~\cite{ani2021doors} (Corollary~2.4) proved PSPACE-complete.
Each door has a state $0$ or $1$ and two directed passages $(s_0,t_0)$ and $(s_1,t_1)$; in state $i$, only passage $i$ may be traversed (from $s_i$ to $t_i$), and traversing it flips the state to $1-i$.
Contracting each connected component of free-walking space between doors into a \emph{location}, an instance specifies a set of locations, a list of $d$ doors $(s_0,t_0,s_1,t_1,\text{bit})$ with initial states, a start location, and a target location, and asks whether a sequence of legal door traversals reaches the target location from the start.
No planar embedding is needed: our wiring routes arbitrary pairs of rows in two dimensions.

\subparagraph*{Organization of the section.}
Both PushPush-$k$S (for all fixed $k\geq 1$ and $k=*$) and PushPush-$*$ build on the same wall-free \emph{work board}:
\begin{enumerate}
  \item Section~\ref{sec:pp-board} designs the work board---doors, location rooms, and arbitrary six-pin wires---under a \emph{backbone invariant} stating that the stopper column and room dividers never move.
  \item Section~\ref{sec:pp-freeze} proves that four end-of-trajectory conditions enforce the backbone invariant throughout the entire play, with no fixed walls.
  \item Section~\ref{sec:pp-storage} settles exact storage (PushPush-$k$S for every $k\geq 1$ and $k=*$). The target supplies the four backbone conditions for free, but the doors end in run-dependent states; we append a door-by-door \emph{cleanup chain} that merges every arrival state into a single target configuration.
  \item Section~\ref{sec:pp-star} settles the player goal (PushPush-$*$). Dropping the cleanup chain, we check the four backbone conditions and arrival at the target room via a seven-round full run-read program compiled by Lemma~\ref{lem:reader-pushpush}, whose quotas do not depend on the final door states.
\end{enumerate}
Coordinate formulas, exhaustive wrong-push case checks, and quota accounting are collected in Appendix~\ref{app:pushpush}.

\subsection{The work board: doors, locations, and arbitrary wiring}
\label{sec:pp-board}

Our work board $R$ is a wall-free $w_0\times h_0$ rectangle divided into two regions (Figure~\ref{fig:pp-overview-board}).
Near the east side, the column with $x$-coordinate $P$ holds the \emph{stopper rack}, a set of ordinary boxes, and the $\mu = w_0 - 2 - P > 0$ interior columns east of it are empty.
Immediately west of column $P$ is the \emph{working column} $c = P - 1$, along which all door rooms and location rooms are stacked vertically.
Consecutive rooms are separated by a \emph{partition}, a single box at $(c,g)$ flanked by rack stoppers at $(P,g-1)$ and $(P,g+1)$ with $(P,g)$ empty; we write $Y_{\mathrm{part}}$ for the set of partition rows and $Y_P$ for the set of rows holding a box in column~$P$.
Some location rooms also place an \emph{end-cap} box at $(c,y)$ two rows inside a partition ($y=g\pm 2$); write $Y_{\mathrm{cap}}$ for the set of these cap rows.
The wide area west of column $c$ holds only sparse \emph{wire pins} (ordinary boxes) routing signals from room outputs back to room inputs.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,0.00) rectangle (134.00,72.90);
\path[reach hole] (11.00,9.50) rectangle (105.10,66.10);
\path[fill=white] (12.40,10.90) rectangle (103.70,64.70);
\path[fill=black!4] (12.40,61.00) rectangle (91.30,64.70);
\path[fill=black!4] (12.40,10.90) rectangle (91.30,14.60);
\draw[guide] (12.40,61.00) -- (91.30,61.00);
\draw[guide] (12.40,14.60) -- (91.30,14.60);
\path[reach hole,opacity=0.65] (15.40,10.90) rectangle (16.80,64.70);
\path[reach hole,opacity=0.65] (33.20,10.90) rectangle (34.60,64.70);
\path[reach hole,opacity=0.65] (58.50,10.90) rectangle (59.90,64.70);
\path[reach hole,opacity=0.65] (91.80,10.90) rectangle (93.20,64.70);
\draw[black!25,line width=0.3pt] (95.30,10.90) -- (95.30,64.70);
\draw[black!25,line width=0.3pt] (96.70,10.90) -- (96.70,64.70);
\draw[black!25,line width=0.3pt] (96.70,10.90) -- (96.70,64.70);
\draw[black!25,line width=0.3pt] (98.10,10.90) -- (98.10,64.70);
\path[ordinary box] (96.86,59.46) rectangle (97.94,60.54);
\path[ordinary box] (96.86,56.66) rectangle (97.94,57.74);
\path[ordinary box] (96.86,54.66) rectangle (97.94,55.74);
\path[ordinary box] (96.86,52.66) rectangle (97.94,53.74);
\path[ordinary box] (96.86,50.66) rectangle (97.94,51.74);
\path[ordinary box] (96.86,48.66) rectangle (97.94,49.74);
\path[ordinary box] (96.86,46.66) rectangle (97.94,47.74);
\path[ordinary box] (96.86,43.26) rectangle (97.94,44.34);
\path[ordinary box] (96.86,41.26) rectangle (97.94,42.34);
\path[ordinary box] (96.86,38.46) rectangle (97.94,39.54);
\path[ordinary box] (96.86,33.66) rectangle (97.94,34.74);
\path[ordinary box] (96.86,27.46) rectangle (97.94,28.54);
\path[ordinary box] (96.86,24.66) rectangle (97.94,25.74);
\path[ordinary box] (96.86,19.86) rectangle (97.94,20.94);
\path[ordinary box] (96.86,17.86) rectangle (97.94,18.94);
\path[ordinary box] (96.86,15.06) rectangle (97.94,16.14);
\path[ordinary box] (95.46,58.06) rectangle (96.54,59.14);
\path[ordinary box] (95.46,39.86) rectangle (96.54,40.94);
\path[ordinary box] (95.46,26.06) rectangle (96.54,27.14);
\path[ordinary box] (95.46,16.46) rectangle (96.54,17.54);
\path[ordinary box] (95.46,37.06) rectangle (96.54,38.14);
\path[ordinary box] (95.46,28.86) rectangle (96.54,29.94);
\path[ordinary box] (95.46,23.26) rectangle (96.54,24.34);
\path[bar box] (95.46,46.66) rectangle (96.54,47.74);
\path[ordinary box] (19.56,45.26) rectangle (20.64,46.34);
\path[ordinary box] (20.96,11.66) rectangle (22.04,12.74);
\path[ordinary box] (71.56,13.06) rectangle (72.64,14.14);
\path[ordinary box] (70.16,62.86) rectangle (71.24,63.94);
\path[ordinary box] (44.86,61.46) rectangle (45.94,62.54);
\path[ordinary box] (46.26,32.26) rectangle (47.34,33.34);
\path[train box] (20.96,45.26) rectangle (22.04,46.34);
\draw[motion,trainfill!80!black] (95.30,45.80) -- (21.50,45.80);
\draw[motion,trainfill!80!black] (21.50,45.80) -- (21.50,13.60);
\draw[motion,trainfill!80!black] (21.50,13.60) -- (70.70,13.60);
\draw[motion,trainfill!80!black] (70.70,13.60) -- (70.70,62.00);
\draw[motion,trainfill!80!black] (70.70,62.00) -- (46.80,62.00);
\draw[motion,trainfill!80!black] (46.80,62.00) -- (46.80,34.20);
\draw[motion,trainfill!80!black] (46.80,34.20) -- (95.15,34.20);
\draw (11.00,9.50) rectangle (105.10,66.10);
\draw[black!35,line width=0.25pt] (12.40,10.90) rectangle (103.70,64.70);
\node[figure label,anchor=south east] at (96.55,67.20) {$c$};
\node[figure label,anchor=south west] at (96.95,67.20) {$P$};
\draw[dimline] (98.10,7.90) -- (103.70,7.90);
\node[figure label,anchor=north] at (100.90,7.20) {$\mu$};
\node[figure label,anchor=south] at (21.50,67.20) {\footnotesize $x_{i,1}$};
\node[figure label,anchor=south] at (46.80,67.20) {\footnotesize $x_{i,2}$};
\node[figure label,anchor=south] at (70.70,67.20) {\footnotesize $x_{i,3}$};
\node[figure label,anchor=west] at (24.20,50.50) {\footnotesize wire $i$};
\node[figure label,anchor=east] at (94.70,22.40) {\footnotesize $z$};
\node[figure label,anchor=north east] at (94.70,33.80) {\footnotesize $z'$};
\node[figure label,anchor=north east] at (94.70,45.40) {\footnotesize $r$};
\draw[line width=0.35pt] (106.30,40.60) -- (107.70,40.60) -- (107.70,58.40) -- (106.30,58.40);
\node[figure label,anchor=west] at (108.40,49.50) {door};
\draw[line width=0.35pt] (106.30,26.80) -- (107.70,26.80) -- (107.70,40.20) -- (106.30,40.20);
\node[figure label,anchor=west] at (108.40,33.50) {location};
\draw[line width=0.35pt] (106.30,17.20) -- (107.70,17.20) -- (107.70,26.40) -- (106.30,26.40);
\node[figure label,anchor=west] at (108.40,21.80) {target};
\draw[line width=0.35pt] (106.30,61.00) -- (107.70,61.00) -- (107.70,64.70) -- (106.30,64.70);
\node[figure label,anchor=west] at (108.40,62.85) {private rows};
\draw[line width=0.35pt] (106.30,10.90) -- (107.70,10.90) -- (107.70,14.60) -- (106.30,14.60);
\node[figure label,anchor=west] at (108.40,12.75) {private rows};
\node[figure label,anchor=east] at (9.50,37.80) {frame};
\draw[->,line width=0.4pt] (9.80,37.80) -- (11.70,37.80);
\path[ordinary box] (16.15,1.25) rectangle (18.05,3.15);
\node[figure label,anchor=west] at (19.00,2.20) {rack, partition, cap, or wire pin};
\path[bar box] (68.15,1.25) rectangle (70.05,3.15);
\node[figure label,anchor=west] at (71.00,2.20) {stored box};
\path[train box] (95.15,1.25) rectangle (97.05,3.15);
\node[figure label,anchor=west] at (98.00,2.20) {active signal};
\end{tikzpicture}%
  \caption{Architecture of the PushPush work board $R$.
    Rooms stack vertically along the working column $c$, backed by the stopper rack in column $P$ and separated by partitions.
    West of $c$, each wire routes one output row to one input row using six ordinary pins placed on private columns and private top/bottom rows, leaving empty vertical lanes (pale yellow) connected to the empty top frame row.
    The wire shown leaves a door from row $r=g+61$ and enters a location room at row $z'$; long stretches of empty rows and columns are drawn shortened.}
  \label{fig:pp-overview-board}
\end{figure}

For this subsection, assume the following \emph{backbone invariant} holds throughout the trajectory:
\begin{quote}
  \emph{No box ever touches the outer frame of $R$; every cell of column $P$ keeps its initial occupancy (boxes on $Y_P$, holes elsewhere); every partition $(c,g)$ ($g\in Y_{\mathrm{part}}$) and cap $(c,y)$ ($y\in Y_{\mathrm{cap}}$) stays occupied; and the forbidden cells $(c,g\pm 1)$ adjacent to every partition stay empty.}
\end{quote}
Section~\ref{sec:pp-freeze} will guarantee this invariant from four conditions on the final configuration alone.

\subparagraph*{Doors: why six slots and role-swapping work.}
Each door occupies a room of height $90$ along column $c$, between north partition $g$ and south partition $g+90$, with no end-caps and a single stored box initially at slot $\alpha$ ($g+30$, state $0$) or slot $\beta$ ($g+60$, state $1$).
Why can a door not use only these two slots?
When the signal slides east into an input slot $e$ (stopped by a rack box at $(P,e)$), it shares column $c$ with the stored box at some slot $m\neq e$.
Under the backbone invariant, neither box can slide east (blocked by column $P$) or west (the player cannot stand on the frozen rack boxes in column $P$ or push them west), and sliding either box into a partition hits a forbidden cell $(c,g\pm 1)$.
Thus the only legal next push slides one of the two boxes vertically onto the other:
\begin{itemize}
  \item sliding the old stored box from $m$ onto $e$ leaves the box at $e$ parked as the new stored box, while the slid box stops adjacent to $e$ (at row $e\pm 1$, on the side toward $m$) and can now slide west as the new signal;
  \item sliding the incoming signal from $e$ onto $m$ keeps the box at $m$ stored, while the slid box stops adjacent to $m$ and leaves west.
\end{itemize}
Because boxes are unlabelled, the first option lets the incoming signal and the stored box \emph{swap roles}, shifting the stored box from $m$ to $e$.
With only the slots $\alpha$ and $\beta$, the second option breaks the door: a signal entering $\beta$ for passage $0$ may be slid onto the stored box at $\alpha$, which leaves the state unchanged and emits a box on row $\alpha+1$.
Passage $1$ emits on the same row (its signal enters $\alpha$, and the stored box slides from $\beta$ onto it), so this wrong choice would lead from $s_0$ to $t_1$.
To traverse passage $0$ from state $0$, we therefore first \emph{test} that the stored box is at $\alpha$ (not $\beta$), which shifts the stored box into a check slot; we then need a staging hop to move the stored box from that check slot to $\beta$ without colliding with passage $1$.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0,-1.75) rectangle (134,54.50);
\path[ordinary box] (31.00,48.35) rectangle (32.45,49.80);
\path[ordinary box] (29.15,46.50) rectangle (30.60,47.95);
\path[ordinary box] (31.00,44.65) rectangle (32.45,46.10);
\path[ordinary box] (31.00,40.95) rectangle (32.45,42.40);
\path[bar box] (29.15,33.55) rectangle (30.60,35.00);
\path[ordinary box] (31.00,33.55) rectangle (32.45,35.00);
\path[train box] (29.15,28.00) rectangle (30.60,29.45);
\path[ordinary box] (31.00,28.00) rectangle (32.45,29.45);
\path[ordinary box] (31.00,24.30) rectangle (32.45,25.75);
\path[ordinary box] (31.00,18.75) rectangle (32.45,20.20);
\path[ordinary box] (31.00,11.35) rectangle (32.45,12.80);
\path[ordinary box] (31.00,7.65) rectangle (32.45,9.10);
\path[ordinary box] (29.15,5.80) rectangle (30.60,7.25);
\path[ordinary box] (31.00,3.95) rectangle (32.45,5.40);
\draw (16.00,3.75) rectangle (32.65,50.00);
\draw[motion] (16.32,28.72) -- (28.65,28.72);
\node[figure label,anchor=north] at (24.33,2.55) {(a) state $0$};
\node[figure label,anchor=east] at (15.00,34.27) {$\alpha$};
\node[figure label,anchor=east] at (15.00,19.47) {$\beta$};
\node[figure label,anchor=east] at (15.00,47.23) {partition};
\node[figure label,anchor=east] at (15.00,6.52) {partition};
\node[figure label,anchor=south east] at (30.70,50.60) {$c$};
\node[figure label,anchor=south west] at (31.10,50.60) {$P$};
\path[ordinary box] (62.78,48.35) rectangle (64.23,49.80);
\path[ordinary box] (60.93,46.50) rectangle (62.38,47.95);
\path[ordinary box] (62.78,44.65) rectangle (64.23,46.10);
\path[ordinary box] (62.78,40.95) rectangle (64.23,42.40);
\path[ordinary box] (62.78,33.55) rectangle (64.23,35.00);
\path[train box] (60.93,29.85) rectangle (62.38,31.30);
\path[bar box] (60.93,28.00) rectangle (62.38,29.45);
\path[ordinary box] (62.78,28.00) rectangle (64.23,29.45);
\path[ordinary box] (62.78,24.30) rectangle (64.23,25.75);
\path[ordinary box] (62.78,18.75) rectangle (64.23,20.20);
\path[ordinary box] (62.78,11.35) rectangle (64.23,12.80);
\path[ordinary box] (62.78,7.65) rectangle (64.23,9.10);
\path[ordinary box] (60.93,5.80) rectangle (62.38,7.25);
\path[ordinary box] (62.78,3.95) rectangle (64.23,5.40);
\draw (47.78,3.75) rectangle (64.43,50.00);
\draw[guide] (60.93,33.55) rectangle (62.38,35.00);
\draw[motion] (61.66,33.72) -- (61.66,31.41);
\draw[motion] (60.43,30.57) -- (48.11,30.57);
\node[figure label,anchor=north] at (56.11,2.55) {(b) first slide};
\node[figure label,anchor=south east] at (62.48,50.60) {$c$};
\node[figure label,anchor=south west] at (62.88,50.60) {$P$};
\path[ordinary box] (94.57,48.35) rectangle (96.02,49.80);
\path[ordinary box] (92.72,46.50) rectangle (94.17,47.95);
\path[ordinary box] (94.57,44.65) rectangle (96.02,46.10);
\path[ordinary box] (94.57,40.95) rectangle (96.02,42.40);
\path[ordinary box] (94.57,33.55) rectangle (96.02,35.00);
\path[ordinary box] (94.57,28.00) rectangle (96.02,29.45);
\path[ordinary box] (94.57,24.30) rectangle (96.02,25.75);
\path[ordinary box] (94.57,18.75) rectangle (96.02,20.20);
\path[train box] (92.72,13.20) rectangle (94.17,14.65);
\path[bar box] (92.72,11.35) rectangle (94.17,12.80);
\path[ordinary box] (94.57,11.35) rectangle (96.02,12.80);
\path[ordinary box] (94.57,7.65) rectangle (96.02,9.10);
\path[ordinary box] (92.72,5.80) rectangle (94.17,7.25);
\path[ordinary box] (94.57,3.95) rectangle (96.02,5.40);
\draw (79.57,3.75) rectangle (96.22,50.00);
\draw[guide] (92.72,28.00) rectangle (94.17,29.45);
\draw[motion] (93.44,28.17) -- (93.44,14.76);
\draw[motion] (92.22,13.92) -- (79.89,13.92);
\node[figure label,anchor=north] at (87.89,2.55) {(c) second slide};
\node[figure label,anchor=south east] at (94.27,50.60) {$c$};
\node[figure label,anchor=south west] at (94.67,50.60) {$P$};
\path[ordinary box] (126.35,48.35) rectangle (127.80,49.80);
\path[ordinary box] (124.50,46.50) rectangle (125.95,47.95);
\path[ordinary box] (126.35,44.65) rectangle (127.80,46.10);
\path[ordinary box] (126.35,40.95) rectangle (127.80,42.40);
\path[ordinary box] (126.35,33.55) rectangle (127.80,35.00);
\path[ordinary box] (126.35,28.00) rectangle (127.80,29.45);
\path[ordinary box] (126.35,24.30) rectangle (127.80,25.75);
\path[bar box] (124.50,18.75) rectangle (125.95,20.20);
\path[ordinary box] (126.35,18.75) rectangle (127.80,20.20);
\path[train box] (124.50,16.90) rectangle (125.95,18.35);
\path[ordinary box] (126.35,11.35) rectangle (127.80,12.80);
\path[ordinary box] (126.35,7.65) rectangle (127.80,9.10);
\path[ordinary box] (124.50,5.80) rectangle (125.95,7.25);
\path[ordinary box] (126.35,3.95) rectangle (127.80,5.40);
\draw (111.35,3.75) rectangle (128.00,50.00);
\draw[guide] (124.50,11.35) rectangle (125.95,12.80);
\draw[motion] (125.22,12.63) -- (125.22,16.79);
\draw[motion] (124.00,17.62) -- (111.67,17.62);
\node[figure label,anchor=north] at (119.67,2.55) {(d) state $1$};
\node[figure label,anchor=south east] at (126.05,50.60) {$c$};
\node[figure label,anchor=south west] at (126.45,50.60) {$P$};
\end{tikzpicture}%
  \caption{Traversing passage $0$ from state $0$ on the actual work board (a copy of Figure~\ref{fig:door-room}; long stretches of empty rows are drawn as one row).
    Stored box orange, signal blue, old cell of the slid box dashed.
    (a)~Signal arrives at check~$\alpha$ (row $40$).
    (b)--(d)~Three slides shuttle the stored box $30\to 40\to 80\to 60$ ($\beta$) while emitting the signal on rows $39,79,61$.}
  \label{fig:pp-door-room}
\end{figure}

Six slots in each door room---each with a rack stopper in column $P$, spaced by at least $10$ rows so their $\pm 1$ neighbours never overlap---implement this three-step ``test, stage, commit'' shuttle symmetrically for both passages (Figures~\ref{fig:pp-door-room} and~\ref{fig:pp-door-shuttle}, coordinates relative to $g$):
\begin{center}
  \small
  \begin{tabular}{@{}lcll@{}}
    \toprule
    Slot & Offset & Valid output row & Destination of wire \\
    \midrule
    Low staging & $10$ & $11$ ($+1$) & Stable $\alpha$ ($30$) \\
    Stable $\alpha$ (state $0$) & $30$ & $29$ ($-1$) & Passage-$1$ destination $t_1$ \\
    Check $\alpha$ (entry $s_0$) & $40$ & $39$ ($-1$) & High staging ($80$) \\
    Check $\beta$ (entry $s_1$) & $50$ & $51$ ($+1$) & Low staging ($10$) \\
    Stable $\beta$ (state $1$) & $60$ & $61$ ($+1$) & Passage-$0$ destination $t_0$ \\
    High staging & $80$ & $79$ ($-1$) & Stable $\beta$ ($60$) \\
    \bottomrule
  \end{tabular}
\end{center}
Every slot has only \emph{one} valid output side; its opposite neighbouring row is a \emph{dead row} with no outgoing wire.
Let us trace passage $0$ when the signal enters check $\alpha$ ($40$):
\begin{itemize}
  \item If the door is in state $0$ (box at $30$), sliding $30$ south onto $40$ emits the signal on row $39$ (wired to high staging $80$) and stores a box at $40$.
    At $80$, sliding $40$ south onto $80$ emits on row $79$ (wired to $\beta=60$) and stores at $80$.
    At $60$, sliding $80$ north onto $60$ emits on row $61$ (wired to $t_0$) and leaves the stored box at $\beta=60$, flipping the state.
    At steps $1$ and $2$, sliding the incoming box onto the old stored box lands on dead rows $31$ and $41$; at step $3$, sliding $60$ south onto $80$ lands on row $79$, which simply routes back to $60$ and retries the final step.
  \item If instead the door is in the wrong state $1$ (box at $60$), sliding $60$ north onto $40$ lands on row $41$ and sliding $40$ south onto $60$ lands on row $59$---both dead rows.
\end{itemize}
Passage $1$ (entering check $\beta$ at $50$ from state $1$) is the exact vertical mirror image, shuttling $60\to 50\to 10\to 30$ via rows $51,11,29$ (Figure~\ref{fig:pp-door-shuttle}; full transition check in Appendix~\ref{app:pp-traps}).
Note that while no signal is in a door room, its single stored box is completely immobile under the backbone invariant.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,0.20) rectangle (134.00,65.00);
\node[figure label,anchor=south] at (22.0,60.5) {\textbf{Passage 0} ($\alpha \to \beta$)};
\node[figure label,anchor=south] at (112.0,60.5) {\textbf{Passage 1} ($\beta \to \alpha$)};
\node[figure label,anchor=south] at (67.00,60.5) {\textbf{Column $c$ slots}};
\draw[black!35,line width=0.45pt] (67.00,7.70) -- (67.00,56.00);
\path[draw=black,fill=boxfill,line width=0.4pt] (51.50,53.80) rectangle (82.50,58.20);
\node[figure label] at (67.00,56.00) {\footnotesize 0: north partition};
\path[draw=black,fill=white,line width=0.4pt] (51.50,46.90) rectangle (82.50,51.30);
\node[figure label] at (67.00,49.10) {\footnotesize 10: low staging};
\path[draw=black,fill=barfill!65!white,line width=0.4pt] (51.50,40.00) rectangle (82.50,44.40);
\node[figure label] at (67.00,42.20) {\footnotesize 30: stable $\alpha$ (state $0$)};
\path[draw=black,fill=white,line width=0.4pt] (51.50,33.10) rectangle (82.50,37.50);
\node[figure label] at (67.00,35.30) {\footnotesize 40: check $\alpha$};
\path[draw=black,fill=white,line width=0.4pt] (51.50,26.20) rectangle (82.50,30.60);
\node[figure label] at (67.00,28.40) {\footnotesize 50: check $\beta$};
\path[draw=black,fill=barfill!65!white,line width=0.4pt] (51.50,19.30) rectangle (82.50,23.70);
\node[figure label] at (67.00,21.50) {\footnotesize 60: stable $\beta$ (state $1$)};
\path[draw=black,fill=white,line width=0.4pt] (51.50,12.40) rectangle (82.50,16.80);
\node[figure label] at (67.00,14.60) {\footnotesize 80: high staging};
\path[draw=black,fill=boxfill,line width=0.4pt] (51.50,5.50) rectangle (82.50,9.90);
\node[figure label] at (67.00,7.70) {\footnotesize 90: south partition};
\draw[motion,black] (11.5,34.70) -- (51.00,34.70);
\node[figure label,anchor=east] at (10.8,34.70) {from $s_0$};
\draw[motion,black] (51.00,36.50) .. controls (27.0,37.80) and (25.0,16.60) .. (51.00,13.80);
\node[figure label,fill=white,inner sep=1.2pt] at (31.5,27.90) {\footnotesize 1: out $39 \to 80$};
\draw[motion,black] (51.00,15.60) .. controls (43.5,16.80) and (43.5,21.10) .. (51.00,22.30);
\node[figure label,fill=white,inner sep=1pt,anchor=east] at (43.5,12.50) {\footnotesize 2: $79 \to 60$};
\draw[motion,black] (51.00,20.50) -- (11.5,20.50);
\node[figure label,anchor=east] at (10.8,20.50) {to $t_0$};
\node[figure label,anchor=north] at (19.0,19.70) {\footnotesize 3: out $61$ (store $\beta$)};
\draw[motion,shortfill!60!black] (122.5,29.00) -- (83.00,29.00);
\node[figure label,anchor=west] at (123.2,29.00) {from $s_1$};
\draw[motion,shortfill!60!black] (83.00,27.20) .. controls (107.0,25.90) and (109.0,47.10) .. (83.00,49.90);
\node[figure label,fill=white,inner sep=1.2pt] at (102.5,35.80) {\footnotesize 1: out $51 \to 10$};
\draw[motion,shortfill!60!black] (83.00,48.10) .. controls (90.5,46.90) and (90.5,42.60) .. (83.00,41.40);
\node[figure label,fill=white,inner sep=1pt,anchor=west] at (90.5,51.20) {\footnotesize 2: $11 \to 30$};
\draw[motion,shortfill!60!black] (83.00,43.20) -- (122.5,43.20);
\node[figure label,anchor=west] at (123.2,43.20) {to $t_1$};
\node[figure label,anchor=south] at (115.0,44.00) {\footnotesize 3: out $29$ (store $\alpha$)};
\node[figure label,anchor=north] at (67.00,4.10) {\footnotesize Wrong state (e.g.\ state $1$ at check $\alpha$): slides land on $41$ or $59$ (both dead rows).};
\end{tikzpicture}%
  \caption{The three-step ``test, stage, commit'' shuttle of a six-slot door room.
    Passage $0$ (left, black) verifies state $0$, stages at $80$, and exits to $t_0$ leaving state $1$; passage $1$ (right, green) is the exact mirror image.
    Entering in the wrong state forces both possible slides onto dead rows.}
  \label{fig:pp-door-shuttle}
\end{figure}

\subparagraph*{Locations, branching, and the target room.}
A location room holds no stored box; it merges any number $\ell$ of incoming wires on private, well-spaced input rows, each backed by a rack stopper in $P$ (Figure~\ref{fig:pp-junction}; exact coordinates in Appendix~\ref{app:pp-coords}).
When a signal arrives at an input row, its only legal moves are vertical slides along column $c$.
Placing a fixed end-cap two rows inside the north partition catches a northward slide one row further in, from which the signal can leave west; a south end-cap symmetrically offers a second exit.
Omitting a cap turns that direction into a forbidden collision with $(c,g\pm 1)$:
\begin{itemize}
  \item $0$ caps build a \emph{sink} room for a dead-end location (Figure~\ref{fig:pp-junction}(b));
  \item $1$ or $2$ caps build a relay or a $2$-way nondeterministic branch (Figure~\ref{fig:pp-junction}(a));
  \item a location with more than two outgoing door passages expands into a binary tree of $1$-input, $2$-output junction rooms (Figure~\ref{fig:pp-junction}(d));
  \item the start location receives one extra input row holding the initial signal box;
  \item the target location (which without loss of generality has no outgoing passages) has only a north cap, and its adjacent exit row $z$ has no outgoing wire---it is the \emph{target parking row} (Figure~\ref{fig:pp-junction}(c)).
\end{itemize}
The total number of rooms, input rows, and wires is $O(N)$, where $N$ is the encoding length of the source door network (Appendix~\ref{app:pp-coords}).

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,11.21) rectangle (134.00,51.00);
\path[ordinary box] (20.10,43.85) rectangle (22.05,45.80);
\path[cut hole] (19.90,41.30) rectangle (22.25,43.65);
\path[ordinary box] (22.45,41.50) rectangle (24.40,43.45);
\path[ordinary box] (20.10,39.15) rectangle (22.05,41.10);
\path[train box] (20.10,32.69) rectangle (22.05,34.64);
\path[ordinary box] (22.45,32.69) rectangle (24.40,34.64);
\path[ordinary box] (22.45,28.57) rectangle (24.40,30.52);
\path[ordinary box] (20.10,22.11) rectangle (22.05,24.06);
\path[cut hole] (19.90,19.56) rectangle (22.25,21.91);
\path[ordinary box] (22.45,19.76) rectangle (24.40,21.71);
\path[ordinary box] (20.10,17.41) rectangle (22.05,19.36);
\draw (10.50,17.21) rectangle (24.60,46.00);
\draw[motion] (11.08,33.66) -- (19.65,33.66);
\draw[motion] (21.08,34.72) -- (21.08,36.95);
\draw[motion] (19.65,37.77) -- (11.08,37.77);
\draw[motion] (21.08,32.60) -- (21.08,26.26);
\draw[motion] (19.65,25.44) -- (11.08,25.44);
\node[figure label,anchor=south] at (21.08,46.60) {$c$};
\node[figure label,anchor=south] at (23.43,46.60) {$P$};
\node[figure label,anchor=east] at (9.70,40.67) {\footnotesize cap};
\node[figure label,anchor=east] at (9.70,37.23) {\footnotesize out 1};
\node[figure label,anchor=east] at (9.70,33.66) {\footnotesize in 1};
\node[figure label,anchor=east] at (9.70,29.55) {\footnotesize in 2};
\node[figure label,anchor=east] at (9.70,25.99) {\footnotesize out 2};
\node[figure label,anchor=east] at (9.70,22.54) {\footnotesize cap};
\node[figure label,anchor=north] at (17.55,15.61) {(a) 2-way location};
\path[ordinary box] (49.10,43.85) rectangle (51.05,45.80);
\path[cut hole] (48.90,41.30) rectangle (51.25,43.65);
\path[ordinary box] (51.45,41.50) rectangle (53.40,43.45);
\path[train box] (49.10,37.39) rectangle (51.05,39.34);
\path[ordinary box] (51.45,37.39) rectangle (53.40,39.34);
\path[cut hole] (48.90,33.07) rectangle (51.25,35.42);
\path[ordinary box] (51.45,33.27) rectangle (53.40,35.22);
\path[ordinary box] (49.10,30.92) rectangle (51.05,32.87);
\draw (39.50,30.72) rectangle (53.60,46.00);
\draw[motion] (40.07,38.36) -- (48.65,38.36);
\draw[motion,sepred] (50.08,39.42) -- (50.08,41.89);
\draw[motion,sepred] (50.08,37.30) -- (50.08,34.84);
\node[figure label,anchor=south] at (50.08,46.60) {$c$};
\node[figure label,anchor=south] at (52.42,46.60) {$P$};
\node[figure label,anchor=east] at (38.70,42.48) {\footnotesize forb.};
\node[figure label,anchor=east] at (38.70,38.36) {\footnotesize in};
\node[figure label,anchor=east] at (38.70,34.25) {\footnotesize forb.};
\node[figure label,anchor=north] at (46.55,29.12) {(b) sink (0 exits)};
\path[ordinary box] (78.10,43.85) rectangle (80.05,45.80);
\path[cut hole] (77.90,41.30) rectangle (80.25,43.65);
\path[ordinary box] (80.45,41.50) rectangle (82.40,43.45);
\path[ordinary box] (78.10,39.15) rectangle (80.05,41.10);
\path[ordinary box] (80.45,32.69) rectangle (82.40,34.64);
\path[cut hole] (77.90,28.37) rectangle (80.25,30.72);
\path[ordinary box] (80.45,28.57) rectangle (82.40,30.52);
\path[ordinary box] (78.10,26.22) rectangle (80.05,28.17);
\draw (68.50,26.02) rectangle (82.60,46.00);
\draw[motion] (69.08,33.66) -- (77.65,33.66);
\draw[motion] (79.08,34.72) -- (79.08,36.95);
\path[train box] (78.10,36.80) rectangle (80.05,38.75);
\draw[guide] (78.10,32.69) rectangle (80.05,34.64);
\draw[motion,sepred] (79.08,32.60) -- (79.08,30.14);
\node[figure label,anchor=south] at (79.08,46.60) {$c$};
\node[figure label,anchor=south] at (81.42,46.60) {$P$};
\node[figure label,anchor=east] at (67.70,40.62) {\footnotesize cap};
\node[figure label,anchor=east] at (67.70,37.27) {\footnotesize $z$};
\node[figure label,anchor=east] at (67.70,33.66) {\footnotesize in};
\node[figure label,anchor=east] at (67.70,29.55) {\footnotesize forb.};
\node[figure label,anchor=north] at (75.55,24.42) {(c) target room};
\path[draw=black,fill=boxfill!45!white,line width=0.4pt] (106.00,38.50) rectangle (118.00,43.50);
\node[figure label] at (112.00,41.00) {\footnotesize loc $v$};
\path[draw=black,fill=boxfill!45!white,line width=0.4pt] (95.50,28.50) rectangle (107.50,33.50);
\node[figure label] at (101.50,31.00) {\footnotesize branch};
\path[draw=black,fill=boxfill!45!white,line width=0.4pt] (116.50,28.50) rectangle (128.50,33.50);
\node[figure label] at (122.50,31.00) {\footnotesize branch};
\draw[motion] (109.00,46.8) -- (109.00,43.80);
\draw[motion] (112.00,46.8) -- (112.00,43.80);
\draw[motion] (115.00,46.8) -- (115.00,43.80);
\node[figure label,anchor=south] at (112.00,47.1) {\footnotesize arrivals at $v$};
\draw[motion] (109.50,38.50) -- (101.50,33.80);
\draw[motion] (114.50,38.50) -- (122.50,33.80);
\draw[motion] (101.50,28.50) -- (96.50,23.0);
\node[figure label,anchor=north] at (96.50,22.2) {\footnotesize $d_1$};
\draw[motion] (101.50,28.50) -- (106.50,23.0);
\node[figure label,anchor=north] at (106.50,22.2) {\footnotesize $d_2$};
\draw[motion] (122.50,28.50) -- (117.50,23.0);
\node[figure label,anchor=north] at (117.50,22.2) {\footnotesize $d_3$};
\draw[motion] (122.50,28.50) -- (127.50,23.0);
\node[figure label,anchor=north] at (127.50,22.2) {\footnotesize $d_4$};
\node[figure label,anchor=north] at (112.00,15.61) {(d) binary choice tree};
\end{tikzpicture}%
  \caption{Location rooms and branching.
    Forbidden partition neighbours $(c,g\pm 1)$ are shaded red.
    (a)~A $2$-way location merges incoming wires and lets the signal choose either cap's exit.
    (b)~With no caps, both vertical slides hit forbidden cells.
    (c)~The target room has only a north cap, parking the signal at row $z$.
    (d)~Arbitrary out-degree is realized by a binary tree of junction rooms.}
  \label{fig:pp-junction}
\end{figure}

\subparagraph*{Arbitrary wiring with movable pins.}
Because merging and branching happen inside rooms, every valid output row $r$ sends at most one wire and every input row $z'$ receives at most one wire.
To connect $(c,r)$ to $(c,z')$ without fixed walls or planarity, we assign wire $i$ three private columns $x_{i,1}<x_{i,2}<x_{i,3}$ west of $c$ and two private rows $y_{i,1}, y_{i,2}$ in dedicated horizontal bands above or below all rooms (Figure~\ref{fig:pp-wire-and-traps}(a); exact coordinates in Appendix~\ref{app:pp-coords}).
We arrange these lines with wide spacing so that all $\pm 1$ column neighbours are disjoint across wires and all private rows are separated from each other, from every room row, and from the frame.

The signal follows a six-turn polyline
\[
  (c,r) \to (x_{i,1},r) \to (x_{i,1},y_{i,1}) \to (x_{i,3},y_{i,1}) \to (x_{i,3},y_{i,2}) \to (x_{i,2},y_{i,2}) \to (x_{i,2},z') \to (c,z'),
\]
stopped at each turn by one ordinary box---the six \emph{wire pins} $p_1,\dots,p_6$---and finally stopped at $(c,z')$ by the frozen rack box $(P,z')$.
Writing $\varepsilon_1,\varepsilon_2,\varepsilon_3\in\{-1,+1\}$ for the signs of the three vertical legs ($+1$ is south), we place $y_{i,1}$ and $y_{i,2}$ in the north or south band so that:
\begin{itemize}
  \item $\varepsilon_1$ points \emph{away} from the room box that $(c,r)$ rested against (so row $r+\varepsilon_1$ is empty, never colliding with a door slot);
  \item $\varepsilon_3$ points toward the \emph{dead} output side of a door slot $z'$ (and south for a junction input), so $p_6$ lies on a dead row, never colliding with any valid output row, slot, partition, or cap.
\end{itemize}
Because every wire has its own columns and its own private rows, the $6n$ pins of $n$ wires have \emph{pairwise distinct $x$-coordinates and pairwise distinct $y$-coordinates}.
Since $p_1$ lies on an output row, $p_6$ on a dead row, and $p_2,\dots,p_5$ in the private bands, no pin lies on a row in $Y_P\cup Y_{\mathrm{part}}\cup Y_{\mathrm{cap}}$ or on the target parking row (Appendix~\ref{app:pp-coords}).
Wires may cross freely: because there is only one active signal, a crossing contains no box and never deflects a slide.

\subparagraph*{Why wrong pushes cannot cheat.}
Unlike the frozen rack boxes in column $P$, the wire pins are ordinary movable boxes.
At any turn along a wire, the signal rests against the previous pin and aligns with the next pin; nothing stops the player from walking around to the \emph{far pin} and reverse-pushing it toward the signal.
Why does this never break soundness?

Because no two wire pins share a row or column and every room without the signal is immobile, at a turn only two boxes can move without sliding a box into the frame or moving the backbone: the signal or its next pin.
If the player reverse-pushes that pin onto the signal, the two boxes collide on an otherwise empty row or column, forming a single adjacent pair with no third stopper left along their line (Figure~\ref{fig:pp-wire-and-traps}(b1)).
Even at unbounded strength, pushing an adjacent pair together with no third stopper hits the boundary (violating the backbone invariant), and no player can stand between two adjacent boxes to separate them.
Only two pins ($p_4$ when $\varepsilon_2=\varepsilon_1$, and $p_6$ when $\varepsilon_3=\varepsilon_2$) can align with one earlier pin ($p_2$ or $p_4$) after a reverse-push; even then, at most one further horizontal slide is possible, stranding that pair in an empty column ($x_{i,1}+1$, $x_{i,3}-1$, or $x_{i,2}+1$) while the signal stays pinned with no third stopper (Figure~\ref{fig:pp-wire-and-traps}(b2)).
A box that a door emits onto a dead row $z'+\varepsilon_3$ fares the same way: the only other box on that row is the final pin $p_6$ of the wire feeding slot $z'$ (if there is such a wire), and one more slide (the box onto $p_6$, or $p_6$ reverse-pushed east to $(c-1,z'+\varepsilon_3)$) leaves an adjacent pair with no third stopper on that row.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,0.00) rectangle (134.00,62.50);
\path[reach hole,opacity=0.65] (4.0,56.10) rectangle (65.0,58.90);
\path[reach hole,opacity=0.55] (14.50,8.5) rectangle (16.50,56.10);
\path[reach hole,opacity=0.55] (28.50,8.5) rectangle (30.50,56.10);
\path[reach hole,opacity=0.55] (44.80,8.5) rectangle (46.80,56.10);
\path[reach hole,opacity=0.55] (50.80,8.5) rectangle (52.80,56.10);
\node[figure label,anchor=west] at (5.0,57.50) {\footnotesize empty top row $y=0$};
\draw[black!20,line width=0.25pt] (13.20,8.5) -- (13.20,56.00);
\node[figure label,anchor=north] at (13.20,7.8) {\footnotesize $x_1$};
\draw[black!20,line width=0.25pt] (27.20,8.5) -- (27.20,56.00);
\node[figure label,anchor=north] at (27.20,7.8) {\footnotesize $x_2$};
\draw[black!20,line width=0.25pt] (41.20,8.5) -- (41.20,56.00);
\node[figure label,anchor=north] at (41.20,7.8) {\footnotesize $x_3$};
\draw[black!20,line width=0.25pt] (57.20,8.5) -- (57.20,56.00);
\node[figure label,anchor=north] at (56.80,7.8) {\footnotesize $c$};
\draw[black!20,line width=0.25pt] (59.60,8.5) -- (59.60,56.00);
\node[figure label,anchor=north] at (60.00,7.8) {\footnotesize $P$};
\draw[black!18,line width=0.25pt] (6.0,49.20) -- (61.80,49.20);
\node[figure label,anchor=east] at (5.4,49.20) {\footnotesize $y_1$};
\draw[black!18,line width=0.25pt] (6.0,36.20) -- (61.80,36.20);
\node[figure label,anchor=east] at (5.4,36.20) {\footnotesize $r$};
\draw[black!18,line width=0.25pt] (6.0,25.20) -- (61.80,25.20);
\node[figure label,anchor=east] at (5.4,25.20) {\footnotesize $z'$};
\draw[black!18,line width=0.25pt] (6.0,14.20) -- (61.80,14.20);
\node[figure label,anchor=east] at (5.4,14.20) {\footnotesize $y_2$};
\path[ordinary box] (9.80,35.20) rectangle (11.80,37.20);
\node[figure label,anchor=north] at (10.80,34.50) {\footnotesize $p_1$};
\path[ordinary box] (12.20,50.60) rectangle (14.20,52.60);
\node[figure label,anchor=south] at (13.20,53.20) {\footnotesize $p_2$};
\path[ordinary box] (42.60,48.20) rectangle (44.60,50.20);
\node[figure label,anchor=west] at (45.30,49.20) {\footnotesize $p_3$};
\path[ordinary box] (40.20,10.80) rectangle (42.20,12.80);
\node[figure label,anchor=north] at (41.20,10.10) {\footnotesize $p_4$};
\path[ordinary box] (23.80,13.20) rectangle (25.80,15.20);
\node[figure label,anchor=east] at (23.10,14.20) {\footnotesize $p_5$};
\path[ordinary box] (26.20,26.60) rectangle (28.20,28.60);
\node[figure label,anchor=south] at (27.20,29.20) {\footnotesize $p_6$};
\path[bar box] (56.20,32.80) rectangle (58.20,34.80);
\path[ordinary box] (58.60,32.80) rectangle (60.60,34.80);
\path[ordinary box] (58.60,24.20) rectangle (60.60,26.20);
\path[train box] (56.20,35.20) rectangle (58.20,37.20);
\draw[motion,trainfill!80!black] (56.00,36.20) -- (13.20,36.20);
\draw[motion,trainfill!80!black] (13.20,36.20) -- (13.20,49.20);
\draw[motion,trainfill!80!black] (13.20,49.20) -- (41.20,49.20);
\draw[motion,trainfill!80!black] (41.20,49.20) -- (41.20,14.20);
\draw[motion,trainfill!80!black] (41.20,14.20) -- (27.20,14.20);
\draw[motion,trainfill!80!black] (27.20,14.20) -- (27.20,25.20);
\draw[motion,trainfill!80!black] (27.20,25.20) -- (57.20,25.20);
\node[figure label,anchor=north] at (35.0,3.2) {(a) Six-pin wire $(c,r)\to(c,z')$};
\draw[black!25,line width=0.35pt] (69.0,0.5) -- (69.0,61.0);
\path[cut hole] (83.00,39.5) rectangle (86.00,56.5);
\draw[black!20,line width=0.25pt] (75.5,46.00) -- (129.0,46.00);
\draw[black!20,line width=0.25pt] (81.50,39.5) -- (81.50,56.5);
\path[ordinary box] (80.22,47.72) rectangle (82.78,50.28);
\path[train box] (80.22,44.72) rectangle (82.78,47.28);
\path[ordinary box] (83.22,44.72) rectangle (85.78,47.28);
\draw[guide] (118.22,44.72) rectangle (120.78,47.28);
\draw[motion,sepred] (117.50,46.00) -- (86.60,46.00);
\node[figure label,anchor=south] at (102.00,48.30) {\footnotesize reverse-push $p_3$};
\node[figure label,anchor=south east] at (82.80,57.0) {\footnotesize $x_1$};
\node[figure label,anchor=south west] at (83.20,57.0) {\footnotesize $x_1\!+\!1$};
\node[figure label,anchor=east] at (79.0,46.00) {\footnotesize $y_1$};
\node[figure label,anchor=north] at (102.0,38.4) {(b1) 1-step dead end: no third stopper};
\path[cut hole] (85.00,11.5) rectangle (88.00,27.5);
\path[cut hole] (110.00,11.5) rectangle (113.00,27.5);
\draw[black!20,line width=0.25pt] (79.5,20.50) -- (128.0,20.50);
\draw[black!20,line width=0.25pt] (79.5,17.50) -- (128.0,17.50);
\path[ordinary box] (82.22,19.22) rectangle (84.78,21.78);
\path[train box] (113.22,16.22) rectangle (115.78,18.78);
\path[ordinary box] (116.22,16.22) rectangle (118.78,18.78);
\draw[guide] (113.22,19.22) rectangle (115.78,21.78);
\path[ordinary box] (85.22,19.22) rectangle (87.78,21.78);
\draw[motion,sepred] (114.50,27.3) -- (114.50,22.30);
\node[figure label,anchor=west,align=left] at (115.40,24.6) {\footnotesize 1: reverse-\\\footnotesize push $p_4$};
\draw[motion,sepred] (112.70,20.50) -- (88.40,20.50);
\node[figure label,anchor=south] at (99.00,22.60) {\footnotesize 2: slide onto $p_2$};
\node[figure label,anchor=south east] at (84.80,28.0) {\footnotesize $x_1$};
\node[figure label,anchor=south west] at (85.20,28.0) {\footnotesize $x_1\!+\!1$};
\node[figure label,anchor=south east] at (112.80,28.0) {\footnotesize $x_3\!-\!1$};
\node[figure label,anchor=south west] at (113.20,28.0) {\footnotesize $x_3$};
\node[figure label,anchor=east] at (80.5,20.90) {\footnotesize $y_1\!+\!\varepsilon_1$};
\node[figure label,anchor=east] at (80.5,17.10) {\footnotesize $y_1$};
\node[figure label,anchor=north] at (102.0,9.8) {(b2) 2-step dead end ($\varepsilon_2=\varepsilon_1$):};
\node[figure label,anchor=north] at (102.0,5.8) {\footnotesize stranded in $x_1\!+\!1$ or $x_3\!-\!1$};
\end{tikzpicture}%
  \caption{Arbitrary six-pin wiring and wrong-push dead ends.
    (a)~A wire from $(c,r)$ to $(c,z')$ uses six pins on private columns $x_1,x_2,x_3$ and private rows $y_1,y_2$; shaded vertical lanes connect every two-column band to the empty top row $y=0$.
    (b1)~Reverse-pushing $p_3$ onto the signal leaves an adjacent pair in empty column $x_1+1$ with no third stopper.
    (b2)~Even in the two-step case ($\varepsilon_2=\varepsilon_1$), reverse-pushing $p_4$ onto row $y_1+\varepsilon_1$ allows at most one slide with $p_2$, stranding both in empty column $x_1+1$ or $x_3-1$ while the signal remains pinned.}
  \label{fig:pp-wire-and-traps}
\end{figure}

\subparagraph*{Walkability.}
Along the canonical trajectory, every box lies in a pairwise separated two-column band (one for each wire column and one for the columns $c$ and $P$), separated by completely empty columns that all reach the empty top row $y=0$ (Figure~\ref{fig:pp-wire-and-traps}(a)).
Every empty cell lies either in an empty column or horizontally adjacent to one, so the player can walk from any empty cell to any other pushing cell in five straight segments via row $y=0$, and at each turn the previous pin leaves the next pushing cell free (Appendix~\ref{app:pp-coords}).

Summarizing this step-by-step induction (complete six-case wrong-push check in Appendix~\ref{app:pp-traps}):

\begin{lemma}[work-board decoding]
\label{lem:pp-decode}
Let $R$ be the work board, and let $\pi$ be a PushPush-$*$ trajectory on $R$ that satisfies the backbone invariant.
\begin{enumerate}
  \item Before any wrong push or any arrival at the target parking cell $(c,z)$, the trajectory simulates a valid walk in the source door network (up to harmless retries inside doors and traversal of binary choice trees): all wire pins remain in place, each door whose room does not contain the signal holds one box at $\alpha$ or $\beta$ recording its state, and no box occupies $(c,z)$.
  \item After the first wrong push prior to reaching $(c,z)$---emitting onto a dead row, sliding into a capless end, or reverse-pushing any wire pin---no continuation obeying the backbone invariant can ever place a box at $(c,z)$.
\end{enumerate}
In particular, if $\pi$ places a box at $(c,z)$, then the target location is reachable from the start location in the source door network.
\end{lemma}

\subsection{Freezing the backbone without walls}
\label{sec:pp-freeze}

Why do the rack in column $P$, the partitions $Y_{\mathrm{part}}$, and the end-caps $Y_{\mathrm{cap}}$ stay fixed when every box on the board is movable?
Unlike in Push-$*$S, we need no distant hole-radius argument: maximal slides themselves make every displacement of $P$, $Y_{\mathrm{part}}$, or $Y_{\mathrm{cap}}$ irreversible, so four simple checks on the \emph{final} configuration freeze the entire backbone from start to finish (Figure~\ref{fig:pp-backbone-freeze}).

\begin{lemma}[backbone invariance]
\label{lem:pp-backbone}
Let $R$ be the work board, and let $\pi$ be a PushPush-$*$ trajectory on $R$ ending in a configuration $B$ such that:
\begin{enumerate}
  \item[(i)] the outer frame of $R$ is empty in $B$;
  \item[(ii)] $(P,y)\in B$ for every rack row $y\in Y_P$;
  \item[(iii)] $(c,g)\in B$ and $(c,g\pm 1)\notin B$ for every partition $g\in Y_{\mathrm{part}}$; and
  \item[(iv)] $(c,y)\in B$ for every end-cap row $y\in Y_{\mathrm{cap}}$.
\end{enumerate}
Then $\pi$ satisfies the backbone invariant throughout: no box ever touches the frame; every cell of column $P$ keeps its initial occupancy; every partition $(c,g)$ ($g\in Y_{\mathrm{part}}$) and cap $(c,y)$ ($y\in Y_{\mathrm{cap}}$) stays occupied; and every forbidden cell $(c,g\pm 1)$ ($g\in Y_{\mathrm{part}}$) stays empty.
\end{lemma}

\begin{proof}
We establish the four claims in order (Figure~\ref{fig:pp-backbone-freeze}).

\emph{1. No boundary hits and empty east margin.}
Once a box lands on a boundary row or column of $R$, no push can move it inward: the player cannot stand outside $R$, and pushing along the boundary keeps the box on the boundary.
Since the frame is empty in $B$ by~(i), no box ever touches the frame along~$\pi$.
Consequently, every slide stops against another box rather than the boundary, so every moved box lands strictly between its starting cell and a stationary box.
The axis-aligned bounding box of all boxes therefore can only shrink; since all initial boxes lie in $x\leq P$, no box ever enters $x>P$.

\emph{2. Column $P$ is frozen.}
Column $P$ cannot receive a box from the east (nothing lies in $x>P$) and cannot receive one from the west (stopping an eastward slide on column $P$ would require a stopper at $x=P+1$).
Hence the number of boxes in column $P$ is non-increasing along $\pi$.
Initially column $P$ holds boxes on $Y_P$, and (ii) requires boxes on all of $Y_P$ at the end; thus column $P$ keeps the exact same box count throughout, and every move that displaces a box on column $P$ must be a vertical slide along column $P$.
Any vertical maximal slide along column $P$ stops against another box on $P$, strictly decreasing the number of maximal contiguous box runs in column $P$ (Figure~\ref{fig:pp-backbone-freeze}(a)).
Because a push moves an entire maximal run, purely vertical slides can never split a run, so the run count on $P$ is non-increasing.
Since the initial and final sets of boxes on $P$ are both $Y_P$, they have the same run count; therefore no box on column $P$ ever moves, and every cell of $P$ keeps its initial occupancy.

\emph{3. Partitions and forbidden neighbours.}
Fix $g\in Y_{\mathrm{part}}$.
By construction, $(P,g\pm 1)$ hold boxes and $(P,g)$ is empty, and by Step~2 this holds throughout~$\pi$.
Call the pattern on column $c$ in which $(c,g)$ holds a box and $(c,g\pm 1)$ are empty an \emph{isolated partition} (Figure~\ref{fig:pp-backbone-freeze}(b)).
We claim that no single push can create an isolated partition from any other occupancy of $\{(c,g-1),(c,g),(c,g+1)\}$.
Indeed, no horizontal push can place a box into $(c,g)$ (nothing lies in $x>P$, and $(P,g)$ is empty so an eastward slide cannot stop at $(c,g)$), and no horizontal push can remove a box from $(c,g\pm 1)$ (eastward motion is blocked by the frozen box $(P,g\pm 1)$, while westward motion requires standing on or pushing $(P,g\pm 1)$).
Consider a vertical push along column $c$ after which $(c,g)$ is occupied and $(c,g\pm 1)$ are empty.
If a box of the moving run lands on $(c,g)$, the cell ahead of it in the direction of motion holds the next box of the run or, for the front box, the box that stopped the slide; either way $(c,g-1)$ or $(c,g+1)$ is occupied afterwards, a contradiction.
Otherwise the box at $(c,g)$ did not move, so neither did its maximal run, which contains every box on $(c,g\pm 1)$; the three cells only gain boxes, so the pattern was already an isolated partition.
By~(iii), every $g\in Y_{\mathrm{part}}$ is an isolated partition at the end of $\pi$; backward induction over the pushes of $\pi$ shows that $(c,g)$ holds a box and $(c,g\pm 1)$ stay empty throughout~$\pi$.

\emph{4. End-caps are frozen.}
Fix a cap row $y=g+2\in Y_{\mathrm{cap}}$ (the case $y=g-2$ is symmetric).
Since $y\notin Y_P$, $(P,y)$ is permanently empty by Step~2, so no horizontal slide can place a box into $(c,y)$ (Figure~\ref{fig:pp-backbone-freeze}(c)).
If $(c,y)$ were ever empty during $\pi$, refilling it by a southward slide would have to cross the permanently occupied partition $(c,g)$ or start from the permanently empty cell $(c,g+1)$, while refilling it by a northward slide would have to stop against or land on $(c,g+1)$---all contradicting Step~3.
Since $(c,y)\in B$ by~(iv), $(c,y)$ stays occupied throughout~$\pi$.
\end{proof}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,1.50) rectangle (134.00,42.50);
\path[reach hole] (35.5,12.00) rectangle (38.5,38.0);
\draw (6.0,12.00) rectangle (38.5,38.0);
\draw[black!30,line width=0.25pt] (35.5,12.00) -- (35.5,38.0);
\draw[guide] (28.20,12.00) -- (28.20,38.0);
\node[figure label,anchor=south] at (26.60,38.5) {$P$};
\node[figure label,anchor=west] at (28.9,32.5) {\footnotesize empty};
\node[figure label,anchor=west] at (28.9,29.5) {\footnotesize east};
\path[ordinary box] (25.25,16.95) rectangle (27.95,19.65);
\path[ordinary box] (25.25,20.15) rectangle (27.95,22.85);
\draw[guide] (25.25,29.75) rectangle (27.95,32.45);
\path[draw=black,fill=frozennew,line width=0.35pt] (25.25,23.35) rectangle (27.95,26.05);
\draw[motion,sepred] (26.60,29.30) -- (26.60,26.60);
\node[figure label,anchor=east] at (23.80,27.26) {\footnotesize merges};
\node[figure label,anchor=east] at (23.80,23.42) {\footnotesize runs};
\node[figure label,anchor=north] at (22.0,9.5) {(a) Column $P$ cannot gain};
\node[figure label,anchor=north] at (22.0,5.5) {boxes or split runs};
\path[reach hole] (62.40,18.20) rectangle (65.60,21.40);
\path[reach hole] (62.40,24.60) rectangle (65.60,27.80);
\draw[black!20,line width=0.25pt] (56.00,15.00) -- (56.00,31.00);
\draw[black!20,line width=0.25pt] (59.20,15.00) -- (59.20,31.00);
\draw[black!20,line width=0.25pt] (62.40,15.00) -- (62.40,31.00);
\draw[black!20,line width=0.25pt] (65.60,15.00) -- (65.60,31.00);
\draw[black!20,line width=0.25pt] (68.80,15.00) -- (68.80,31.00);
\draw[black!20,line width=0.25pt] (56.00,15.00) -- (68.80,15.00);
\draw[black!20,line width=0.25pt] (56.00,18.20) -- (68.80,18.20);
\draw[black!20,line width=0.25pt] (56.00,21.40) -- (68.80,21.40);
\draw[black!20,line width=0.25pt] (56.00,24.60) -- (68.80,24.60);
\draw[black!20,line width=0.25pt] (56.00,27.80) -- (68.80,27.80);
\draw[black!20,line width=0.25pt] (56.00,31.00) -- (68.80,31.00);
\draw (56.00,15.00) rectangle (68.80,31.00);
\path[ordinary box] (65.85,24.85) rectangle (68.55,27.55);
\path[ordinary box] (65.85,18.45) rectangle (68.55,21.15);
\path[ordinary box] (62.65,21.65) rectangle (65.35,24.35);
\draw[motion,sepred] (56.96,23.00) -- (61.92,23.00);
\draw[sepred,line width=0.55pt] (58.52,22.00) -- (60.52,24.00);
\draw[sepred,line width=0.55pt] (58.52,24.00) -- (60.52,22.00);
\draw[motion,sepred] (63.04,26.20) -- (57.92,26.20);
\draw[sepred,line width=0.55pt] (59.48,25.20) -- (61.48,27.20);
\draw[sepred,line width=0.55pt] (59.48,27.20) -- (61.48,25.20);
\node[figure label,anchor=south] at (64.00,31.70) {$c$};
\node[figure label,anchor=south] at (67.20,31.70) {$P$};
\node[figure label,anchor=east] at (55.20,26.20) {\footnotesize $g\!-\!1$};
\node[figure label,anchor=east] at (55.20,23.00) {\footnotesize $g$};
\node[figure label,anchor=east] at (55.20,19.80) {\footnotesize $g\!+\!1$};
\node[figure label,anchor=north] at (62.40,9.5) {(b) Partition $(c,g)$};
\node[figure label,anchor=north] at (62.40,5.5) {cannot be re-isolated};
\path[cut hole] (110.40,24.60) rectangle (113.60,27.80);
\draw[black!20,line width=0.25pt] (104.00,15.00) -- (104.00,31.00);
\draw[black!20,line width=0.25pt] (107.20,15.00) -- (107.20,31.00);
\draw[black!20,line width=0.25pt] (110.40,15.00) -- (110.40,31.00);
\draw[black!20,line width=0.25pt] (113.60,15.00) -- (113.60,31.00);
\draw[black!20,line width=0.25pt] (116.80,15.00) -- (116.80,31.00);
\draw[black!20,line width=0.25pt] (104.00,15.00) -- (116.80,15.00);
\draw[black!20,line width=0.25pt] (104.00,18.20) -- (116.80,18.20);
\draw[black!20,line width=0.25pt] (104.00,21.40) -- (116.80,21.40);
\draw[black!20,line width=0.25pt] (104.00,24.60) -- (116.80,24.60);
\draw[black!20,line width=0.25pt] (104.00,27.80) -- (116.80,27.80);
\draw[black!20,line width=0.25pt] (104.00,31.00) -- (116.80,31.00);
\draw (104.00,15.00) rectangle (116.80,31.00);
\path[ordinary box] (110.65,28.05) rectangle (113.35,30.75);
\path[ordinary box] (113.85,24.85) rectangle (116.55,27.55);
\draw[guide] (110.65,21.65) rectangle (113.35,24.35);
\draw[motion,sepred] (104.96,23.00) -- (109.92,23.00);
\draw[sepred,line width=0.55pt] (106.52,22.00) -- (108.52,24.00);
\draw[sepred,line width=0.55pt] (106.52,24.00) -- (108.52,22.00);
\draw[motion,sepred] (112.00,16.28) -- (112.00,25.88);
\draw[sepred,line width=0.55pt] (111.00,17.84) -- (113.00,19.84);
\draw[sepred,line width=0.55pt] (111.00,19.84) -- (113.00,17.84);
\node[figure label,anchor=south] at (112.00,31.70) {$c$};
\node[figure label,anchor=south] at (115.20,31.70) {$P$};
\node[figure label,anchor=east] at (103.20,29.40) {\footnotesize $g$};
\node[figure label,anchor=east] at (103.20,26.20) {\footnotesize $g\!+\!1$};
\node[figure label,anchor=east] at (103.20,23.00) {\footnotesize $g\!+\!2$};
\node[figure label,anchor=north] at (110.40,9.5) {(c) Vacated cap $(c,g\!+\!2)$};
\node[figure label,anchor=north] at (110.40,5.5) {cannot be refilled};
\end{tikzpicture}%
  \caption{The three mechanisms of Lemma~\ref{lem:pp-backbone}.
    (a)~Without boundary hits, $x>P$ stays empty; column $P$ cannot gain boxes, and any vertical slide along $P$ irreversibly merges two runs.
    (b)~With $(P,g\pm 1)$ frozen and $(P,g)$ empty, neither horizontal nor vertical slides can recreate an isolated partition at $(c,g)$.
    (c)~With $(P,g+2)$ empty, $(c,g)$ frozen, and $(c,g+1)$ permanently empty (red), a vacated cap $(c,g+2)$ can never be refilled.}
  \label{fig:pp-backbone-freeze}
\end{figure}

Notice that Lemma~\ref{lem:pp-backbone} makes no assumption about \emph{how} conditions (i)--(iv) are enforced at the end of $\pi$: exact storage enforces them directly, and the player-goal version enforces them via a run-read program.

\subsection{\texorpdfstring{Exact storage: PushPush-$k$S for every $k\geq 1$ and $k=*$}{Exact storage: PushPush-kS for every k>=1 and k=*}}
\label{sec:pp-storage}

With an exact storage goal, conditions~(i)--(iv) of Lemma~\ref{lem:pp-backbone} come for free as soon as the target set $T$ leaves the frame and forbidden cells $(c,g\pm 1)$ empty and includes every rack box, partition, and end-cap.
So why are we not already done?

The obstacle is that \emph{an exact target must fix the final cell of every box before the puzzle begins}.
When the signal reaches the target room, each door $i\in\{1,\dots,d\}$ holds its stored box at $\alpha_i$ or $\beta_i$ depending on the parity of traversals along the chosen path.
No single target configuration matches every accepting run of the source door network.

\subparagraph*{The door-by-door cleanup chain.}
We collapse all $2^d$ possible arrival states into one fixed configuration by appending a \emph{cleanup chain} right after the target room (Figure~\ref{fig:pp-cleanup}).
In each door room $i\in\{1,\dots,d\}$, we add one new input slot $E_i$ (backed by a rack stopper in $P$) with unique valid output row $E_i - 1$ directly to its north, placed strictly \emph{south} of both stable slots $\alpha_i$ and $\beta_i$ and spaced far enough from all six door slots and their $\pm 1$ neighbours that $(c,E_i)$ stays empty and never obstructs vertical slides during normal door traversals (exact offset in Appendix~\ref{app:pp-coords}).
We then add $d$ ordinary six-pin wires (re-allocating private columns and rows across all wires together):
\[
  (c,z) \;\to\; (c,E_1), \qquad (c,E_i - 1) \;\to\; (c,E_{i+1}) \quad (1\leq i < d).
\]
When the signal reaches $(c,z)$ in the target room, every door $i$ has its stored box at $\alpha_i$ or $\beta_i$.
The signal leaves $(c,z)$ along the first cleanup wire and arrives at $(c,E_1)$.
Because both $\alpha_1$ and $\beta_1$ lie north of $E_1$, the player pushes the old stored box of door $1$ \emph{south}: whether it started at $\alpha_1$ or $\beta_1$, it slides onto the box at $E_1$, stops at $(c,E_1 - 1)$, and (when $d>1$) leaves west along the next cleanup wire to $E_2$, leaving the incoming box parked at $(c,E_1)$ (Figure~\ref{fig:pp-cleanup}(a)).
Repeating for $i=1,\dots,d$ parks one box at $(c,E_i)$ in every door, and on door $d$ the old stored box simply stops at $(c,E_d - 1)$ without leaving west (Figure~\ref{fig:pp-cleanup}(b)).

The resulting \emph{storage board} is again a work board in the sense of Section~\ref{sec:pp-board}: each $E_i$ is one more rack row, and the cleanup wires are ordinary wires whose pins keep pairwise distinct coordinates and avoid every row in $Y_P\cup Y_{\mathrm{part}}\cup Y_{\mathrm{cap}}$; the only pin on the target parking row is $p_1$ of the first cleanup wire (Appendix~\ref{app:pp-coords}).
Hence Lemma~\ref{lem:pp-backbone} applies to it, and Lemma~\ref{lem:pp-decode} holds on it with ``$(c,z)$'' replaced by ``$(c,z)$ or a cleanup slot $(c,E_i)$'' throughout: before the signal first reaches $(c,z)$, no slide stops at the empty cells $(c,E_i)$, and the wrong-push dead ends never reach them (Appendix~\ref{app:pp-traps}).

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,10.27) rectangle (134.00,52.50);
\path[ordinary box] (27.95,45.85) rectangle (29.90,47.80);
\path[ordinary box] (30.30,43.50) rectangle (32.25,45.45);
\path[ordinary box] (30.30,39.03) rectangle (32.25,40.98);
\path[ordinary box] (30.30,34.57) rectangle (32.25,36.52);
\path[bar box] (27.95,30.10) rectangle (29.90,32.05);
\path[train box] (27.95,27.75) rectangle (29.90,29.70);
\path[ordinary box] (30.30,27.75) rectangle (32.25,29.70);
\path[ordinary box] (30.30,23.29) rectangle (32.25,25.24);
\path[ordinary box] (30.30,18.82) rectangle (32.25,20.77);
\path[ordinary box] (27.95,16.47) rectangle (29.90,18.42);
\draw[guide] (27.95,39.03) rectangle (29.90,40.98);
\draw[motion] (28.93,39.19) -- (28.93,31.90);
\draw[motion,trainfill!80!black] (16.94,28.73) -- (27.45,28.73);
\draw[motion,barfill!70!black] (27.45,31.08) -- (16.94,31.08);
\draw (16.00,16.27) rectangle (32.45,48.00);
\node[figure label,anchor=south] at (28.93,48.60) {$c$};
\node[figure label,anchor=south] at (31.27,48.60) {$P$};
\node[figure label,anchor=north] at (24.23,14.77) {(a1) from state $0$};
\path[ordinary box] (54.45,45.85) rectangle (56.40,47.80);
\path[ordinary box] (56.80,43.50) rectangle (58.75,45.45);
\path[ordinary box] (56.80,39.03) rectangle (58.75,40.98);
\path[ordinary box] (56.80,34.57) rectangle (58.75,36.52);
\path[bar box] (54.45,30.10) rectangle (56.40,32.05);
\path[train box] (54.45,27.75) rectangle (56.40,29.70);
\path[ordinary box] (56.80,27.75) rectangle (58.75,29.70);
\path[ordinary box] (56.80,23.29) rectangle (58.75,25.24);
\path[ordinary box] (56.80,18.82) rectangle (58.75,20.77);
\path[ordinary box] (54.45,16.47) rectangle (56.40,18.42);
\draw[guide] (54.45,34.57) rectangle (56.40,36.52);
\draw[motion] (55.42,34.72) -- (55.42,31.90);
\draw[motion,trainfill!80!black] (43.44,28.73) -- (53.95,28.73);
\draw[motion,barfill!70!black] (53.95,31.08) -- (43.44,31.08);
\draw (42.50,16.27) rectangle (58.95,48.00);
\node[figure label,anchor=south] at (55.42,48.60) {$c$};
\node[figure label,anchor=south] at (57.77,48.60) {$P$};
\node[figure label,anchor=north] at (50.73,14.77) {(a2) from state $1$};
\node[figure label,anchor=east] at (15.0,46.83) {\footnotesize part.};
\node[figure label,anchor=east] at (15.0,40.01) {\footnotesize $\alpha$ (30)};
\node[figure label,anchor=east] at (15.0,35.54) {\footnotesize $\beta$ (60)};
\node[figure label,anchor=east] at (15.0,31.78) {\footnotesize $E_i\!-\!1$};
\node[figure label,anchor=east] at (15.0,28.03) {\footnotesize $E_i$ (70)};
\node[figure label,anchor=east] at (15.0,17.45) {\footnotesize part.};
\draw[black!25,line width=0.35pt] (65.0,11.27) -- (65.0,51.00);
\path[draw=black,fill=boxfill!45!white,line width=0.4pt] (76.50,42.80) rectangle (122.50,48.00);
\node[figure label] at (99.50,45.40) {\footnotesize target room exit $(c,z)$};
\path[draw=black,fill=barfill!45!white,line width=0.4pt] (76.50,33.60) rectangle (122.50,38.80);
\node[figure label] at (99.50,36.20) {\footnotesize Door $1$: park $E_1$, emit $E_1\!-\!1$};
\path[draw=black,fill=barfill!45!white,line width=0.4pt] (76.50,24.40) rectangle (122.50,29.60);
\node[figure label] at (99.50,27.00) {\footnotesize Door $2$: park $E_2$, emit $E_2\!-\!1$};
\path[draw=black,fill=trainfill!35!white,line width=0.4pt] (76.50,16.47) rectangle (122.50,21.67);
\node[figure label] at (99.50,19.07) {\footnotesize Door $d$: park $E_d$, stop at $E_d\!-\!1$};
\draw[motion] (99.50,42.80) -- (99.50,39.05);
\draw[motion] (99.50,33.60) -- (99.50,29.85);
\draw[motion,densely dashed] (99.50,24.40) -- (99.50,21.92);
\node[figure label,anchor=west] at (100.90,40.80) {\footnotesize 6-pin wire};
\node[figure label,anchor=west] at (100.90,31.60) {\footnotesize 6-pin wire};
\node[figure label,anchor=west] at (100.90,23.04) {\footnotesize $\dots$};
\node[figure label,anchor=north] at (99.50,14.77) {(b) Cleanup chain ($2^d$ states $\to 1$ target)};
\end{tikzpicture}%
  \caption{Collapsing run-dependent door states into one target.
    (a1)--(a2)~In door $i$, slot $E_i$ lies south of both $\alpha_i$ and $\beta_i$: whether the old stored box (orange) starts at $\alpha_i$ or $\beta_i$, one southward slide onto the arriving signal (blue) parks the arriving box at $E_i$ and emits the old box west from $E_i-1$.
    (b)~Chaining the $d$ doors from the target exit $(c,z)$ collapses all $2^d$ arrival states to a single exact target.}
  \label{fig:pp-cleanup}
\end{figure}

We define the exact storage target $T$ to be the union of:
\begin{itemize}
  \item all rack boxes $\{(P,y): y\in Y_P\}$, partitions $\{(c,g): g\in Y_{\mathrm{part}}\}$, caps $\{(c,y): y\in Y_{\mathrm{cap}}\}$, and wire pins;
  \item every door's cleanup slot $(c,E_i)$ for $i=1,\dots,d$; and
  \item the final signal cell $(c,E_d - 1)$ (or $(c,z)$ if $d=0$).
\end{itemize}
These cells are pairwise distinct, $|T| = |B_0|$, and $T$ depends only on the source instance, never on the path taken.

\begin{theorem}
\label{thm:pushpush-storage}
For every fixed $k\geq 1$ and for $k=*$, PushPush-$k$S and PushPush-$k$FS are PSPACE-complete.
\end{theorem}

\begin{proof}
Membership in PSPACE is proved in Section~\ref{sec:preliminaries}.
Because an instance without walls is also a valid walled instance ($W=\emptyset$), it suffices to prove hardness for PushPush-$k$S ($k\geq 1$ and $k=*$).
Given a door network of encoding length $N$, construct the storage work board $R$ with target $T$; it has $O(N)$ rooms, wires, and boxes, width and height $O(N)$, and area $O(N^2)$, so it is built in polynomial time (Appendix~\ref{app:pp-coords}).

\emph{Completeness (using only single-box pushes).}
If the source door network has a path from start to target, follow it through the rooms and wires to park the signal at $(c,z)$, then run the cleanup chain through doors $1,\dots,d$, ending at $(c,E_d - 1)$ (or stopping at $(c,z)$ when $d=0$).
Every pushing support cell is reachable via the empty vertical lanes and top row $y=0$ (Appendix~\ref{app:pp-coords}).
Every push along this canonical trajectory starts from a single box against empty space along its direction of motion (the second box it meets only stops the slide), so the trajectory is legal under PushPush-$1$S and therefore under PushPush-$k$S for every $k\geq 1$ and for $k=*$.

\emph{Soundness (at unbounded strength).}
Because increasing strength only adds legal moves, any solution under PushPush-$k$S ($k\geq 1$) is also a solution under PushPush-$*$S.
Fix any PushPush-$*$S trajectory $\pi$ reaching $T$.
By definition of $T$, conditions~(i)--(iv) of Lemma~\ref{lem:pp-backbone} hold at the end of $\pi$, so $\pi$ obeys the backbone invariant throughout.
When $d>0$, $T$ requires a box at $(c,E_1)$; when $d=0$, $T$ requires a box at $(c,z)$.
In either case, Lemma~\ref{lem:pp-decode} on the storage board yields a path from the start location to the target location in the source door network (we need not even analyse moves after the first arrival at $(c,z)$, since the prefix up to that moment already witnesses reachability).
\end{proof}

\subsection{\texorpdfstring{Player goal: PushPush-$*$}{Player goal: PushPush-*}}
\label{sec:pp-star}

We now drop the storage goal and ask only for the player to reach a single goal cell.
Without a storage target, we no longer need doors to end in fixed states, so we use the work board $R$ of Section~\ref{sec:pp-board}, without the cleanup slots $E_i$ and cleanup wires.
The challenge is the opposite one: how do we enforce conditions~(i)--(iv) of Lemma~\ref{lem:pp-backbone} and arrival at $(c,z)$ using only a player goal?

We invoke the PushPush-$*$ reader of Section~\ref{sec:readers} (Lemma~\ref{lem:reader-pushpush}), which compiles any fixed-length \emph{full} program of run reads on $R$ into a polynomial-size wall-free PushPush-$*$ instance.
Recall that a run read deletes the shortest prefix of complete maximal hole runs on each line reaching its quota, and in a \emph{full} program (whose quotas sum to the exact total number of holes $|R|-|B_0|$), every run read must pay its quota \emph{exactly}: no cut may fall inside a run of holes, and no line may overshoot its quota.

\subparagraph*{The seven-round program.}
Let $B_{\mathrm{can}}$ be any canonical parked configuration on $R$: all rack boxes, partitions, caps, and wire pins sit in their initial cells, each door holds its stored box at $\alpha_i$ or $\beta_i$ (for definiteness, take the initial door states), and the signal rests at the target parking cell $(c,z)$.
We define a seven-round program $\mathcal{P}_7$ of run reads cycling through the sides \emph{bottom, left, top, right, bottom, left, top} (unlisted lines have quota $0$; Figure~\ref{fig:pp-seven-rounds}):
\begin{enumerate}
  \item \emph{Round~1 (bottom):} quota $h_0$ on the left and right boundary columns $0$ and $w_0-1$.
  \item \emph{Round~2 (left):} quota $w_0-2$ on the top and bottom boundary rows $0$ and $h_0-1$.
  \item \emph{Round~3 (top):} all quotas $0$ (an empty turn to rotate to the right side).
  \item \emph{Round~4 (right):} on every rack row $y\in Y_P$, quota $\mu = w_0-2-P$; on every partition, cap, or target row $y\in Y_{\mathrm{part}}\cup Y_{\mathrm{cap}}\cup\{z\}$, quota $\mu+1$.
  \item \emph{Round~5 (bottom):} all quotas $0$ (an empty turn to rotate to the left side).
  \item \emph{Round~6 (left):} on every partition-neighbour row $g\pm 1$ ($g\in Y_{\mathrm{part}}$), quota $P-1$.
  \item \emph{Round~7 (top):} on every column $x$, quota equal to the number of holes of $R\setminus B_{\mathrm{can}}$ still remaining in column $x$ after Rounds~1--6.
\end{enumerate}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,0.00) rectangle (134.00,48.50);
\path[reach hole] (4.10,12.00) rectangle (32.10,44.00);
\path[fill=white] (6.10,14.00) rectangle (30.10,42.00);
\draw (4.10,12.00) rectangle (32.10,44.00);
\draw[black!25,line width=0.25pt] (24.30,14.00) -- (24.30,42.00);
\draw[black!25,line width=0.25pt] (26.30,14.00) -- (26.30,42.00);
\draw[black!25,line width=0.25pt] (28.30,14.00) -- (28.30,42.00);
\node[figure label,anchor=south] at (24.75,44.50) {\footnotesize $c$};
\node[figure label,anchor=south] at (27.85,44.50) {\footnotesize $P$};
\node[figure label,anchor=north] at (18.10,10.60) {(a) Rounds 1--2};
\node[figure label,anchor=north] at (18.10,6.80) {\footnotesize empty frame};
\draw[motion,trainfill!80!black] (5.10,13.50) -- (5.10,42.50);
\draw[motion,trainfill!80!black] (31.10,13.50) -- (31.10,42.50);
\draw[motion,barfill!70!black] (6.70,43.00) -- (29.50,43.00);
\draw[motion,barfill!70!black] (6.70,13.00) -- (29.50,13.00);
\path[fill=black!6] (36.70,12.00) rectangle (64.70,44.00);
\path[fill=white] (38.70,14.00) rectangle (62.70,42.00);
\draw (36.70,12.00) rectangle (64.70,44.00);
\draw[black!25,line width=0.25pt] (56.90,14.00) -- (56.90,42.00);
\draw[black!25,line width=0.25pt] (58.90,14.00) -- (58.90,42.00);
\draw[black!25,line width=0.25pt] (60.90,14.00) -- (60.90,42.00);
\node[figure label,anchor=south] at (57.35,44.50) {\footnotesize $c$};
\node[figure label,anchor=south] at (60.45,44.50) {\footnotesize $P$};
\node[figure label,anchor=north] at (50.70,10.60) {(b) Round 4 (right)};
\node[figure label,anchor=north,align=center,font=\fontsize{6.6}{7.8}\selectfont] at (50.70,6.80) {$\mu$ on $Y_P$;\\$\mu{+}1$ on $Y_{\mathrm{part}},Y_{\mathrm{cap}},z$};
\path[reach hole] (60.90,36.00) rectangle (62.70,38.00);
\path[ordinary box] (59.08,36.18) rectangle (60.72,37.82);
\draw[motion,trainfill!80!black] (62.50,37.00) -- (61.10,37.00);
\path[reach hole] (60.90,30.00) rectangle (62.70,32.00);
\path[ordinary box] (59.08,30.18) rectangle (60.72,31.82);
\draw[motion,trainfill!80!black] (62.50,31.00) -- (61.10,31.00);
\path[reach hole] (60.90,24.00) rectangle (62.70,26.00);
\path[ordinary box] (59.08,24.18) rectangle (60.72,25.82);
\draw[motion,trainfill!80!black] (62.50,25.00) -- (61.10,25.00);
\path[reach hole] (58.90,33.00) rectangle (62.70,35.00);
\path[ordinary box] (57.08,33.18) rectangle (58.72,34.82);
\draw[motion,barfill!70!black] (62.50,34.00) -- (59.10,34.00);
\path[reach hole] (58.90,20.00) rectangle (62.70,22.00);
\path[ordinary box] (57.08,20.18) rectangle (58.72,21.82);
\draw[motion,barfill!70!black] (62.50,21.00) -- (59.10,21.00);
\path[reach hole] (58.90,17.00) rectangle (62.70,19.00);
\path[train box] (57.08,17.18) rectangle (58.72,18.82);
\draw[motion,barfill!70!black] (62.50,18.00) -- (59.10,18.00);
\path[fill=black!6] (69.30,12.00) rectangle (97.30,44.00);
\path[fill=white] (71.30,14.00) rectangle (95.30,42.00);
\draw (69.30,12.00) rectangle (97.30,44.00);
\draw[black!25,line width=0.25pt] (89.50,14.00) -- (89.50,42.00);
\draw[black!25,line width=0.25pt] (91.50,14.00) -- (91.50,42.00);
\draw[black!25,line width=0.25pt] (93.50,14.00) -- (93.50,42.00);
\node[figure label,anchor=south] at (89.95,44.50) {\footnotesize $c$};
\node[figure label,anchor=south] at (93.05,44.50) {\footnotesize $P$};
\node[figure label,anchor=north] at (83.30,10.60) {(c) Round 6 (left)};
\node[figure label,anchor=north] at (83.30,6.80) {\footnotesize $P\!-\!1$ on $g\pm1$};
\path[ordinary box] (89.68,29.18) rectangle (91.32,30.82);
\path[reach hole] (71.30,26.80) rectangle (91.50,28.80);
\path[ordinary box] (91.68,26.98) rectangle (93.32,28.62);
\draw[motion,trainfill!80!black] (71.60,27.80) -- (91.30,27.80);
\path[reach hole] (71.30,31.20) rectangle (91.50,33.20);
\path[ordinary box] (91.68,31.38) rectangle (93.32,33.02);
\draw[motion,trainfill!80!black] (71.60,32.20) -- (91.30,32.20);
\node[figure label,anchor=west] at (72.10,35.00) {\footnotesize $(c,g\pm 1)$ empty};
\path[fill=black!6] (101.90,12.00) rectangle (129.90,44.00);
\path[fill=white] (103.90,14.00) rectangle (127.90,42.00);
\draw (101.90,12.00) rectangle (129.90,44.00);
\draw[black!25,line width=0.25pt] (122.10,14.00) -- (122.10,42.00);
\draw[black!25,line width=0.25pt] (124.10,14.00) -- (124.10,42.00);
\draw[black!25,line width=0.25pt] (126.10,14.00) -- (126.10,42.00);
\node[figure label,anchor=south] at (122.55,44.50) {\footnotesize $c$};
\node[figure label,anchor=south] at (125.65,44.50) {\footnotesize $P$};
\node[figure label,anchor=north] at (115.90,10.60) {(d) Round 7 (top)};
\node[figure label,anchor=north] at (115.90,6.80) {\footnotesize state-independent};
\path[reach hole] (122.10,14.00) rectangle (124.10,42.00);
\path[ordinary box] (124.28,31.68) rectangle (125.92,33.32);
\path[ordinary box] (124.28,21.68) rectangle (125.92,23.32);
\path[bar box] (122.28,31.68) rectangle (123.92,33.32);
\draw[guide] (122.28,21.68) rectangle (123.92,23.32);
\node[figure label,anchor=east] at (121.60,32.50) {\footnotesize $\alpha$};
\node[figure label,anchor=east] at (121.60,22.50) {\footnotesize $\beta$};
\draw[<->,line width=0.45pt,barfill!70!black] (117.70,32.50) .. controls (115.50,27.50) .. (117.70,22.50);
\node[figure label,anchor=east] at (115.30,29.00) {\footnotesize same};
\node[figure label,anchor=east] at (115.30,26.00) {\footnotesize total};
\draw[motion,trainfill!80!black] (107.40,41.50) -- (107.40,36.50);
\draw[motion,trainfill!80!black] (111.90,41.50) -- (111.90,36.50);
\draw[motion,trainfill!80!black] (123.10,41.50) -- (123.10,36.50);
\end{tikzpicture}%
  \caption{The seven-round full run-read program $\mathcal{P}_7$ on the work board $R$ (Rounds~3 and~5 are empty turns).
    (a)~Rounds~1--2 strip the four boundary lines, forcing an empty frame.
    (b)~Round~4 reads $\mu$ from the right on $Y_P$-rows (forcing boxes on $P$) and $\mu+1$ on $Y_{\mathrm{part}}\cup Y_{\mathrm{cap}}\cup\{z\}$ (forcing boxes on $c$).
    (c)~Round~6 sweeps $P-1$ from the left on $g\pm 1$ (forcing $(c,g\pm 1)$ empty).
    (d)~Round~7 finishes every column; because Rounds~4 and~6 never touch $(c,\alpha_i)$ or $(c,\beta_i)$, column $c$'s remaining hole count is independent of the final door states.}
  \label{fig:pp-seven-rounds}
\end{figure}

\subparagraph*{Why the program is state-independent and certifies the backbone.}
Two facts make this seven-round program work (verified line by line in Appendix~\ref{app:pp-quotas}):
\begin{itemize}
  \item \emph{State independence and fullness.}
    Changing a door's final state moves its stored box from $(c,\alpha_i)$ to $(c,\beta_i)$ within the \emph{same} column $c$.
    Both $\alpha_i$ and $\beta_i$ lie in $Y_P$ (disjoint from $Y_{\mathrm{part}}\cup Y_{\mathrm{cap}}\cup\{z\}$ and from $\{g\pm 1: g\in Y_{\mathrm{part}}\}$), so Round~4 reads only strictly east of column $P$ on rows $\alpha_i,\beta_i$ and Round~6 skips them completely.
    Thus Rounds~1--6 delete the exact same set of cells on every canonical parked configuration, and the remaining hole count of column $c$ in Round~7 is identical regardless of which doors end in state $0$ or~$1$.
    Moreover, every positive quota in Rounds~4 and~6 stops directly against a box in $B_{\mathrm{can}}$ (while Rounds~1 and~2 strip full boundary lines to the board edges), so every canonical parked configuration passes all seven rounds with exact run cuts, and the quotas sum to $|R|-|B_0|$ (the program is full).
  \item \emph{Exact certification of conditions~(i)--(iv) and $(c,z)$ along a trajectory.}
    Suppose a PushPush-$*$ trajectory $\pi$ on $R$ ends in a corner state $((w_0-1,h_0-1),B)$ whose hole set $R\setminus B$ is accepted by $\mathcal{P}_7$.
    We interleave the rounds with Steps~1 and~2 of Lemma~\ref{lem:pp-backbone}:
    \begin{enumerate}
      \item Rounds~1 and~2 exhaust the full capacities of all four boundary lines, forcing the frame empty in $B$ (condition~(i)).
        By Step~1 of Lemma~\ref{lem:pp-backbone} (which uses only condition~(i)), no box ever touches the frame or enters $x>P$ along $\pi$, so all $\mu$ interior cells strictly east of $P$ (columns $P+1,\dots,w_0-2$) are empty in $B$ on every row.
      \item In Round~4, after Round~1 has stripped column $w_0-1$, for every $y\in Y_P$ the $\mu$ empty cells east of $P$ form a rightmost hole run of length at least $\mu$; if $(P,y)$ were also empty, this run would have length at least $\mu+1$, overshooting quota $\mu$ and violating fullness.
        Hence $(P,y)\in B$ for all $y\in Y_P$ (condition~(ii)).
        By Step~2 of Lemma~\ref{lem:pp-backbone} (which uses only conditions~(i) and~(ii)), column $P$ keeps its initial occupancy throughout $\pi$; in particular, $(P,y)\notin B$ for every $y\in Y_{\mathrm{part}}\cup Y_{\mathrm{cap}}\cup\{z\}$.
      \item Returning to Round~4 for $y\in Y_{\mathrm{part}}\cup Y_{\mathrm{cap}}\cup\{z\}$, all $\mu+1$ interior cells east of $c$ (columns $P,\dots,w_0-2$) are empty in $B$; if $(c,y)$ were also empty, the rightmost hole run on row $y$ would have length at least $\mu+2$, overshooting quota $\mu+1$ and violating fullness.
        Hence $(c,y)\in B$ for every $y\in Y_{\mathrm{part}}\cup Y_{\mathrm{cap}}\cup\{z\}$, giving partition occupancy, condition~(iv), and a parked signal at $(c,z)$.
      \item Finally, in Round~6, for every $g\in Y_{\mathrm{part}}$, row $g\pm 1$ lies in $Y_P$, so Round~4 already deleted columns $P+1,\dots,w_0-2$ and $(P,g\pm 1)\in B$, leaving zero holes at or east of $P$ on row $g\pm 1$.
        After Round~1 has stripped column $0$, only the $P-1$ cells $\{1,\dots,c\}\times\{g\pm 1\}$ remain available; reading $P-1$ holes from the left forces every one of them---in particular $(c,g\pm 1)$---to be empty, completing condition~(iii).
    \end{enumerate}
\end{itemize}

\begin{theorem}
\label{thm:pushpush-star}
PushPush-$*$ and PushPush-$*$F are PSPACE-complete.
\end{theorem}

\begin{proof}
Membership in PSPACE is in Section~\ref{sec:preliminaries}, and PushPush-$*$F follows from PushPush-$*$ with $W=\emptyset$.
Given a door network of encoding length $N$, build the work board $R$ of Section~\ref{sec:pp-board}, of area $O(N^2)$, compute the seven-round full run-read program $\mathcal{P}_7$ from a canonical parked configuration, and apply Lemma~\ref{lem:reader-pushpush} to obtain a wall-free PushPush-$*$ instance with a player goal.
Because the number of rounds is a fixed constant ($7$), Lemma~\ref{lem:reader-pushpush} runs in polynomial time and produces a polynomial-size board.

If the door network has a path from start to target, simulate it on $R$ to park the signal at $(c,z)$ with every door's stored box at $\alpha_i$ or $\beta_i$, then walk via the empty lanes and boundary frame to the lower right corner $(w_0-1,h_0-1)$ of $R$ (Appendix~\ref{app:pp-coords}).
As shown above, this corner state is accepted by $\mathcal{P}_7$ regardless of the final door states, so Lemma~\ref{lem:reader-pushpush} yields a solution to the PushPush-$*$ instance.

Conversely, if the PushPush-$*$ instance is solvable, Lemma~\ref{lem:reader-pushpush} extracts a PushPush-$*$ trajectory $\pi$ on $R$ ending at a corner state whose configuration $B$ is accepted by $\mathcal{P}_7$.
By the interleaved certification argument above, $B$ satisfies conditions~(i)--(iv) of Lemma~\ref{lem:pp-backbone} and contains a box at $(c,z)$, so Lemma~\ref{lem:pp-backbone} guarantees the backbone invariant throughout $\pi$ and Lemma~\ref{lem:pp-decode} decodes a valid path from the start location to the target location in the source door network.
\end{proof}

\FloatBarrier

\section{\texorpdfstring{Push-$k$FS and Push-$k$S}{Push-kFS and Push-kS}}
\label{sec:push-k}

Sections~\ref{sec:push-storage}--\ref{sec:pushpush} settle unbounded strength and every PushPush storage variant.
What remains for Theorem~\ref{thm:storage} are the finite-strength storage variants of Push: Push-$k$FS and Push-$k$S for every fixed $k\geq 1$.
In fact, our walled construction goes further---one fixed instance works simultaneously for every finite $k\geq 1$ and for $k=*$.

At first sight, a reduction already proved for Push-1FS (Sokoban) might seem to carry over to higher strength, because every single-box move remains legal when the player can push up to $k$ boxes.
The obstacle is soundness: increasing strength strictly enlarges the player's moves, so a stronger player can shove a whole line of boxes through a corridor that was designed to jam under single pushes.
Even knowing that both Push-1FS and Push-$*$FS are PSPACE-complete does not by itself settle intermediate~$k$, because a stronger player might solve instances that had no Push-1FS solution.

We break this obstacle in two stages.
\begin{enumerate}
  \item In Section~\ref{sec:push-k-fs}, we isolate a static condition on a walled board and its storage target under which \emph{every successful trajectory, even at unbounded strength, pushes only single boxes}.
    Realizing Hearn and Demaine's Sokoban reduction~\cite{hearn2005ncl} so that this condition holds yields a single $k$-independent reduction proving Push-$k$FS PSPACE-complete for every $k\geq 1$ and for $k=*$.
  \item In Section~\ref{sec:push-k-s}, we remove the fixed walls at every finite strength~$k$ by replacing them with $w\times w$ frozen blocks of boxes ($w=k+1$).
    Thickening the walls stretches the tunnels inside every gadget, breaking the width-$2$ soundness of~\cite{hearn2005ncl}; we redesign every gadget for width~$w$ and prove soundness directly from one enclosed-cavity trap together with the same single-push lemma.
\end{enumerate}
Both reductions start from configuration-to-configuration reachability on a $3$-connected simple planar AND/OR constraint graph $G$ with satisfying orientations $\sigma,\tau$, which Hearn and Demaine proved PSPACE-complete~\cite{hearn2005ncl} (Corollary~6 and Theorems~9 and~12).
Every vertex has degree~$3$; each AND vertex has two light edges (weight~$1$) and one heavy edge (weight~$2$), each OR vertex has three heavy edges, and every vertex requires total incoming weight at least~$2$.
Coordinate tables, single-box macros, and global routing details are collected in Appendices~\ref{app:push-k-fs} and~\ref{app:push-k-s}.

\subsection{\texorpdfstring{One walled construction for every strength: Push-$k$FS}{One walled construction for every strength: Push-kFS}}
\label{sec:push-k-fs}

Why can a storage target strip an unbounded-strength player of multi-box pushes?
Watch what happens whenever a box moves from $u$ to $u+d$ in direction~$d$: the cell $u+d$ in front must be a non-wall cell, and the cell $u-d$ behind must also be a non-wall cell---either it holds the player, or (for an inner box of a multi-box push) it holds the preceding box of the pushed line.
Define the \emph{static move graph} $D_W$ on the non-wall cells $R\setminus W$ by placing a directed arc $u\to u+d$ whenever $u-d,u,u+d\in R\setminus W$, for each unit cardinal direction~$d$.
Ignoring other boxes and player reachability, \emph{every pushed box moves along an arc of $D_W$}, including every inner box of a multi-box push.

Let $Q_1,Q_2,\dots$ be the strongly connected components (SCCs) of $D_W$.
Consider three static properties of an instance with initial box set $B_0$ and target set~$T$:
\begin{enumerate}
  \item[(C1)] For every component $Q_i$, $|B_0\cap Q_i| = |T\cap Q_i|$.
  \item[(C2)] Every component $Q_i$ with $B_0\cap Q_i\neq\emptyset$ lies in a single row or a single column.
  \item[(C3)] No component $Q_i$ contains two orthogonally adjacent targets in~$T$.
\end{enumerate}
A \emph{single push} is a push of one box.

\begin{lemma}[SCC transfer]
\label{lem:scc-transfer}
If a walled instance satisfies \textup{(C1)--(C3)}, then along every successful Push-$*$FS trajectory:
\begin{enumerate}
  \item[(i)] no box ever leaves its initial SCC of $D_W$;
  \item[(ii)] no two boxes in the same SCC are ever adjacent; and
  \item[(iii)] every push is a single push.
\end{enumerate}
Consequently, the instance has the same solvability under Push-$k$FS for every $k\geq 1$ and under Push-$*$FS.
\end{lemma}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,4.50) rectangle (134.00,34.20);
\path[cut hole] (16.80,19.40) rectangle (20.20,22.80);
\path[reach hole] (20.20,19.40) rectangle (23.60,22.80);
\path[reach hole] (23.60,19.40) rectangle (27.00,22.80);
\path[reach hole] (27.00,19.40) rectangle (30.40,22.80);
\path[reach hole] (30.40,19.40) rectangle (33.80,22.80);
\path[reach hole] (33.80,19.40) rectangle (37.20,22.80);
\path[reach hole] (37.20,19.40) rectangle (40.60,22.80);
\path[reach hole] (16.80,29.60) rectangle (20.20,33.00);
\path[reach hole] (30.40,29.60) rectangle (33.80,33.00);
\path[reach hole] (16.80,26.20) rectangle (20.20,29.60);
\path[reach hole] (30.40,26.20) rectangle (33.80,29.60);
\path[reach hole] (16.80,22.80) rectangle (20.20,26.20);
\path[reach hole] (30.40,22.80) rectangle (33.80,26.20);
\draw[black!10,line width=0.2pt] (13.40,12.60) -- (13.40,33.00);
\draw[black!10,line width=0.2pt] (16.80,12.60) -- (16.80,33.00);
\draw[black!10,line width=0.2pt] (20.20,12.60) -- (20.20,33.00);
\draw[black!10,line width=0.2pt] (23.60,12.60) -- (23.60,33.00);
\draw[black!10,line width=0.2pt] (27.00,12.60) -- (27.00,33.00);
\draw[black!10,line width=0.2pt] (30.40,12.60) -- (30.40,33.00);
\draw[black!10,line width=0.2pt] (33.80,12.60) -- (33.80,33.00);
\draw[black!10,line width=0.2pt] (37.20,12.60) -- (37.20,33.00);
\draw[black!10,line width=0.2pt] (10.00,29.60) -- (40.60,29.60);
\draw[black!10,line width=0.2pt] (10.00,26.20) -- (40.60,26.20);
\draw[black!10,line width=0.2pt] (10.00,22.80) -- (40.60,22.80);
\draw[black!10,line width=0.2pt] (10.00,19.40) -- (40.60,19.40);
\draw[black!10,line width=0.2pt] (10.00,16.00) -- (40.60,16.00);
\path[ordinary box] (10.20,29.80) rectangle (13.20,32.80);
\path[ordinary box] (10.20,26.40) rectangle (13.20,29.40);
\path[ordinary box] (10.20,23.00) rectangle (13.20,26.00);
\path[ordinary box] (10.20,19.60) rectangle (13.20,22.60);
\path[ordinary box] (10.20,16.20) rectangle (13.20,19.20);
\path[ordinary box] (10.20,12.80) rectangle (13.20,15.80);
\path[ordinary box] (13.60,29.80) rectangle (16.60,32.80);
\path[ordinary box] (13.60,26.40) rectangle (16.60,29.40);
\path[ordinary box] (13.60,23.00) rectangle (16.60,26.00);
\path[ordinary box] (13.60,19.60) rectangle (16.60,22.60);
\path[ordinary box] (13.60,16.20) rectangle (16.60,19.20);
\path[ordinary box] (13.60,12.80) rectangle (16.60,15.80);
\path[ordinary box] (17.00,16.20) rectangle (20.00,19.20);
\path[ordinary box] (17.00,12.80) rectangle (20.00,15.80);
\path[ordinary box] (20.40,16.20) rectangle (23.40,19.20);
\path[ordinary box] (20.40,12.80) rectangle (23.40,15.80);
\path[ordinary box] (23.80,16.20) rectangle (26.80,19.20);
\path[ordinary box] (23.80,12.80) rectangle (26.80,15.80);
\path[ordinary box] (27.20,16.20) rectangle (30.20,19.20);
\path[ordinary box] (27.20,12.80) rectangle (30.20,15.80);
\path[ordinary box] (30.60,16.20) rectangle (33.60,19.20);
\path[ordinary box] (30.60,12.80) rectangle (33.60,15.80);
\path[ordinary box] (34.00,29.80) rectangle (37.00,32.80);
\path[ordinary box] (34.00,26.40) rectangle (37.00,29.40);
\path[ordinary box] (34.00,23.00) rectangle (37.00,26.00);
\path[ordinary box] (34.00,16.20) rectangle (37.00,19.20);
\path[ordinary box] (34.00,12.80) rectangle (37.00,15.80);
\path[ordinary box] (37.40,29.80) rectangle (40.40,32.80);
\path[ordinary box] (37.40,26.40) rectangle (40.40,29.40);
\path[ordinary box] (37.40,23.00) rectangle (40.40,26.00);
\path[ordinary box] (37.40,16.20) rectangle (40.40,19.20);
\path[ordinary box] (37.40,12.80) rectangle (40.40,15.80);
\draw[line width=0.45pt] (10.00,12.60) rectangle (40.60,33.00);
\draw[<->,line width=0.55pt,blue!65!black] (18.50,30.45) -- (18.50,25.35);
\draw[<->,line width=0.55pt,blue!65!black] (32.10,30.45) -- (32.10,25.35);
\draw[<->,line width=0.55pt,orange!75!black] (23.09,21.10) -- (38.22,21.10);
\draw[->,sepred,line width=0.7pt] (21.45,21.10) -- (19.55,21.10);
\draw[->,sepred,line width=0.7pt] (18.50,24.05) -- (18.50,22.20);
\draw[->,sepred,line width=0.7pt] (32.10,24.05) -- (32.10,21.65);
\node[figure label,font=\fontsize{7.2}{8}\selectfont,text=sepred!90!black] at (18.25,20.90) {$K$};
\node[draw,fill=trainfill!25,inner sep=1.8pt,font=\fontsize{8}{9}\selectfont] (v1) at (49.10,29.70) {$Q_V$};
\node[draw,fill=barfill!35,inner sep=1.8pt,font=\fontsize{8}{9}\selectfont] (h) at (49.10,22.60) {$Q_H$};
\node[draw,fill=cutfill,inner sep=1.8pt,font=\fontsize{8}{9}\selectfont] (k) at (49.10,15.50) {$\{K\}$};
\draw[->,sepred,line width=0.65pt] (v1) -- (h);
\draw[->,sepred,line width=0.65pt] (h) -- (k);
\draw[->,sepred,line width=0.65pt] (v1) to[bend right=34] (k);
\node[figure label,anchor=west,font=\fontsize{7.5}{9}\selectfont] at (53.40,29.70) {rank $1$};
\node[figure label,anchor=west,font=\fontsize{7.5}{9}\selectfont] at (53.40,22.60) {rank $2$};
\node[figure label,anchor=west,font=\fontsize{7.5}{9}\selectfont] at (53.40,15.50) {rank $3$};
\path[reach hole] (82.00,26.20) rectangle (85.40,29.60);
\path[reach hole] (85.40,26.20) rectangle (88.80,29.60);
\path[reach hole] (88.80,26.20) rectangle (92.20,29.60);
\path[reach hole] (92.20,26.20) rectangle (95.60,29.60);
\path[reach hole] (95.60,26.20) rectangle (99.00,29.60);
\path[reach hole] (99.00,26.20) rectangle (102.40,29.60);
\path[reach hole] (102.40,26.20) rectangle (105.80,29.60);
\path[reach hole] (105.80,26.20) rectangle (109.20,29.60);
\draw[black!10,line width=0.2pt] (85.40,19.40) -- (85.40,33.00);
\draw[black!10,line width=0.2pt] (88.80,19.40) -- (88.80,33.00);
\draw[black!10,line width=0.2pt] (92.20,19.40) -- (92.20,33.00);
\draw[black!10,line width=0.2pt] (95.60,19.40) -- (95.60,33.00);
\draw[black!10,line width=0.2pt] (99.00,19.40) -- (99.00,33.00);
\draw[black!10,line width=0.2pt] (102.40,19.40) -- (102.40,33.00);
\draw[black!10,line width=0.2pt] (105.80,19.40) -- (105.80,33.00);
\draw[black!10,line width=0.2pt] (82.00,29.60) -- (109.20,29.60);
\draw[black!10,line width=0.2pt] (82.00,26.20) -- (109.20,26.20);
\draw[black!10,line width=0.2pt] (82.00,22.80) -- (109.20,22.80);
\path[ordinary box] (82.20,19.60) rectangle (85.20,22.60);
\path[ordinary box] (85.60,19.60) rectangle (88.60,22.60);
\path[ordinary box] (89.00,19.60) rectangle (92.00,22.60);
\path[ordinary box] (92.40,19.60) rectangle (95.40,22.60);
\path[ordinary box] (95.80,19.60) rectangle (98.80,22.60);
\path[ordinary box] (99.20,19.60) rectangle (102.20,22.60);
\path[ordinary box] (102.60,19.60) rectangle (105.60,22.60);
\path[ordinary box] (106.00,19.60) rectangle (109.00,22.60);
\path[train box] (89.00,26.40) rectangle (92.00,29.40);
\node[figure label,font=\fontsize{7.2}{7.7}\selectfont] at (90.50,27.90) {$u$};
\path[bar box] (92.40,26.40) rectangle (95.40,29.40);
\node[figure label,font=\fontsize{7.2}{7.7}\selectfont] at (93.90,27.90) {$v$};
\draw[line width=0.45pt] (82.00,19.40) rectangle (109.20,33.00);
\node[player] at (86.59,27.90) {};
\draw[motion] (87.34,27.90) -- (88.85,27.90);
\draw[motion,blue!70!black] (95.65,27.90) -- (98.15,27.90);
\draw[->,sepred,line width=0.55pt,densely dashed] (90.50,29.45) -- (90.50,31.65);
\draw[sepred,line width=0.6pt] (89.75,30.45) -- (91.25,31.95);
\draw[sepred,line width=0.6pt] (89.75,31.95) -- (91.25,30.45);
\node[figure label,anchor=west,font=\fontsize{6.8}{7.5}\selectfont,text=sepred!90!black] at (92.20,31.40) {leaves $Q$ ($\Phi\uparrow$)};
\node[figure label,anchor=north,align=center,font=\fontsize{7.4}{8.6}\selectfont] at (95.60,18.40) {Outside push slides $u,v$ together;\\cannot separate $\Rightarrow$ adjacent in $T$ ($\perp$ C3)};
\node[figure label,anchor=north,font=\fontsize{8.4}{9.5}\selectfont] at (35.80,9.00) {(a)~Move graph $D_W$ and topological ranks};
\node[figure label,anchor=north,font=\fontsize{8.4}{9.5}\selectfont] at (95.60,9.00) {(b)~Glued pair in a straight SCC};
\end{tikzpicture}%
  \caption{The SCC transfer lemma (Lemma~\ref{lem:scc-transfer}; a copy of Figure~\ref{fig:ov-scc-transfer}).
    (a)~In the static move graph $D_W$, straight tracks form collinear bidirectional SCCs (blue vertical, orange horizontal); cross-track arcs (red) go strictly down the condensation DAG, so any box leaving its SCC raises the potential $\Phi$.
    (b)~Once boxes remain inside a straight SCC $Q$, two adjacent boxes $u,v\in Q$ can never separate: pushing either out of $Q$ raises $\Phi$, pushing one away along $Q$ requires standing on the other, and pushing from outside slides both together, forcing adjacent targets in $T\cap Q$ against~(C3).}
  \label{fig:pk-scc-transfer}
\end{figure}

\begin{proof}
Order the SCCs of $D_W$ topologically by assigning an integer rank $\operatorname{rk}(Q)$ that increases strictly along every arc between distinct components, and define the potential $\Phi(B) = \sum_{u\in B} \operatorname{rk}(Q(u))$, where $Q(u)$ is the SCC of~$u$ (Figure~\ref{fig:pk-scc-transfer}(a)).
When a push moves boxes along arcs of $D_W$, no box decreases its rank, and any box crossing into a new SCC increases $\Phi$ strictly.
By~(C1), $\Phi(B_0) = \sum_i |B_0\cap Q_i|\,\operatorname{rk}(Q_i) = \sum_i |T\cap Q_i|\,\operatorname{rk}(Q_i) = \Phi(T)$, so no box ever changes SCC; this proves~(i).

For~(ii), suppose two boxes occupy adjacent cells $u, u+d$ in the same component~$Q$.
By~(i), $Q$ contains initial boxes, so by~(C2) it lies in one row or column, and both boxes must remain in~$Q$ until the end (Figure~\ref{fig:pk-scc-transfer}(b)).
Any push perpendicular to $Q$ moves a box out of~$Q$, contradicting~(i).
Along~$Q$, pushing just the leading box forward requires standing on the trailing box, and pushing from behind moves both boxes together as a contiguous line.
Thus the two boxes remain adjacent all the way to~$T$, giving two adjacent targets in $T\cap Q$ and contradicting~(C3).

For~(iii), suppose a push moves at least two boxes, and let $u$ and $u+d$ be the cells of the two boxes closest to the player.
The push moves the first box from $u$ to $u+d$, so by~(i) both cells lie in the same SCC~$Q$.
Before the push, $u$ and $u+d$ already held adjacent boxes in~$Q$, contradicting~(ii).

Finally, every Push-$1$FS solution is a Push-$k$FS solution and every Push-$k$FS solution is a Push-$*$FS solution, while by~(iii) every Push-$*$FS solution uses only single pushes and is therefore a Push-$1$FS solution; so solvability is the same at all strengths.
\end{proof}

Notice what Lemma~\ref{lem:scc-transfer} does \emph{not} claim: wrong multi-box pushes may still be legal on the board, and the reachable state graphs at different strengths differ---it is only the \emph{successful} trajectories that collapse to single pushes.
Notice also a useful bonus of~(i)--(ii) that we will need in Section~\ref{sec:push-k-s}: on any straight SCC $Q$, boxes cannot pass one another or become adjacent, so they preserve their linear order along~$Q$ at distance at least~$2$ and match the targets in $T\cap Q$ in that exact order, even though boxes are unlabelled.

\subparagraph*{Adapting Hearn and Demaine's Sokoban gadgets to (C1)--(C3).}
Can we build a walled board from Hearn and Demaine's Sokoban reduction~\cite{hearn2005ncl} (Section~4.3, Figure~15) that obeys (C1)--(C3)?
In~\cite{hearn2005ncl}, every gadget is a narrow track flanked by $2\times 2$ blocks of immovable boxes; we first replace those immovable blocks by real fixed walls of thickness~$2$ (Figure~\ref{fig:pk-hd-gadgets}; exact coordinates in Appendix~\ref{app:pkfs-geom}).
A straight track runs alongside a $2$-thick wall strip with boxes spaced by~$2$; shifting every box along the track by one cell flips the edge's orientation between phase~$0$ and phase~$1$.
Three routing utilities adapt tracks in the plane:
\begin{itemize}
  \item a \emph{concave corner} turns a track by $90^\circ$ around an empty dead corner cell $K$, which has incoming arcs from both arms and no outgoing arc;
  \item a \emph{phase shifter} places a $3\times 2$ roof over the track to create an odd gap of~$5$ between boxes $D$ and~$E$, repairing parity mismatches along an edge; and
  \item a \emph{flip} swaps which side of the track holds the wall using two $2\times 2$ wall islands, sliding its middle box~$I$ by three cells ($0\leftrightarrow 3$) while leaving a $1$-cell-wide crossing passage through the walls open for the player to cross the track in either normal phase.
\end{itemize}
The AND and OR cores join a vertical input track ($V,E$) perpendicularly to a horizontal track carrying input~$A$ (with neighbour~$D$) on the left and output~$C$ (with neighbour~$M$) on the right.
As required in~\cite{hearn2005ncl}, every AND core attaches a protective concave corner directly to its left input~$D$ so that $D$ cannot back up without entering the dead cell~$K$; this bends the $A$ input upward only four columns west of~$V$.

\begin{figure}[htbp]
  \centering
  \input{figures/pk-hd-gadgets}
  \caption{The width-$2$ walled gadgets of Section~\ref{sec:push-k-fs} in normal phase~$0$ (all coordinates in Appendix~\ref{app:pkfs-geom}).
    Fixed walls are gray, the gate boxes $A,V,C$ and the flip middle box~$I$ orange, corner boxes green, ordinary line boxes blue, dead corners~$K$ pale red, and the flip crossing passage pale yellow.
    The only non-dead cross-track arcs run from the vertical $V$-track into the horizontal $A/C$-track (red arrows); keeping every gate in this single orientation makes all cross-track arcs run strictly vertical to horizontal.}
  \label{fig:pk-hd-gadgets}
\end{figure}

Three design issues arise when we try to enforce (C1)--(C3) globally:
\begin{enumerate}
  \item \emph{Avoiding cross-track cycles for~(C2).}
    Inside every straight track, phase shifter, and flip, each track cell borders a wall on at least one side, so no box has an arc leaving its line.
    A concave corner only sends boxes into the sink cell~$K$, which has no outgoing arc.
    Thus the \emph{only} cross-track arcs between live tracks enter the horizontal track from the vertical $V$-track inside AND and OR.
    If we rotated one logic gate by $90^\circ$ relative to another, a vertical-to-horizontal arc in one gate and a horizontal-to-vertical arc in another could link perpendicular tracks into a single non-collinear SCC, breaking~(C2).
    We therefore place \emph{every AND and OR core in the exact same orientation} (only translating them, never rotating or reflecting), while allowing the routing utilities to rotate and reflect freely.
    Every live cross-track arc now points strictly from a global vertical track to a global horizontal track, so no cycle can mix directions and every box-bearing SCC is collinear.
  \item \emph{Separating AND's narrow inputs and embedding in the plane.}
    Because AND's protective corner places the upward $A$-track only four columns west of~$V$, we cannot assume arbitrary free space around them.
    We instead attach a fixed finite fan-out template to every AND core (Appendix~\ref{app:pkfs-geom}, Figure~\ref{fig:pk-app-fanout}(a)): a vertical flip whose detour clears $V$, followed by a concave corner turning $A$ westward.
    Every AND and OR core now exposes three well-separated straight tails facing west, north, and east.
    Starting from an orthogonal grid drawing of the planar cubic graph~$G$~\cite{tamassia1987embedding} (rank-compressed so coordinates and area are polynomial, then scaled by a constant spacing), we place each core in its vertex box, permute the symmetric ports (the two light ports of AND, or all three ports of OR) to match the drawing's cyclic order without rotating the gate, and wire the three tails inside the vertex box using constant-size orthogonal templates.
    Since the player can cross the wall strip of an edge only through the passage of a flip, we also place an extra pair of flips on every edge: each flip opens a crossing, and two flips leave the wall side unchanged.
    As the planar dual is connected, the player can then travel between all faces.
  \item \emph{Exact targets for every box to satisfy~(C1) and~(C3).}
    Rather than leaving auxiliary boxes unconstrained, every NCL orientation $\rho$ uniquely determines a full normal box configuration $B_\rho$ (every edge box, flip box~$I$, corner box, and gate box): each port shifts by one cell outward on inflow, a phase shifter on each straight segment whose endpoint reference-slot distance is odd repairs parity so every straight splice has spacing~$2$, and every box moves between its phase-$0$ and phase-$1$ slots inside its own bidirectional track SCC (Appendix~\ref{app:pkfs-geom}).
    Pairing initial and target boxes of the same track slot immediately gives~(C1), and every intra-track gap in $B_\tau$ is at least~$2$ (with $K$ always empty), giving~(C3).
\end{enumerate}

Putting $B_0 = B_\sigma$ and $T = B_\tau$ with the player in an outer empty margin gives a polynomial-size walled board $\mathcal{R}(G,\sigma,\tau)$ completely independent of~$k$.

\begin{theorem}
\label{thm:push-k-fs}
There is a single polynomial-time reduction $\mathcal{R}$ from planar AND/OR NCL such that for every instance $\mathcal{N}=(G,\sigma,\tau)$,
\begin{align*}
  \mathcal{N}\text{ is solvable in NCL}
  &\;\Longleftrightarrow\; \mathcal{R}(\mathcal{N})\text{ is solvable in Push-}k\text{FS}\quad(\text{for every }k\geq 1) \\
  &\;\Longleftrightarrow\; \mathcal{R}(\mathcal{N})\text{ is solvable in Push-}*\text{FS}.
\end{align*}
In particular, Push-$k$FS is PSPACE-complete for every fixed $k\geq 1$ and for $k=*$.
\end{theorem}

\begin{proof}
Membership in PSPACE is proved in Section~\ref{sec:preliminaries}.

\emph{Completeness (single pushes).}
Suppose an NCL move reverses an edge $e$ from $v\to u$ to $u\to v$, so $u$ loses inflow and $v$ gains inflow.
We update the boxes of~$e$ by single-box macros in three steps: execute the local macro at~$u$ (which keeps all other edges in place), sweep the utilities and straight-line boxes along $e$ from $u$ toward~$v$ (moving the leading box ahead of the trailing box on each straight segment, and executing each flip atomically so all crossing passages stay open between macros), and finish with the local macro at~$v$ (full macros and pushing-cell checks in Appendix~\ref{app:pkfs-macros}).
Every auxiliary box lands in its exact slot of the new normal configuration, so by induction on the NCL path, $\mathcal{R}(\mathcal{N})$ has a Push-$1$FS trajectory from $B_\sigma$ to $B_\tau$.

\emph{Soundness (at unbounded strength).}
Suppose $\mathcal{R}(\mathcal{N})$ has a Push-$*$FS trajectory from $B_\sigma$ to $B_\tau$.
Because $\mathcal{R}(\mathcal{N})$ satisfies (C1)--(C3) (checked above and in Appendix~\ref{app:pkfs-geom}), Lemma~\ref{lem:scc-transfer} implies that this trajectory uses only single pushes.
We decode it as on the wall-free board of Section~\ref{sec:push-k-s}.
For $w=2$, the line, corner, phase shifter, flip, and OR core of Section~\ref{sec:push-k-s} coincide cell for cell with ours, and our protected AND core is the AND core of Section~\ref{sec:push-k-s} with $w=2$ and protective-chain length $L=0$ (so $F_1=D$); only the AND fan-out differs, and it is built from the same $w=2$ lines, flip, and corner.
Lemma~\ref{lem:thick-contracts} covers $\mathcal{R}(\mathcal{N})$, and the decoding that follows it uses only Lemmas~\ref{lem:scc-transfer} and~\ref{lem:thick-contracts} and the outer port boxes (located on $\mathcal{R}(\mathcal{N})$ in Appendix~\ref{app:pkfs-geom}), so it yields an NCL path from $\sigma$ to~$\tau$.

By Lemma~\ref{lem:scc-transfer}, solvability under Push-$1$FS, Push-$k$FS (every $k\geq 1$), and Push-$*$FS all coincide on $\mathcal{R}(\mathcal{N})$.
\end{proof}

Push-$*$FS was already established as a stepping stone in Section~\ref{sec:push-storage}; Theorem~\ref{thm:push-k-fs} settles all finite strengths $k\geq 1$ simultaneously on a single strength-independent board.

\subsection{\texorpdfstring{Removing walls at finite strength: Push-$k$S}{Removing walls at finite strength: Push-kS}}
\label{sec:push-k-s}

We now remove the fixed walls for a fixed finite strength $k\geq 1$ and set $w = k+1 \geq 2$.
Why can we not simply turn the thickness-$2$ walls of Section~\ref{sec:push-k-fs} into boxes with targets?
Because a $2\times 2$ block freezes boxes only when $k=1$; at strength $k\geq 2$, the player can push an entire row of two boxes right through the wall.
We therefore design a walled board with thick walls~$W$, and in the wall-free instance we place a box on every cell of~$W$; call this set of boxes~$B_W$.
We use the following \emph{freezing rule}~\cite{demaine2004pushpush}: if \emph{every cell of $W$ belongs to a $w\times w$ square contained in~$W$}, then no box of~$B_W$ ever moves at strength~$k$, because the very first push moving a box of~$B_W$ would start from outside such a square (which is still completely filled) and therefore push an entire row or column of at least $w = k+1$ boxes, exceeding the strength bound~$k$.
So the boxes of~$B_W$ act exactly as the walls~$W$, and we may apply Lemma~\ref{lem:scc-transfer} on the walled board to the remaining \emph{working boxes} alone.

Making every wall a union of $\geq w\times w$ rectangles, however, creates two real difficulties:
\begin{enumerate}
  \item \emph{Unit boxes in thick tunnels.}
    We cannot scale the whole board by~$w$, because the working boxes remain $1\times 1$.
    Thickening the roofs of the phase shifter, flip, AND, and OR to width~$w$ stretches their internal tunnels to length $\Theta(w)$, and widens the flip islands so that AND's narrow $4$-column fan-out would collide with the $V$-track.
  \item \emph{Non-canonical intermediate states.}
    Inside a tunnel of length~$w$, a working box can stop at intermediate cells that do not exist when $w=2$.
    So we prove soundness directly for arbitrary Push-$k$S trajectories on our redesigned gadgets; for $w=2$ the same proof also gives the soundness of Section~\ref{sec:push-k-fs}.
\end{enumerate}

\subparagraph*{One mechanism for direct soundness: the enclosed cavity.}
Both the redesign and its soundness proof are driven by a single observation, which relies on the working-box invariants already guaranteed by Lemma~\ref{lem:scc-transfer} (every working box stays in its straight SCC, and no two boxes in the same SCC are ever adjacent):
\begin{quote}
  \emph{Enclosed-cavity trap.}
  Suppose two consecutive working boxes $X,Y$ on a straight track enclose a non-empty interval of empty cells, the player is outside the interval, and every cell of the interval is flanked on both sides of the track by a frozen wall or by a working box~$Z$ whose SCC is perpendicular to the track and does not contain that cell, so that $Z$ cannot move into the interval by Lemma~\ref{lem:scc-transfer}(i).
  Then along any successful trajectory, the player can never enter the interval, and neither $X$, $Y$, nor any such $Z$ moves away from it: each of these pushes requires standing inside the interval, pushing $X$ or $Y$ toward the other only shrinks the interval while keeping the player outside, and $X$ and $Y$ can never become adjacent (Lemma~\ref{lem:scc-transfer}(ii)) to crush the interval away.
\end{quote}
Whenever a target configuration forbids such a closed pair, the state is unrecoverable---provided we check that the \emph{first} move forming the bad state is a push from outside, leaving the player outside the newly sealed cavity.

\subparagraph*{Parameterized gadgets of width~$w$.}
We can arrange every gadget of Section~\ref{sec:push-k-fs} using unions of $\geq w\times w$ wall rectangles so that all tracks, ports, and enclosed cavities behave uniformly for every $w=k+1$ (Figures~\ref{fig:pk-thick-utilities} and~\ref{fig:pk-thick-gates}; exact coordinates in Appendix~\ref{app:pks-geom}):
\begin{itemize}
  \item \emph{Straight line and thick concave corner} (Figure~\ref{fig:pk-thick-utilities}(a)): widen the wall strips to thickness~$w$ while keeping the unit track and dead corner~$K$ unchanged.
  \item \emph{Thick phase shifter} (Figure~\ref{fig:pk-thick-utilities}(b)): let $m$ be the smallest odd integer with $m\geq\max(3,w)$, and place an $m\times w$ roof over the track above a $w$-thick bottom wall, creating an odd gap $m+2$ between $D$ and~$E$.
  \item \emph{Thick flip} (Figure~\ref{fig:pk-thick-utilities}(c)): the crossing passage runs through the lower wall in column $x=1$ and through the upper wall in column $x=2$, crossing the track at $(1,0)$ and $(2,0)$; we keep these two columns adjacent and grow both wall islands away from them to $w\times w$ squares.
    So the middle box~$I$ still slides only three cells between its two phases ($x=0$ and $x=3$), leaving the crossing passage open in both normal phases and creating two walled cavity zones flanking the crossing.
\end{itemize}

\begin{figure}[htbp]
  \centering
  \input{figures/pk-thick-utilities}
  \caption{Parameterized width-$w$ routing utilities for Push-$k$S, illustrated at $w=3$ ($k=2$), where every wall cell is a frozen ordinary box (gray) belonging to a $w\times w$ square.
    (a)~Thick concave corner in the bad state sealing dead cell~$K$ (red).
    (b)~Thick phase shifter ($m=3$) in the bad state sealing the cavity under the $m\times w$ roof (red).
    (c)~Thick flip in normal phase $q=0$: the $1$-cell-wide crossing passage (yellow, length $2w+2$) stays open while the two islands grow outward to $w\times w$.}
  \label{fig:pk-thick-utilities}
\end{figure}

\begin{itemize}
  \item \emph{Thick OR core} (Figure~\ref{fig:pk-thick-gates}(a)): thicken both the bottom wall and the right wall/roof to width~$w$; this lengthens the right entry tunnel to length~$w$ while keeping the $A/V$ junction identical to Section~\ref{sec:push-k-fs}.
  \item \emph{Thick AND core with distant protective corner} (Figure~\ref{fig:pk-thick-gates}(b)): thicken the bottom wall and right roof to width~$w$.
    To protect $D$ from moving left without crowding $V$ when the flip on $A$ has width $\Theta(w)$, we move the protective concave corner $L$ cells to the left, so that its dead cell is $K=(-L-1,0)$ for an even $L\geq 0$, and fill the straight horizontal track from the corner box $F_1$ to $D$ with $L/2+1$ boxes at spacing~$2$ ($F_1$, then ordinary line boxes, then~$D$) and \emph{no utilities in between}.
    Why does moving the corner far away cost nothing?
    Because $K$ is a dead cell ($F_{1,x}\geq -L$), and by Lemma~\ref{lem:scc-transfer} the $L/2+1$ boxes from $F_1$ to $D$ keep their linear order at distance at least~$2$, giving the same lower bounds $D_x\geq 0$ and $A_x\geq 2$ as when the corner sits adjacent to~$D$ (the case $L=0$, $F_1=D$, which at $w=2$ is the protected AND core of Section~\ref{sec:push-k-fs}).
    For Push-$k$S we take $L=6w+8$ (Appendix~\ref{app:pks-geom}); then the vertical $A$-branch sits more than $5w$ columns west of~$V$, leaving room for a thick flip and an upper corner turning $A$ westward (Figure~\ref{fig:pk-app-fanout}(b)).
\end{itemize}

\begin{figure}[htbp]
  \centering
  \input{figures/pk-thick-gates}
  \caption{Parameterized width-$w$ OR and AND cores ($w=3$, $a=b=c=0$).
    (a)~Thick OR core: the $w$-wide roof creates a tunnel over $[5,w+4]\times\{0\}$ (red) with right entry at $(w+5,0)$ when $c=0$.
    (b)~Thick AND core: moving the protective corner to $K=(-L-1,0)$ ($L=6w+8$) leaves $>5w$ columns clear between the $A$ and $V$ vertical branches while the $L/2+1$ boxes from $F_1$ to $D$ preserve the bound $D_x\geq 0$ by spacing $\geq 2$.
    The drawing shortens this chain, omitting the boxes at~$\cdots$.}
  \label{fig:pk-thick-gates}
\end{figure}

Every wall piece in these cores and utilities is a union of rectangles of size at least $w\times w$, so by the freezing rule every box of~$B_W$ is frozen at strength~$k$.
Keeping all AND and OR cores in this single orientation, assembling the planar orthogonal drawing~\cite{tamassia1987embedding} with constant-size fixed-core routing templates (without scaling the unit-grid cores; Appendix~\ref{app:pks-comp}), adding a pair of extra flips on every edge, fixing parity with at most one thick phase shifter on each straight segment, and surrounding the bounding box by an outer empty margin of width $r=100(w+3)$ holding the initial player~$p_0$ produces a polynomial-size wall-free board $\mathcal{R}_k(G,\sigma,\tau)$ whose working boxes satisfy (C1)--(C3) (Appendix~\ref{app:pks-geom}).
By Lemma~\ref{lem:scc-transfer}, in any successful Push-$k$S trajectory every working box stays in its straight SCC, preserves its linear order at distance $\geq 2$, matches its exact named target at the end, and moves only by single pushes.

\subparagraph*{Threshold contracts and two-tier cavity exclusion.}
Rather than assuming boxes remain near canonical slots, we state a simple \emph{threshold contract} for every gadget along any successful trajectory.
On an oriented edge segment with unit tangent~$t$, say a box $X$ with phase-$0$ reference slot~$\bar X$ is \emph{high} if $\langle X-\bar X,t\rangle \geq 1$.

\begin{lemma}[Gadget threshold contracts]
\label{lem:thick-contracts}
For any planar AND/OR NCL instance~$\mathcal{N}$, along any successful Push-$k$S trajectory on $\mathcal{R}_k(\mathcal{N})$, and for $w=2$ along any successful Push-$*$FS trajectory on the walled board $\mathcal{R}(\mathcal{N})$ of Section~\ref{sec:push-k-fs}:
\begin{enumerate}
  \item Every straight line, thick concave corner, thick phase shifter, and thick flip propagates the high threshold forward from its entry box to its exit box (and reversed along a path, propagates the contrapositive).
  \item In every thick AND core, for every even $L\geq 0$, defining $a^*=[A_x\leq 2]$, $b^*=[V_y\leq -2]$, and $c^*=[C_x\leq w+4]$ (in the local core coordinates of Appendix~\ref{app:pks-geom}, where $A=(3-a,0)$, $V=(3,-1-b)$, and $C=(w+5-c,0)$ do not depend on~$L$), we have $c^*\Rightarrow a^*\wedge b^*$.
  \item In every thick OR core, defining $a^*=[A_x\leq 2]$, $b^*=[V_y\leq -2]$, and $c^*=[C_x\leq w+5]$, we have $c^*\Rightarrow a^*\vee b^*$.
\end{enumerate}
\end{lemma}

\begin{proof}
All claims use the working-box invariants of Lemma~\ref{lem:scc-transfer} (order preservation, spacing $\geq 2$, exact named targets, and no box ever entering a dead cell~$K$ or crossing tracks).

\emph{1. Routing utilities.}
On a straight line with reference spacing~$2$, box spacing $\geq 2$ makes the offset $\langle X_j-\bar X_j,t\rangle$ non-decreasing in~$j$.
In a concave corner, if $F$ is high and $U$ is not high, neither box can enter~$K$, so $F$ and $U$ sit directly adjacent to~$K$ (Figure~\ref{fig:pk-thick-utilities}(a)); the first move forming this state pushes $F$ or $U$ inward from outside~$K$, sealing $K$ forever because pushing either box back requires standing at~$K$, whereas no normal target seals~$K$.
In a phase shifter, if $D$ is high and $E$ is not high (Figure~\ref{fig:pk-thick-utilities}(b)), the open interval between $D$ and $E$ lies completely under the $m\times w$ roof; the first move entering this state pushes $D$ or $E$ inward from outside, forming an enclosed cavity that no normal target contains.
A thick flip applies the enclosed-cavity trap twice in cascade:
\[
  H\text{ high} \;\Longrightarrow\; I\text{ past the left island} \;\Longrightarrow\; J\text{ high}.
\]
Violating the first implication seals a non-empty cavity between the bottom wall and the left upper island; violating the second seals a cavity between the right lower island and the upper wall (Figure~\ref{fig:pk-thick-utilities}(c)).
In each case the first move forming the bad state leaves the player outside, and neither normal phase lies in either bad set.
When a utility is traversed in reverse, its normal phase-$1$ slot becomes the new phase-$0$ slot with reversed tangent, so the new high predicate is the negation of the old one and the contrapositive gives the reversed contract.

\emph{2. Thick AND core (two-tier cavity exclusion; Figure~\ref{fig:pk-cavity-and-decode}(a)).}
Recall that the protective chain gives $A_x\geq 2$, and the vertical SCC of~$V$ gives $V_y\leq -1$.
We exclude two bad sets in order:
\begin{itemize}
  \item \emph{Tier~1:} $A_x\geq 3$ and $C_x\leq w+4$.
    Here the open interval between $A$ and $C$ lies completely under the $w$-wide AND roof, walled above and below.
    The first push entering Tier~1 pushes $A$ right or $C$ left from outside, sealing an enclosed cavity; no legal normal target of AND lies in Tier~1, so Tier~1 never occurs.
  \item \emph{Tier~2:} $A_x = 2$, $V_y = -1$, and $C_x\leq w+4$.
    Here $V$ caps the single gap column left of the roof from above, while the remaining columns between $A$ and $C$ are capped by the roof; together with $A$, $C$, and the bottom wall, they enclose the open interval between $A$ and $C$ (the trap with $Z=V$).
    Because Tier~1 never occurs, the first move into Tier~2 cannot come from pushing $A$ left from $x=3$; it must push $V$ down or $C$ left, leaving the player outside the cavity.
    From inside Tier~2, pushing $A$ left, $V$ up, or $C$ right all require standing inside the cavity; pushing $V$ down leaves $V$'s SCC; and pushing $A$ right drops immediately into Tier~1 (already excluded).
    Since no legal AND target lies in Tier~2, Tier~2 never occurs either.
\end{itemize}
Therefore $c^*$ ($C_x\leq w+4$) forces $A_x = 2$ (so $a^*=1$) and $V_y\leq -2$ (so $b^*=1$).

\emph{3. Thick OR core.}
The exact same two-tier argument applies with the roof shifted one cell right: Tier~1 ($A_x\geq 4,\, C_x\leq w+5$) is a pure-roof enclosed cavity, and once Tier~1 is excluded, Tier~2 ($A_x=3,\, V_y=-1,\, C_x\leq w+5$) can first be entered only by pushing $A$ right from $2$ to $3$, $V$ down, or $C$ left (all from outside), and any escape either requires standing inside the cavity, leaves $V$'s SCC, or pushes $A$ right into Tier~1.
Hence $c^*$ forces $A_x\leq 2$ or $V_y\leq -2$, i.e., $a^*\vee b^*=1$.
\end{proof}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,6.70) rectangle (134.00,52.00);
\path[cut hole] (8.70,42.80) rectangle (11.10,45.20);
\path[cut hole] (11.10,42.80) rectangle (13.50,45.20);
\path[cut hole] (13.50,42.80) rectangle (15.90,45.20);
\draw[black!10,line width=0.2pt] (3.90,38.00) -- (3.90,50.00);
\draw[black!10,line width=0.2pt] (6.30,38.00) -- (6.30,50.00);
\draw[black!10,line width=0.2pt] (8.70,38.00) -- (8.70,50.00);
\draw[black!10,line width=0.2pt] (11.10,38.00) -- (11.10,50.00);
\draw[black!10,line width=0.2pt] (13.50,38.00) -- (13.50,50.00);
\draw[black!10,line width=0.2pt] (15.90,38.00) -- (15.90,50.00);
\draw[black!10,line width=0.2pt] (18.30,38.00) -- (18.30,50.00);
\draw[black!10,line width=0.2pt] (20.70,38.00) -- (20.70,50.00);
\draw[black!10,line width=0.2pt] (1.50,47.60) -- (23.10,47.60);
\draw[black!10,line width=0.2pt] (1.50,45.20) -- (23.10,45.20);
\draw[black!10,line width=0.2pt] (1.50,42.80) -- (23.10,42.80);
\draw[black!10,line width=0.2pt] (1.50,40.40) -- (23.10,40.40);
\path[ordinary box] (1.70,40.60) rectangle (3.70,42.60);
\path[ordinary box] (1.70,38.20) rectangle (3.70,40.20);
\path[ordinary box] (4.10,40.60) rectangle (6.10,42.60);
\path[ordinary box] (4.10,38.20) rectangle (6.10,40.20);
\path[ordinary box] (6.50,40.60) rectangle (8.50,42.60);
\path[ordinary box] (6.50,38.20) rectangle (8.50,40.20);
\path[ordinary box] (8.90,47.80) rectangle (10.90,49.80);
\path[ordinary box] (8.90,45.40) rectangle (10.90,47.40);
\path[ordinary box] (8.90,40.60) rectangle (10.90,42.60);
\path[ordinary box] (8.90,38.20) rectangle (10.90,40.20);
\path[ordinary box] (11.30,47.80) rectangle (13.30,49.80);
\path[ordinary box] (11.30,45.40) rectangle (13.30,47.40);
\path[ordinary box] (11.30,40.60) rectangle (13.30,42.60);
\path[ordinary box] (11.30,38.20) rectangle (13.30,40.20);
\path[ordinary box] (13.70,47.80) rectangle (15.70,49.80);
\path[ordinary box] (13.70,45.40) rectangle (15.70,47.40);
\path[ordinary box] (13.70,40.60) rectangle (15.70,42.60);
\path[ordinary box] (13.70,38.20) rectangle (15.70,40.20);
\path[ordinary box] (16.10,40.60) rectangle (18.10,42.60);
\path[ordinary box] (16.10,38.20) rectangle (18.10,40.20);
\path[ordinary box] (18.50,40.60) rectangle (20.50,42.60);
\path[ordinary box] (18.50,38.20) rectangle (20.50,40.20);
\path[ordinary box] (20.90,40.60) rectangle (22.90,42.60);
\path[ordinary box] (20.90,38.20) rectangle (22.90,40.20);
\path[bar box] (6.50,43.00) rectangle (8.50,45.00);
\node[figure label,font=\fontsize{6.5}{7.0}\selectfont] at (7.50,44.00) {$A$};
\path[bar box] (16.10,43.00) rectangle (18.10,45.00);
\node[figure label,font=\fontsize{6.5}{7.0}\selectfont] at (17.10,44.00) {$C$};
\draw[line width=0.45pt] (1.50,38.00) rectangle (23.10,50.00);
\draw[sepred,line width=0.6pt] (9.18,43.28) -- (10.62,44.72);
\draw[sepred,line width=0.6pt] (9.18,44.72) -- (10.62,43.28);
\draw[sepred,line width=0.6pt] (13.98,43.28) -- (15.42,44.72);
\draw[sepred,line width=0.6pt] (13.98,44.72) -- (15.42,43.28);
\node[figure label,anchor=west,align=left,font=\fontsize{7.2}{8.4}\selectfont] at (24.90,44.00) {\textbf{Tier 1} ($A_x\geq 3,\,C_x\leq w+4$):\\pure-roof cavity; player outside\\$\Rightarrow$ $A\leftarrow,\,C\rightarrow$ blocked};
\path[cut hole] (6.30,21.80) rectangle (8.70,24.20);
\path[cut hole] (8.70,21.80) rectangle (11.10,24.20);
\path[cut hole] (11.10,21.80) rectangle (13.50,24.20);
\path[cut hole] (13.50,21.80) rectangle (15.90,24.20);
\draw[black!10,line width=0.2pt] (3.90,17.00) -- (3.90,29.00);
\draw[black!10,line width=0.2pt] (6.30,17.00) -- (6.30,29.00);
\draw[black!10,line width=0.2pt] (8.70,17.00) -- (8.70,29.00);
\draw[black!10,line width=0.2pt] (11.10,17.00) -- (11.10,29.00);
\draw[black!10,line width=0.2pt] (13.50,17.00) -- (13.50,29.00);
\draw[black!10,line width=0.2pt] (15.90,17.00) -- (15.90,29.00);
\draw[black!10,line width=0.2pt] (18.30,17.00) -- (18.30,29.00);
\draw[black!10,line width=0.2pt] (20.70,17.00) -- (20.70,29.00);
\draw[black!10,line width=0.2pt] (1.50,26.60) -- (23.10,26.60);
\draw[black!10,line width=0.2pt] (1.50,24.20) -- (23.10,24.20);
\draw[black!10,line width=0.2pt] (1.50,21.80) -- (23.10,21.80);
\draw[black!10,line width=0.2pt] (1.50,19.40) -- (23.10,19.40);
\path[ordinary box] (1.70,19.60) rectangle (3.70,21.60);
\path[ordinary box] (1.70,17.20) rectangle (3.70,19.20);
\path[ordinary box] (4.10,19.60) rectangle (6.10,21.60);
\path[ordinary box] (4.10,17.20) rectangle (6.10,19.20);
\path[ordinary box] (6.50,19.60) rectangle (8.50,21.60);
\path[ordinary box] (6.50,17.20) rectangle (8.50,19.20);
\path[ordinary box] (8.90,26.80) rectangle (10.90,28.80);
\path[ordinary box] (8.90,24.40) rectangle (10.90,26.40);
\path[ordinary box] (8.90,19.60) rectangle (10.90,21.60);
\path[ordinary box] (8.90,17.20) rectangle (10.90,19.20);
\path[ordinary box] (11.30,26.80) rectangle (13.30,28.80);
\path[ordinary box] (11.30,24.40) rectangle (13.30,26.40);
\path[ordinary box] (11.30,19.60) rectangle (13.30,21.60);
\path[ordinary box] (11.30,17.20) rectangle (13.30,19.20);
\path[ordinary box] (13.70,26.80) rectangle (15.70,28.80);
\path[ordinary box] (13.70,24.40) rectangle (15.70,26.40);
\path[ordinary box] (13.70,19.60) rectangle (15.70,21.60);
\path[ordinary box] (13.70,17.20) rectangle (15.70,19.20);
\path[ordinary box] (16.10,19.60) rectangle (18.10,21.60);
\path[ordinary box] (16.10,17.20) rectangle (18.10,19.20);
\path[ordinary box] (18.50,19.60) rectangle (20.50,21.60);
\path[ordinary box] (18.50,17.20) rectangle (20.50,19.20);
\path[ordinary box] (20.90,19.60) rectangle (22.90,21.60);
\path[ordinary box] (20.90,17.20) rectangle (22.90,19.20);
\path[bar box] (4.10,22.00) rectangle (6.10,24.00);
\node[figure label,font=\fontsize{6.5}{7.0}\selectfont] at (5.10,23.00) {$A$};
\path[bar box] (6.50,24.40) rectangle (8.50,26.40);
\node[figure label,font=\fontsize{6.5}{7.0}\selectfont] at (7.50,25.40) {$V$};
\path[bar box] (16.10,22.00) rectangle (18.10,24.00);
\node[figure label,font=\fontsize{6.5}{7.0}\selectfont] at (17.10,23.00) {$C$};
\draw[line width=0.45pt] (1.50,17.00) rectangle (23.10,29.00);
\draw[sepred,line width=0.6pt] (6.78,22.28) -- (8.22,23.72);
\draw[sepred,line width=0.6pt] (6.78,23.72) -- (8.22,22.28);
\node[figure label,anchor=west,align=left,font=\fontsize{7.2}{8.4}\selectfont] at (24.90,23.00) {\textbf{Tier 2} ($A_x=2,\,V_y=-1$):\\$V$ caps $x=3$; exits blocked,\\$V\downarrow\notin Q$, $A\rightarrow$ hits Tier 1};
\draw[->,sepred,line width=0.65pt] (12.30,29.60) -- (12.30,37.40);
\node[figure label,anchor=west,font=\fontsize{7.2}{8}\selectfont,text=sepred!90!black] at (13.30,33.50) {push $A$ right};
\draw[black!20,line width=0.4pt] (66.0,11.0) -- (66.0,51.5);
\node[draw,fill=barfill!35,minimum width=6.5mm,minimum height=5.5mm,font=\fontsize{7.8}{8.5}\selectfont] (u) at (73.5,44.00) {$u$};
\node[draw,fill=trainfill!22,minimum width=10.5mm,minimum height=5.2mm,font=\fontsize{7.1}{8}\selectfont] (t1) at (91.0,44.00) {utilities};
\node[draw,fill=trainfill!22,minimum width=10.0mm,minimum height=5.2mm,font=\fontsize{7.1}{8}\selectfont] (t2) at (109.5,44.00) {flip/cor.};
\node[draw,fill=barfill!35,minimum width=6.5mm,minimum height=5.5mm,font=\fontsize{7.8}{8.5}\selectfont] (v) at (127.0,44.00) {$v$};
\draw[motion] (u) -- (t1);
\draw[motion] (t1) -- (t2);
\draw[motion] (t2) -- (v);
\node[figure label,anchor=south,font=\fontsize{7.2}{8.2}\selectfont,text=blue!65!black] at (100.2,47.60) {$i(e,u)=1\;\Rightarrow\;\text{high}\;\Rightarrow\;\text{high}\;\Rightarrow\;i(e,v)=0$};
\node[figure label,anchor=north,font=\fontsize{7.2}{8.2}\selectfont] at (100.2,40.40) {Hence $i(e,u)+i(e,v)\leq 1$ on every edge $e=uv$};
\node[draw,rounded corners=1.5pt,fill=trainfill!20,align=center,minimum width=15mm,minimum height=9.2mm,font=\fontsize{7.2}{8.5}\selectfont] (s0) at (76.50,25.00) {$(1,0)$\\\textbf{$v\to u$}};
\node[draw,rounded corners=1.5pt,fill=reachfill,align=center,minimum width=15mm,minimum height=9.2mm,font=\fontsize{7.2}{8.5}\selectfont] (s1) at (100.20,25.00) {$(0,0)$\\\textbf{keep $v\to u$}};
\node[draw,rounded corners=1.5pt,fill=trainfill!20,align=center,minimum width=15mm,minimum height=9.2mm,font=\fontsize{7.2}{8.5}\selectfont] (s2) at (124.00,25.00) {$(0,1)$\\\textbf{flip $u\to v$}};
\draw[motion] (s0.east) -- (s1.west);
\draw[motion] (s1.east) -- (s2.west);
\node[figure label,anchor=south,font=\fontsize{6.8}{7.5}\selectfont] at (88.35,25.80) {drop};
\node[figure label,anchor=south,font=\fontsize{6.8}{7.5}\selectfont] at (112.1,25.80) {claim};
\node[figure label,anchor=north,align=center,font=\fontsize{7.1}{8.2}\selectfont] at (100.2,19.40) {Single push changes $\leq 1$ edge claim\\$\Rightarrow$ at most one legal NCL reversal};
\node[figure label,anchor=north,font=\fontsize{8.2}{9.5}\selectfont] at (32.5,11.20) {(a)~Two-tier enclosed-cavity exclusion (AND)};
\node[figure label,anchor=north,font=\fontsize{8.2}{9.5}\selectfont] at (100.2,11.20) {(b)~Edge threshold contract \& completion};
\end{tikzpicture}%
  \caption{Direct soundness for Push-$k$S.
    (a)~Two-tier cavity exclusion on thick AND: Tier~1 is a pure-roof enclosed cavity; once Tier~1 is ruled out, Tier~2 (capped by~$V$ at $x=3$) can only be entered from outside, and pushing $A$ right drops straight into Tier~1, making their union unrecoverable.
    (b)~Threshold claims compose along each edge $e=uv$ to enforce $i(e,u)+i(e,v)\leq 1$, permitting asynchronous $(0,0)$ intermediate states; keeping unclaimed edges fixed and flipping only on new claims extracts a legal NCL trajectory.}
  \label{fig:pk-cavity-and-decode}
\end{figure}

\subparagraph*{Decoding asynchronous trajectories via partial-orientation completion.}
During an arbitrary successful Push-$k$S trajectory, boxes along an edge need not move in lockstep: a box near one endpoint can pull back long before the far endpoint advances.
To decode such asynchronous trajectories, we read each vertex's inflow claims at its three \emph{outer port boxes} (where each edge meets the vertex box): for an edge $e$ incident to~$u$ with outward unit vector~$d_u$ and non-inflow slot $X_{\mathrm{out},u}$, set the \emph{inflow claim}
\[
  i(e,u) \;=\; \bigl[\langle X_{e,u} - X_{\mathrm{out},u},\, d_u\rangle \geq 1\bigr] \;\in\; \{0,1\}.
\]
At any state of a successful trajectory, two properties hold simultaneously:
\begin{itemize}
  \item \emph{Every vertex is satisfied by its inflow claims alone.}
    For AND, if $i(e_C,u)=0$, propagating inward along the $C$-branch by the contrapositive of Part~1 of Lemma~\ref{lem:thick-contracts} gives $M_x\leq w+6$; spacing $\geq 2$ gives $C_x\leq w+4$, so Part~2 of Lemma~\ref{lem:thick-contracts} gives $A_x=2$ and $V_y\leq -2$; spacing $\geq 2$ then forces $D_x=0$, $F_{1,x}=-L$ (via the protective chain), $U_{1,y}\leq -2$ (via the protective corner), and $E_y\leq -4$.
    Propagating these near-core thresholds outward along the $A$- and $V$-branches via Part~1 of Lemma~\ref{lem:thick-contracts} yields $i(e_A,u)=i(e_V,u)=1$, so $i(e_C,u)=0 \Rightarrow i(e_A,u)=i(e_V,u)=1$.
    For OR, if $i(e_C,u)=0$, the same inward propagation gives $M_x\leq w+7$ and $C_x\leq w+5$, so Part~3 gives $A_x\leq 2$ or $V_y\leq -2$; spacing $\geq 2$ turns this into $D_x\leq 0$ or $E_y\leq -4$, and propagating outward along the $A$- or $V$-branch gives $i(e_A,u)\vee i(e_V,u)=1$ (branch details in Appendix~\ref{app:pks-comp}).
  \item \emph{No edge claims inflow at both ends.}
    Orienting edge $e=uv$ from $u$ to~$v$, the claim $i(e,u)=1$ is the high predicate at the start of the edge, and $i(e,v)=1$ is the negation of the high predicate at the end of the edge.
    Composing Part~1 of Lemma~\ref{lem:thick-contracts} along all utilities of~$e$ gives $i(e,u)=1 \Rightarrow i(e,v)=0$, so $i(e,u)+i(e,v)\leq 1$ (Figure~\ref{fig:pk-cavity-and-decode}(b)).
\end{itemize}
An edge may temporarily have $i(e,u)=i(e,v)=0$, forming a \emph{partial orientation} of~$G$.
We complete it to a valid NCL trajectory greedily: maintain a full orientation $\rho$ agreeing with every active claim (orienting any unclaimed edge arbitrarily still satisfies every vertex, because adding inflow cannot break a lower bound).
Whenever a single push occurs along the Push-$k$S trajectory, it moves at most one outer port box, changing the claim of at most one edge~$e$: if a claim disappears, keep $\rho$ unchanged; if a new claim $i(e,u)=1$ appears and $\rho$ points away from~$u$, flip $e$ toward~$u$.
Both before and after that single flip, $\rho$ extends a valid partial orientation and is therefore a satisfying NCL orientation.
Since every edge has exactly one active claim in $B_\sigma$ and in $B_\tau$ (by exact order-preserving target matching), the resulting sequence of single-edge reversals runs from $\sigma$ to $\tau$.

\begin{theorem}
\label{thm:push-k-s}
For every fixed $k\geq 1$, Push-$k$S is PSPACE-complete.
\end{theorem}

\begin{proof}
Membership in PSPACE is in Section~\ref{sec:preliminaries}.
Fix $k\geq 1$ and $w=k+1$.
Given a simple, $3$-connected planar AND/OR NCL instance $(G,\sigma,\tau)$, build the wall-free board $\mathcal{R}_k(G,\sigma,\tau)$ with initial configuration $B_W\cup B_\sigma$, target $B_W\cup B_\tau$, and initial player~$p_0$ in the outer empty margin; since $w$ and all core/routing constants are fixed, the board has polynomial size and is built in polynomial time (Appendix~\ref{app:pks-comp}).

\emph{Completeness.}
Every single-edge NCL reversal from $v\to u$ to $u\to v$ is simulated by single-box pushes (legal for all $k\geq 1$) that never touch~$B_W$: run the lose-inflow macro at~$u$, propagate along~$e$ utility by utility to~$v$, and run the gain-inflow macro at~$v$ (Appendix~\ref{app:pks-geom}).
Thickening the AND/OR roofs only lengthens the empty entry tunnel from $(w+4,0)$ (AND) or $(w+5,0)$ (OR) without blocking any pushing cell.
As in Section~\ref{sec:push-k-fs}, the extra pair of flips on every edge lets the player cross every edge between macros, and during a flip macro the player stays on one side of that flip, so its blocked passage ($I\in\{1,2\}$) is never needed (Appendix~\ref{app:pks-comp}).
Every auxiliary box returns to its exact slot in $B_{\rho'}$, so an NCL path from $\sigma$ to $\tau$ yields a Push-$k$S solution.

\emph{Soundness.}
In any Push-$k$S trajectory from $B_W\cup B_\sigma$ to $B_W\cup B_\tau$, every cell of~$W$ lies in a $w\times w$ square in~$W$, so by the freezing rule no box of~$B_W$ ever moves.
Turning $B_W$ back into the walls~$W$ gives a walled board satisfying (C1)--(C3), so Lemma~\ref{lem:scc-transfer} guarantees single pushes, straight-SCC containment, order preservation with spacing $\geq 2$, and exact named target matching for all working boxes.
Lemma~\ref{lem:thick-contracts} and the partial-orientation completion above then extract a valid NCL trajectory from $\sigma$ to $\tau$.
\end{proof}

The freezing rule requires $w = k+1 > k$ and therefore fails at unbounded strength $k=*$, which is why Push-$*$S needed the wall-free train construction of Section~\ref{sec:push-storage}.
Together, Theorems~\ref{thm:push-storage}, \ref{thm:push-star}, \ref{thm:pushpush-storage}, \ref{thm:pushpush-star}, \ref{thm:push-k-fs}, and~\ref{thm:push-k-s} prove Theorems~\ref{thm:star} and~\ref{thm:storage} and complete Table~\ref{tab:classification}.

\FloatBarrier

\phantomsection
\addcontentsline{toc}{section}{References}
\bibliography{paper}
% Secondary technical details.
\appendix

\section{The source problem}
\label{app:push-source}

This appendix reduces standard NCL to the two-page, bounded-nesting, ordered form used in Sections~\ref{sec:push-storage} and~\ref{sec:push-star}.

\begin{proposition}
\label{prop:source-ncl}
There is a constant $m_0$ such that NCL reduces in polynomial time to instances $(G,\sigma,\tau)$ of NCL with wires satisfying:
\begin{enumerate}
  \item $G$ is drawn across a horizontal central row with edges $e_1,\dots,e_n$ crossing it in order: every top vertex is a wire, and every bottom vertex is either a wire or an AND/OR vertex on three consecutive edges $e_i,e_{i+1},e_{i+2}$, with the heavy edge of every AND vertex rightmost ($e_{i+2}$);
  \item vertices in the same half do not cross, and the nesting depth in each half is at most $m_0$;
  \item $\sigma$ and $\tau$ are ordered, and $\tau$ is reachable from $\sigma$ through ordered orientations if and only if $\tau$ is reachable from $\sigma$ through arbitrary satisfying orientations.
\end{enumerate}
\end{proposition}

The reduction proceeds in three steps: drawing a bounded-bandwidth constraint graph in a strip of constant height and planarizing its crossings (Appendix~\ref{app:source-strip}), cutting the drawing along a comb tree into two nested pages (Appendix~\ref{app:source-comb}), and encoding the initial and target orientations by edge cursors so that ordered moves suffice (Appendix~\ref{app:source-ordered}).

\subsection{Bounded-bandwidth strip drawing and planarization}
\label{app:source-strip}

\subparagraph*{Edge weights and vertex constraints.}
In the standard formulation of NCL~\cite{hearn2005ncl,vanDerZanden2015}, every vertex has degree~$3$, every edge has weight $1$ (light) or $2$ (heavy), and every vertex requires total incoming weight at least~$2$.
Two vertex types suffice: an \emph{OR} vertex has three weight-$2$ edges (satisfied when at least one points in), and an \emph{AND} vertex has one weight-$2$ edge and two weight-$1$ edges (satisfied when the heavy edge points in, or both light edges point in).
This agrees with Section~\ref{sec:ncl}, with the additional property that every edge joins either two weight-$2$ ports (OR or AND-heavy) or two weight-$1$ ports (AND-light).

\subparagraph*{Constant-height strip drawing.}
We start from configuration-to-configuration reachability for AND/OR NCL on graphs of bandwidth at most a fixed constant~$\omega$, which is PSPACE-complete~\cite[Theorem~6]{vanDerZanden2015}.
Given such a constraint graph $H_0$ with initial and target orientations $\sigma_0,\tau_0$, we obtain a linear vertex ordering $v_1,\dots,v_N$ with $|i-j|\leq \omega$ for every edge $v_i v_j$ directly from the reduction of~\cite{vanDerZanden2015}, or in polynomial time $O(N^{\omega+1})$ by Saxe's dynamic-programming algorithm~\cite{saxe1980bandwidth}.

Place $v_1,\dots,v_N$ from left to right along the bottom of a horizontal strip, giving each vertex $v_i$ its own constant-width \emph{panel} $P_i$ containing three distinct vertical columns for its three incident half-edges (a self-loop uses two distinct columns of~$P_i$).
Above the vertices, reserve $3(\omega+1)$ horizontal tracks indexed by $(i \bmod (\omega+1),\,s)$ for $s\in\{1,2,3\}$.
Route each edge $v_i v_j$ ($i\leq j$) upward along its column in $P_i$ to track $(i \bmod (\omega+1),\,s)$ (where $s$ is its half-edge slot at~$v_i$), horizontally across to its column in $P_j$, and vertically down to~$v_j$ (Figure~\ref{fig:source-strip}(a)).
Two edges assigned to the same track start at least $\omega+1$ panels apart, and every edge spans at most $\omega$ panels, so horizontal segments on the same track never overlap.
Crossings occur only transversely between vertical segments and horizontal tracks, with at most $3\cdot 3(\omega+1)=O(\omega)$ crossings per panel.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,0.00) rectangle (134.00,41.50);
\draw[guide,black!40] (6.00,8.50) -- (6.00,37.50);
\draw[guide,black!40] (25.00,8.50) -- (25.00,37.50);
\draw[guide,black!40] (44.00,8.50) -- (44.00,37.50);
\draw[guide,black!40] (63.00,8.50) -- (63.00,37.50);
\draw[guide,black!40] (82.00,8.50) -- (82.00,37.50);
\node[figure label,anchor=south] at (15.50,38.30) {\scriptsize $P_1$};
\node[figure label,anchor=south] at (34.50,38.30) {\scriptsize $P_2$};
\node[figure label,anchor=south] at (53.50,38.30) {\scriptsize $P_3$};
\node[figure label,anchor=south] at (72.50,38.30) {\scriptsize $P_4$};
\draw[line width=0.45pt,black!55] (15.50,11.00) -- (10.70,14.80);
\draw[line width=0.45pt,black!55] (15.50,11.00) -- (15.50,14.80);
\draw[line width=0.45pt,black!55] (15.50,11.00) -- (20.30,14.80);
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=3.4mm] at (15.50,11.00) {\tiny $v_1$};
\node[figure label,anchor=north] at (15.50,8.80) {\tiny OR};
\draw[line width=0.45pt,black!55] (34.50,11.00) -- (29.70,14.80);
\draw[line width=0.45pt,black!55] (34.50,11.00) -- (34.50,14.80);
\draw[line width=0.45pt,black!55] (34.50,11.00) -- (39.30,14.80);
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=3.4mm] at (34.50,11.00) {\tiny $v_2$};
\node[figure label,anchor=north] at (34.50,8.80) {\tiny AND};
\draw[line width=0.45pt,black!55] (53.50,11.00) -- (48.70,14.80);
\draw[line width=0.45pt,black!55] (53.50,11.00) -- (53.50,14.80);
\draw[line width=0.45pt,black!55] (53.50,11.00) -- (58.30,14.80);
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=3.4mm] at (53.50,11.00) {\tiny $v_3$};
\node[figure label,anchor=north] at (53.50,8.80) {\tiny AND};
\draw[line width=0.45pt,black!55] (72.50,11.00) -- (67.70,14.80);
\draw[line width=0.45pt,black!55] (72.50,11.00) -- (72.50,14.80);
\draw[line width=0.45pt,black!55] (72.50,11.00) -- (77.30,14.80);
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=3.4mm] at (72.50,11.00) {\tiny $v_4$};
\node[figure label,anchor=north] at (72.50,8.80) {\tiny AND};
\draw[black!15,line width=0.3pt] (4.50,18.50) -- (83.50,18.50);
\draw[black!15,line width=0.3pt] (4.50,22.50) -- (83.50,22.50);
\draw[black!15,line width=0.3pt] (4.50,26.50) -- (83.50,26.50);
\draw[black!15,line width=0.3pt] (4.50,30.50) -- (83.50,30.50);
\draw[black!15,line width=0.3pt] (4.50,34.50) -- (83.50,34.50);
\draw[line width=0.75pt,trainfill!80!black] (10.70,14.80) -- (10.70,34.50) -- (3.50,34.50);
\draw[line width=0.75pt,trainfill!80!black] (77.30,14.80) -- (77.30,34.50) -- (84.50,34.50);
\draw[line width=0.75pt,trainfill!80!black] (15.50,14.80) -- (15.50,30.50) -- (53.50,30.50) -- (53.50,14.80);
\draw[line width=0.75pt,trainfill!80!black] (20.30,14.80) -- (20.30,18.50) -- (29.70,18.50) -- (29.70,14.80);
\draw[line width=0.60pt,barfill!75!black] (34.50,14.80) -- (34.50,26.50) -- (72.50,26.50) -- (72.50,14.80);
\draw[line width=0.60pt,barfill!75!black] (39.30,14.80) -- (39.30,22.50) -- (58.30,22.50) -- (58.30,14.80);
\draw[line width=0.60pt,barfill!75!black] (48.70,14.80) -- (48.70,18.50) -- (67.70,18.50) -- (67.70,14.80);
\draw[draw=sepred,fill=cutfill,fill opacity=0.45,line width=0.45pt] (52.00,17.00) rectangle (55.00,20.00);
\draw[draw=sepred,fill=cutfill,fill opacity=0.45,line width=0.45pt] (56.80,17.00) rectangle (59.80,20.00);
\draw[draw=sepred,fill=cutfill,fill opacity=0.45,line width=0.45pt] (52.00,21.00) rectangle (55.00,24.00);
\draw[draw=sepred,fill=cutfill,fill opacity=0.45,line width=0.45pt] (52.00,25.00) rectangle (55.00,28.00);
\draw[guide,sepred,->] (55.10,26.50) .. controls (85.0,27.0) and (89.0,26.0) .. (94.0,24.5);
\draw[line width=0.35pt] (3.0,18.50) -- (2.0,18.50) -- (2.0,34.50) -- (3.0,34.50);
\node[figure label,rotate=90,anchor=south] at (1.5,26.50) {\scriptsize $\le 3(b{+}1)$};
\node[figure label,anchor=north] at (44.00,4.0) {(a) strip drawing (bandwidth $b$)};
\draw[draw=sepred,fill=cutfill!25,dash pattern=on 2pt off 1.5pt,line width=0.5pt] (97.00,11.50) rectangle (128.00,35.50);
\draw[line width=0.60pt,barfill!75!black] (93.50,23.50) -- (101.00,23.50);
\draw[line width=0.60pt,barfill!75!black] (124.00,23.50) -- (131.50,23.50);
\draw[line width=0.75pt,trainfill!80!black] (112.50,8.50) -- (112.50,15.30);
\draw[line width=0.75pt,trainfill!80!black] (112.50,31.70) -- (112.50,38.50);
\draw[line width=0.5pt,black!65] (101.00,23.50) -- (112.50,31.70);
\draw[line width=0.5pt,black!65] (112.50,31.70) -- (124.00,23.50);
\draw[line width=0.5pt,black!65] (124.00,23.50) -- (112.50,15.30);
\draw[line width=0.5pt,black!65] (112.50,15.30) -- (101.00,23.50);
\draw[line width=0.5pt,black!65] (101.00,23.50) -- (107.30,23.50);
\draw[line width=0.5pt,black!65] (124.00,23.50) -- (117.70,23.50);
\draw[line width=0.5pt,black!65] (112.50,15.30) -- (112.50,19.50);
\draw[line width=0.5pt,black!65] (112.50,31.70) -- (112.50,27.50);
\draw[line width=0.5pt,black!65] (107.30,23.50) -- (112.50,27.50);
\draw[line width=0.5pt,black!65] (112.50,27.50) -- (117.70,23.50);
\draw[line width=0.5pt,black!65] (117.70,23.50) -- (112.50,19.50);
\draw[line width=0.5pt,black!65] (112.50,19.50) -- (107.30,23.50);
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=2.1mm] at (101.00,23.50) {};
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=2.1mm] at (124.00,23.50) {};
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=2.1mm] at (112.50,15.30) {};
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=2.1mm] at (112.50,31.70) {};
\node[circle,draw=black,fill=white,inner sep=0pt,minimum size=1.8mm] at (107.30,23.50) {};
\node[circle,draw=black,fill=white,inner sep=0pt,minimum size=1.8mm] at (117.70,23.50) {};
\node[circle,draw=black,fill=white,inner sep=0pt,minimum size=1.8mm] at (112.50,19.50) {};
\node[circle,draw=black,fill=white,inner sep=0pt,minimum size=1.8mm] at (112.50,27.50) {};
\node[figure label] at (112.50,23.50) {\tiny planar};
\node[figure label,anchor=south] at (112.50,38.70) {\scriptsize $O(1)$ gadget};
\node[figure label,anchor=north] at (112.50,4.0) {(b) crossover replacement};
\end{tikzpicture}%
  \caption{(a)~A bounded-bandwidth constraint graph drawn in a strip of constant height: each vertex $v_i$ sits in a panel $P_i$ with three vertical half-edge columns, and edges route along at most $3(\omega+1)$ horizontal tracks (blue for heavy weight-$2$ edges, orange for light weight-$1$ edges).
    (b)~Each crossing sits in a small disjoint box (red) and is replaced by Hearn and Demaine's constant-size planar crossover gadget~\cite[Theorem~9]{hearn2005ncl}.}
  \label{fig:source-strip}
\end{figure}

\subparagraph*{Planarization.}
Although the source graphs of~\cite[Theorem~6]{vanDerZanden2015} are planar, planarity together with bounded bandwidth does not automatically yield a \emph{planar} drawing inside a strip of constant height (as noted in the proof of~\cite[Theorem~11]{vanDerZanden2015}).
We therefore enclose each crossing in a small disjoint box inside its panel and replace the crossing by Hearn and Demaine's constant-size planar crossover gadget~\cite[Theorem~9]{hearn2005ncl} (Figure~\ref{fig:source-strip}(b)), drawn on a fixed grid template.
To map $\sigma_0$ and $\tau_0$ to the planarized graph $H$, orient all segments of each original edge consistently and choose any valid internal orientation of each constant-size crossover gadget matching its four boundary ports; by~\cite[Theorem~9]{hearn2005ncl}, the resulting orientations $\sigma_H,\tau_H$ preserve reachability.
The planar strip drawing $H$ has two geometric properties, both independent of the input size:
\begin{itemize}
  \item each panel $P_i$ contains at most a constant number $C$ of vertices, edge pieces, and bends;
  \item the entire polyline of every edge of $H$ lies in the union of at most $s = \omega+1$ consecutive panels.
\end{itemize}

\subsection{Comb cut, two-page layout, and heavy-edge placement}
\label{app:source-comb}

\subparagraph*{The comb tree and its contour $\Gamma$.}
Draw a horizontal \emph{trunk} below the strip, completely disjoint from~$H$.
Within each panel $P_i$, perturb vertex $x$-coordinates slightly if needed so all vertices of $H$ have distinct $x$-coordinates and no vertical line through a vertex hits another vertex or bend, then drop a straight vertical \emph{twig} from each vertex of $H$ down to the trunk.
The twigs are pairwise disjoint and may cross edges of $H$ transversely; since $P_i$ has at most $C$ geometric features, the twigs in $P_i$ cross edges of $H$ at most $O(C^2)$ times.

Take a sufficiently thin closed regular neighbourhood of this comb tree, and let $\Gamma$ be its boundary, a simple closed curve (Figure~\ref{fig:source-comb}(a)).
Near each vertex $v$ of $H$ (a leaf of the comb), $\Gamma$ cuts the three edges incident to $v$ once each, in three \emph{consecutive} crossings along~$\Gamma$.
At each transverse intersection between a twig and an edge of $H$, $\Gamma$ cuts that edge twice, once on each side of the twig.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,0.00) rectangle (134.00,44.50);
\draw[line width=1.1pt,black!30] (18.00,11.00) -- (43.00,11.00);
\draw[line width=1.1pt,black!30] (18.00,11.00) -- (18.00,23.00);
\draw[line width=1.1pt,black!30] (43.00,11.00) -- (43.00,30.00);
\node[figure label,anchor=west] at (46.20,11.00) {\scriptsize trunk};
\path[fill=reachfill!45,draw=sepred,line width=0.55pt,rounded corners=1.2mm] (30.50,9.00) -- (16.00,9.00) -- (16.00,19.80) -- (13.80,23.00) -- (14.60,27.20) -- (21.40,27.20) -- (22.20,23.00) -- (20.00,19.80) -- (20.00,13.00) -- (41.00,13.00) -- (41.00,26.80) -- (38.80,30.00) -- (39.60,34.20) -- (46.40,34.20) -- (47.20,30.00) -- (45.00,26.80) -- (45.00,9.00) -- (30.50,9.00) -- cycle;
\node[figure label,text=sepred] at (7.5,24.0) {\scriptsize $\Gamma$};
\draw[line width=0.9pt,black!30] (18.00,11.00) -- (43.00,11.00);
\draw[line width=0.9pt,black!30] (18.00,11.00) -- (18.00,23.00);
\draw[line width=0.9pt,black!30] (43.00,11.00) -- (43.00,30.00);
\draw[line width=0.65pt,barfill!75!black] (18.00,23.00) -- (15.80,26.90) .. controls (12.0,42.5) and (43.0,43.0) .. (43.00,34.10) -- (43.00,30.00);
\draw[line width=0.65pt,barfill!75!black] (18.00,23.00) -- (20.60,26.40) .. controls (25.0,34.5) and (32.5,31.5) .. (38.90,30.20) -- (43.00,30.00);
\draw[line width=0.85pt,trainfill!80!black] (18.00,23.00) -- (22.00,22.50) .. controls (28.0,21.5) and (34.0,19.5) .. (41.00,19.50) -- (45.00,19.50) .. controls (54.0,19.5) and (54.5,29.0) .. (47.10,29.60) -- (43.00,30.00);
\node[circle,draw=black,fill=white,inner sep=0pt,minimum size=3.4mm] at (18.00,23.00) {\tiny $u$};
\node[circle,draw=black,fill=white,inner sep=0pt,minimum size=3.4mm] at (43.00,30.00) {\tiny $v$};
\draw[sepred,line width=0.7pt] (30.50,7.40) -- (30.50,10.60);
\node[figure label,anchor=north,text=sepred] at (30.50,7.10) {\scriptsize cut $\Gamma$ here};
\node[port,draw=sepred] at (15.80,26.90) {};
\node[figure label] at (14.00,28.70) {\tiny $1$};
\node[port,draw=sepred] at (20.60,26.40) {};
\node[figure label] at (20.80,28.60) {\tiny $2$};
\node[port,draw=sepred] at (22.00,22.50) {};
\node[figure label] at (24.20,24.00) {\tiny $3$};
\node[port,draw=sepred] at (41.00,19.50) {};
\node[figure label] at (38.80,17.90) {\tiny $4$};
\node[port,draw=sepred] at (38.90,30.20) {};
\node[figure label] at (36.70,31.70) {\tiny $5$};
\node[port,draw=sepred] at (43.00,34.10) {};
\node[figure label] at (44.80,36.10) {\tiny $6$};
\node[port,draw=sepred] at (47.10,29.60) {};
\node[figure label] at (49.40,31.00) {\tiny $7$};
\node[port,draw=sepred] at (45.00,19.50) {};
\node[figure label] at (47.30,18.00) {\tiny $8$};
\node[figure label,anchor=north] at (31.0,4.0) {(a) comb tree and contour $\Gamma$};
\draw[motion] (58.0,24.0) -- (65.0,24.0);
\node[figure label,anchor=south] at (61.5,24.8) {\scriptsize unroll};
\draw[guide,sepred] (65.8,24.00) -- (133.2,24.00);
\node[figure label,anchor=south west,text=sepred] at (120.4,24.60) {\tiny central row};
\draw[line width=0.85pt,trainfill!80!black] (82.40,24.00) .. controls (82.40,30.50) and (89.60,30.50) .. (89.60,24.00);
\node[circle,draw=black,fill=white,inner sep=0pt,minimum size=1.8mm] at (86.00,28.88) {};
\draw[line width=0.65pt,barfill!75!black] (75.20,24.00) .. controls (75.20,37.00) and (96.80,37.00) .. (96.80,24.00);
\node[circle,draw=black,fill=white,inner sep=0pt,minimum size=1.8mm] at (86.00,33.75) {};
\draw[line width=0.65pt,barfill!75!black] (68.00,24.00) .. controls (68.00,43.50) and (104.00,43.50) .. (104.00,24.00);
\node[circle,draw=black,fill=white,inner sep=0pt,minimum size=1.8mm] at (86.00,38.62) {};
\draw[line width=0.85pt,trainfill!80!black] (111.20,24.00) .. controls (111.20,30.50) and (118.40,30.50) .. (118.40,24.00);
\node[circle,draw=black,fill=white,inner sep=0pt,minimum size=1.8mm] at (114.80,28.88) {};
\draw[line width=0.65pt,barfill!75!black] (68.00,24.00) -- (75.20,16.00);
\draw[line width=0.65pt,barfill!75!black] (75.20,24.00) -- (75.20,16.00);
\draw[line width=0.85pt,trainfill!80!black] (82.40,24.00) -- (75.20,16.00);
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=3.4mm] at (75.20,16.00) {\tiny $u$};
\draw[line width=0.65pt,barfill!75!black] (96.80,24.00) -- (104.00,16.00);
\draw[line width=0.65pt,barfill!75!black] (104.00,24.00) -- (104.00,16.00);
\draw[line width=0.85pt,trainfill!80!black] (111.20,24.00) -- (104.00,16.00);
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=3.4mm] at (104.00,16.00) {\tiny $v$};
\draw[line width=0.85pt,trainfill!80!black] (89.60,24.00) .. controls (89.60,6.50) and (118.40,6.50) .. (118.40,24.00);
\node[circle,draw=black,fill=white,inner sep=0pt,minimum size=1.8mm] at (104.00,10.88) {};
\node[port,draw=sepred] at (68.00,24.00) {};
\node[figure label] at (66.40,25.80) {\tiny $1$};
\node[port,draw=sepred] at (75.20,24.00) {};
\node[figure label] at (73.60,25.80) {\tiny $2$};
\node[port,draw=sepred] at (82.40,24.00) {};
\node[figure label] at (80.80,25.80) {\tiny $3$};
\node[port,draw=sepred] at (89.60,24.00) {};
\node[figure label] at (91.30,25.80) {\tiny $4$};
\node[port,draw=sepred] at (96.80,24.00) {};
\node[figure label] at (95.20,25.80) {\tiny $5$};
\node[port,draw=sepred] at (104.00,24.00) {};
\node[figure label] at (105.70,25.80) {\tiny $6$};
\node[port,draw=sepred] at (111.20,24.00) {};
\node[figure label] at (109.60,25.80) {\tiny $7$};
\node[port,draw=sepred] at (118.40,24.00) {};
\node[figure label] at (120.00,22.00) {\tiny $8$};
\node[figure label,anchor=east] at (132.5,41.2) {\scriptsize outside $\Gamma$ (wires only)};
\node[figure label,anchor=west] at (66.5,8.5) {\scriptsize inside $\Gamma$ (wires \& leaves)};
\node[figure label,anchor=north] at (99.0,4.0) {(b) unrolled two-page layout};
\end{tikzpicture}%
  \caption{From a planar strip drawing to a two-page layout.
    (a)~Two vertices $u,v$ joined by two light edges (orange) and one heavy edge (blue) that crosses the twig of~$v$.
    The comb tree (gray) is surrounded by its thin neighbourhood boundary $\Gamma$ (red), producing eight crossings $1,\dots,8$.
    (b)~Cutting $\Gamma$ on the underside of the trunk and flattening it into the central row yields non-crossing wires in the top half (outside~$\Gamma$) and non-crossing wires plus consecutive three-port vertices in the bottom half (inside~$\Gamma$).}
  \label{fig:source-comb}
\end{figure}

\subparagraph*{Unrolling into two pages.}
Cut $\Gamma$ open along the empty underside of the trunk and flatten it into a horizontal line, the \emph{central row} (Figure~\ref{fig:source-comb}(b)).
Each crossing of $H$ with $\Gamma$ becomes an edge $e_1,\dots,e_n$ (a train) crossing the central row in order:
\begin{itemize}
  \item \emph{Top half (outside $\Gamma$):} every connected component of $H$ outside $\Gamma$ is a sub-arc of an edge of $H$ joining two crossings on $\Gamma$; contracting it gives a degree-$2$ \emph{wire} (requiring at least one incoming edge).
    Because $H$ is planar, these sub-arcs do not cross outside~$\Gamma$, so top-half wires nest like parentheses.
  \item \emph{Bottom half (inside $\Gamma$):} inside the thin neighbourhood of the comb, every component of $H$ is either a short sub-arc crossing a twig (giving a bottom-half wire) or a three-edge star at a leaf (giving an AND or OR vertex on three consecutive crossings $e_i,e_{i+1},e_{i+2}$).
    Planarity again prevents crossings inside~$\Gamma$, so bottom-half vertices nest like parentheses.
\end{itemize}
Each original edge of $H$ leaves both of its endpoint leaves across $\Gamma$ and may cross twigs along the way, so it is subdivided into a chain of $d\geq 2$ trains alternating between top and bottom wires.

\subparagraph*{Putting the heavy edge rightmost.}
At an AND vertex on consecutive ports $(a,b,c)$, we want the heavy edge to occupy the rightmost slot~$c$.
One way is to bend the tip of the twig inside a tiny disc around the vertex so it approaches between the heavy edge and its clockwise neighbour along~$\Gamma$.
Alternatively, a purely discrete cyclic shift on the two-page layout achieves the same effect without modifying the drawing:
if the heavy edge sits at $a$, replace $(a,b,c)$ by five consecutive ports $(a,b,c,m,f)$, add a top wire $m$--$f$ and a bottom wire $a$--$f$, and attach the AND star to $(b,c,m)$ while keeping $a$'s original top wire attached to~$a$ (Figure~\ref{fig:source-shift-and-lift}(a));
symmetrically, if the heavy edge sits at $b$, replace $(a,b,c)$ by $(f,m,a,b,c)$ with top wire $f$--$m$, bottom wire $f$--$c$, and AND star on $(m,a,b)$ (making $b$ rightmost).
Each shift subdivides one original edge by two extra wires, keeps both halves non-crossing, adds at most $2$ ports per AND vertex, and increases nesting depth by at most~$1$.
Call the resulting wire-subdivided graph~$G$.

\subparagraph*{Constant nesting depth $m_0$.}
Because $\Gamma$ is cut along the underside of the trunk, all crossings coming from a single panel $P_i$---including the at most $2$ extra ports per AND vertex added by the discrete cyclic shifts, whose shift wires stay within the same panel---appear in a contiguous interval of at most $B$ ports along the central row, where $B$ is a constant depending only on~$C$ (and thus only on~$\omega$).
Every AND or OR vertex occupies $3$ consecutive ports.
Every wire joins two consecutive $\Gamma$-crossings along some edge of $H$; since the entire polyline of that edge lies in at most $s=\omega+1$ consecutive panels, the two endpoints of any wire are separated by at most $sB$ ports along the central row.
In any strictly nested chain of vertices in the same half, each enclosing wire strictly contains the previous interval and therefore widens the port span by at least~$2$.
Hence the nesting depth in either half is bounded by the constant $m_0 = sB$ (independent of~$N$).

\subsection{Wire subdivision, cursors, and ordered orientations}
\label{app:source-ordered}

It remains to construct ordered orientations $\sigma,\tau$ of $G$ from $\sigma_H,\tau_H$ so that
\begin{align*}
  \tau_H \text{ is reachable from } \sigma_H \text{ in } H
  &\;\Longleftrightarrow\;
  \tau \text{ is reachable from } \sigma \text{ via ordered moves in } G \\
  &\;\Longleftrightarrow\;
  \tau \text{ is reachable from } \sigma \text{ in } G.
\end{align*}
Note first that a self-loop in $H$ contributes its full edge weight to its vertex in either orientation, so flipping a self-loop never affects any constraint.
We may therefore first adjust $\tau_H$ on every self-loop to match $\sigma_H$ (and restore it at the end of a path in~$H$), and keep self-loops fixed when lifting moves.

\subparagraph*{Cursors and canonical ordered encoding.}
Fix an arbitrary ordering $(u,v)$ of the endpoints of each original edge $e$ of $H$; in $G$, $e$ is subdivided into a chain of $d\geq 2$ trains separated by $d-1$ wires.
Number the trains from $u$ to $v$, writing $1$ if a train points toward $v$ and $0$ if it points toward~$u$.
Every wire requires at least one incoming edge, forbidding the adjacent pair $01$; thus every satisfying orientation of the chain has the \emph{cursor form} $1^j 0^{d-j}$ for a unique $j\in\{0,1,\dots,d\}$ (Figure~\ref{fig:pstar-cursor}(a)): $j=d$ supplies $v$, $j=0$ supplies $u$, and $0<j<d$ is \emph{withheld}, supplying neither endpoint.
Reversing one train shifts $j$ by $\pm 1$ while keeping all internal wires satisfied.

Given any satisfying orientation $\rho_H$ of $H$, assign \emph{demands} at each original vertex:
\begin{itemize}
  \item every OR vertex demands all its incoming edges in~$\rho_H$;
  \item every AND vertex demands \emph{only its heavy edge} when its heavy edge points in (local incoming bits $(\iota_r,\iota_l,\iota_m)=100$, where $\iota_r$ is the heavy edge $e_{i+2}$ and $\iota_l,\iota_m$ are the left and middle light edges $e_i,e_{i+1}$), and demands \emph{both light edges} otherwise ($011$).
\end{itemize}
Because a vertex demands only edges pointing into it in~$\rho_H$, at most one endpoint demands any original edge~$e$.
Define the canonical orientation $\rho$ of $G$ by setting $e$'s cursor to $j=d$ if $v$ demands $e$, to $j=0$ if $u$ demands $e$, and to the withheld position $j=1$ if neither endpoint demands $e$ (for a self-loop at an OR vertex, set $j=d$ so one end supplies the OR; a light self-loop at an AND vertex uses both light ports and only supplies weight~$1$, so the heavy edge must point in and the self-loop stays at $j=1$).
Every vertex of $G$ is satisfied in~$\rho$, and every AND vertex has local incoming bits $100$ or $011$, both of which satisfy the ordering condition $\iota_m\leq \iota_l$.
Set $\sigma$ and $\tau$ to the canonical encodings of $\sigma_H$ and~$\tau_H$.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,-0.80) rectangle (134.00,28.00);
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=3.4mm] at (8.00,24.00) {\scriptsize $u$};
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=3.4mm] at (50.50,24.00) {\scriptsize $v$};
\node[port] at (16.50,24.00) {};
\node[port] at (25.00,24.00) {};
\node[port] at (33.50,24.00) {};
\node[port] at (42.00,24.00) {};
\draw[motion] (10.00,24.00) -- (15.30,24.00);
\draw[motion] (17.70,24.00) -- (23.80,24.00);
\draw[motion] (26.20,24.00) -- (32.30,24.00);
\draw[motion] (34.70,24.00) -- (40.80,24.00);
\draw[motion] (43.20,24.00) -- (48.50,24.00);
\node[figure label,anchor=west] at (53.50,24.00) {\scriptsize $j=d$: supplies $v$};
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=3.4mm] at (8.00,16.00) {\scriptsize $u$};
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=3.4mm] at (50.50,16.00) {\scriptsize $v$};
\node[port] at (16.50,16.00) {};
\node[port] at (25.00,16.00) {};
\node[port] at (33.50,16.00) {};
\node[port] at (42.00,16.00) {};
\draw[motion] (10.00,16.00) -- (15.30,16.00);
\draw[motion] (17.70,16.00) -- (23.80,16.00);
\draw[motion] (32.30,16.00) -- (26.20,16.00);
\draw[motion] (40.80,16.00) -- (34.70,16.00);
\draw[motion] (48.50,16.00) -- (43.20,16.00);
\node[figure label,anchor=west] at (53.50,16.00) {\scriptsize $0<j<d$: internal};
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=3.4mm] at (8.00,8.00) {\scriptsize $u$};
\node[circle,draw=black,fill=reachfill,inner sep=0pt,minimum size=3.4mm] at (50.50,8.00) {\scriptsize $v$};
\node[port] at (16.50,8.00) {};
\node[port] at (25.00,8.00) {};
\node[port] at (33.50,8.00) {};
\node[port] at (42.00,8.00) {};
\draw[motion] (15.30,8.00) -- (10.00,8.00);
\draw[motion] (23.80,8.00) -- (17.70,8.00);
\draw[motion] (32.30,8.00) -- (26.20,8.00);
\draw[motion] (40.80,8.00) -- (34.70,8.00);
\draw[motion] (48.50,8.00) -- (43.20,8.00);
\node[figure label,anchor=west] at (53.50,8.00) {\scriptsize $j=0$: supplies $u$};
\node[figure label,anchor=north] at (36.0,3.2) {(a) cursor $1^j 0^{d-j}$ on a subdivided edge};
\node[draw=black,fill=reachfill,line width=0.45pt,inner sep=2.2pt] (a0) at (86.00,16.50) {\scriptsize $100$};
\node[draw=black,fill=white,line width=0.45pt,inner sep=2.2pt] (a1) at (99.50,16.50) {\scriptsize $110$};
\node[draw=black,fill=white,line width=0.45pt,inner sep=2.2pt] (a2) at (113.00,16.50) {\scriptsize $111$};
\node[draw=black,fill=reachfill,line width=0.45pt,inner sep=2.2pt] (a3) at (126.50,16.50) {\scriptsize $011$};
\draw[<->,line width=0.5pt] (a0) -- (a1);
\draw[<->,line width=0.5pt] (a1) -- (a2);
\draw[<->,line width=0.5pt] (a2) -- (a3);
\node[figure label,anchor=south] at (106.25,20.70) {\scriptsize $(\iota_r,\iota_l,\iota_m)$ with $\iota_m\le \iota_l$};
\node[figure label,anchor=north] at (106.25,3.2) {(b) ordered AND transitions};
\end{tikzpicture}%
  \caption{Subdivided edges and ordered AND transitions.
    (a)~Along a chain of $d$ trains between original vertices $u$ and $v$, wire constraints forbid consecutive edges pointing away from each other, so every valid orientation has the cursor form $1^j 0^{d-j}$.
    (b)~Ordered AND transitions used in the completeness lift.}
  \label{fig:pstar-cursor}
\end{figure}

\begin{figure}[htbp]
  \centering
  \input{figures/source-shift-and-lift}
  \caption{(a)~Discrete cyclic shift moving a heavy edge $a$ (blue) to the rightmost slot $m$ of an AND vertex $(b,c,m)$ using two extra wires ($m$--$f$ above, $a$--$f$ below).
    (b)~Lifting a heavy-edge reversal from AND vertex $v$ to AND vertex $u$ through ordered states: prepare $v$ ($B$ then $C$: $100\to 110\to 111$), slide $e$'s cursor from $v$ to $u$ ($v:111\to 011$, $u:011\to 111$), and clean up $u$ ($C'$ then $B'$: $111\to 110\to 100$).}
  \label{fig:source-shift-and-lift}
\end{figure}

\subparagraph*{Completeness (ordered moves in $G$).}
Suppose an NCL move in $H$ reverses an edge $e$ from $v$ to~$u$.
\begin{itemize}
  \item \emph{If $e$ is a light (weight-$1$) edge:} both endpoints are AND vertices.
    Because the orientation is valid both before and after the flip, $u$ lacks $e$ before the flip and $v$ lacks $e$ after the flip, so both $u$ and $v$ must have their heavy edge pointing in throughout.
    Hence both endpoints have canonical demand $100$ before and after the flip, $e$'s cursor stays at $j=1$, and the canonical encoding of $G$ does not change (zero moves).
  \item \emph{If $e$ is a heavy (weight-$2$) edge:} perform three stages (Figure~\ref{fig:source-shift-and-lift}(b)):
    \begin{enumerate}
      \item \emph{Prepare $v$:} if $v$ is an AND vertex losing its heavy edge~$e$, both of its light edges---left light edge $B$ ($e_i$) and middle light edge $C$ ($e_{i+1}$)---must point into $v$ in~$H$.
        Currently neither is demanded at either endpoint, so both sit at $j=1$.
        Slide $B$'s cursor from $1$ to $v$, then slide $C$'s cursor from $1$ to~$v$; $v$'s local state moves $100\to 110\to 111$.
      \item \emph{Slide $e$:} move $e$'s cursor step by step from $v$ to~$u$.
        If $v$ is an AND vertex it moves $111\to 011$, and if $v$ is an OR vertex another incoming edge still supplies it; $u$ moves $011\to 111$ (if AND) or simply gains an incoming edge (if OR).
      \item \emph{Clean up $u$:} if $u$ is an AND vertex that just gained its heavy edge~$e$, retract its middle light edge $C'$'s cursor from $u$ back to~$1$, then retract its left light edge $B'$'s cursor from $u$ back to~$1$; $u$'s local state moves $111\to 110\to 100$.
    \end{enumerate}
    A light edge cannot be both prepared at $v$ and cleaned up at $u$, since that would require it to point into both $v$ and $u$ simultaneously in~$H$.
    Every intermediate AND state lies in $\{100,110,111,011\}$ and is therefore ordered.
\end{itemize}
Concatenating these lifted moves yields an ordered NCL path from $\sigma$ to $\tau$ in~$G$.

\subparagraph*{Soundness (arbitrary moves in $G$).}
Conversely, suppose $\tau$ is reachable from $\sigma$ in $G$ through any sequence of satisfying orientations (not necessarily ordered).
Maintain a recorded orientation $\tilde{\rho}$ of $H$, initialized to~$\sigma_H$.
Along the sequence in $G$, every subdivided chain keeps the cursor form $1^j 0^{d-j}$: for each non-loop edge $e$ between $u$ and $v$, keep $\tilde{\rho}(e)$ unchanged while $0<j<d$, and flip $\tilde{\rho}(e)$ to point into $v$ (respectively~$u$) only when $j$ reaches $d$ (respectively~$0$); keep self-loops at their initial orientation.
At every step, whenever a chain supplies an endpoint $w$ in $G$, the recorded edge $\tilde{\rho}(e)$ already points into $w$ (and every self-loop always contributes its full weight).
Since vertex constraints are monotone and every vertex of $G$ is satisfied, every update of $\tilde{\rho}$ is a valid NCL move in~$H$.

When the sequence reaches $\tau$ in~$G$, every edge demanded by $\tau_H$ has its cursor at the demanding endpoint and therefore already agrees with $\tau_H$ in~$\tilde{\rho}$.
Any remaining edge where $\tilde{\rho}$ differs from $\tau_H$ is undemanded in $\tau_H$ (or a self-loop); flipping these edges one by one to match $\tau_H$ preserves all demands of $\tau_H$ and hence keeps every vertex satisfied.
Thus $\tau_H$ is reachable from $\sigma_H$ in~$H$.

Combining the two directions gives all three equivalences and proves Proposition~\ref{prop:source-ncl}.

\subparagraph*{Further wire subdivisions.}
The cursor encoding and the three-way equivalence above depend only on the property that every original edge of $H$ is subdivided into a chain of $d\geq 2$ trains separated by $d-1$ wires.
Consequently, if we further subdivide wires of the two-page layout---in particular, by applying the partner repair of Lemma~\ref{lem:partner-repair} in Section~\ref{sec:push-star}, which replaces each repaired upper wire by an alternating chain of upper and lower wires---to obtain a refined two-page graph $G'$, applying the exact same canonical cursor encoding to $(\sigma_H,\tau_H)$ on $G'$ produces ordered orientations $\sigma',\tau'$ of $G'$ such that $\tau_H$ is reachable from $\sigma_H$ in $H$ if and only if $\tau'$ is reachable from $\sigma'$ in $G'$ (and if and only if $\tau'$ is reachable from $\sigma'$ via ordered moves in~$G'$).

\section{\texorpdfstring{Details for Push-$*$S}{Details for Push-*S}}
\label{app:push-storage}

This appendix supplies the exact coordinates, scales, separator list, core freezing and hole budgets, track and cut-off case analysis, and canonical moves omitted from Section~\ref{sec:push-storage}.

\subsection{Coordinates, scales, and separators}
\label{app:ps-coords}

Let $n$ be the number of trains (edges of the drawn graph $G$), $n_3\leq n/3$ the number of AND and OR vertices, and $m\leq m_0$ the nesting depth (Appendix~\ref{app:push-source}).
Set
\[
  \bar n = n+1,\qquad q_0 = 512\bar n(m+1),\qquad S = 64\bar n,\qquad Y_1 = 8q_0,
\]
\[
  Y_j = Y_1 S^{2j-2},\qquad L_j = Y_1 S^{2j-1}\quad(1\leq j\leq m),\qquad L_0 = 0,\qquad D = Y_1 S^{2m}.
\]
The board is the rectangle $[0,\bar nD]\times[0,2D]$ with central row $y=D$, and train $e_i$ ($1\leq i\leq n$) on column $x_i=iD$; the player starts at $p_0=(0,0)$.
Every scale $Y_j,L_j,D$ is divisible by $4096$.
For a half $s\in\{\mathrm{top},\mathrm{bot}\}$ and depth $d\in[0,D-1]$, write the physical row as $\mathrm{phys}_{\mathrm{top}}(d)=d$ and $\mathrm{phys}_{\mathrm{bot}}(d)=2D-d$, and let $\eta_{\mathrm{top}}=+1$, $\eta_{\mathrm{bot}}=-1$ be the inward vertical sign.
Since $D=4096(m+1)64^{2m}\bar n^{2m+1}$, the board area $(\bar nD+1)(2D+1)=O\bigl((m+1)^2 64^{4m}\bar n^{4m+3}\bigr)$ is polynomial in $n$ for constant~$m$, and every cell is classified as box or hole in polynomial time.

\subparagraph*{Streets per half.}
Let $\mathcal{L}_s\subseteq\{1,\dots,m\}$ be the set of levels of vertices in half $s$ (every AND or OR vertex lies in the bottom half on three consecutive trains, so it has level~$1$).
The \emph{street rows} of half $s$ are depths $\{0\}\cup\{Y_j, Y_j+2 : j\in\mathcal{L}_s\}$.
Each wire on trains $i<i'$ at level $j$ in half $s$ has two \emph{ends} $(x_i,\varepsilon=+1)$ and $(x_{i'},\varepsilon=-1)$ at depth $Y_j$, where $\varepsilon\in\{+1,-1\}$ points towards its bar; each AND or OR vertex on consecutive trains $c-1,c,c+1$ has two outer ends $(x_{c-1},+1)$ and $(x_{c+1},-1)$ at level~$1$ in the bottom half.
For each such end $(x_i,\varepsilon)$ at level $j$ in half $s$, define its train-corridor column $f=x_i-\varepsilon L_j$ and its bar-corridor column $g=x_i+2\varepsilon$.
For each AND or OR vertex with middle train $x_c$, define its \emph{public columns} $x_c+4,x_c+6$ (and $x_c-2$ for an OR vertex; an AND vertex omits $x_c-2$), and its \emph{private column} $x_c+2$.
The \emph{street columns} of half $s$ consist of the boundary columns $0,\bar nD$, all train columns $x_1,\dots,x_n$, and the auxiliary column set $U_s$ containing every $f,g$ of ends in half $s$ together with (for $s=\mathrm{bot}$) the public and private columns of every AND and OR vertex.
Every street row and street column has an even coordinate, so no two street rows of the same half are adjacent and no two street columns of the same half are adjacent.

\subparagraph*{Fixed corridors and private branches.}
The board starts full of boxes (or walls in Section~\ref{sec:push-walls}) except for the following holes:
\begin{itemize}
  \item \emph{Frame:} rows $0,2D$ and columns $0,\bar nD$.
  \item \emph{Train and bar corridors:} at every wire or outer AND/OR end $(x_i,\varepsilon)$ at level $j$ in half $s$, the vertical leg on column $f=x_i-\varepsilon L_j$ at depths $1,\dots,Y_j+2$, the horizontal leg at depth $Y_j+2$ strictly between $f$ and $x_i$, and the bar corridor on column $g=x_i+2\varepsilon$ at depths $1,\dots,Y_j-1$.
  \item \emph{Public columns and private branches:} at every bottom AND or OR vertex with middle train $x_c$ (working row $y_1=2D-Y_1$), each public column ($x_c-2,x_c+4,x_c+6$ for OR; $x_c+4,x_c+6$ for AND) is empty at depths $1,\dots,Y_1-1$, and the \emph{private branch} consists of the three holes
    \[
      N = \{(x_c+2, y_1-1),\; (x_c+1, y_1-2),\; (x_c+2, y_1-2)\}
    \]
    (depths $Y_1+1$ and $Y_1+2$).
\end{itemize}

\subparagraph*{Canonical working holes of $B_\rho$.}
Given an ordered satisfying orientation $\rho$, the working holes of $B_\rho$ are as follows:
\begin{itemize}
  \item \emph{Wire and outer AND/OR ends:} at each end $(x_i,\varepsilon)$ on working row $y=\mathrm{phys}_s(Y_j)$, include the three-cell \emph{pocket} $\{(x_i,y),\,(x_i,y+\eta_s),\,(x_i+\varepsilon,y)\}$.
    Add $(x_i,y+2\eta_s)$ if $e_i$ points into this end, and add $(x_i+2\varepsilon,y)$ if the bar points into this end (for a wire, its bar points into its left end iff the left edge does not point in; for an AND or OR vertex, the left or right bar points into its outer pocket iff $e_{c-1}$ or $e_{c+1}$ does not point into the vertex).
  \item \emph{AND and OR cores:} at a vertex with middle train $x_c$ and working row $y_1=2D-Y_1$, set $\kappa=4$ for OR and $\kappa=2$ for AND.
    Let $l=1$ if $e_{c-1}$ points in and $l=2$ otherwise; $v=2$ if $e_c$ points in and $v=1$ otherwise; $r=1$ and $p=4$ if $e_{c+1}$ points in, and $r=2$ and $p=0$ otherwise.
    Include the middle-train holes $(x_c,y_1-1),\dots,(x_c,y_1-v)$, the core gap $I_G=\{(x_c+\delta,y_1):\delta\in[l-\kappa+1,p]\}$, and the relay gap $I_J=\{(x_c+\delta,y_1):\delta\in[p+2,7-r]\}$.
\end{itemize}
On the working row of an AND or OR vertex (strictly between $x_{c-1}$ and $x_{c+1}$, length $2D-1$), the remaining occupied cells form three runs: the left bar of length $D-\kappa$ on $[x_{c-1}+l+1,\,x_c+l-\kappa]$, the single-box short bar at $x_c+p+1$, and the right bar of length $D-8$ on $[x_c+8-r,\,x_{c+1}-r-1]$, leaving $(2D-1)-(D-\kappa)-1-(D-8)=\kappa+6$ holes.
Since $\rho$ is ordered and satisfying, $I_G$ and $I_J$ are nonempty in $B_\rho$: for OR, $l-\kappa+1\leq -1\leq p$; for AND, $p=0$ forces $e_{c-1}$ and $e_c$ to point in, so $l=1$ and $I_G=\{x_c\}$.
Each ordinary train has length $y_B-y_T-4$ (where $y_T,y_B$ are its two working rows), each middle train has length $y_1-y_T-4$, and each wire bar between $x_a$ and $x_b$ has length $x_b-x_a-4$, independent of~$\rho$.
Hence all $B_\rho$ have equal size.

\subparagraph*{Separators (wall-free board of Section~\ref{sec:push-no-walls}).}
When walls become boxes, we add five families of single-cell holes:
\begin{enumerate}
  \item \emph{Central-row separators:} $(x,D)$ for every $x\in U_{\mathrm{top}}\cup U_{\mathrm{bot}}$.
  \item \emph{Wide-gap horizontal separators:} in each half $s$, on every street row at depth $d\in\{Y_j,Y_j+2:j\in\mathcal{L}_s\}$ and for every pair of consecutive street columns $a<b$ of half $s$ with $b-a>L_m$, place a hole at the even-rounded midpoint $(2\lfloor(a+b)/4\rfloor,\mathrm{phys}_s(d))$, unless that midpoint lies on a bar track.
  \item \emph{Inter-level vertical separators:} in each half $s$, for every column $x\in U_s$ belonging to a level-$j$ vertex with $j<m$ (including the public and private columns of AND and OR vertices, which have level~$1$), place a hole at $(x,\mathrm{phys}_s((Y_j+Y_{j+1})/2))$.
  \item \emph{Local horizontal separators next to trains:} for each wire or outer AND/OR end $(x_i,\varepsilon)$ at level $j$ in half $s$ with $f=x_i-\varepsilon L_j$, place a hole at $((f+x_i)/2,\mathrm{phys}_s(d))$ on every street row of half $s$ at depth $0<d\leq Y_j$, and place a hole at $(x_i+\varepsilon,\mathrm{phys}_s(d))$ on every street row of half $s$ at depth $0<d<Y_j$.
  \item \emph{Half-depth core separators:} for each AND or OR vertex with middle train $x_c$, place holes at $(x_c,2D-Y_1/2)$ and $(x_c+2,2D-Y_1/2)$.
\end{enumerate}
Every hole of $B_\tau$ lies on a street of its half or on the central row in a column of $U_{\mathrm{top}}\cup U_{\mathrm{bot}}$, and no separator is adjacent to a hole off its own street, so the backward pull induction of Section~\ref{sec:push-no-walls} applies directly.

\subsection{Hole budgets, core freezing, and deep crossings}
\label{app:ps-bg}

\subparagraph*{Global hole budgets and scale inequalities.}
For $1\leq j\leq m$, define the global hole budgets
\[
  b_j = q_0 + 8\bar n(Y_j+L_j+10),\qquad K_j = q_0 + 4n(Y_j+2) + 2nL_{j-1}.
\]
Because $q_0\geq 2048$, $S\geq 128$, and $Y_j\geq 8q_0\geq 16384$, we have $q_0/Y_j\leq 1/8$, $16/Y_j\leq 1/8$, and $L_{j-1}/Y_j\leq 1/S$, yielding four bounds:
\begin{enumerate}
  \item $Y_1/2 = 4q_0 > q_0$.
  \item $K_j/Y_j \leq 1/8 + 5n + 2n/S < 16\bar n = L_j/(4Y_j)$, so $K_j < L_j/4 < L_j/2$; also $L_j/4 = 16\bar n Y_j > L_{j-1}+12$, giving $L_j/2 - L_{j-1} - 12 > K_j$.
  \item $b_j/Y_j \leq 1/8 + 8\bar n(S+1+1/8) = 512\bar n^2 + 9\bar n + 1/8 < S^2/4$ and $(Y_j+4b_j+16)/Y_j < 4096\bar n^2 = S^2 = Y_{j+1}/Y_j$, so $(Y_{j+1}-Y_j)/2 - 2 > 2b_j + 6 > b_j$.
  \item $4(b_m+L_m+10)/Y_m < 4096\bar n^2 = D/Y_m$, so $D > 4(b_m+L_m+10)$, and in particular $D-L_m > b_m$ and $(D-2L_m)/2 - 1 > b_m$.
\end{enumerate}
Outside the frame, corridors, horizontal legs, and public columns, the board contains at most $4m(4n+1)$ wide-gap separators, $8nm$ local separators, $5n$ inter-level separators, $5n$ central-row separators, $5n_3$ half-depth separators and private-branch holes, and $10n+10n_3$ working holes, totalling strictly fewer than $q_0$.
Initially, all $2n$ train corridors and horizontal legs, $2n$ bar corridors, and at most $3n_3\leq n$ public columns contribute at most $5n(Y_m+2)+2nL_m$ holes, so the total interior hole count is $b < q_0 + 5n(Y_m+2) + 2nL_m < b_m$.
Thus every central-row separator lies at distance at least $D-L_m > b_m > b$ from the frame, and every wide-gap separator lies at distance at least $(D-2L_m)/2 - 1 > b_m > b$ from the ends of its gap.

\subparagraph*{Stage budgets and bar-corridor shielding.}
At the start of stage $j$ ($j=m,\dots,1$), all corridors of levels $>j$ are already in $A$, so the holes outside $A$ number fewer than $q_0 + 5n(Y_j+2) + 2nL_j < b_j$.
For $j<m$, the segment of each level-$j$ column $x\in U_s$ strictly between depth $Y_j+2$ and depth $Y_{j+1}$ (or the central row $D$ if $j$ is the deepest level of half~$s$) crosses no street rows (so its side neighbours are off the streets and fixed); its inter-level separator lies at distance at least $(Y_{j+1}-Y_j)/2 - 2 > b_j$ from both endpoints, so it is blocking by the along-segment version of Lemma~\ref{lem:hole-radius} and fixes that segment (for $j=m$, the central-row separator already fixed the segment strictly between $Y_m+2$ and~$D$).
On each level-$j$ bar-corridor column $g=x_i+2\varepsilon$, the crossing box $(g,\mathrm{phys}_s(Y_j+2))$ is then backed vertically by the fixed box at depth $Y_j+3$ and horizontally by the wide-gap box $(x_i+3\varepsilon,\mathrm{phys}_s(Y_j+2))$ fixed in the long-segments step, while $(g,\mathrm{phys}_s(Y_j+1))$ has off-street horizontal neighbours and $(x_i+\varepsilon,\mathrm{phys}_s(Y_j+2))$ has off-street vertical neighbours; thus none of these three boxes can be the first to move, which closes the train end of the level-$j$ horizontal corridor leg.
After the level-$j$ train corridors and horizontal legs join $A$, the remaining corridors outside $A$ consist of at most $3n$ bar and public corridors of depth at most $Y_j-1$ and at most $2n$ shallower train corridors and legs of depth at most $Y_{j-1}+2$ and length at most $L_{j-1}$ (zero when $j=1$).
Since $2(Y_{j-1}+2)\leq Y_j+2$ for $j>1$, the remaining holes outside $A$ number fewer than $K_j$.
Each level-$j$ midpoint separator $((f+x_i)/2,\mathrm{phys}_s(d))$ ($d\leq Y_j$) lies at distance $L_j/2 > K_j$ from $f$ and $x_i$, so it is blocking and fixes the entire segment between $f$ and $x_i$ on row $\mathrm{phys}_s(d)$.

On any shallower street row $d<Y_j$ crossing a level-$j$ train $x_i$ and its bar corridor $g=x_i+2\varepsilon$, the cell $(x_i-\varepsilon,\mathrm{phys}_s(d))$ was just fixed, and the cell $(x_i+3\varepsilon,\mathrm{phys}_s(d))$ on the far side of the bar corridor lies in a wide gap already fixed in the long-segments step (no shallower bar spans across $(x_i+2\varepsilon,\mathrm{phys}_s(d))$ because vertices nested inside level~$j$ lie strictly between $x_i$ and its partner).
Moreover, the single cell $(x_i+\varepsilon,\mathrm{phys}_s(d))$ is a hole whose vertical neighbours are off the streets and fixed.
Therefore no horizontal push can move a box into $(x_i+\varepsilon,\mathrm{phys}_s(d))$ or into the bar corridor $(x_i+2\varepsilon,\mathrm{phys}_s(d))$ (pushing from the train side requires standing on or pushing $(x_i-\varepsilon,\mathrm{phys}_s(d))$, and pushing from the far side requires standing on or pushing $(x_i+3\varepsilon,\mathrm{phys}_s(d))$), and no vertical push can enter the bar corridor from its working row, since that would require standing on $(g,\mathrm{phys}_s(Y_j+1))$, whose box was fixed in the closing step above.
Thus every level-$j$ bar corridor and every adjacent hole $(x_i+\varepsilon,\mathrm{phys}_s(d))$ stays empty; adding the bar corridors to $A$ reduces the holes outside $A$ below $b_{j-1}$ for $j>1$ (and below $q_0$ once the level-$1$ public columns also join $A$).

\subparagraph*{Core freezing.}
Fix an AND or OR vertex in the bottom half with middle train $x_c$ and working row $y_1=2D-Y_1$ (depth $Y_1$).
We use local column offsets $\delta=x-x_c$ and depth $d=2D-y$.
In the long-segments step, the wide gaps on street row $d=Y_1+2$ fixed $(+7,Y_1+2)$, together with $(-3,Y_1+2)$ for an OR vertex and $(-1,Y_1+2)$ for an AND vertex (for AND, column $-2$ is off the streets, so the wide gap reaches column~$0$).
In the level-$1$ closing step, the inter-level (or central-row) separators fixed every public column ($+4,+6$, and $-2$ for OR) and the private column $+2$ from depth $Y_1+3$ down to its separator.
Now consider the set $F_{\mathrm{core}}$ of initial boxes consisting of:
\begin{itemize}
  \item on row $d=Y_1+2$: offsets $[+3,+6]$, and for OR also $[-2,-1]$;
  \item on each public column ($+4,+6$, and $-2$ for OR): depths $Y_1+1$ and $Y_1+2$.
\end{itemize}
Every maximal horizontal segment of $F_{\mathrm{core}}$ has an endpoint adjacent to a fixed box ($(+7,Y_1+2)$, $(-3,Y_1+2)$, or an off-street box at depth $Y_1+1$), and every maximal vertical segment of $F_{\mathrm{core}}$ has an endpoint adjacent to a fixed box (at depth $Y_1+3$, or an off-street box at columns $-1,+3,+5$).
Consider the hypothetical first push in $\pi$ that moves a box of $F_{\mathrm{core}}$: the player cannot start inside the still-full set $F_{\mathrm{core}}$, pushing along a maximal segment towards its fixed neighbour would push that fixed box, and pushing away from it would require standing on or pushing that fixed box.
Hence no box of $F_{\mathrm{core}}$ ever moves.
In particular, every public column is backed at depth $Y_1+1$ by a fixed box of $F_{\mathrm{core}}$ and has no crossing street rows at depths $1,\dots,Y_1-1$, so no box can enter it; all public columns stay empty and join $A$ at the end of level~$1$.

At this point $A$ contains the frame, every train and bar corridor, and every public column, leaving fewer than $q_0$ holes outside $A$.
On columns $0$ (middle train) and $+2$ (private column), at depths $1,\dots,Y_1-1$, there are no crossing street rows (the shallowest street row is $Y_1$), so all side neighbours are off the streets and fixed.
Each column segment starts full of boxes except for its single half-depth separator at depth $Y_1/2 = 4q_0 > q_0$.
By Lemma~\ref{lem:hole-radius} along each segment, both half-depth separators are blocking, fixing every box on columns $0$ and $+2$ at depths $1,\dots,Y_1-1$.
Finally, no box can enter the private branch $N=\{(+2,Y_1+1),(+1,Y_1+2),(+2,Y_1+2)\}$:
cell $(+2,Y_1+1)$ has off-street fixed horizontal neighbours $(+1,Y_1+1)$ and $(+3,Y_1+1)$;
column $+2$ is bounded by the just-fixed $(+2,Y_1-1)$ (blocking pushes from depth $Y_1$ into $N$) and fixed $(+2,Y_1+3)$;
cell $(+1,Y_1+2)$ has off-street fixed vertical neighbours $(+1,Y_1+1)$ and $(+1,Y_1+3)$;
and row $Y_1+2$ is bounded on the right by fixed $(+3,Y_1+2)\in F_{\mathrm{core}}$ and on the left by fixed $(-1,Y_1+2)$ (blocking pushes from column~$0$ into $N$).
Thus $N$ stays empty as well.

\subparagraph*{Deep crossings and remaining deep segments.}
With fewer than $q_0$ holes remaining outside~$A$, consider any cell that lies either (i)~at a deep crossing $(x,\mathrm{phys}_s(d))$ where a deeper street row $d\in\{Y_{j'},Y_{j'}+2\}$ ($j'>j$) crosses a level-$j$ train $x_i$, or where a level-$j'$ bar row $Y_{j'}$ crosses an inner column $x\in U_s$ of level $j<j'$, or (ii)~on a level-$j$ ($j<m$) column $x\in U_s$ strictly between its inter-level separator at depth $(Y_j+Y_{j+1})/2$ and the central row~$D$.
Every such cell lies at Manhattan distance at least $\min((Y_{j+1}-Y_j)/2-2,\,D-2L_m,\,D-Y_m-2) > q_0$ from the frame, from every corridor, and from every public column (a level-$j'$ horizontal corridor leg runs away from its bar and hence stays at distance at least $D-L_j>q_0$ from every inner column~$x$).
Since every such cell starts occupied, Lemma~\ref{lem:hole-radius} implies that the player never enters it, so it stays occupied throughout~$\pi$.
In particular:
\begin{itemize}
  \item Every deep crossing on a bar (meeting an inner train or an inner column $x\in U_s$) and every deeper street-row cell $(x_i,\mathrm{phys}_s(d))$ ($d\in\{Y_{j'},Y_{j'}+2\}$, $j'>j$) on a level-$j$ train stays occupied throughout~$\pi$, while still allowing the bar or train to shift boxes across it (so its cell occupancy is preserved, not box identity).
  \item On each level-$j$ ($j<m$) column $x\in U_s$, because every cell strictly between its blocking inter-level separator and blocking central-row separator stays occupied, no vertical push along $x$ can move any box in that interval (any such push would fill one of the two blocking separators).
    Hence every off-row background box on $x$ in that interval is fixed by identity; and on every deeper non-bar street row (such as depth $Y_{j'}+2$ with $j'>j$, or depth $Y_{j'}$ outside level-$j'$ bars), the crossing boxes at $x$ and the background boxes between a level-$j$ train and its level-$j$ columns are backed horizontally by the fixed wide gaps on one side and the permanently occupied train cell $(x_i,\mathrm{phys}_s(d))$ on the other (and vertically by fixed boxes or off-street neighbours), so by the first-move argument they are fixed by identity as well.
\end{itemize}
Every background box off the tracks is now fixed by identity and no hole off the tracks is ever filled, completing the proof of Lemma~\ref{lem:push-background}.

\subsection{Soundness: cut-off cases}
\label{app:ps-sound}

\subparagraph*{Parameters along a trajectory.}
By the \emph{Tracks} paragraph of Section~\ref{sec:push-walls} (and Lemma~\ref{lem:push-background} without walls), every run of boxes on a track keeps its exact length throughout $\pi$ and consecutive runs never merge.
This gives the following parameter identities at every configuration along $\pi$:
\begin{itemize}
  \item \emph{Wire bar:} the hole counts $h_l,h_r\geq 0$ at its two ends satisfy $h_l+h_r=3$.
  \item \emph{Ordinary train $x_i$} (working rows $y_T,y_B$): let $a_T=(\text{top cell of train})-y_T$ and $a_B=y_B-(\text{bottom cell of train})$.
    Train length $y_B-y_T-4$ gives $a_T+a_B=5$, while non-merging with the outer extensions (shifted inward by $t_T,t_B\geq 0$) gives $a_T\geq t_T+1\geq 1$ and $a_B\geq t_B+1\geq 1$.
    Along $\pi$, the shifts always satisfy $t_T\leq 2$ and $t_B\leq 2$: since $a_T\leq 4$ (from $a_T+a_B=5,a_B\geq 1$), we have $t_T\leq 3$, and if $t_T$ ever reached $3$ for the first time, the push shifting the top extension from $t_T=2$ to $t_T=3$ would leave the player above the extension (at $(x_i,3)$) outside the top gap, which would then be the single cell $(x_i,y_T+3)$ (as $a_T=4$).
    Because $y_T$ is even, $y_T+3$ is odd and lies off all street rows (its horizontal neighbours are walls or fixed background), while the extension at $y_T+2$ and the train at $y_T+4$ bound it vertically; no later push from outside can move the extension back up, so $t_T=3$ would persist to the end of $\pi$, contradicting $t_T=0$ in $B_\tau$.
    Symmetrically $t_B\leq 2$.
    Since $t_T\leq 2$, the top gap $[y_T+t_T,\,y_T+a_T-1]$ reaches the train corridor at depth $y_T+2$ iff $a_T\geq 3$ (equivalently $a_B\leq 2$), and symmetrically the bottom gap reaches its train corridor iff $a_B\geq 3$; thus the train points into its top end iff $a_T\geq 3$ and into its bottom end iff $a_B\geq 3$.
  \item \emph{Middle train $x_c$} (top working row $y_T$, bottom working row $y_1=2D-Y_1$): with $a_T=(\text{top cell of train})-y_T$ and $v\geq 0$ holes directly above $y_1$, train length $y_1-y_T-4$ gives $a_T+v=4$ (with $a_T\geq t_T+1\geq 1$).
    Since $a_T\leq 4$, the exact same enclosure argument gives $t_T\leq 2$ throughout $\pi$, so the middle train points up iff $a_T\geq 3$ ($v\leq 1$) and into the bottom core iff $v\geq 2$ ($a_T\leq 2$).
  \item \emph{AND or OR working row:} with $l,r\geq 0$ holes at the left and right outer ends and the single-box short bar at $x_c+p+1$, non-emptiness of $I_G=[l-\kappa+1,p]$ and $I_J=[p+2,7-r]$ gives $p\geq l-\kappa+1$ and $p+r\leq 5$.
\end{itemize}

\subparagraph*{Cut-off invariants and exhaustive case analysis.}
Consider the four cut-off conditions below, each paired with the requirement that the player stands \emph{outside} the listed cut-off region:
\begin{enumerate}
  \item[$\mathcal{T}_{\mathrm{pkt}}$] \emph{Ordinary pocket} ($a\leq 2$ and $h\leq 1$ at a wire or outer AND/OR end): the train gap $[t,a-1]\subseteq[0,1]$ misses the train corridor at depth offset $+2$, and the bar gap (at most $1$ cell) misses the bar corridor at horizontal offset $+2$.
    The cut-off region is the union of the train gap and bar gap (when $t=1$, the extension box at the corner splits this union into at most two components, neither connected to the frame or any public column, and the player stands outside both).
  \item[$\mathcal{T}_{\mathrm{OR}}$] \emph{OR core} ($l\geq 2$, $p\leq 3$, $v\leq 1$): the nonempty core $I_G=[l-3,p]\subseteq[-1,3]$ misses all three public columns $-2,4,6$; $I_G\neq\emptyset$ implies $p\geq -1$, so $I_J=[p+2,7-r]$ starts at $\geq 1$ and misses column~$0$; and $v\leq 1$ disconnects the middle-train gap $V$ from the private branch $N$.
    The cut-off region is $I_G\cup V$ (plus $N$ if $2\in I_G$; if $2\notin I_G$, then $N$ is separated from $I_G\cup V$).
  \item[$\mathcal{T}_{\mathrm{mid}}$] \emph{AND core without middle} ($p\leq 3$, $v\leq 1$): since $\kappa=2$, $I_G=[l-1,p]\subseteq[-1,3]$ misses both public columns $4,6$, and the same region as in $\mathcal{T}_{\mathrm{OR}}$ is cut off.
  \item[$\mathcal{T}_{\mathrm{left}}$] \emph{AND core without left} ($p\leq 3$, $l\geq 2$): $I_G=[l-1,p]\subseteq[1,3]$, so the left bar occupies column~$0$, blocking $V$ from reaching $I_G$ even if $v\geq 2$; moreover $I_G\neq\emptyset$ gives $p\geq 1$, so $I_J=[p+2,7-r]$ starts at $\geq 3$ and misses private column~$2$.
    If $2\in I_G$, the cut-off region is $I_G\cup N$ (plus $V$ if $v\geq 2$); if $2\notin I_G$, it is $I_G$ alone.
\end{enumerate}
In every one of $\mathcal{T}_{\mathrm{pkt}},\mathcal{T}_{\mathrm{OR}},\mathcal{T}_{\mathrm{mid}},\mathcal{T}_{\mathrm{left}}$, the cut-off region has no path of holes to the frame or to any public column, and breaking any defining inequality requires pushing a train, bar, short bar, or extension \emph{away} from the cut-off region, which is only possible from inside it.
Any push from outside only moves those runs further in, preserving the condition and keeping the player outside.
Because $B_\tau$ is ordered and satisfying, it avoids all four conditions ($\mathcal{T}_{\mathrm{pkt}}$ fails at every pocket; in an OR, either $p=4$, or $p=0$ with $l=1$ or $v=2$; in an AND, either $p=4$, or $p=0$ with $l=1$ and $v=2$).

At the first vertex $u$ violated during $\pi$, the reversing push moved the train of an edge $e$ towards $u$ from its far endpoint, leaving the player outside~$u$.
Every case hits one of the four conditions:
\begin{itemize}
  \item \emph{Wire:} neither train points in ($a_l,a_r\leq 2$). Since $h_l+h_r=3$, at least one end has $h\leq 1$, hitting~$\mathcal{T}_{\mathrm{pkt}}$.
  \item \emph{OR:} all three edges point away ($a_l,a_r\leq 2$ and $v\leq 1$).
    If $l\leq 1$ or $r\leq 1$, that outer pocket hits $\mathcal{T}_{\mathrm{pkt}}$; otherwise $l,r\geq 2$, and $p+r\leq 5$ gives $p\leq 3$, hitting~$\mathcal{T}_{\mathrm{OR}}$.
  \item \emph{AND:} the heavy edge points away ($a_r\leq 2$) and at least one light edge points away ($a_l\leq 2$ or $v\leq 1$).
    If $r\leq 1$, the right pocket hits $\mathcal{T}_{\mathrm{pkt}}$; otherwise $r\geq 2$, so $p+r\leq 5$ gives $p\leq 3$.
    If $v\leq 1$, this hits $\mathcal{T}_{\mathrm{mid}}$; otherwise $a_l\leq 2$, and then $l\leq 1$ hits $\mathcal{T}_{\mathrm{pkt}}$ on the left while $l\geq 2$ hits $\mathcal{T}_{\mathrm{left}}$.
\end{itemize}
This contradiction completes the proof of Lemma~\ref{lem:push-sound}.

\subsection{Completeness: reversing edges}
\label{app:ps-complete}

To prove Lemma~\ref{lem:push-complete}, we simulate one ordered step $\rho\to\rho'$ reversing an edge $e$ from its old endpoint $u$ to its new endpoint $w$, moving from $(p_0,B_\rho)$ to $(p_0,B_{\rho'})$ by pushing only trains, bars, and short bars (so the same trajectory works with and without walls).

Each basic move starts and ends on the empty frame at $p_0$:
shifting a train, wire bar, or outer AND/OR bar takes $1$ push from an open pocket or core (returning via the same or newly opened corridor), while shifting the single-box short bar between $p=0$ and $p=4$ takes $4$ consecutive pushes (from $(x_c,y_1)\in I_G$ right to $p=4$ when $r=1$, returning via $+4$; or from $(x_c+6,y_1)\in I_J$ left to $p=0$ via $+6$, returning via $+4$).
To reverse $e$ from $u$ to $w$, first retract any internal bar at $u$, next push $e$'s train $1$ cell away from $w$ towards $u$, and finally advance any internal bar at $w$:
\begin{center}
  \footnotesize
  \setlength{\tabcolsep}{5pt}
  \begin{tabular}{@{}lll@{}}
    \toprule
    Role of $e$ & Before pushing $e$ (at losing $u$) & After pushing $e$ (at gaining $w$) \\
    \midrule
    Wire, left & flip bar to point left & flip bar to point right \\
    Wire, right & none & none \\
    AND/OR, $e_{c-1}$ & retract left ($l:1\to 2$) & advance left ($l:2\to 1$) \\
    AND/OR, $e_c$ & none & none \\
    AND/OR, $e_{c+1}$ & retract short ($4\to 0$), right ($1\to 2$) & advance right ($2\to 1$), short ($0\to 4$) \\
    \bottomrule
  \end{tabular}
\end{center}
Every move enters an open pocket or core.
At a wire, satisfaction of $\rho$ and $\rho'$ keeps the opposite edge pointing in whenever the bar flips, and keeps $w$'s pocket open via its bar before $e$'s train is pushed.
At an AND or OR vertex:
\begin{itemize}
  \item outer pockets are opened by their train corridors when retracting $r$ or $l$, and by their bar corridors before pushing $e$'s train; advancing $r$ and retracting $p$ enter $I_J$ directly via public columns $+4$ and $+6$;
  \item advancing $l$ (at $w$), pushing the middle train $e_c$ up from $(x_c,y_1-1)$ (at $w$), and advancing $p$ (at $w$) all enter $I_G$ (with $(x_c,y_1)\in I_G$ whenever $p=0$ or when pushing $e_c$ or advancing $p$): whenever $p=4$, public column $+4$ opens $I_G$; when $p=0$, an OR with $l=1$ uses public column $-2$, and otherwise $v=2$ gives the route $+4\to I_J\to N\to V\to(x_c,y_1)\in I_G$.
    Satisfaction and orderedness of $\rho$ and $\rho'$ guarantee that an AND vertex never needs $I_G$ with $l=2,p=0$: before gaining $e_{c-1}$, the AND is satisfied without it, so its heavy edge $e_{c+1}$ points in and $p=4$; acquiring $e_c$ forces $e_{c-1}$ to point in, so $l=1$, and $e_{c+1}$ already points in, so $p=4$; and advancing $p$ happens only with both light edges pointing in, so $l=1$ and $v=2$.
\end{itemize}
Each edge reversal uses at most $4$ basic moves (at most one $4$-push short-bar shift), hence at most $7$ pushes, and leaves $(p_0,B_{\rho'})$.

\section{\texorpdfstring{Details for Push-$*$}{Details for Push-*}}
\label{app:push-star}

This appendix supplies the detailed proofs omitted from Section~\ref{sec:push-star}.

\subsection{Readers: coordinates, rank bounds, recursion, and maximal slides}
\label{app:pstar-reader}

\subparagraph*{Exact coordinates of the one-read and extended boards (Section~\ref{sec:readers}).}
For a $w_0\times h_0$ source board $R$ with $n_0$ initial holes and bottom quotas $q_x$ summing to $Q\leq n_0$, place $R$ on $[-w_0,-1]\times[1-h_0,0]$ with $c=(-1,0)$, and set $L=\max(7,\,Q+\max(n_0,w_0)+4)$ and $y^*=L-2-Q\in[2,L-2]$.
The one-read board $R_1=[-w_0,1]\times[1-h_0,L]$ fills all cells outside $R$ with boxes except:
\begin{itemize}
  \item column $0$: $C=(0,0)$, $(0,1)$, and $(0,L)$ (with sealing cell $g=(0,L-2)$);
  \item column $1$: $(1,1),\dots,(1,L)$; and
  \item pinholes at $(x,s_x)$ for $x\in\{-w_0,\dots,-1\}$, where $s_{-1}=L-2$ and $s_{x-1}=s_x-q_x$.
\end{itemize}
The player goal is $g_{\mathrm{old}}=(-w_0,s_{-w_0}-q_{-w_0})=(-w_0,y^*)$ (which holds a box initially unless $q_{-w_0}=0$, when it coincides with the westmost pinhole).
For composition, set $y_{\mathrm{mid}}=2L-y^*+1$ and $q_{\mathrm{aux}}=w_0+4$; take $e_{\mathrm{rows}}=e_{\mathrm{wid}}=0$ for a plain read step, or $e_{\mathrm{rows}}=h_0$ and $e_{\mathrm{wid}}=w_0$ for a clear-preparation step, and set $y_{\max}=y_{\mathrm{mid}}+e_{\mathrm{rows}}$.
Let $x_{\mathrm{res}}=n_0+w_0+L+2+2y_{\max}+(q_{\mathrm{aux}}+e_{\mathrm{wid}})y_{\max}+4$, which exceeds the total hole count $N_{\mathrm{total}}$ of the extended board $R^+$ by at least~$2$.
Extend $R_1$ to $[-w_0-2,\,x_{\mathrm{res}}+2(q_{\mathrm{aux}}+e_{\mathrm{wid}}-1)]\times[1-h_0,y_{\max}]$ by filling all new cells with boxes except:
\begin{itemize}
  \item the southwest entry $(-w_0-1,y^*)$, push-down shaft $(-w_0-1,y)$ ($L+1\leq y\leq y_{\mathrm{mid}}$), and west corridor $(-w_0-2,y)$ ($L+1\leq y\leq y_{\max}$);
  \item when $e_{\mathrm{rows}}=h_0$, clear-preparation entries $(-w_0-1,y)$ ($y_{\mathrm{mid}}+1\leq y\leq y_{\max}$); and
  \item isolated far-east reserve holes at $(x_{\mathrm{res}}+2j,y)$ on every auxiliary row $y\in[1,y_{\max}]$, for $0\leq j<q_{\mathrm{aux}}$ (and $0\leq j<q_{\mathrm{aux}}+w_0$ when $y>y_{\mathrm{mid}}$).
\end{itemize}
Rotating $R^+$ by $90^\circ$ counter-clockwise ($(x,y)\mapsto(y,-x)$) maps the new southwest corner $(-w_0-2,y_{\max})$ to the new lower right corner $(y_{\max},w_0+2)$ and maps every row of $R$ ($y\in[1-h_0,0]$) and auxiliary row ($y\in[1,y_{\max}]$) to a vertical column for the next bottom read.

\subparagraph*{Column-$0$ colouring and excursion deletion (Lemma~\ref{lem:one-read}).}
In part~(b) of the proof of Lemma~\ref{lem:one-read}, the two northeast quadrants $\{x\geq0,\ y<0\}$ and $\{x>0,\ y\leq0\}$ start full of boxes; their complements are intervals along every row and column, and every push moves its first hole to the player's new cell, which lies between two existing holes.
Hence both quadrants stay full forever, and the player leaves $R$ only from $c=(-1,0)$ through $C=(0,0)$.
Once $C$ holds a box, it cannot become a hole again because no hole or player position lies to its north or east.
Before the first visit to $g=(0,L-2)$, strip injection (part~(a)) keeps all $w_0$ pinholes untouched and every other cell of $\{x<0,\ y>0\}$ full, so no horizontal push can create a hole in column~$0$: pushing west from column~$1$ into $y>0$ would consume a pinhole, pushing east requires a player in $\{x<0,\ y>0\}$, and $C$ cannot reopen.

Write $z=L-y$ along column~$0$, with the initial three holes at $z=0$ (red) and $z=L-1,L$ (blue).
Let $D_R$ and $D_B$ be the numbers of red and blue holes deleted horizontally from column~$0$.
We prove by induction on moves before the first visit to $g$ that:
\begin{align*}
  \text{the } i\text{-th red hole from } z=0 &\text{ has } z\leq i-1+D_R,\\
  \text{the } j\text{-th blue hole from } z=L &\text{ has } z\geq L-j+1-D_B.
\end{align*}
Initially $D_R=D_B=0$, the sole red hole is at $z=0$, and the two blue holes are at $z=L,L-1$, so both bounds hold; since total holes plus deletions equal $3$, red holes stay in $z\leq 2$ and blue holes in $z\geq L-2$ (disjoint since $L\geq 7$).
At each step:
\begin{itemize}
  \item A vertical push between two holes of the same colour moves the pushed hole to a cell adjacent to the pushing hole, whose rank differs by $1$, keeping both bounds.
  \item A vertical push from a hole of one colour into a hole of the opposite colour removes the innermost rank of the opposite colour (leaving its remaining ranks unchanged) and creates a new hole of the pushing colour at distance $1$ past its previous maximum rank, preserving both bounds.
  \item A horizontal deletion of a red (or blue) hole decreases the rank of every subsequent hole of that colour by $1$ while increasing $D_R$ (or $D_B$) by $1$, leaving $i-1+D_R$ (or $L-j+1-D_B$) unchanged.
\end{itemize}
When the player first stands on $g$ ($z=2$), $g$ must be a red hole of some rank $i$ with $i+D_R\geq 3$.
Since $i+D_R\leq (\text{\# red holes})+D_R=3-(\text{\# blue holes})-D_B$, both the number of blue holes and $D_B$ must be $0$; in particular, $C$ ($z=L$) is filled.

Before this visit to $g$, whenever the player leaves $R$ from $c$ through $C$, $c$ remains empty while the player is outside $R$ (no push from outside $R$ can reach $c$ without consuming a pinhole, and the only cell adjacent to $R$ is $C$).
Any return into $R$ therefore steps directly from $C$ back into $c$, leaving every hole inside $R$ unchanged since departure.
Deleting every excursion outside $R$ produces a valid trajectory inside $R$ ending at $c$ with the exact hole set $E$ present at the last departure from~$R$.

\subparagraph*{Proof of Lemma~\ref{lem:reader-interface} (one-layer composition interface).}
We verify parts~(1)--(4) and the $O(A^3)$ area bound for the rotated extended board $\widetilde{R}$ built from a $w_0\times h_0$ board $R$ of area $A=w_0 h_0$ (coordinates above).

\emph{Part~(1): Source extraction and prefix deletion (Push-$*$ and PushPush-$*$).}
Fix first a Push-$*$ trajectory on $R^+$ reaching the new southwest corner $(-w_0-2,y_{\max})$ (which becomes $c^+$ on $\widetilde{R}$).
Before the first entry into $\{x<-w_0\}\cup\{y>L\}$, this region can only lose holes: a push creates a hole where the player steps.
A first entry from the north would need a hole below $L$ in the player's column.
Such holes lie only in the two west columns or in the far-east reserve, and the player cannot reach $x\ge x_{\mathrm{res}}$ by Lemma~\ref{lem:hole-radius} (since $x_{\mathrm{res}}>N_{\mathrm{total}}$).
The only hole west of $-w_0$ at height $y\le L$ is the southwest entry $(-w_0-1,y^*)$, which must therefore survive until the player steps into it from $g_{\mathrm{old}}$; consuming it earlier would close the only entrance.

Until that step the player may visit $x>1$ and spend reserve holes from afar.
Apply the strip count in part~(a) of Lemma~\ref{lem:one-read} to the source columns $-w_0\le x\le j$, for $j=-1,\ldots,-w_0$.
The reserve lies east of every strip, and the southwest entry must still be preserved.
Before a strip's first southern visit, advancing the southernmost of its non-pinhole holes by one row costs an original pinhole in that strip.
There are at most $w_0<y^*$ such pinholes, so first entry into its southern part comes from the east and uses an original pinhole.
The same injection on the $w_0$ strips forces entry by walking into $(j,s_j)$ for every $j$.
In particular, until the first visit to $g=(0,L-2)$ all pinholes are intact.
A horizontal push into column $0$ on a positive row would need either a western pinhole or a player already south of $R$ in a western column.
On row $0$, the two initially full northeast quadrants of part~(b) keep $C$ from reopening.
Column $0$ thus undergoes only vertical pushes and horizontal deletions of holes, and the red--blue rank bound above forces $C$ to be filled by the visit to~$g$.
Removing the excursions through $C$ as in part~(b) gives a trajectory inside $R$ reaching its corner $c$ with hole set $E$ at the last departure.

At $g$ the entire western band $\{x<0,\ 1\le y<y^*\}$ is solid, including the two added west columns.
To reach a new northernmost row in this band from the east would require a western hole on that row; entry from the south spends a hole in the same column farther north, hence in $R$ (since all intervening unvisited rows are solid), and that hole now lies on a visited row and cannot pay for another advance.
Since $y^*-1>n_0$, the western player cannot return to the data rows $y\le 0$, even after entering the southwest extension.
The initially full northwest quadrant $\{x<-w_0,\ y<y^*\}$ stays full (its complement meets each row and column in an interval), while the northeast quadrants and the sealed $C$ exclude holes east of $R$ on the data rows.
Thus on every row of $R$, $E^+$ has no hole outside~$R$, proving~(1)(ii).
Moreover, the data rows can lose holes only to northward pushes, lowest hole first in each source column.
Between first visits to successive pinholes, advancing $q_x$ rows in column $x$ costs at least $q_x$ such holes by part~(c) of Lemma~\ref{lem:one-read} (the southwest entry is still intact during the last column's read), and later excursions can only lengthen these deleted prefixes.
At the new corner $c^+$, $E^+\cap R$ is therefore obtained from $E$ by deleting a bottom prefix of $t_x\ge q_x$ holes in each column~$x$, proving~(1)(i) for Push-$*$.

Under PushPush-$*$, a slide of displacement $d$ has the same effect on the full state as $d$ unit Push-$*$ pushes followed by $d-1$ steps back.
Applying the strip, rank, and band arguments above to this expansion yields the same last departure from $R$ through $C$, the same solid data-row exterior~(1)(ii), and allows only bottom-up deletions in $R$ thereafter through arrival at~$c^+$.
Before that departure, any slide extending past the old boundary of $R$ would consume $C$ or an unvisited pinhole, sealing the exit or violating strip injection; deleting the outside excursions therefore leaves a valid PushPush-$*$ trajectory inside $R$ with the exact same stopping cells, ending at corner state $(c,B)$ with hole set~$E$.
After sealing, each physical slide that reaches $R$ consumes a complete maximal hole run of its column and creates its new holes south of $R$, so $E^+\cap R$ deletes a bottom prefix of complete maximal runs of total length $t_x\ge q_x$ in each column~$x$.

\emph{Part~(2): Auxiliary isolation after sweep.}
On $R^+$, every column of $R_1$ and the two added west columns lie in $[-w_0-2,1]$ (width $q_{\mathrm{aux}}=w_0+4$).
Any read from the old left taking at least $q_{\mathrm{aux}}$ holes on an auxiliary row $y\ge 1$ therefore deletes every hole in $[-w_0-2,1]$ on row~$y$; every surviving auxiliary hole lies in $\{x>1,\ y\ge 1\}$, strictly south of $R$'s rows and strictly east of $R$'s columns, hence off every reading line of~$R$ in all subsequent reads and clears.
In plain mode, this sweep is merged into the next read on $\widetilde{R}$ (whose quotas on $R$'s rows see no holes outside $R$ by~(1)(ii)).
In clear-preparation mode, step~(1) reads only $R$'s rows (again disjoint from auxiliary rows and box-filled outside $R$ by~(1)(ii)), step~(2) reads quota $h_0$ from the old top on each selected column $x\in I$ (which exhausts every surviving hole of $R$ in column $x$, since $R$ has height $h_0$ and all auxiliary holes lie south of~$R$), steps~(3)--(4) have quota~$0$, and step~(5) runs the $q_{\mathrm{aux}}$ sweep before any further read inspects~$R$.

\emph{Part~(3): Canonical forward pass (Push-$*$ and PushPush-$*$).}
Under Push-$*$, starting from any reachable corner state $(c,B)$ of $R$ with at least $q_x$ holes in every column $x$, the canonical route of Section~\ref{sec:readers} reaches $g_{\mathrm{old}}$ after deleting the exact bottom $q_x$ holes per column of $R$, steps west into $(-w_0-1,y^*)$, pushes the column stack south into the shaft $[L+1,y_{\mathrm{mid}}]$, and walks down the west corridor to $c^+$.
In clear-preparation mode, before reaching $c^+$ it visits each of the $h_0$ extra rows $y\in[y_{\mathrm{mid}}+1,y_{\max}]$ and pushes east $w_0$ times, leaving one prepared hole directly under every column of $R$ while leaving $q_{\mathrm{aux}}$ isolated far-east reserve holes untouched.
On every auxiliary row, $[-w_0-2,1]$ holds at most $q_{\mathrm{aux}}$ leftover holes and the far-east reserve holds $q_{\mathrm{aux}}$ isolated holes, so the subsequent left read of quota $q_{\mathrm{aux}}$ succeeds exactly (and in clear-preparation mode, the $h_0$ prepared holes below each column of $R$ ensure that step~(2)'s top read of $h_0$ succeeds even if a column in $I$ is empty in~$R$).

Under PushPush-$*$ (plain mode), suppose $(c,B)$ is reachable in $R$ under PushPush-$*$ and its hole set $E$ passes $\{q_x\}$ with exact run cuts.
First, the source trajectory on $R$ embeds unchanged into $R^+$: the corner $c$ stays empty throughout the source trajectory (a box pushed onto $c$ could never leave it), so the only added hole adjacent to $R$---namely $C=(0,0)$---could lengthen a source slide only if that slide already occupied $c$ in $R$ alone; on every other row the east extension starts with a box, and boxes separate the southern pinholes from $R$, keeping all stopping cells identical.
From $c$, the player walks to $(0,L)$; one northward slide fills $(0,1)$ and $C$, vacates $(0,L-1)$ and $g=(0,L-2)$, and leaves the player at $(0,L-1)$, from which one step north reaches~$g$.
At each pinhole $(j,s_j)$: if $q_j=0$, turn west immediately; otherwise, for each successive source hole run of length $d$, starting from the player's current cell $(j,y)$ (initially $(j,s_j)$), one northward slide consumes the entire run and vacates $d$ consecutive holes starting at $(j,y-1)$, after which the player walks north through the remaining $d-1$ vacated holes to reach $(j,y-d)$ (still south of $R$ because $y^*-1>n_0$).
Because the cut at $q_j$ falls between runs, the player reaches $(j,s_j-q_j)$ after deleting the exact $q_j$ holes prescribed on column~$j$, ending at $g_{\mathrm{old}}=(-w_0,y^*)$.
Stepping west into $(-w_0-1,y^*)$, the box stack in column $-w_0-1$ faces the shaft hole run $[L+1,y_{\mathrm{mid}}]$ of length $L-y^*+1$; one southward slide vacates that many holes starting at $(-w_0-1,y^*+1)$, and the player walks south to $(-w_0-1,L+1)$, steps west into the corridor, and walks to~$c^+$.
On each auxiliary row of this corner state, if $t\le q_{\mathrm{aux}}$ leftover holes lie in $[-w_0-2,1]$, the next left run read consumes those $t$ holes in complete runs and then $q_{\mathrm{aux}}-t$ isolated far-east reserve holes (each of run length~$1$, separated by boxes), paying $q_{\mathrm{aux}}$ with an exact cut and leaving all remaining auxiliary holes strictly south of $R$'s rows and east of $R$'s columns.

\emph{Part~(4): Lifting extra deletions to acceptance.}
For ordinary Push-$*$ reads and clears, suppose the reduced program $\mathcal{P}'$ on $\widetilde{R}$ accepts $E^+$.
By parts~(1) and~(2), restricting the execution of $\mathcal{P}'$ on $E^+$ to the sub-rectangle $R$ executes the remaining suffix of $\mathcal{P}$ on $E^+\cap R$ (in clear-preparation mode, step~(1) executes the left read on $R$'s rows, step~(2) clears columns $I$ in $R$, steps~(3)--(4) delete zero holes, and step~(5) sweeps all auxiliary holes off $R$'s lines before any later read).
Thus the remaining suffix of $\mathcal{P}$ accepts $E^+\cap R$.
Since $t_x\ge q_x$ implies $E^+\cap R\subseteq\mathrm{read}_{\mathrm{bot},q}(E)$, inclusion monotonicity (Lemma~\ref{lem:prog-monotone}) implies that the suffix also accepts $\mathrm{read}_{\mathrm{bot},q}(E)$, so $\mathcal{P}$ accepts~$E$.

For PushPush-$*$ run-read programs (no clears), we induct on the number of reads $r\ge 1$ to show that any solution to the reader extracts a PushPush-$*$ corner state $E$ of the original board $R$ admitting a \emph{relaxed run execution}---where each step $s$ and line $L$ of $R$ deletes a prefix of complete maximal runs of total length $t^{(s)}_L\ge q^{(s)}_L$ from the currently remaining holes of~$E$.
For the base case $r=1$ (Lemma~\ref{lem:one-read} under PushPush-$*$), the slide expansion in part~(1) applied to $R_1$ extracts a PushPush-$*$ corner state $E$ of $R$ whose bottom columns lose prefixes of complete runs of lengths $t_x\ge q_x$.
For $r\ge 2$, the inductive hypothesis on $\widetilde{R}$ yields a PushPush-$*$ trajectory to $(c^+,B^+)$ whose hole set $E^+$ admits a relaxed run execution of the reduced $(r-1)$-step program $\mathcal{P}'$.
By part~(1), this extracts a PushPush-$*$ corner state $E$ of $R$ with bottom prefixes of complete runs of lengths $t^{(1)}_x\ge q^{(1)}_x$ deleted, and no holes outside $R$ on $R$'s rows.
In the relaxed run execution of $\mathcal{P}'$ on $E^+$, step~$1$ (which reads $R$'s rows and sweeps every auxiliary row with quota $q_{\mathrm{aux}}$) deletes complete run prefixes of lengths $t^{(2)}_y\ge q^{(2)}_y$ on $R$'s rows and empties $[-w_0-2,1]$ on every auxiliary row by part~(2).
Every remaining hole on every row and column of $R$ now lies strictly inside $R$, so the remaining steps of $\mathcal{P}'$'s relaxed run execution restrict to complete run prefixes of lengths $t^{(s)}_L\ge q^{(s)}_L$ on~$R$, completing the induction.
Finally, these prefixes delete pairwise disjoint subsets of the same extracted hole set~$E$, so when $\mathcal{P}$ is full ($\sum_{s,L} q^{(s)}_L=|E|$) we get $|E|=\sum_{s,L} q^{(s)}_L\le \sum_{s,L} t^{(s)}_L\le |E|$, forcing $t^{(s)}_L=q^{(s)}_L$ for every $(s,L)$ and exact run-read acceptance of~$E$.

\emph{Area bound.}
For $A=w_0 h_0$, we have $L=O(A)$, $y_{\max}\le 2L+h_0=O(A)$, $N_{\mathrm{total}}=O(w_0\,y_{\max})=O(A^2)$, and $x_{\mathrm{res}}=O(A^2)$, so $\widetilde{R}$ has width $O(A)$, height $O(A^2)$, and area $O(A^3)$.

\subparagraph*{Direction normalization and recursion (Lemmas~\ref{lem:reader-push} and~\ref{lem:reader-pushpush}).}
First normalize an arbitrary four-direction program $\mathcal{P}$ without changing acceptance (or fullness) by merging any consecutive clears of the same orientation into one clear and then inserting zero-quota reads:
insert at most three zero-quota reads before the first step (starting with a bottom read so that no clear appears in steps $1$ or~$2$) and at most three zero-quota reads between consecutive steps so that all reads cycle strictly in the order \emph{bottom, left, top, right, bottom, \dots}, every clear of columns sits immediately after a \emph{left} read (before a \emph{top} read), and every clear of rows sits immediately after a \emph{top} read (before a \emph{right} read).
This multiplies the length of $\mathcal{P}$ by at most~$4$ (still constant for fixed length).
Under a $90^\circ$ counter-clockwise rotation $(x,y)\mapsto(y,-x)$ after peeling off one read, a clear of rows following a top read becomes a clear of columns following a left read, so both clear orientations are handled by the same rule.

Let $r$ be the number of remaining reads and $e$ the number of remaining clears:
\begin{itemize}
  \item \emph{Base cases ($e=0$, $r\leq 1$).}
    If $r=0$, the instance is $R$ with player goal~$c$.
    If $r=1$ (a single bottom read), apply Lemma~\ref{lem:one-read} directly (and under PushPush-$*$, the canonical one-read slide-and-walk route from part~(3) of Lemma~\ref{lem:reader-interface} gives completeness for any exact-cut corner state).
  \item \emph{Plain read step ($e=0$ with $r\geq 2$, or step~$3$ is not a clear).}
    Build the rotated extended board $\widetilde{R}$ in plain mode ($e_{\mathrm{rows}}=e_{\mathrm{wid}}=0$) for step~$1$, merge quota $q_{\mathrm{aux}}=w_0+4$ on every auxiliary row into step~$2$ (now the first bottom read on $\widetilde{R}$), and recurse on the remaining $r-1$ reads and $e$ clears.
  \item \emph{Clear compilation step (step~$3$ is a clear of column set $I$, following bottom read~$1$ and left read~$2$).}
    Build $\widetilde{R}$ in clear-preparation mode ($e_{\mathrm{rows}}=h_0$, $e_{\mathrm{wid}}=w_0$) for step~$1$, and replace the first three steps by five cyclic reads on $\widetilde{R}$:
    (1)~bottom read on $\widetilde{R}$ (= old step~$2$, left read on $R$'s rows; quota $0$ on auxiliary rows),
    (2)~left read on $\widetilde{R}$ (= old top read of quota $h_0$ on columns in $I$),
    (3)--(4)~two zero-quota turns (top and right on $\widetilde{R}$), and
    (5)~bottom read on $\widetilde{R}$ of quota $q_{\mathrm{aux}}=w_0+4$ on all auxiliary rows (= old left read sweeping $[-w_0-2,1]$).
    After~(5), the next cyclic side is left on $\widetilde{R}$ (= old top on $R$), already aligned with step~$4$ of~$\mathcal{P}$ (if step~$3$ was the last step of~$\mathcal{P}$, stop after~(2)).
    This removes $2$ reads and $1$ clear and adds at most $5$ reads, mapping $(r,e)\mapsto(r+3,e-1)$.
\end{itemize}
Hence the potential $r+4e$ decreases by at least~$1$ at every recursive step, terminating at the base cases after a constant number of steps (each cubing the area), so the final instance has polynomial area and is built in polynomial time.
For Lemma~\ref{lem:reader-push}, completeness follows by induction from Lemma~\ref{lem:reader-interface}(3) and soundness from Lemma~\ref{lem:reader-interface}(1),(2),(4).
For Lemma~\ref{lem:reader-pushpush} ($e=0$, full program $\mathcal{P}$), completeness follows by induction on $r$ for programs accepted with exact run cuts: fullness gives exact cuts on $R$, Lemma~\ref{lem:reader-interface}(3) preserves exact cuts across both $R$ and the auxiliary sweep (and later zero-quota reads on auxiliary lines ignore surviving far-east reserve holes), reaching the $r=1$ base case; soundness follows directly from Lemma~\ref{lem:reader-interface}(4).

\subsection{Scales, fullness of \texorpdfstring{$\mathcal{P}_\tau$}{P\_tau}, and completeness}
\label{app:pstar-scales}

\subparagraph*{Two-box core geometry and closed-form scales.}
On the working row $y_1=2D-Y_1$ of a bottom AND or OR vertex (middle train at local offset~$0$, outer trains at $-D,D$), the left bar has length $D-\kappa$ ($\kappa=4$ for OR, $\kappa=2$ for AND), the two-box short bar occupies $[p+1,p+2]$, and the right bar has length $D-14$, leaving $\kappa+11$ working-row holes split into $I_G=[l-\kappa+1,p]$ and $I_J=[p+3,13-r]$.
The four public columns at $-2,6,8,12$ are empty at depths $1,\dots,Y_1-1$ (unlike Section~\ref{sec:push-storage}, both OR and AND include column $-2$; in AND, $(-2,y_1)$ is always covered by the left bar since $l-2\geq -2$); the five-cell private branch is $N=\{(4,y_1-1),(1,y_1-2),(2,y_1-2),(3,y_1-2),(4,y_1-2)\}$; and columns $0,4$ hold half-depth separators at row $2D-Y_1/2$.
Given incoming edge bits $\iota_l,\iota_m,\iota_r\in\{0,1\}$, the canonical state sets $l=2-\iota_l$, $r=2-\iota_r$, $p=1+5\iota_r$, and $v=1+\iota_m$.
Every ordinary train has $5$ holes across its ends, every wire bar has $3$ holes, and every middle train has $4$ holes strictly above $y_1$, so all canonical configurations have the same total hole count~$K$.

Let $n$ and $m$ be the number of trains and maximum working level after partner repair (Lemma~\ref{lem:partner-repair}), and take the exact same scales $\bar n,q_0,S,Y_j,L_j,D$, board $[0,\bar nD]\times[0,2D]$, central row $M=D$, and budgets $b_j,K_j$ as in Appendices~\ref{app:ps-coords} and~\ref{app:ps-bg}; inequalities~(1)--(4) and the polynomial area bound of Appendix~\ref{app:ps-bg} hold verbatim.
With the two-box short bar ($7n_3$ half-depth and five-cell private-branch holes and $12n+15n_3$ working holes), the non-corridor holes of the marker-free board still total fewer than $q_0$, so the marker-free interior hole count stays below $b_m$.
The added central markers number $2|U|+|X_{\mathrm{gap}}|+|X_{\mathrm{samp}}|\leq 20n+2+2n_3 < q_0$, so the full interior hole count $b$ satisfies $b < b_m + q_0 < 2b_m$.
By inequality~(4) of Appendix~\ref{app:ps-bg}, $D > 4(b_m+L_m+10)$, so the nearest interior hole to the left or right boundary lies at distance at least $(D-L_m)/2 - 1 > b$, every even-rounded wide-gap $X_{\mathrm{gap}}$ column lies at distance at least $D/2 - 3L_m/2 - 2 > b$ from the nearest street column, and the central marker rows lie at distance at least $D-4 > b$ from the top and bottom boundaries.

\subparagraph*{Generator pseudocode, fullness, and acceptance of $R\setminus B_\tau$.}
To specify every side, line set, and quota of $\mathcal{P}_\tau$ (Table~\ref{tab:pstar-program}) unambiguously, Figure~\ref{fig:pstar-gen} gives the generator pseudocode.
It maintains a working set $S$ of remaining target holes, initialized to $S\leftarrow R\setminus B_\tau$, and emits operations using four primitives that simultaneously update~$S$:
\begin{itemize}
  \item $\textsc{Read}(\mathrm{side},\,L\mapsto q_L)$ appends a read from $\mathrm{side}\in\{\mathrm{top},\mathrm{bot},\mathrm{left},\mathrm{right}\}$ with quota $q_L$ on each listed line $L$ (and $0$ on all other perpendicular lines), and deletes from $S$ the first $q_L$ holes of $S\cap L$ counted from $\mathrm{side}$.
  \item $\textsc{ReadAll}(\mathrm{side},\,\mathcal{L})$ invokes $\textsc{Read}(\mathrm{side},\,L\mapsto|S\cap L|\text{ for }L\in\mathcal{L})$.
  \item $\textsc{ReadPrefix}(\mathrm{side},\,\mathcal{L},\,\phi_L)$ sets $q_L=|\{c\in S\cap L:\phi_L(c)\}|$ for each $L\in\mathcal{L}$ (where $\phi_L$ selects a prefix from $\mathrm{side}$) and invokes $\textsc{Read}(\mathrm{side},\,L\mapsto q_L)$.
  \item $\textsc{Clear}(\mathcal{L})$ appends a clear of the lines in $\mathcal{L}$ and sets $S\leftarrow S\setminus\bigcup_{L\in\mathcal{L}}L$.
\end{itemize}
Here $X_{\mathrm{ord}},X_{\mathrm{mid}}$ are the ordinary and middle train columns, with $j_T(x)$ the top working level of train $x$ and $\theta_i\in\{0,1\}$ recording whether $\tau$ points train $i$ into its upper end; $U=U_{\mathrm{top}}\cup U_{\mathrm{bot}}$ with $U_{\mathrm{bot}}=U_{\mathrm{bot}}^{\mathrm{open}}\cup U_{\mathrm{bot}}^{\mathrm{priv}}$ ($U_{\mathrm{bot}}^{\mathrm{priv}}$ being the private columns $x_c+4$); $U_s^{(j)}\subseteq U_s$ ($1\leq j<m$) are the half-$s$ level-$j$ columns with inter-level separator row $z_{s,j}=\mathrm{phys}_s((Y_j+Y_{j+1})/2)$ and $U_s^{(\emptyset)}=U\setminus\bigcup_{j=1}^{m-1}U_s^{(j)}$; $r_{\mathrm{top}}(x)=z_{\mathrm{top},j}$ if $x\in U_{\mathrm{top}}^{(j)}$ ($j<m$) and $M-2$ otherwise (symmetrically $r_{\mathrm{bot}}(x)=z_{\mathrm{bot},j}$ or $M+2$); $Y_{\mathrm{work}}$ is the set of working rows, $Y_{\mathrm{probe}}=\{Y_j+2:j\in\mathcal{L}_{\mathrm{top}}\}$, $Y_{\mathrm{mark}}=\{M-4,M-2,M+2,M+4\}$, and $Y_{\mathrm{adj}}=\{y\pm 1:y\in Y_{\mathrm{work}}\}$.

\begin{figure}[htbp]
  \centering
  \footnotesize
  \begin{tabular}{@{}p{0.96\linewidth}@{}}
    \toprule
    \textbf{Generator for $\mathcal{P}_\tau$} (input: $R$, $B_\tau$; state: remaining target hole set $S\leftarrow R\setminus B_\tau$) \\
    \midrule
    \textbf{Stage 1} \emph{(frame, side bands, corridor/public pre-reads; $5$ steps)} \\
    \quad 1.\; $\textsc{ReadAll}(\mathrm{top},\,\{x=0,\,x=\bar nD\})$; \quad 2.\; $\textsc{ReadAll}(\mathrm{left},\,\{y=0,\,y=2D\})$; \\
    \quad 3.\; $\textsc{Clear}(\{x\in[1,b]\cup[\bar nD-b,\bar nD-1]\})$; \\
    \quad 4.\; $\textsc{ReadPrefix}(\mathrm{top},\,U_{\mathrm{top}},\,y<r_{\mathrm{top}}(x))$; \quad 5.\; $\textsc{ReadPrefix}(\mathrm{bot},\,U_{\mathrm{bot}}^{\mathrm{open}},\,y>r_{\mathrm{bot}}(x))$. \\[2pt]
    \textbf{Stage 2} \emph{(row clears and train pre-reads; $4$ steps)} \\
    \quad 6.\; $\textsc{Clear}(\{y\notin Y\cup Z\cup Y_{\mathrm{mark}}\cup Y_{\mathrm{adj}}\})$; \\
    \quad 7.\; $\textsc{ReadPrefix}(\mathrm{top},\,X_{\mathrm{ord}}\cup X_{\mathrm{mid}},\,y\leq Y_{j_T(x)}+1)$ \emph{(quota $2$ per train)}; \\
    \quad 8.\; $\textsc{Read}(\mathrm{bot},\,x\mapsto 2\text{ for }x\in X_{\mathrm{ord}})$; \quad 9.\; $\textsc{Clear}(Y_{\mathrm{adj}}\setminus\{y_1-1\})$. \\[2pt]
    \textbf{Stage 3} \emph{(private columns, markers $M\pm2$, top $X_{\mathrm{gap}}$ and marker $M-4$; $4$ steps)} \\
    \quad 10.\; $\textsc{Read}(\mathrm{bot},\,x\mapsto 4\text{ for }x\in U_{\mathrm{bot}}^{\mathrm{priv}})$; \quad 11.\; $\textsc{ReadAll}(\mathrm{left},\,\{M-2,\,M+2\})$ \emph{(quota $|U|$ each)}; \\
    \quad 12.\; $\textsc{ReadPrefix}(\mathrm{top},\,X_{\mathrm{gap}},\,y<M-4)$; \quad 13.\; $\textsc{ReadAll}(\mathrm{left},\,\{M-4\})$ \emph{(quota $|X_{\mathrm{gap}}|$)}. \\[2pt]
    \textbf{Stage 4} \emph{(top probe rows, finishing trains, core cell $0$; $7$ steps)} \\
    \quad 14.\; $\textsc{ReadAll}(\mathrm{left},\,Y_{\mathrm{probe}})$; \quad 15.\; $\textsc{Clear}(Y_{\mathrm{probe}})$; \\
    \quad 16.\; $\textsc{ReadAll}(\mathrm{top},\,X_{\mathrm{ord}})$ \emph{(quota $1-\theta_i$)}; \quad 17.\; $\textsc{Clear}(X_{\mathrm{ord}})$; \\
    \quad 18.\; $\textsc{ReadPrefix}(\mathrm{top},\,X_{\mathrm{mid}},\,y<y_1)$ \emph{(quota $2-\theta_i$)}; \\
    \quad 19.\; $\textsc{Clear}(\{y\notin Y\cup Z\cup\{M+4\}\})$; \quad 20.\; $\textsc{ReadPrefix}(\mathrm{top},\,X_{\mathrm{mid}},\,y\leq y_1)$ \emph{(quota $\mathbf{1}[(x,y_1)\in S]$)}. \\[2pt]
    \textbf{Stage 5} \emph{(bottom $X_{\mathrm{gap}}$, sampling columns $X_{\mathrm{samp}}$, remaining street rows; $6$ steps)} \\
    \quad 21.\; $\textsc{ReadAll}(\mathrm{bot},\,X_{\mathrm{gap}})$; \quad 22.\; $\textsc{Clear}(X_{\mathrm{gap}})$; \\
    \quad 23.\; $\textsc{ReadPrefix}(\mathrm{bot},\,X_{\mathrm{samp}},\,y>M+4)$; \quad 24.\; $\textsc{ReadAll}(\mathrm{left},\,\{M+4\})$ \emph{(quota $|X_{\mathrm{samp}}|$)}; \\
    \quad 25.\; $\textsc{ReadAll}(\mathrm{left},\,Y\setminus(\{0,2D\}\cup Y_{\mathrm{probe}}))$; \quad 26.\; $\textsc{Clear}(\{x\notin U\cup X_{\mathrm{mid}}\})$. \\[2pt]
    \textbf{Stage 6} \emph{(bottom separator verification; $2m+1$ steps)} \\
    \quad 27.\; $\textsc{Read}(\mathrm{bot},\,x\mapsto 1\text{ for }x\in U_{\mathrm{bot}}^{(\emptyset)})$; \quad 28.\; $\textsc{ReadAll}(\mathrm{left},\,\{H-Y_1/2\})$ \emph{(quota $|X_{\mathrm{mid}}|$)}; \quad 29.\; $\textsc{Clear}(X_{\mathrm{mid}})$; \\
    \quad \textbf{for} $j=1,\dots,m-1$ \textbf{do}\quad $\textsc{ReadAll}(\mathrm{left},\,\{z_{\mathrm{bot},j}\})$ \emph{(quota $|U_{\mathrm{bot}}^{(j)}|$)};\quad $\textsc{Read}(\mathrm{bot},\,x\mapsto 1\text{ for }x\in U_{\mathrm{bot}}^{(j)})$. \\[2pt]
    \textbf{Stage 7} \emph{(top separator verification; $2m-1$ steps)} \\
    \quad $\textsc{Clear}(U_{\mathrm{top}}^{(\emptyset)})$; \\
    \quad \textbf{for} $j=1,\dots,m-1$ \textbf{do}\quad $\textsc{ReadAll}(\mathrm{left},\,\{z_{\mathrm{top},j}\})$ \emph{(quota $|U_{\mathrm{top}}^{(j)}|$)};\quad $\textsc{Clear}(U_{\mathrm{top}}^{(j)})$. \\
    \bottomrule
  \end{tabular}
  \caption{Explicit generator for the seven-stage reading program $\mathcal{P}_\tau$, maintaining the remaining hole set $S$ of $R\setminus B_\tau$ ($4m+26$ steps total: $3m+17$ reads and $m+9$ clears).}
  \label{fig:pstar-gen}
\end{figure}

We verify the evolution of $S$ column by column across Figure~\ref{fig:pstar-gen}:
\begin{itemize}
  \item \emph{Frame and inner side bands:} Steps~1--2 consume every boundary hole, and Step~3 clears the empty $b$-column inner side bands (deleting zero).
  \item \emph{Ordinary trains:} Steps~7--8 delete $2$ holes from each end, leaving $1$ hole (at top probe row $Y_j+2$ if $\theta_i=1$, or at the bottom end if $\theta_i=0$).
    Steps~14 and~16 consume $\theta_i$ on the probe row and $1-\theta_i$ on the column, leaving $0$ before Step~17 clears the column.
  \item \emph{Middle trains:} Step~7 deletes $2$ holes from the top; Steps~14, 18, and~20 delete $\theta_i$ on the probe row, then $2-\theta_i$ holes directly above $y_1$, then $(0,y_1)$ if open in $B_\tau$.
    Only the half-depth separator at $(0,2D-Y_1/2)$ remains, which Step~28 consumes before Step~29 clears the column.
  \item \emph{Private columns $+4$:} Step~10 reads $4$ holes from the bottom: the half-depth separator $(4,2D-Y_1/2)$, the working-row hole $(4,y_1)$ (which lies in $I_J$ when $p=1$ and in $I_G$ when $p=6$), and the two branch cells $(4,y_1-1),(4,y_1-2)$.
    Only the inter-level separator (if any), markers $(4,M\pm 2)$, and central separator $(4,M)$ remain for Steps~11 and Stages~6--7.
  \item \emph{Markers and $X_{\mathrm{gap}},X_{\mathrm{samp}}$:} Step~11 reads $M\pm 2$ ($|U|$ each), Step~12 reads $X_{\mathrm{gap}}$ above $M-4$, and Step~13 reads $M-4$ ($|X_{\mathrm{gap}}|$).
    Steps~21--24 finish and clear $X_{\mathrm{gap}}$ from the bottom, read $X_{\mathrm{samp}}$ strictly below $M+4$ (consuming $(10,y_1)$ if open on $x_c+10$, and $(2,y_1-2)\in N$ together with $(2,y_1)$ if open on $x_c+2$), and read $M+4$ ($|X_{\mathrm{samp}}|$).
    Every remaining hole on $Y$---wire bars (two per bar after Stage~1's bar-corridor pre-reads), remaining AND/OR core cells, bottom horizontal train-corridor legs, the remaining private-branch cells $(1,y_1-2),(3,y_1-2)$, and deeper bar-side holes $(x_i+\varepsilon,\mathrm{phys}_s(d))$---is consumed by Step~25, so Step~26 clears all columns outside $U\cup X_{\mathrm{mid}}$ deleting zero.
  \item \emph{Remaining $U$ columns:} Entering Stage~6, each $x\in U$ holds only its central separator $(x,M)$ and at most one inter-level separator per half.
    Stage~6 consumes every bottom inter-level separator (in row order) and every $(x,M)$ (one bottom read per column in $U$); Stage~7 consumes every top inter-level separator and clears each group.
\end{itemize}
By construction, every read consumes exactly its quota from $S$, every clear acts on lines disjoint from $S$ (deleting zero), and $S=\emptyset$ after Stage~7.
Hence $\mathcal{P}_\tau$ accepts $R\setminus B_\tau$, its quotas sum to $|R\setminus B_\tau|=K$ (fullness), and the total number of steps is $5+4+4+7+6+(2m+1)+(2m-1)=4m+26=O(m)$.

\subparagraph*{Completeness (Lemma~\ref{lem:pstar-complete}).}
Given an ordered NCL path from $\sigma$ to $\tau$ in the repaired graph $G$ (obtained from a path $\sigma_H\to\tau_H$ in $H$ by Appendix~\ref{app:source-ordered}), we simulate each single-train reversal $\rho\to\rho'$ from $(p_0,B_\rho)$ to $(p_0,B_{\rho'})$ by the same three-step schedule as in Appendix~\ref{app:ps-complete}: retract the internal bar or short bar at the losing endpoint, push the train one cell, and advance the bar or short bar at the gaining endpoint.
Each reversal uses at most four basic moves, at most one being the five-push short-bar macro of Figure~\ref{fig:pstar-five-pushes} (moving $[p+1,p+2]$ between $p=1$ and $p=6$), hence at most eight pushes.
Wire pockets are entered through the train corridor branch (depth $Y_j+2$) and bar corridor, as in Section~\ref{sec:push-walls}.
At an AND/OR core, $\gamma_H=1$ ($p=6$) joins $I_G$ to public column $6$ and $I_J$ to $12$, while $\gamma_H=0$ ($p=1$) joins $I_J$ to public columns $6,8$ and, through the working-row cell $(4,y_1)\in I_J$ below $N$, joins $N$ to the frame; an ordered move lets an AND vertex acquire $\gamma_M=1$ only when $\gamma_L=1$ (and retract $\gamma_L$ only when $\gamma_M=0$, so $\gamma_H=1$), ensuring access to $V$ and $I_G$ at every step.
All central marker holes lie at rows $M\pm2,M\pm4$ on columns outside the canonical push rays (and the even-rounded wide-gap $X_{\mathrm{gap}}$ separators stay inside their wide background gaps), so every canonical walk and first-hole push remains legal on the marked board.
Once $(p_0,B_\tau)$ is reached, the player walks along the empty frame to $c$ and executes the canonical pass of Lemma~\ref{lem:reader-push} for $\mathcal{P}_\tau$.

\subsection{Separator certification and level-by-level freezing}
\label{app:pstar-bg}

\subparagraph*{Inter-level and half-depth separators (Step~2).}
In Stage~6, bottom inter-level separator rows are read from shallowest to deepest.
Consider level $j$:
\begin{itemize}
  \item Columns in $U$ without a bottom inter-level separator had their single bottom read at the start of Stage~6, and columns of shallower levels $1,\dots,j-1$ had theirs right after their own separator row was read; each of those reads consumed the intact central separator $(x,M)$ (leaving no remaining unconsumed holes of $E$ on that column below $M$), so none of those columns can contribute to the level-$j$ row.
  \item Every corridor column of a deeper level $>j$ was pre-read from the bottom in Stage~1 by at least $Y_{j+1}-1$ holes.
    Since the level-$j$ inter-level row lies at depth strictly less than $Y_{j+1}-1$ from the bottom frame, by rank from the bottom no unconsumed hole of $E$ remains on those columns at or closer to the bottom frame than the level-$j$ inter-level row.
  \item Private columns $+4$ belong only to level~$1$.
\end{itemize}
Thus only the $U$ columns of level~$j$ can pay on this row, at most one hole each, and the quota equals their count; hence every bottom inter-level separator survives in~$E$.
Stage~7 applies the same argument to the top half (clearing each level's columns immediately after reading its row).

For the bottom half-depth row $2D-Y_1/2$ in Stage~6, every bottom corridor and public column has already pre-read past $Y_1/2$ in Stage~1 or spent its central separator; every private column $+4$ already paid $4$ holes from the bottom in Stage~3 (and Stage~2's zero-deleting row clears confine any holes of $E$ below $y_1$ on column $+4$ to the single half-depth cell), so column $+4$ has no unconsumed hole left at $2D-Y_1/2$ either.
Only the middle trains remain able to pay on row $2D-Y_1/2$, one hole each, matching the quota and certifying every middle train's half-depth separator in~$E$.
Finally, on each private column $+4$, its inter-level separator above $y_1$ survives to Stage~6 (after partner repair~(P2), any board with an AND or OR vertex has $m\geq 2$; even if $m=1$, marker $M+2$ survives until Stage~3 Step~11, still after Step~10, and row $M+4\in Y_{\mathrm{mark}}$ is hole-free on column $+4$ by Step~1), so Stage~3's four bottom reads must come strictly below that separator; Stage~2's zero-deleting row clears leave only four cells in that interval where $E$ can hold a hole (the half-depth separator, $(4,y_1)$, and $(4,y_1-1),(4,y_1-2)$), certifying all four cells as holes in~$E$.

\subparagraph*{First-move rule and global freezing budgets (Step~3).}
Suppose a set $S_{\mathrm{box}}$ starts full of boxes, and every maximal horizontal or vertical segment of $S_{\mathrm{box}}$ has at least one endpoint adjacent to a known blocking cell (either a permanently empty blocking hole or an already fixed box).
Consider the first push along $\pi$ that moves a box of $S_{\mathrm{box}}$.
It cannot start with the player inside $S_{\mathrm{box}}$ (since $S_{\mathrm{box}}$ is still full).
Along its line of action, it must act along a maximal segment of $S_{\mathrm{box}}$; pushing toward the blocking endpoint would either push that fixed box or fill that blocking hole, while pushing away from it would require the player to stand on the blocking cell (or include it in the pushed line), both impossible.
Hence no box of $S_{\mathrm{box}}$ ever moves.
(When applied to a one-cell-wide street segment, its side neighbours off the streets are already fixed by Step~2.)

In the level-$j$ stage ($j=m,\dots,1$), after the level-$j$ train corridors and horizontal branches join $A$, the remaining uncertified corridors consist of at most $3n$ bar/public corridors of depth $\leq Y_j+2$, at most $2n$ shallower train corridors of depth $\leq Y_{j-1}+2$, and at most $2n$ shallower horizontal branches of length $\leq L_{j-1}$ (zero when $j=1$).
Since $2(Y_{j-1}+2)\leq Y_j+2$ for $j>1$, the total number of holes outside $A$ is at most $K_j=q_0+4n(Y_j+2)+2nL_{j-1}$.
For each level-$j$ midpoint column $x_{\mathrm{mid}}=(f+x_i)/2\in X_{\mathrm{gap}}$, every street-row cell at depth $d>Y_j+2$ is already occupied in $E'$ (either fixed in the wide-gap step, or lying on a deeper level-$j'$ bar with $j'>j$ at Manhattan distance $>K_j$ from $A$, hence occupied throughout $\pi$ by Lemma~\ref{lem:hole-radius}), and depth $Y_j+2$ is already in~$A$.
Hence Stage~3 Step~12 (top) / Stage~5 Step~21 (bottom) forces every level-$j$ midpoint separator ($0<d\leq Y_j$) to survive in $E'$; by inequality~(2) of Appendix~\ref{app:ps-bg}, each lies at distance at least $L_j/2 - L_{j-1} - 12 > K_j$ from any street column and is therefore blocking by Lemma~\ref{lem:hole-radius} (along its street row).
After level-$j$ bar corridors join $A$, the holes outside $A$ drop below $q_0+5n(Y_{j-1}+2)+2nL_{j-1} < b_{j-1}$, and by inequality~(3) of Appendix~\ref{app:ps-bg} the level-$(j-1)$ inter-level separators lie at distance at least $(Y_j-Y_{j-1})/2 - 2 > 2b_{j-1}+6 > b_{j-1}$ from the ends of their segments, making them blocking for level~$j-1$.
At level~$1$, the core-freezing argument of Appendix~\ref{app:ps-bg} applies verbatim with the two-box set $F_{\mathrm{core}}$ consisting of offsets $[-2,-1]$ and $[5,12]$ on row $d=Y_1+2$ (column $+10\in X_{\mathrm{samp}}$ is off-street in the bottom half) and depths $Y_1+1,Y_1+2$ on all four public columns $-2,6,8,12$ (for both OR and AND); this adds all public columns to~$A$.
Fewer than $q_0$ holes then remain outside $A$, and $Y_1/2=4q_0>q_0$ freezes columns $0$ and $4$ below $y_1$ and then the five-cell private branch $N$; every deep crossing (on bars and on inner trains at deeper street rows) and every remaining deep background segment between an inter-level separator and the central row lies farther than $q_0$ from $A$ ($\min((Y_{j+1}-Y_j)/2-2,\,D-2L_m,\,D-Y_m-2)>q_0$) and therefore stays occupied throughout~$\pi$, pinning the remaining deep background boxes by identity as in Appendix~\ref{app:ps-bg}.

\subsection{Occupancy strings and partner repair}
\label{app:pstar-tracks}

\subparagraph*{Half-train occupancy strings (Step~4).}
For any train $i$, its midpoint $(x_i,M)$ lies at distance $D>b$ from the frame and starts occupied, so $(x_i,M)$ holds a box throughout $\pi$.
Consider the upper half of column $x_i$ from depth $1$ down to $M$.
We show by induction on pushes that its occupancy string ($0$ for hole, $1$ for box) has the form
\[
  0^s\,1^{u_i-1}\,0^g\,1^q \qquad (s,g\geq 0,\; q\geq 1),
\]
where the block $1^{u_i-1}$ is tagged as the outer box run (even when $g=0$ momentarily joins it with $1^q$).
Initially $s=0$, $g\in\{2,3\}$, and $q\geq 1$.
Horizontal pushes across deep crossings preserve occupancy, while all other side neighbours are either fixed background or permanently empty corridors, so no horizontal push alters the string.
A vertical push along column $x_i$ translates a maximal contiguous run of boxes by $1$ cell: if $g>0$, pushing the outer run down increases $s$ by $1$ and decreases $g$ by $1$ (and pushing it up does the reverse), while pushing the inner run across $M$ changes $g$ and $q$ without altering the outer run; if $g=0$, pushing the combined run translates the tagged block $1^{u_i-1}$ rigidly.
Because the $s$ holes above the outer run are interior holes, $s\leq b_m$, and $b_m + u_i - 1 < M$, so the tagged outer run never crosses~$M$, keeping $q\geq 1$.

In Stage~2, $\mathcal{P}_\tau$ clears depth~$1$ (just inside the top frame) before reading any train column; fullness forces $s=0$ in~$E$.
Thus the upper gap $0^g$ begins at depth $u_i=Y_j$.
Stage~2 also clears row $Y_j+3$, forcing $g\leq 3$ and confining $0^g$ to $\{Y_j,Y_j+1,Y_j+2\}$; because all other un-cleared rows are disjoint from these three cells, the remaining probe-row hole count $z_i$ entering Stage~4 ($g_i-2$ for a middle train) comes strictly from $(x_i,Y_j+2)$.
Symmetrically, for the lower half of an ordinary train $i$ (working row $y_B$), the same induction from $M$ down to $2D-1$ with Stage~2 clearing rows $2D-1$ and $y_B-3$ gives $s_{\mathrm{bot}}=0$ and $g_{\mathrm{bot}}\leq 3$ in~$E$ (confining its lower gap to $\{y_B,y_B-1,y_B-2\}$).
For a middle train $i$, the lower half of column $x_i$ from $M$ down to $y_1-1$ (one cell above the bottom working row) starts as $1^d 0^{h_i}$ ($d\geq 1$, $h_i\in\{1,2\}$) and maintains this form by the same induction (since it cannot gain boxes from $y_1$, boxes can only slide down into $y_1$, keeping all holes directly above $y_1$); Stage~2 clears row $y_1-3$, forcing $h_i\leq 2$.

\subparagraph*{Proof of Lemma~\ref{lem:partner-repair} (partner repair).}
Each ear or cut replaces an upper wire by an alternating path of upper and lower wires, preserving every AND/OR vertex and every original incidence without creating pure-wire cycles; every original edge of $H$ remains subdivided into a chain of $d\geq 2$ trains separated by wires, so the cursor encoding of Appendix~\ref{app:source-ordered} applies directly to the repaired layout and preserves reachability.
After all ears and cuts, every middle train either kept an already safe partner or meets a newly inserted port whose lower end belongs to a newly created bottom wire, establishing~(P1).

\emph{Ears.}
An ear replaces a top leaf wire by a two-level nested pair; any other upper wire either encloses both or is disjoint from them, and ears of different AND/OR vertices are disjoint, so the top nesting depth increases by at most $1$, to $m_T'\leq m_T+1$.
In the bottom half, the new wire $\mathsf{p}$--$\mathsf{q}$ sits directly beside the contiguous AND/OR block as a sibling leaf sharing the exact same strict ancestors, so the bottom nesting depth does not increase ($m_B'\leq m_B$).
At most $n_3$ ears add at most $2n_3$ ports.

\emph{Cuts.}
Each middle train has one partner, so each AND/OR vertex triggers at most one cut; merging duplicate cuts leaves at most $n_3$ cuts, none splitting an AND/OR block.
At any cut, the $t$ active upper wires crossing it form a nested chain, so $t\leq m_T'$.
Inserting $\mathsf{p}_t,\dots,\mathsf{p}_1,\mathsf{q}_1,\dots,\mathsf{q}_t$ closes the active arcs inside-out on the left and reopens them outside-in on the right, so no new gap has more than $t$ active upper arcs; thus the top nesting depth stays at most $m_T'$.
In the bottom half, the new wires $\mathsf{p}_j$--$\mathsf{q}_j$ ($j=1,\dots,t$) form a local nested chain of length $t\leq m_T'$, disjoint from every other cut block and every AND/OR block, so any bottom nesting chain consists of original ancestors plus at most one cut chain, giving bottom nesting depth at most $m_B'+m_T'\leq m_B+m_T+1$.
Cuts add at most $2n_3 m_T'\leq 2n_3(m_T+1)$ ports, so the total port count is $n\leq n_{\mathrm{init}}+2n_3+2n_3(m_T+1)=n_{\mathrm{init}}+2n_3(m_T+2)$.

\emph{Parity levels.}
For each vertex $v$, let $d(v)$ be its nesting depth within its half ($d(v)=1$ for leaves).
Assign levels from the inside out: bottom AND/OR vertices (which are leaves) get level~$1$; every other vertex $v$ gets the smallest level that exceeds the levels of all vertices nested inside it and has the parity or range required by~(P2), namely even for a top-half wire containing a middle train, odd for any other top-half wire, and at least $2$ for a bottom wire.
Strict nesting holds by construction.
By induction on $d(v)$, every top-half wire gets level at most $2d(v)$ (its children have levels at most $2d(v)-2$, and one of $2d(v)-1,2d(v)$ has the required parity), and every bottom wire gets level at most $d(v)+1$ (its children have levels at most $d(v)$).
For example, in the ear of Figure~\ref{fig:pstar-partner-repair}(b) the wire $\mathsf{q}$--$\mathsf{a}$ gets level~$1$ and the enclosing wire $\mathsf{b}$--$\mathsf{p}$, which holds the middle train $\mathsf{b}$, gets level~$2$.
This establishes~(P2), with maximum working level
\[
  m \;\leq\; \max(2m_T',\; m_B'+m_T'+1) \;\leq\; \max(2m_T+2,\; m_T+m_B+2).
\]

\subsection{Decoding arithmetic and five-trap case analysis}
\label{app:pstar-decode}

\subparagraph*{Cell-by-cell certification and interval decoding (Step~5).}
Fix an AND or OR vertex with local working-row offsets $-2,0,2,4,6,8,10,12$.
Every hole of $B_\tau$ among these eight cells is forced to be a hole in $E$:
\begin{itemize}
  \item Offsets $-2,6,8,12$ (public columns): Stage~1 pre-reads each public column $x$ from the bottom frame up to just before $r_{\mathrm{bot}}(x)$ (its level-$1$ inter-level separator, or marker $M+2$), and the only target holes in that range are the corridor below $y_1$ and possibly $(x,y_1)$.
    In $E$ the corridor is permanently empty (Step~3), and the cells strictly between $y_1$ and $r_{\mathrm{bot}}(x)$ hold boxes: depths $Y_1+1,Y_1+2$ belong to the frozen set $F_{\mathrm{core}}$, and the deeper cells lie on the background segment fixed by the blocking separator at $r_{\mathrm{bot}}(x)$ (Appendix~\ref{app:pstar-bg}).
    Since that separator survives to Stage~6, a target hole at $y_1$ raises the pre-read quota by $1$ and forces that working-row cell to be empty in~$E$.
  \item Offsets $2,10$ (sampling columns $X_{\mathrm{samp}}$): Stage~5 reads them from the bottom before reading the intact marker at $M+4$, after Stage~4 has cleared all non-street rows below~$M$.
    By Steps~2--4, every street cell below $M+4$ on these columns outside $y_1$ and $y_1-2$ (other than the already-consumed bottom-frame cell $(x,2D)$) holds a box in $E$ (background boxes are fixed, and any deeper bottom wire bar crossing $x_c$ keeps its boxes with its three holes within three cells of its own trains).
    Thus on offset $10$ only $(10,y_1)$ can be a hole of $E$ below $M+4$, while on offset $2$ only $(2,y_1)$ and the permanently empty private-branch cell $(2,y_1-2)\in N$ can be holes of $E$ below $M+4$; hence a target hole at $(10,y_1)$ (quota~$1$) or $(2,y_1)$ (quota~$2$) forces that cell to be a hole in~$E$.
  \item Offset $4$ (private column): certified empty in Appendix~\ref{app:pstar-bg} (Stage~3's four bottom reads below its inter-level separator).
  \item Offset $0$ (middle train): by Step~4, its $g_i+h_i=4$ holes strictly above $y_1$ are exactly paid by Stage~2 and Stage~4's first reads, and its half-depth separator below is still required in Stage~6.
    Thus when $(0,y_1)$ is a hole in $B_\tau$, Stage~4's extra top read of $1$ hole must consume $(0,y_1)$.
\end{itemize}
Similarly, when $B_\tau$ has $2$ holes at an outer end ($l^*=2$ or $r^*=2$), the bar corridor meets the second hole from the train, so Stage~1's pre-read on that bar corridor forces $l\geq 2$ or $r\geq 2$ in~$E$.

Now let $I_G=[l-\kappa+1,p]$ and $I_J=[p+3,13-r]$ with $l,r\geq 0$ and $l-\kappa\leq p\leq 11-r$.
\begin{itemize}
  \item \emph{Bit $\gamma_R=[r\leq 1]$:} Since $p\leq 11-r\leq 11$, cell $12$ lies strictly right of $I_G=[l-\kappa+1,p]$, so when cell $12$ is certified empty it cannot lie in $I_G$ or any box run (including $[p+1,p+2]$) and must lie in $I_J$.
    If $\gamma_R^*=1$, cell $12$ is certified empty, so $13-r\geq 12$, i.e., $r\leq 1$; if $\gamma_R^*=0$, the bar-corridor pre-read gives $r\geq 2$.
  \item \emph{Bit $\gamma_L=[l\leq 1]$:} Set $x_L=2-\kappa$ ($-2$ for OR, $0$ for AND).
    Since $I_J$ begins at $p+3\geq l-\kappa+3\geq 3-\kappa>x_L$, cell $x_L$ can lie only in $I_G$.
    If $\gamma_L^*=1$, cell $x_L$ is certified empty, so $l-\kappa+1\leq 2-\kappa$, i.e., $l\leq 1$; if $\gamma_L^*=0$, the bar-corridor pre-read gives $l\geq 2$.
  \item \emph{Bit $\gamma_H=[p\geq 6]$:} Any certified empty cell $x$ excludes $p\in\{x-2,x-1\}$ (since the short bar occupies $[p+1,p+2]$).
    If $\gamma_H^*=1$, certified holes $2,4,6$ exclude $[0,5]$.
    For $p\in[-2,-1]$: in an OR, $(0,y_1)$ is certified empty and excludes $[-2,-1]$; in an AND, if $l\geq 2$ then $p\geq l-2\geq 0$ automatically, while if $l\leq 1$ then $\gamma_L^*=1$ certifies $(0,y_1)$ and excludes $[-2,-1]$.
    Finally, $p\in[-4,-3]$ requires $l-\kappa\leq -3$, which occurs only for OR ($\kappa=4$) with $l\leq 1$; then $\gamma_L^*=1$ certifies $-2$ and excludes $[-4,-3]$.
    Hence $p\geq 6$.
    If $\gamma_H^*=0$, certified holes $8,10$ exclude $[6,9]$; in canonical $B_\tau$ we also have $\gamma_R^*=0$, so the bar-corridor pre-read forces $r\geq 2$ and hence $p\leq 11-r\leq 9$.
    Hence $p\leq 5$.
  \item \emph{Non-emptiness of $I_G$ and $I_J$:}
    If $\gamma_H^*=1$, then $p\geq 6$, so certified hole $2$ lies in $I_G$ and certified hole $12$ lies in $I_J$.
    If $\gamma_H^*=0$, then $p\leq 5$, so certified hole $8$ lies in $I_J$.
    For $I_G$: if $\gamma_L^*=1$, then $x_L\in I_G$; if $\gamma_L^*=0$ and $\gamma_H^*=0$, the vertex must be a satisfied OR (an AND with $\gamma_H^*=\gamma_L^*=0$ violates its constraint), so $l\geq 2$, $p\geq l-4\geq -2$, and $(0,y_1)$ is certified empty; since $I_J$ starts at $p+3\geq 1$, cell $0$ cannot lie in $I_J$ and must lie in $I_G$.
\end{itemize}
Hence both $I_G$ and $I_J$ are nonempty in~$E$, proving that the three runs on the working row never merged during~$\pi$.

\subparagraph*{Five cut-off shapes and first-violation coverage (Step~6).}
At an ordinary wire or outer AND/OR end, let $a\in\{1,2,3,4\}$ be the number of holes at the train end (as in Appendix~\ref{app:ps-sound}: $a\geq 3$ means the train points in, while $a\leq 2$ confines the train gap to offsets $\{0,1\}$) and $h$ the bar-end hole count.
The five cut-off conditions (each paired with ``the player is outside the cut-off region''; Figure~\ref{fig:pstar-traps}) are:
\begin{enumerate}
  \item[$\mathcal{T}_{\mathrm{pkt}}$] \emph{Ordinary pocket} ($a\leq 2$ and $h\leq 1$): the train gap lies in offsets $\{0,1\}$ and the bar has at most $1$ hole, reaching neither the train corridor nor the bar corridor.
  \item[$\mathcal{T}_{\mathrm{rel}}$] \emph{Relay gap} ($p\geq 6$ and $r\geq 2$): the nonempty gap $I_J=[p+3,13-r]\subseteq[9,11]$ misses every public column ($-2,6,8,12$), the private branch ($4$), and the middle train ($0$).
  \item[$\mathcal{T}_{\mathrm{OR}}$] \emph{OR core} ($l\geq 2$, $p\leq 5$, $v\leq 1$): the nonempty core $I_G=[l-3,p]\subseteq[-1,5]$ misses every public column; $I_G\neq\emptyset$ gives $p\geq l-3\geq -1$, ensuring $0\notin I_J$; and $v\leq 1$ disconnects $V$ from $N$.
    If $4\in I_G$, then $N$ is reachable only through $I_G$ (so $I_G\cup N$ is cut off); otherwise $N$ is separated from $I_G$.
  \item[$\mathcal{T}_{\mathrm{mid}}$] \emph{AND core without middle} ($p\leq 5$, $v\leq 1$): since an AND core has left end $l-1\geq -1$, $I_G\subseteq[-1,5]$ is cut off by the exact same argument as~$\mathcal{T}_{\mathrm{OR}}$.
  \item[$\mathcal{T}_{\mathrm{left}}$] \emph{AND core without left} ($p\leq 5$, $l\geq 2$): $I_G=[l-1,p]\subseteq[1,5]$, so the left bar occupies cell~$0$, blocking $V$ and $N$ from reaching $I_G$ through $0$ even if $v\geq 2$.
    If $4\in I_G$, then $N$ (and $V$ if $v\geq 2$) joins the cut-off region because its working-row exit returns only to $I_G$ and cell $0$ is occupied; if $4\notin I_G$, then $I_G$ is separated from $N$ and $V$.
\end{enumerate}
In every case, restoring any violated inequality requires enlarging a gap bordering the cut-off region (increasing $a$, $h$, or $v$, decreasing $l$ or $r$, or shifting $p$ across $5\leftrightarrow 6$), which requires pushing a train, bar, or short bar \emph{away} from the cut-off region---possible only by pushing from inside it; pushes from outside can only push those runs further in.
Thus each condition is invariant while the player remains outside.

Every first violation at a vertex $u$ (with the player pushed to the far end of the reversed train, hence outside~$u$) hits one of these five shapes:
\begin{itemize}
  \item \emph{Wire:} neither train points in ($a_1,a_2\leq 2$).
    The two bar ends sum to $3$ holes, so at least one end has $h\leq 1$, hitting~$\mathcal{T}_{\mathrm{pkt}}$.
  \item \emph{OR:} all three trains point away ($a_l,a_r\leq 2$ and $v\leq 1$).
    If $l\leq 1$ or $r\leq 1$, that outer pocket hits $\mathcal{T}_{\mathrm{pkt}}$.
    Otherwise $l,r\geq 2$; then $p\geq 6$ hits $\mathcal{T}_{\mathrm{rel}}$ and $p\leq 5$ hits~$\mathcal{T}_{\mathrm{OR}}$.
  \item \emph{AND:} the heavy train points away ($a_r\leq 2$) and at least one light train points away ($a_l\leq 2$ or $v\leq 1$).
    If $r\leq 1$, the right pocket hits $\mathcal{T}_{\mathrm{pkt}}$.
    Otherwise $r\geq 2$; if $p\geq 6$, this hits $\mathcal{T}_{\mathrm{rel}}$.
    For $p\leq 5$: if $v\leq 1$, this hits $\mathcal{T}_{\mathrm{mid}}$; if $a_l\leq 2$, then $l\leq 1$ hits $\mathcal{T}_{\mathrm{pkt}}$ on the left and $l\geq 2$ hits $\mathcal{T}_{\mathrm{left}}$.
\end{itemize}
Step~5 decodes a final state satisfying every vertex constraint and $\gamma_H^*=\gamma_R^*$, which avoids all five shapes---contradiction.

\section{\texorpdfstring{Details for PushPush-$k$S and PushPush-$*$}{Details for PushPush-kS and PushPush-*}}
\label{app:pushpush}

This appendix records the exact coordinates, walkability proof, door transition verification, exhaustive wrong-push case analysis, and seven-round quota accounting omitted from Section~\ref{sec:pushpush}.

\subsection{Coordinates, room layout, and walkability}
\label{app:pp-coords}

Let an instance of directed symmetric self-closing doors have $L$ locations $\{0,\dots,L-1\}$, $d$ doors $(s_0,t_0,s_1,t_1,\mathrm{bit})$, start location $v_{\mathrm{start}}$, and target location $v_{\mathrm{target}}$.
We first assign local row coordinates starting at $g=0$ (north partition of the first room) and then apply a global vertical shift.

\subparagraph*{Door rooms.}
For each door $i\in\{1,\dots,d\}$ with north partition $g_i$ and south partition $g_i+90$, the six base slots lie at
\[
  g_i + 10,\quad g_i + 30,\quad g_i + 40,\quad g_i + 50,\quad g_i + 60,\quad g_i + 80,
\]
with valid output sides $+1,-1,-1,+1,+1,-1$ respectively, and input-pin sides $\varepsilon_3$ equal to the negatives $-1,+1,+1,-1,-1,+1$.
Each slot row joins $Y_P$; the initial stored box sits at $(c,g_i+30)$ if $\mathrm{bit}=0$ and at $(c,g_i+60)$ if $\mathrm{bit}=1$.
Four internal wires connect $(g_i+39)\to(g_i+80)$, $(g_i+79)\to(g_i+60)$, $(g_i+51)\to(g_i+10)$, and $(g_i+11)\to(g_i+30)$; external wires link $(g_i+61)$ to an input of $t_0$, $(g_i+29)$ to an input of $t_1$, an exit of $s_0$ to $(g_i+40)$ (when $s_0\neq v_{\mathrm{target}}$), and an exit of $s_1$ to $(g_i+50)$ (when $s_1\neq v_{\mathrm{target}}$; without loss of generality $v_{\mathrm{target}}$ has no outgoing passages).
In the storage construction of Section~\ref{sec:pp-storage}, we also add the cleanup slot $E_i=g_i+70$ to $Y_P$ with valid output row $E_i-1=g_i+69$ (side $-1$) and input-pin side $\varepsilon_3=+1$.

\subparagraph*{Location and junction rooms.}
A junction room with $\ell\geq 0$ inputs and $r_{\mathrm{out}}\in\{0,1,2\}$ exits has north partition $g$, south partition $g'=g+20+8\ell$, and input rows $g+10+8j$ ($0\leq j<\ell$), all placed in $Y_P$ with input-pin side $\varepsilon_3=+1$.
If $r_{\mathrm{out}}\geq 1$, it places a north cap at $g+2\in Y_{\mathrm{cap}}$ with valid output row $g+3$ (side $+1$); if $r_{\mathrm{out}}=2$, it also places a south cap at $g'-2\in Y_{\mathrm{cap}}$ with valid output row $g'-3$ (side $-1$).
For each location $v$:
\begin{itemize}
  \item its primary room has one input per door passage ending at $v$, plus one extra input row holding the initial signal box if $v=v_{\mathrm{start}}$;
  \item if $v=v_{\mathrm{target}}$, it has $r_{\mathrm{out}}=1$ (north cap only) and its exit $z=g+3$ is the target parking row;
  \item if $v\neq v_{\mathrm{target}}$ and $v$ has $q$ outgoing door passages, we set $r_{\mathrm{out}}=\min(2,q)$ and, when $q>2$, recursively split the $q$ destinations into two balanced halves, wiring a half of size~$1$ directly to its destination and feeding any half of size $\geq 2$ into a $1$-input, $2$-output auxiliary junction room until each leaf has at most $2$ destinations.
\end{itemize}
In the storage construction, we append the $d$ cleanup wires $(c,z)\to(c,E_1)$ and $(c,E_i-1)\to(c,E_{i+1})$ ($1\leq i<d$), and when $d>0$ the signal ends at the final signal cell $(c,E_d-1)$; the target parking row is still~$z$.
If $N$ is the encoding length of the source instance, a location of out-degree $q\geq 2$ adds $q-2$ auxiliary rooms, so the binary choice trees add at most $2d$ auxiliary junction rooms; the total number of rooms, input rows, and wires is $O(N)$, and the final partition coordinate $g_{\max}$ is $O(N)$.

\subparagraph*{Global dimensions and wire pins.}
Let $n$ be the total number of wires.
Set
\[
  \mathrm{shift} = 20n + 15,\qquad P = 30n + 40,\qquad c = P - 1,\qquad w_0 = P + 6,\qquad h_0 = g_{\max} + 2\,\mathrm{shift} + 1,
\]
so $\mu = w_0 - 2 - P = 4$, and increase every room row coordinate by $\mathrm{shift}$.
We also add $g\pm 1$ to $Y_P$ for every $g\in Y_{\mathrm{part}}$.
For wire $i\in\{0,\dots,n-1\}$ connecting shifted output row $r$ to shifted input row $z'$ with sides $\varepsilon_1,\varepsilon_3\in\{-1,+1\}$, define its three private columns and two private rows by
\[
  x_{i,1} = 30i + 8,\qquad x_{i,2} = 30i + 15,\qquad x_{i,3} = 30i + 24,
\]
\[
  y_{i,1} = \mathrm{level}(2i,\; \varepsilon_1 = +1),\qquad y_{i,2} = \mathrm{level}(2i+1,\; \varepsilon_3 = -1),\qquad \varepsilon_2 = \operatorname{sign}(y_{i,2} - y_{i,1}),
\]
where $\mathrm{level}(j,\mathrm{true}) = g_{\max} + \mathrm{shift} + 10 + 10j$ (south of all rooms) and $\mathrm{level}(j,\mathrm{false}) = 5 + 10j$ (north of all rooms).
Notice that $\varepsilon_1 = +1$ puts $y_{i,1}$ south of all rooms ($\operatorname{sign}(y_{i,1}-r)=+1=\varepsilon_1$) and $\varepsilon_1=-1$ puts $y_{i,1}$ north of all rooms ($\operatorname{sign}(y_{i,1}-r)=-1=\varepsilon_1$); likewise $\varepsilon_3=-1$ puts $y_{i,2}$ south of all rooms ($\operatorname{sign}(z'-y_{i,2})=-1=\varepsilon_3$) and $\varepsilon_3=+1$ puts $y_{i,2}$ north of all rooms ($\operatorname{sign}(z'-y_{i,2})=+1=\varepsilon_3$).
Because $0\leq 2i < 2i+1 < 2n$, all private rows lie in $[5,\, 20n-5]$ or $[g_{\max}+\mathrm{shift}+10,\, h_0-16]$, separated by at least $10$ rows from each other, at least $9$ rows from every room and rack row, and at least $5$ rows from the frame rows $0$ and $h_0-1$.
All $6n$ wire pins
\[
  p_1=(x_{i,1}-1,r),\quad p_2=(x_{i,1},y_{i,1}+\varepsilon_1),\quad p_3=(x_{i,3}+1,y_{i,1}),
\]
\[
  p_4=(x_{i,3},y_{i,2}+\varepsilon_2),\quad p_5=(x_{i,2}-1,y_{i,2}),\quad p_6=(x_{i,2},z'+\varepsilon_3)
\]
therefore have pairwise distinct $x$-coordinates in $\{7,\dots,30n-5\}$ and pairwise distinct $y$-coordinates disjoint from $Y_P\cup Y_{\mathrm{part}}\cup Y_{\mathrm{cap}}$ (and, without the cleanup wires, also disjoint from the target parking row; on the storage board, when $d>0$, only the first cleanup wire's pin $p_1$ lies on the target parking row).
The initial player stands at the lower right corner $(w_0-1,h_0-1)$, and the board has width $O(N)$, height $O(N)$, and area $O(N^2)$.

\subparagraph*{Walkability.}
At any point during canonical play (and at the start and end), every occupied column belongs to one of the pairwise separated two-column bands $(x_{i,1}-1,x_{i,1})$, $(x_{i,2}-1,x_{i,2})$, $(x_{i,3},x_{i,3}+1)$, or $(c,P)$, and row $0$ is completely empty.
For any column $x$, at least one of $x$, $x-1$, or $x+1$ is an entirely empty column (the nearest \emph{lane} $\lambda(x)$).
To walk from any empty cell $(x,y)$ to any target pushing cell $(u,v)$, the player walks horizontally at most one step to $(\lambda(x),y)$, north to $(\lambda(x),0)$, horizontally along row $0$ to $(\lambda(u),0)$, south to $(\lambda(u),v)$, and horizontally at most one step to $(u,v)$.
Every support cell required along the canonical trajectory is empty:
\begin{itemize}
  \item inside a room, two active slots on column $c$ are separated by at least $8$ rows, so the vertical pushing cell behind the pushed box is empty; to push a signal west from an output row $r$, the player stands at $(P,r)$, which is empty since $r\notin Y_P$;
  \item at each of the six turns of wire $i$, the pin that just stopped the signal lies in the direction of the \emph{incoming} slide, whereas the next slide is perpendicular, so the player stands at $(x_{i,1},r-\varepsilon_1)$, $(x_{i,1}-1,y_{i,1})$, $(x_{i,3},y_{i,1}-\varepsilon_2)$, $(x_{i,3}+1,y_{i,2})$, $(x_{i,2},y_{i,2}-\varepsilon_3)$, and $(x_{i,2}-1,z')$ respectively---all empty because no other box shares their column or row;
  \item after parking at $(c,z)$, the same five-segment route reaches $(w_0-1,h_0-1)$ via column $w_0-1$.
\end{itemize}

\subsection{Door transitions and exhaustive wrong-push case analysis}
\label{app:pp-traps}

\subparagraph*{Door room transitions.}
Under the backbone invariant, a door room with north partition $g$ and south partition $g+90$ contains one stored box on column $c$ at a slot $m\in\{10,30,40,50,60,80\}$ (relative to $g$).
When a signal arrives at an input slot $e\neq m$, sliding one box onto the other produces the following outcomes:
\begin{center}
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}ccccl@{}}
    \toprule
    In $e$ & Stored $m$ & Push $m\to e$ (store $e$) & Push $e\to m$ (store $m$) & Outcome \\
    \midrule
    $40$ (check $\alpha$) & $30$ ($\alpha$) & emit $39\to 80$ & emit $31$ (dead) & Passage $0$, step 1 \\
    $80$ (high) & $40$ & emit $79\to 60$ & emit $41$ (dead) & Passage $0$, step 2 \\
    $60$ ($\beta$) & $80$ & emit $61\to t_0$ & emit $79\to 60$ (retry) & Passage $0$, commit \\
    $40$ (check $\alpha$) & $60$ ($\beta$) & emit $41$ (dead) & emit $59$ (dead) & Blocked (wrong state) \\
    \midrule
    $50$ (check $\beta$) & $60$ ($\beta$) & emit $51\to 10$ & emit $59$ (dead) & Passage $1$, step 1 \\
    $10$ (low) & $50$ & emit $11\to 30$ & emit $49$ (dead) & Passage $1$, step 2 \\
    $30$ ($\alpha$) & $10$ & emit $29\to t_1$ & emit $11\to 30$ (retry) & Passage $1$, commit \\
    $50$ (check $\beta$) & $30$ ($\alpha$) & emit $49$ (dead) & emit $31$ (dead) & Blocked (wrong state) \\
    \bottomrule
  \end{tabular}
\end{center}
Notice that all four reachable dead rows ($31,41,49,59$) lie among the input-pin sides $z'+\varepsilon_3$ of door slots, and that the retry at step~3 of either passage preserves the stored staging box and re-enters the exact same commit slot, so every reachable arrival occurs at $e\neq m$.
On the storage board, $(c,E_i)=(c,g_i+70)$ is empty prior to cleanup, so vertical slides between $40,60,80$ pass through it without stopping; no normal or wrong move inside the door room can stop at $(c,E_i)$.

\subparagraph*{Exhaustive wrong-push analysis (proof of Lemma~\ref{lem:pp-decode}).}
Suppose a trajectory $\pi$ obeys the backbone invariant and has not yet placed a box at $(c,z)$ (hence no cleanup wire has fired on the storage board).
Because no two wire pins share a row or column and every room without the signal is immobile, every wire pin other than the one aligned with the active signal has no second box on its row or column (so pushing it hits the frame, violating the backbone invariant).
The remaining pushes that are not listed below (pushing the signal away from its next pin, pushing the signal together with the pin it rests on, pushing a signal east from an output row, pushing two adjacent boxes of a room vertically, or pushing a rack box, partition, or cap) slide a box into the frame or a forbidden cell or move the backbone, so they violate the backbone invariant.
At any canonical turn along wire $i$ (or at a dead-row emission from a room), we list every other possible first wrong push and its stopping cell:
\begin{enumerate}
  \item \emph{Reverse-pushing $p_1=(x_{i,1}-1,r)$ east toward $(c,r)$:}
    $p_1$ stops at $(c-1,r)$.
    Column $c-1$ holds no other box, row $r$ holds no third box (since $(P,r)$ is empty), and the signal remains vertically adjacent to the stored box or cap on column $c$.
    Neither box on column $c$ can separate vertically without hitting a forbidden cell or moving a frozen end-cap (violating the backbone invariant), and the horizontal pair $\{(c-1,r),(c,r)\}$ has no stopper to its east or west.
    No further legal push exists.
  \item \emph{Reverse-pushing $p_2=(x_{i,1},y_{i,1}+\varepsilon_1)$ toward $(x_{i,1},r)$:}
    $p_2$ stops at $(x_{i,1},r+\varepsilon_1)$.
    Because $\varepsilon_1$ points away from the room box adjacent to $(c,r)$, row $r+\varepsilon_1$ is completely empty (even on $c$ and $P$).
    The signal stays pinned against $p_1=(x_{i,1}-1,r)$ on row $r$ (no third box on row $r$), and column $x_{i,1}$ has no third box.
    No further legal push exists.
  \item \emph{Reverse-pushing $p_3=(x_{i,3}+1,y_{i,1})$ west toward $(x_{i,1},y_{i,1})$, or $p_5=(x_{i,2}-1,y_{i,2})$ east toward $(x_{i,3},y_{i,2})$:}
    The pin stops at $(x_{i,1}+1,y_{i,1})$ (resp.\ $(x_{i,3}-1,y_{i,2})$).
    Columns $x_{i,1}+1$ and $x_{i,3}-1$ are completely empty, rows $y_{i,1}$ and $y_{i,2}$ have no third box, and the signal stays pinned against its vertical pin $p_2$ (resp.\ $p_4$) with no third box on column $x_{i,1}$ (resp.\ $x_{i,3}$).
    No further legal push exists.
  \item \emph{Reverse-pushing $p_4=(x_{i,3},y_{i,2}+\varepsilon_2)$ toward $(x_{i,3},y_{i,1})$:}
    $p_4$ stops at $(x_{i,3},y_{i,1}+\varepsilon_2)$.
    If $\varepsilon_2\neq \varepsilon_1$, row $y_{i,1}+\varepsilon_2$ is completely empty and no further push exists.
    If $\varepsilon_2=\varepsilon_1$, row $y_{i,1}+\varepsilon_1$ contains exactly one other box, namely $p_2=(x_{i,1},y_{i,1}+\varepsilon_1)$.
    The only possible next push slides either $(x_{i,3},y_{i,1}+\varepsilon_1)$ west onto $p_2$ (landing at $(x_{i,1}+1,y_{i,1}+\varepsilon_1)$) or $p_2$ east onto $(x_{i,3},y_{i,1}+\varepsilon_1)$ (landing at $(x_{i,3}-1,y_{i,1}+\varepsilon_1)$).
    In both outcomes, the two boxes sit adjacent on row $y_{i,1}+\varepsilon_1$ with no third box, the displaced box lies in empty column $x_{i,1}+1$ or $x_{i,3}-1$, column $x_{i,1}$ has no other box, and on column $x_{i,3}$ the original signal stays pinned at $(x_{i,3},y_{i,1})$ against $p_3=(x_{i,3}+1,y_{i,1})$ (either alone on column $x_{i,3}$ or vertically adjacent to $(x_{i,3},y_{i,1}+\varepsilon_1)$ with no third box).
    No further push exists, and column $c$ is untouched.
  \item \emph{Reverse-pushing $p_6=(x_{i,2},z'+\varepsilon_3)$ toward $(x_{i,2},y_{i,2})$:}
    $p_6$ stops at $(x_{i,2},y_{i,2}+\varepsilon_3)$.
    The analysis is identical to Case~4: if $\varepsilon_3\neq \varepsilon_2$, row $y_{i,2}+\varepsilon_3$ is empty; if $\varepsilon_3=\varepsilon_2$, it may interact once with $p_4=(x_{i,3},y_{i,2}+\varepsilon_2)$, stranding the pair in empty column $x_{i,3}-1$ or $x_{i,2}+1$ while the signal stays pinned at $(x_{i,2},y_{i,2})$ against $p_5=(x_{i,2}-1,y_{i,2})$.
    Column $c$ is untouched.
  \item \emph{Emitting onto a dead row $z'+\varepsilon_3$ from a door room (or sliding into a capless end):}
    Sliding into a capless end hits $(c,g\pm 1)$, violating the backbone invariant immediately.
    On a dead row $z'+\varepsilon_3$, either no box lies west of $c$ (so pushing west hits the boundary), or the sole box west of $c$ is the final pin $p_6=(x_{j,2},z'+\varepsilon_3)$ of the wire feeding slot $z'$.
    Pushing the signal west onto $p_6$ lands it at $(x_{j,2}+1,z'+\varepsilon_3)$ in the empty column $x_{j,2}+1$, while reverse-pushing $p_6$ east lands it at $(c-1,z'+\varepsilon_3)$ in the empty column $c-1$.
    In either outcome, row $z'+\varepsilon_3$ has no third box, the remaining box in the door room sits alone against column $P$ (or vertically adjacent to the trapped signal with no third box), and no further push can move any box into $(c,z)$ or into any cleanup slot $(c,E_i)$.
\end{enumerate}
In every case, a contiguous run of boxes alone on a line cannot be pushed even at unbounded strength without hitting the frame (or a forbidden partition neighbour on column $c$), and adjacent boxes have no space between them for a reverse push.
Thus no continuation obeying the backbone invariant can ever reach $(c,z)$ or any $(c,E_i)$, completing the proof of Lemma~\ref{lem:pp-decode}.

\subsection{Seven-round quota accounting and verification}
\label{app:pp-quotas}

On the work board $R$ of Section~\ref{sec:pp-board}, of size $w_0\times h_0$ with rack column $P$, $\mu=w_0-2-P=4$, and $Y_{\mathrm{occ}} = Y_{\mathrm{part}}\cup Y_{\mathrm{cap}}\cup\{z\}$, the seven-round program $\mathcal{P}_7$ has exact quotas:
\begin{align*}
  q^{(1)}_x &= h_0\cdot \mathbf{1}[x\in\{0,w_0-1\}], &
  q^{(2)}_y &= (w_0-2)\cdot \mathbf{1}[y\in\{0,h_0-1\}],\\
  q^{(3)}_x &= 0, &
  q^{(5)}_x &= 0,\\
  q^{(4)}_y &= \mu\cdot\mathbf{1}[y\in Y_P] + (\mu+1)\cdot\mathbf{1}[y\in Y_{\mathrm{occ}}], &
  q^{(6)}_y &= (P-1)\cdot\mathbf{1}[\exists g\in Y_{\mathrm{part}}:\ |y-g|=1],
\end{align*}
and for every $x\in\{1,\dots,w_0-2\}$, $q^{(7)}_x$ equals the number of cells $(x,y)$ with $1\leq y\leq h_0-2$ that are holes in $B_{\mathrm{can}}$ and were not deleted in Rounds~4 or~6 (i.e., $x\leq w_0-2-q^{(4)}_y$ and $x>q^{(6)}_y$).

\subparagraph*{Exact cuts, fullness, and state independence.}
In any canonical parked configuration $B_{\mathrm{can}}$, the sets $Y_P$ and $Y_{\mathrm{occ}}=Y_{\mathrm{part}}\cup Y_{\mathrm{cap}}\cup\{z\}$ are pairwise disjoint, and every wire pin avoids $Y_P\cup Y_{\mathrm{occ}}$ and every row $g\pm 1$ ($g\in Y_{\mathrm{part}}$):
\begin{itemize}
  \item Rounds~1 and~2 delete every cell of the empty frame (exact cuts at the board edge).
  \item In Round~4, for every $y\in Y_P$, $(P,y)\in B_{\mathrm{can}}$ and columns $P+1,\dots,w_0-2$ are empty, so the rightmost hole run has exact length $\mu=q^{(4)}_y$.
    For every $y\in Y_{\mathrm{occ}}$, $(P,y)\notin B_{\mathrm{can}}$ and $(c,y)\in B_{\mathrm{can}}$, so the rightmost hole run has exact length $\mu+1=q^{(4)}_y$.
  \item In Round~6, for every $g\in Y_{\mathrm{part}}$, row $g\pm 1$ lies in $Y_P$ (so Round~4 deleted columns $P+1,\dots,w_0-2$), $(P,g\pm 1)\in B_{\mathrm{can}}$, and columns $1,\dots,c$ are all empty, so the leftmost hole run has exact length $P-1=q^{(6)}_{g\pm 1}$.
  \item Round~7 deletes every remaining hole in each column $x$.
    Because each remaining hole of $R\setminus B_{\mathrm{can}}$ is counted once in Round~7 and every cell deleted in Rounds~1--6 is a hole of $R\setminus B_{\mathrm{can}}$, the seven rounds sum to $|R\setminus B_{\mathrm{can}}| = w_0 h_0 - |B_0|$ (the program is full) and accept $R\setminus B_{\mathrm{can}}$ with exact run cuts.
  \item Finally, changing any door $i$'s state swaps the box between $(c,\alpha_i)$ and $(c,\beta_i)$.
    Since $\alpha_i,\beta_i\in Y_P\setminus(Y_{\mathrm{occ}}\cup\{g\pm 1:g\in Y_{\mathrm{part}}\})$, we have $q^{(4)}_{\alpha_i}=q^{(4)}_{\beta_i}=\mu$ (stopping east of column $P$) and $q^{(6)}_{\alpha_i}=q^{(6)}_{\beta_i}=0$.
    Hence both $(c,\alpha_i)$ and $(c,\beta_i)$ survive into Round~7 on column $c$, so $q^{(7)}_c$ (and every other quota) is independent of the final door states.
\end{itemize}

\section{\texorpdfstring{Details for Push-$k$FS}{Details for Push-kFS}}
\label{app:push-k-fs}

This appendix records the exact coordinates, phase assignment, AND fan-out, and single-box macros for the $k$-independent walled board of Section~\ref{sec:push-k-fs}.
Coordinates have $x$ increasing rightward and $y$ increasing downward.

\subsection{Gadget coordinates, phase encoding, and the AND fan-out}
\label{app:pkfs-geom}

All AND and OR cores are placed only by translation; routing utilities may be rotated and reflected.
Semi-infinite wall strips below indicate port templates truncated at matching splices (with at least $16$-cell straight buffer segments and $3$-cell overlap preserving all $1$-cell neighbourhoods).

\begin{center}
  \scriptsize
  \setlength{\tabcolsep}{2.5pt}
  \begin{tabular}{@{}lll@{}}
    \toprule
    Gadget & Fixed walls & Normal box slots ($q\in\{0,1\}$ or $(a,b,c)$) \\
    \midrule
    Line & $y\in\{1,2\}$ & $(2j+q,0)$ \\
    Corner & $\{x\leq 2,\,y\in\{-2,-1\}\}$ & $F=(-2+q,0),\,U=(0,1+q);\,K=(0,0)$ \\
           & $\cup\{x\in\{1,2\},\,y\geq -2\}$ & \\
    Shifter & $\{y\in\{1,2\}\}$ & $D=(q,0),\,E=(5+q,0)$ \\
            & $\cup\{x\in[2,4],\,y\in\{-2,-1\}\}$ & \\
    Flip & $\{y\in\{1,2\},\,x\leq 0\text{ or }x\in\{2,3\}\}$ & $H=(-2+q,0),\,I=(3q,0),\,J=(4+q,0)$ \\
         & $\cup\{y\in\{-2,-1\},\,x\in\{0,1\}\text{ or }x\geq 3\}$ & passage: $(1,2)\to\dots\to(2,-2)$ \\
    OR & $\{y\in\{1,2\}\}\cup\{x\in\{5,6\},\,y\leq -1\}$ & $D=(1-a,0),\,A=(3-a,0),\,C=(8-c,0),$ \\
       & & $M=(10-c,0),\,V=(4,-1-b),\,E=(4,-3-b)$ \\
    AND & $\{x\geq -3,\,y\in\{1,2\}\}$ & $D=(1-a,0),\,A=(3-a,0),\,C=(7-c,0),$ \\
    (prot.) & $\cup\{x\in\{-3,-2\},\,y\leq 2\}$ & $M=(9-c,0),\,V=(3,-1-b),\,E=(3,-3-b),$ \\
            & $\cup\{x\in\{4,5\},\,y\leq -1\}$ & $U=(-1,-1-a),\,S=(-1,-3-a);\,K=(-1,0)$ \\
    \bottomrule
  \end{tabular}
\end{center}
Here $a,b\in\{0,1\}$ record inflow on the two inputs and $c\in\{0,1\}$ records \emph{outflow} on the third port, so legal NCL states satisfy $c\leq a\wedge b$ (AND) and $c\leq a\vee b$ (OR).
The protected AND simply glues a concave corner transformed by $(x,y)\mapsto(-1-x,-y)$ onto AND's left input, identifying the corner's $F$ box with $D=(1-a,0)$ and replacing the leftward tail by the upward $A$ track at $x=-1$.

\subparagraph*{AND fan-out and global layout.}
Because the upward $A$ track ($x=-1$) sits only four columns west of $V$ ($x=3$), every AND core uses a fixed finite fan-out template (Figure~\ref{fig:pk-app-fanout}(a)):
along $x=-1$ upward, place ordinary boxes at $y=-1-a,-3-a,\dots,-19-a$, a vertical flip transformed by $(x,y)\mapsto(-1-y,-21-x)$ with middle box $I=(-1,-21-3a)$ and $J=(-1,-25-a)$, ordinary boxes up to $y=-59-a$, and a standard concave corner at $K_2=(-1,-61)$ turning $A$ westward.
On the $V$ side, the flip's detour reaches only $x=2$, leaving $V$'s track ($x=3$) and wall ($x=4,5$) untouched; the upper corner's top wall ends at $x=1$, also clearing~$V$.
Every AND and OR core therefore exposes three separated straight tails pointing west, north, and east.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,0.00) rectangle (134.00,59.50);
\path[fill=black!50,draw=black!75] (22,12) rectangle (55,15);
\path[fill=black!50,draw=black!75] (22,15) rectangle (25,31);
\path[fill=black!50,draw=black!75] (22,33) rectangle (25,37);
\path[fill=black!50,draw=black!75] (28,27) rectangle (31,31);
\path[fill=black!50,draw=black!75] (28,35) rectangle (31,52);
\path[fill=black!50,draw=black!75] (8,49) rectangle (31,52);
\path[fill=black!50,draw=black!75] (36,17.5) rectangle (39,55);
\draw[line width=1.1pt,trainfill!90!black] (26.5,16.2) -- (26.5,47.5) -- (8,47.5);
\draw[line width=1.1pt,trainfill!90!black] (26.5,16.2) -- (55,16.2);
\draw[line width=1.1pt,trainfill!90!black] (34.5,17.5) -- (34.5,55);
\draw[->,sepred,line width=0.65pt,densely dashed] (26.5,32) -- (32.5,32) -- (32.5,25.5) -- (26.5,25.5);
\node[fill=cutfill,draw=sepred,inner sep=1pt,font=\fontsize{6.8}{7}\selectfont] at (26.5,16.2) {$K_1$};
\node[fill=barfill,draw=black,inner sep=1pt,font=\fontsize{6.8}{7}\selectfont] at (26.5,32.0) {$I$};
\node[fill=cutfill,draw=sepred,inner sep=1pt,font=\fontsize{6.8}{7}\selectfont] at (26.5,47.5) {$K_2$};
\node[figure label,anchor=east,font=\fontsize{7.3}{8}\selectfont] at (21.2,32.0) {$y=-21$};
\node[figure label,anchor=south,font=\fontsize{7.3}{8}\selectfont] at (19.5,52.6) {$y=-61$};
\node[figure label,anchor=south,font=\fontsize{7.5}{8.5}\selectfont] at (34.5,55.5) {$V$ ($x=3$)};
\node[figure label,anchor=east,font=\fontsize{7.5}{8.5}\selectfont] at (7.5,47.5) {$A$ (west)};
\node[figure label,anchor=west,font=\fontsize{7.5}{8.5}\selectfont] at (55.5,16.2) {$C$};
\node[figure label,anchor=west,align=left,font=\fontsize{7.0}{8.0}\selectfont,text=sepred!90!black] at (40.2,29.0) {detour reaches\\$x=2$ (clears $B$)};
\draw[dimline] (26.5,9.5) -- (34.5,9.5);
\node[figure label,anchor=north,font=\fontsize{7.4}{8}\selectfont] at (30.5,9.0) {$4$ cols};
\node[figure label,anchor=north,font=\fontsize{8.3}{9.5}\selectfont] at (33.0,4.5) {(a)~Push-$k$FS AND fan-out ($w=2$)};
\draw[black!20,line width=0.4pt] (65.5,5.0) -- (65.5,57.5);
\path[ordinary box] (77,11) rectangle (126,15);
\path[ordinary box] (77,15) rectangle (81,31);
\path[ordinary box] (77,33) rectangle (81,37);
\path[ordinary box] (84,27) rectangle (88,31);
\path[ordinary box] (84,35) rectangle (88,50);
\path[ordinary box] (70,46) rectangle (88,50);
\path[ordinary box] (114,17.5) rectangle (118,55);
\draw[line width=1.1pt,trainfill!90!black] (82.5,16.2) -- (82.5,44.5) -- (70,44.5);
\draw[line width=1.1pt,trainfill!90!black] (82.5,16.2) -- (126,16.2);
\draw[line width=1.1pt,trainfill!90!black] (112.5,17.5) -- (112.5,55);
\path[reach hole,opacity=0.65] (88.5,17.5) rectangle (111.5,50.0);
\draw[dimline] (88.5,35.0) -- (111.5,35.0);
\node[figure label,anchor=south,align=center,font=\fontsize{7.4}{8.4}\selectfont] at (100.0,35.8) {$>5w$ cols\\open space};
\node[fill=cutfill,draw=sepred,inner sep=1pt,font=\fontsize{6.6}{7}\selectfont] at (82.5,16.2) {$K_1$};
\node[fill=barfill,draw=black,inner sep=1pt,font=\fontsize{6.6}{7}\selectfont] at (82.5,32.0) {$I$};
\node[fill=cutfill,draw=sepred,inner sep=1pt,font=\fontsize{6.6}{7}\selectfont] at (82.5,44.5) {$K_2$};
\node[figure label,anchor=east,font=\fontsize{7.4}{8}\selectfont] at (69.5,44.5) {$\pi_A$};
\node[figure label,anchor=south,font=\fontsize{7.4}{8}\selectfont] at (112.5,55.5) {$\pi_V$ ($x=3$)};
\node[figure label,anchor=west,font=\fontsize{7.4}{8}\selectfont] at (126.5,16.2) {$\pi_C$};
\draw[dimline] (82.5,9.5) -- (112.5,9.5);
\node[figure label,anchor=north,font=\fontsize{7.4}{8}\selectfont] at (97.5,9.0) {$6w+12$ cols ($x=s$ to $x=3$)};
\node[figure label,anchor=north,font=\fontsize{8.3}{9.5}\selectfont] at (100.0,4.5) {(b)~Push-$k$S finite AND core ($7$ blocks $\geq w\times w$)};
\end{tikzpicture}%
  \caption{Separating AND's narrow vertical inputs into west, north, and east ports.
    (a)~In Push-$k$FS ($w=2$), a fixed flip at $y=-21$ and upper corner at $y=-61$ turn $A$ west while keeping the flip detour at $x\leq 2$, clear of $V$ at $x=3$.
    (b)~In Push-$k$S ($w=k+1$), moving the protective corner far west to $x=s=-6w-9$ yields a seven-rectangle finite core (each block $\geq w\times w$) with more than $5w$ open columns between the $A$ branch and~$V$.}
  \label{fig:pk-app-fanout}
\end{figure}

For the global board, compute a planar orthogonal grid drawing of the cubic graph~$G$~\cite{tamassia1987embedding}, compress its distinct $x$- and $y$-coordinates to integer ranks (keeping polynomial area), and scale by a large constant~$\lambda$ (chosen so every straight segment has length at least~$60$).
Inside each vertex box, match the cyclic order of the three incident edges by permuting AND's two light inputs or OR's three inputs (without rotating the core) and wiring the three tails with one of finitely many constant-size orthogonal templates (also with segment lengths at least~$60$).
Insert a flip whenever wall sides mismatch between consecutive bends, and insert one extra pair of flips on a straight segment of every edge: each flip gives the player a crossing of the edge, and the second flip restores the wall side.
Finally, surround the bounding box by a $20$-cell empty margin and place the player in the outer margin.

\subparagraph*{Per-edge phase encoding and check of (C1)--(C3).}
Orient each edge $e=uv$ arbitrarily and write $q=1$ for $v\to u$.
At every port with outward unit vector~$d$ and non-inflow slot $X_{\mathrm{out}}$, the boundary slot is $X(\iota)=X_{\mathrm{out}}+\iota d$ (where $\iota=1$ means inflow).
At $u$ this is $X_{\mathrm{out},u}+qd_u$, and at $v$ it is $X_{\mathrm{out},v}+(1-q)d_v = (X_{\mathrm{out},v}+d_v)+q(-d_v)$, matching the path tangent at both ends for all port combinations.
At the port where $e$ leaves the vertex box of~$u$, the box in this boundary slot is the \emph{outer port box} $X_{e,u}$ read by the decoding of Section~\ref{sec:push-k-s}.
Every utility propagates $q\in\{0,1\}$ forward (and $1-q$ when traversed in reverse); on each straight segment (between consecutive bends or ports) whose endpoint reference-slot distance is odd, insert one phase shifter (gap~$5$) and fill the remaining even distance at spacing~$2$, avoiding duplicate boxes at splices.
Thus every NCL orientation $\rho$ uniquely defines a complete normal configuration $B_\rho$.

Every track cell in a straight line, phase shifter, or flip borders a wall on at least one side, so its only arcs in $D_W$ stay on its line; concave corners add only arcs into the sink~$K$.
Because all logic gates share one orientation, the only cross-track arcs between live tracks are $(3,-1)\to(3,0)$ (AND) and $(4,-1)\to(4,0)$ (OR), both vertical-to-horizontal; no cycle can mix directions, giving~(C2).
Every box's phase-$0$ and phase-$1$ slots lie in the same bidirectional straight SCC (including flip's $I$ from $0$ to~$3$), giving~(C1).
Intra-track target spacings are $2$ (lines, splices, $D/A$, $V/E$, $C/M$), $\geq 4$ ($A/C$ in AND and in OR), $5$ (phase shifter), and $(2,4)$ or $(4,2)$ (flip), with no target at~$K$, giving~(C3).

\subsection{Single-box macros}
\label{app:pkfs-macros}

In the macros below, every push moves one box; $I\!\to^3$ denotes three consecutive single pushes of~$I$.
Whenever an edge reverses from $v\to u$ to $u\to v$, we execute the lose-inflow macro at~$u$, sweep the utilities and straight segments along the edge from $u$ toward~$v$ (pushing leading boxes ahead of trailing boxes on each straight segment), and end with the gain-inflow macro at~$v$.
This propagation order prepares the exact outer neighbour on each side of the active utility ($P_1=(-4,0),P_2=(0,4)$ for a corner; $P_1=(-2,0),P_2=(8,0)$ for a phase shifter; $P_1=(-4,0),P_2=(7,0)$ for a flip).

\begin{center}
  \footnotesize
  \setlength{\tabcolsep}{5pt}
  \begin{tabular}{@{}lll@{}}
    \toprule
    Utility / transition & Forward ($q:0\to 1$) & Reverse ($q:1\to 0$) \\
    \midrule
    Concave corner & $U\downarrow,\;F\rightarrow$ & $F\leftarrow,\;U\uparrow$ \\
    Phase shifter & $E\rightarrow,\;D\rightarrow$ & $D\leftarrow,\;E\leftarrow$ \\
    Flip (atomic) & $J\rightarrow,\;I\rightarrow^3,\;H\rightarrow$ & $H\leftarrow,\;I\leftarrow^3,\;J\leftarrow$ \\
    \midrule
    AND / OR transition & AND macro & OR macro \\
    \midrule
    $a:0\to 1$ & $U\uparrow,\;D\leftarrow,\;A\leftarrow$ & $D\leftarrow,\;A\leftarrow$ \\
    $a:1\to 0$ & $A\rightarrow,\;D\rightarrow,\;U\downarrow$ & $A\rightarrow,\;D\rightarrow$ \\
    $b:0\to 1$ ($a=1$) & $E\uparrow,\;V\uparrow$ & $E\uparrow,\;V\uparrow$ \\
    $b:0\to 1$ ($a=0$) & $E\uparrow,\;A\rightarrow,\;V\uparrow,\;A\leftarrow$ & $E\uparrow,\;V\uparrow$ \\
    $b:1\to 0$ & $V\downarrow,\;E\downarrow$ & $V\downarrow,\;E\downarrow$ \\
    $c:0\to 1$ & $C\leftarrow,\;M\leftarrow$ & $C\leftarrow,\;M\leftarrow$ \\
    $c:1\to 0$ & $M\rightarrow,\;C\rightarrow$ & $M\rightarrow,\;C\rightarrow$ \\
    \bottomrule
  \end{tabular}
\end{center}

Between macros, every flip stands in a full normal phase ($I\in\{0,3\}$) with its crossing passage $(1,2)\to\dots\to(2,-2)$ open; since the planar dual is connected and every edge has its extra pair of flips, the player can walk between all outer face regions.
During a flip macro, the player never needs to cross that flip while $I\in\{1,2\}$: in the forward macro all three pushing cells are reached from above, walking between the passage column $x=2$ and the open region $x\leq -1$ along row $y=-3$ around the island $\{0,1\}\times\{-2,-1\}$, and in the reverse macro they are reached from below, walking between the passage column $x=1$ and the open region $x\geq 4$ along row $y=3$ around the island $\{2,3\}\times\{1,2\}$.
Inside AND and OR, the only non-trivial interior entries are:
\begin{itemize}
  \item $A\leftarrow$ needs $(4,0)$: in AND, $a=0$ forces $c=0$, so the player enters from the right at $(6,-1)$; in OR, either $c=0$ (enter via $(7,-1)$) or $c=1,a=0$ forces $b=1$ (enter via $(4,-1)$).
  \item $V\uparrow$ needs $(3,0)$ (AND) or $(4,0)$ (OR): in AND with $a=0$ (forcing $c=0$), push $A$ temporarily from $3$ to~$4$ so the player stands at $(3,0)$ to push $V\uparrow$, then enter from $(6,-1)$ to push $A$ back to~$3$; in AND with $a=1$ (forcing $c=0$ since $b=0$), enter $(3,0)$ from the right via $(6,-1)\to(6,0)\to(5,0)\to(4,0)\to(3,0)$; in OR with $a=1$, enter via $(3,-1)\to(3,0)\to(4,0)$, while in OR with $a=0$ (forcing $c=0$ since $b=0$), enter from the right via $(7,-1)\to\dots\to(4,0)$.
  \item $C\rightarrow$ needs $(5,0)$ (AND, where $c=1$ forces $a=b=1$, entering via $(3,-1)$) or $(6,0)$ (OR, where $c=1$ forces $a=1$ or $b=1$, entering via $x=3$ or $x=4$).
\end{itemize}

\section{\texorpdfstring{Details for Push-$k$S}{Details for Push-kS}}
\label{app:push-k-s}

Here we summarize the width-$w$ utility and finite core coordinates ($w=k+1\geq 2$), the macro routes through thick tunnels, and the fixed-core global composition used in Section~\ref{sec:push-k-s}.

\subsection{Parameterized utilities, core rectangles, normal slots, and macro routes}
\label{app:pks-geom}

Let $m$ be the smallest odd integer with $m\geq\max(3,w)$.
The width-$w$ routing utilities have virtual walls (cells of~$W$, which hold the frozen boxes~$B_W$ in the instance; unions of $\geq w\times w$ rectangles) and normal box slots ($q\in\{0,1\}$):
\begin{center}
  \scriptsize
  \setlength{\tabcolsep}{2pt}
  \begin{tabular}{@{}lll@{}}
    \toprule
    Utility & Virtual walls & Normal box slots ($q\in\{0,1\}$) \\
    \midrule
    Line & $1\leq y\leq w$ & $(2j+q,0)$ \\
    Corner & $\{x\leq w,\,-w\leq y\leq -1\}$ & $F=(-2+q,0),\,U=(0,1+q);\,K=(0,0)$ \\
           & $\cup\{1\leq x\leq w,\,y\geq -w\}$ & \\
    Shifter & $\{1\leq y\leq w\}$ & $D=(q,0),\,E=(m+2+q,0)$ \\
            & $\cup\{2\leq x\leq m+1,\,-w\leq y\leq -1\}$ & \\
    Flip & $\{1\leq y\leq w:\ x\leq 0\text{ or }x\in[2,w+1]\}$ & $H=(-w+q,0),\,I=(3q,0),$ \\
         & $\cup\{-w\leq y\leq -1:\ x\in[2-w,1]\text{ or }x\geq 3\}$ & $J=(w+2+q,0)$; passage: \\
         & & $(1,w)\to\dots\to(1,0)\to(2,0)\to\dots\to(2,-w)$ \\
    \bottomrule
  \end{tabular}
\end{center}
In a thick flip, the two cavity zones are $[2-w,0]\times\{0\}$ and $[3,w+1]\times\{0\}$, giving the cascade $H_x\geq 1-w \Rightarrow I_x\geq 2 \Rightarrow J_x\geq w+3$ of Lemma~\ref{lem:thick-contracts}.

For the finite AND core (Figure~\ref{fig:pk-app-fanout}(b)), set
\[
  L = 6w+8,\qquad s = -6w-9,\qquad f = 3w+9,\qquad g = -6w-21,
\]
where $L$ is the protective-chain length of Section~\ref{sec:push-k-s} and $s=-L-1$, with $(a,b,c)=(0,0,0)$ outer port slots $\pi_A = (s-2w-7,g)$, $\pi_V = (3,-8w-31)$, $\pi_C = (3w+13,0)$, and tail wall ends $\eta_A = \pi_{A,x}-2w-10$, $\eta_V = \pi_{V,y}-2w-10$, $\eta_C = \pi_{C,x}+2w+10$.
Its virtual walls are the union of seven closed integer rectangles, each of width and height at least~$w$ (with the two flip islands exactly $w\times w$):
\begin{center}
  \footnotesize
  \setlength{\tabcolsep}{6pt}
  \begin{tabular}{@{}lll@{}}
    \toprule
    Wall rectangle & $x$-range & $y$-range \\
    \midrule
    Bottom wall & $[s-w,\,\eta_C]$ & $[1,\,w]$ \\
    Protective corner / lower $A$ left wall & $[s-w,\,s-1]$ & $[-f,\,w]$ \\
    Flip left island ($w\times w$) & $[s-w,\,s-1]$ & $[-f-w-1,\,-f-2]$ \\
    Flip right island ($w\times w$) & $[s+1,\,s+w]$ & $[-f-1,\,-f+w-2]$ \\
    Upper $A$ right wall & $[s+1,\,s+w]$ & $[g-w,\,-f-3]$ \\
    West-tail roof & $[\eta_A,\,s+w]$ & $[g-w,\,g-1]$ \\
    $V$ right wall / AND roof & $[4,\,w+3]$ & $[\eta_V,\,-1]$ \\
    \bottomrule
  \end{tabular}
\end{center}
The protective corner sits at $K_1=(s,0)$, the vertical flip at $(s,-f)$ via $(x,y)\mapsto(s-y,-f-x)$, and the upper corner turning $A$ west at $K_2=(s,g)$.
The $A$ branch's rightmost wall sits at $x=s+w=-5w-9$, leaving more than $5w$ open columns west of $V$ at $x=3$.
For a legal state $(a,b,c)$ ($c\leq a\wedge b$), the normal working boxes of the finite AND core are:
\begin{itemize}
  \item west tail: $(s-1-2j-a,\,g)$ for $0\leq j\leq w+3$ ($j=0$ is $F_2$);
  \item upper vertical tail: $(s,\,g+2+2j-a)$ for $0\leq j\leq w+4$ ($j=0$ is $U_2$, $j=w+4$ is flip's~$J$);
  \item flip middle box: $I=(s,-f-3a)$;
  \item lower vertical tail: $(s,\,-f+w+2j-a)$ for $0\leq j\leq w+4$ ($j=0$ is flip's~$H$, $j=w+4$ is $U_1$);
  \item protective horizontal chain: $(s+2+2j-a,\,0)$ for $0\leq j\leq 3w+4$ ($j=0$ is $F_1$, $j=3w+4$ is $D$);
  \item core $A$: $(3-a,0)$; $V$ branch: $(3,-1-2j-b)$ ($0\leq j\leq 4w+15$); $C$ branch: $(w+5+2j-c,0)$ ($0\leq j\leq w+4$).
\end{itemize}
The finite OR core uses just two rectangles---bottom wall $[\eta_A,\eta_C]\times[1,w]$ and right wall/roof $[5,w+4]\times[\eta_V,-1]$---with $(a,b,c)=(0,0,0)$ outer port slots $\pi_A=(-2w-7,0)$, $\pi_V=(4,-2w-13)$, $\pi_C=(3w+14,0)$ (and $\eta_A,\eta_V,\eta_C$ defined by the same formulas as above) and normal boxes $(1-2j-a,0)$ ($0\leq j\leq w+4$), $A=(3-a,0)$, $(4,-1-2j-b)$ ($0\leq j\leq w+6$), and $(w+6+2j-c,0)$ ($0\leq j\leq w+4$).
Both cores fit inside a box of side $200(w+3)$.
Condition~(C1) holds because every working box moves between its phase-$0$ and phase-$1$ slots inside its own straight track.
For~(C2), the argument of Appendix~\ref{app:pkfs-geom} carries over: every track cell of a thick utility borders a wall on at least one side, corners add only arcs into their sink~$K$, and the open region of the AND core between the $A$ branch and the $V$ track (and the open region left of $V$ in OR) holds no box and only sends arcs into tracks.
As all cores share one orientation, the only arcs between box-bearing tracks are $(3,-1)\to(3,0)$ (AND) and $(4,-1)\to(4,0)$ (OR), both from a vertical to a horizontal track, so every box-bearing component is straight.
For~(C3), all intra-track normal spacings are at least~$2$: $2$ on lines and splices, $\geq w+2$ for the $A/C$ pair of AND and of OR, $m+2\geq 5$ in a phase shifter, and $(w,w+2)$ or $(w+2,w)$ in a thick flip.

\subparagraph*{Macro routes through thick tunnels.}
The single-box macros follow the same push sequences as Appendix~\ref{app:pkfs-macros} (with AND's $a$-transition sweeping the west tail, upper tail, $I$ three times, lower tail, and the $3w+5$ boxes of the protective chain in order before~$A$, and reversing for $a:1\to 0$).
Every thickened roof only lengthens an empty straight walk without blocking any pushing cell:
\begin{itemize}
  \item In a phase shifter, the player enters under the $m\times w$ roof from $(1,-1)$ (forward, walking east to $(m+1,0)$ to push $E\rightarrow$) or from $(m+2,-1)$ (reverse, walking west to $(2,0)$ to push $D\leftarrow$).
  \item In a thick flip (forward $q:0\to 1$), the player enters from above via $(2,-1)$ to reach $(w+1,0)$ for $J\rightarrow$, detours around the $w\times w$ upper island to $(1-w,-1)$ to walk to $(-1,0)$ and push $I\rightarrow^3$ (finishing at the open crossing $(2,0)$), then pushes $H\rightarrow$ from $(-w-1,0)$; the reverse macro mirrors this from below via $(1,1)$ and $(w+2,1)$.
  \item In AND ($x_{\mathrm{in}}=w+4$) and OR ($x_{\mathrm{in}}=w+5$), the right tunnel entry is $(x_{\mathrm{in}},-1)\to(x_{\mathrm{in}},0)$, open whenever $c=0$.
    When $b:0\to 1$ in AND with $a=0$ (forcing $c=0$), the player pushes $A$ from $3$ to~$4$, pushes $V\uparrow$ from $(3,0)$, and walks from $(x_{\mathrm{in}},-1)$ through the empty tunnel to $(5,0)$ to restore $A$ to~$3$; in OR, $V\uparrow$ needs $(4,0)$, reached via $(3,-1)\to(3,0)\to(4,0)$ when $a=1$ and via $(x_{\mathrm{in}},-1)\to\dots\to(4,0)$ when $a=0$ (which forces $c=0$).
    For $C\rightarrow$ ($x_{\mathrm{in}}\to x_{\mathrm{in}}+1$, needing $(x_{\mathrm{in}}-1,0)$), $c=1$ guarantees $a=b=1$ in AND (entering via $(3,-1)$) and $a=1$ or $b=1$ in OR (entering via $x=3$ or $x=4$).
\end{itemize}

\subsection{Fixed-core routing, offset adapters, and global walkability}
\label{app:pks-comp}

When embedding the cores into a planar orthogonal grid drawing of~$G$, we must \emph{never scale the unit-grid cores} (since working boxes stay $1\times 1$); instead, we scale only the external routing geometry around each fixed core.

Let $\beta_0$ bound both finite cores and their local pushing cells inside the square $\mathcal{C}_{\beta_0}=[-\beta_0,\beta_0]^2$, set the routing clearance to $r = 100(w+3)$, and extend the three straight tails (west, north, east) to $\mathcal{C}_\beta$ with $\beta \geq 4r+4\beta_0$.
First we fix routing templates.
The tails of every core leave through its west, north, and east sides, while the three edges at a vertex of the drawing leave it in three of the four directions, so there are $12$ cases: four choices of the three outer sides and three cyclic-order-preserving bijections from the tails to them.
In each case, since the bijection preserves the cyclic order, the annulus between the squares of radius~$1$ and~$10$ contains three disjoint curves joining the matched side midpoints, with radial ends; replacing them by nearby orthogonal grid polylines and scaling gives an integer $N_0$, independent of~$w$ and~$G$, and for each case a template of three disjoint simple orthogonal polylines from the edge midpoints of $\mathcal{C}_{N_0}$ to the matched edge midpoints of $\mathcal{C}_{10N_0}$, with radial ends and pairwise distance at least~$1$.

Now set $\mu = 100(\beta+r+1)$, $\beta_2 = N_0 \mu$, and $\beta_1 = \beta_2 - 12r$, and extend each core's three straight tails to $\mathcal{C}_{\beta_1}$.
The west tail lands at $(-\beta_1,y_0)$ with $|y_0|\leq \beta$, which may not sit at the edge midpoint $(-\beta_2,0)$.
To snap it to $(-\beta_2,0)$ without creating short bends when $|y_0|$ is small, attach the explicit five-segment overshoot-and-return \emph{offset adapter} with $z_0 = y_0 - \beta - 4r$ (Figure~\ref{fig:pk-app-adapter}(a)):
\[
  (-\beta_1,y_0)\to(-\beta_1-4r,y_0)\to(-\beta_1-4r,z_0)\to(-\beta_1-8r,z_0)\to(-\beta_1-8r,0)\to(-\beta_2,0).
\]
Its five segments have lengths $4r$, $\beta+4r$, $4r$, $-z_0\geq 4r$, and $4r$, and all non-adjacent segments sit at distance at least $4r$.
Rotated copies handle the north and east tails inside disjoint $12r$-wide strips outside $\mathcal{C}_{\beta_1}$.
From the three edge midpoints of $\mathcal{C}_{\beta_2}$, attach the template of the vertex's case scaled by~$\mu$ to reach the desired edge midpoints of $\mathcal{C}_{10\beta_2}$ (Figure~\ref{fig:pk-app-adapter}(b)), with every segment length and clearance at least $4r$.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[paper figure,x=1mm,y=1mm]
\path[use as bounding box] (0.00,5.00) rectangle (134.00,55.50);
\path[fill=black!4] (14.00,12.0) rectangle (50.00,50.5);
\draw[guide] (14.00,12.0) -- (14.00,50.5);
\draw[guide] (50.00,12.0) -- (50.00,50.5);
\node[figure label,anchor=south,font=\fontsize{7.6}{8}\selectfont] at (14.00,51.1) {$x=-\beta_2$};
\node[figure label,anchor=south,font=\fontsize{7.6}{8}\selectfont] at (50.00,51.1) {$x=-\beta_1$};
\draw[black!25,densely dotted,line width=0.4pt] (7.0,28.00) -- (51.0,28.00);
\node[figure label,anchor=west,font=\fontsize{7.2}{8}\selectfont,text=black!65] at (51.5,28.00) {$y=0$};
\draw[line width=1.1pt,trainfill!90!black] (56.0,23.00) -- (50.00,23.00) -- (38.00,23.00) -- (38.00,43.50) -- (26.00,43.50) -- (26.00,28.00) -- (14.00,28.00) -- (7.5,28.00);
\node[circle,fill=sepred,inner sep=0pt,minimum size=1.4mm] at (50.00,23.00) {};
\node[circle,fill=sepred,inner sep=0pt,minimum size=1.4mm] at (14.00,28.00) {};
\node[figure label,anchor=west,font=\fontsize{7.3}{8}\selectfont] at (51.2,20.70) {$(-\beta_1,y_0)$};
\node[figure label,anchor=east,font=\fontsize{7.3}{8}\selectfont] at (12.8,30.20) {$(-\beta_2,0)$};
\node[figure label,anchor=south,font=\fontsize{7.3}{8}\selectfont] at (32.00,44.70) {$y=z_0=y_0-\beta-4r$};
\draw[dimline] (14.00,13.2) -- (26.00,13.2);
\node[figure label,anchor=south,font=\fontsize{7.0}{8}\selectfont] at (20.00,13.8) {$4r$};
\draw[dimline] (26.00,13.2) -- (38.00,13.2);
\node[figure label,anchor=south,font=\fontsize{7.0}{8}\selectfont] at (32.00,13.8) {$4r$};
\draw[dimline] (38.00,13.2) -- (50.00,13.2);
\node[figure label,anchor=south,font=\fontsize{7.0}{8}\selectfont] at (44.00,13.8) {$4r$};
\draw[dimline] (40.00,23.00) -- (40.00,43.50);
\node[figure label,anchor=west,font=\fontsize{7.0}{8}\selectfont] at (40.40,33.25) {$\beta+4r$};
\node[figure label,anchor=north,font=\fontsize{8.2}{9.5}\selectfont] at (32.5,9.5) {(a)~Five-segment offset adapter (all clearances $\geq 4r$)};
\draw[black!20,line width=0.4pt] (66.5,9.5) -- (66.5,53.5);
\path[fill=reachfill!40,draw=black,line width=0.45pt] (79.50,11.00) rectangle (121.50,53.00);
\path[fill=black!5,draw=black!70,dash pattern=on 2pt off 1.5pt] (88.30,19.80) rectangle (112.70,44.20);
\path[fill=white,draw=black!60] (92.30,23.80) rectangle (108.70,40.20);
\path[fill=barfill!65,draw=black,line width=0.45pt] (96.30,27.80) rectangle (104.70,36.20);
\node[figure label,font=\fontsize{7.2}{8}\selectfont] at (100.50,32.00) {core};
\draw[line width=0.95pt,trainfill!90!black] (96.30,33.40) -- (92.30,33.40) -- (91.00,33.40) -- (91.00,29.60) -- (89.70,29.60) -- (89.70,32.00) -- (88.30,32.00) -- (84.00,32.00) -- (84.00,15.00) -- (100.50,15.00) -- (100.50,11.00);
\draw[line width=0.95pt,shortfill!85!black] (101.70,36.20) -- (101.70,40.20) -- (101.70,41.50) -- (98.30,41.50) -- (98.30,42.80) -- (100.50,42.80) -- (100.50,44.20) -- (100.50,49.00) -- (84.00,49.00) -- (84.00,35.00) -- (81.50,35.00) -- (81.50,32.00) -- (79.50,32.00);
\draw[line width=0.95pt,orange!85!black] (104.70,30.70) -- (108.70,30.70) -- (110.00,30.70) -- (110.00,34.20) -- (111.30,34.20) -- (111.30,32.00) -- (121.50,32.00);
\node[figure label,anchor=south east,font=\fontsize{7.2}{8}\selectfont] at (108.20,24.30) {$\mathcal{C}_{\beta_1}$};
\node[figure label,anchor=south east,font=\fontsize{7.2}{8}\selectfont] at (112.40,20.20) {$\mathcal{C}_{\beta_2}$};
\node[figure label,anchor=south east,font=\fontsize{7.4}{8}\selectfont] at (120.70,11.80) {$\mathcal{C}_{10\beta_2}$};
\node[port] at (79.50,32.00) {};
\node[port] at (100.50,11.00) {};
\node[port] at (121.50,32.00) {};
\node[figure label,anchor=north,font=\fontsize{8.2}{9.5}\selectfont] at (100.50,9.5) {(b)~Fixed-core routing inside $\mathcal{C}_{10\beta_2}$};
\end{tikzpicture}%
  \caption{Fixed-core global composition for Push-$k$S without scaling the unit-grid cores.
    (a)~The five-segment overshoot-and-return offset adapter snaps a tail at $(-\beta_1,y_0)$ to $(-\beta_2,0)$ with every segment length and non-adjacent clearance at least $4r$, even when $|y_0|$ is small.
    (b)~Concentric squares $\mathcal{C}_{\beta_1}\subset \mathcal{C}_{\beta_2}\subset \mathcal{C}_{10\beta_2}$ join the unscaled core's west, north, and east tails to any three outer ports in the same cyclic order.}
  \label{fig:pk-app-adapter}
\end{figure}

Finally, take a rank-compressed planar orthogonal grid drawing of~$G$~\cite{tamassia1987embedding} and scale its coordinates by $\Delta = 100\beta_2 + 100r$.
Place each core and its routing square $\mathcal{C}_{10\beta_2}$ at its vertex, realize every $90^\circ$ bend by a thick concave corner, insert a thick flip whenever wall sides mismatch, place two extra thick flips on one long segment of each edge, and insert a thick phase shifter on each straight segment whose endpoint reference-slot distance is odd (every segment has length at least $4r$, which easily accommodates it), splicing all straight tails with overlap at least $w+3$ so every wall block remains a union of $\geq w\times w$ rectangles.
Finally, surround the bounding box by an empty outer margin of width $r$ and place the initial player $p_0$ in this margin.
Because $w$ and all routing constants are fixed, the resulting board has polynomial area and is constructed in polynomial time.

\subparagraph*{Global walkability and outer-port claim propagation.}
Because $G$ is $3$-connected, every face boundary is a simple cycle and every face retains a connected inner empty region outside the thin routing strips, linked to the outer entrances of every utility and gate core.
As in Appendix~\ref{app:pkfs-macros}, between macros every flip is in a normal phase ($I\in\{0,3\}$) with its crossing passage open, and every edge carries its extra pair of flips, so the player can walk between all faces; during a flip macro the player stays on one side of that flip (by the routes above), so its passage, blocked while $I\in\{1,2\}$, is never needed.

For soundness, Section~\ref{sec:push-k-s} proved the NCL threshold inequalities on the near-core boxes ($U_1,E,M$ for AND; $D,E,M$ for OR).
Along each vertex branch from a near-core box to its outer port box on the boundary of $\mathcal{C}_{10\beta_2}$ (in particular along AND's $A$-branch $U_1\to H\to J\to U_2\to F_2\to X_{e_A,u}$, using the contrapositive of the upper corner contract at $U_2\to F_2$), composing Part~1 of Lemma~\ref{lem:thick-contracts} yields $\text{near claim}\Rightarrow\text{outer claim}$ for every port.
Because NCL constraints are monotone in inflow, every vertex satisfies its constraint using the outer-port claims $i(e,u)$ alone, completing the proof of Theorem~\ref{thm:push-k-s}.

\end{document}